\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem,booktabs,array,longtable}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\disj}{\mathrel{|}}
\newcommand{\cross}{\mathrel{\times}}
\newcommand{\inside}{\subset}
\newcommand{\co}[1]{\overline{#1}}
\newcommand{\PP}{\mathcal P}
\newcommand{\FF}{\mathrm F}
\newcommand{\I}{\mathrm I}\newcommand{\II}{\mathrm{II}}\newcommand{\III}{\mathrm{III}}
\newcommand{\Inc}{\operatorname{Inc}}
\newcommand{\val}{\operatorname{val}}

\setlist{itemsep=2pt,topsep=3pt}
\newcommand{\figfit}[1]{\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{#1}}
\tikzset{every node/.style={},wht/.style={circle,draw,fill=white,inner sep=0pt,minimum size=5.5pt},blk/.style={circle,draw,fill=black,inner sep=0pt,minimum size=5.5pt},
cen/.style={circle,draw=blue!60!black,fill=blue!25,inner sep=0pt,minimum size=5.5pt},wit/.style={circle,draw=black!70,fill=orange!55,inner sep=0pt,minimum size=4.5pt},
edge/.style={line width=.6pt},non/.style={line width=.7pt,red!75!black,densely dashed},lab/.style={font=\scriptsize,inner sep=0pt},
cored/.style={circle,draw,fill=black,inner sep=0pt,minimum size=4.5pt},coc/.style={circle,draw=blue!60!black,fill=blue!25,inner sep=0pt,minimum size=4.5pt},ext/.style={circle,draw,fill=orange!40,inner sep=.6pt,minimum size=10pt,font=\scriptsize},
box/.style={draw,rounded corners=3pt,fill=black!6,minimum height=13pt,inner sep=2.5pt,font=\scriptsize},ln/.style={line width=.6pt},sm/.style={font=\tiny,inner sep=1pt}}
\title{Forbidden induced subgraphs of circular-arc graphs}
\newcommand*{\contact}{}
\author{Contributed by Tom Bradschetl\thanks{No academic affiliation.\ifx\contact\empty\else\ Contact: \contact\fi}\\[6pt]
  \small Proof, programs, formalization and text: Claude Opus 5.6\\
  \small (Anthropic, model \texttt{claude-opus-5-6}, in Claude Code 2.1.358, effort level \texttt{max}),\\
  \small see the section \hyperref[sec:prov]{Provenance}}
\date{January 1, 2027}
\begin{document}
\maketitle
%
\begin{abstract}
We determine all minimal forbidden induced subgraphs of the class of circular-arc graphs: the graphs of \emph{cycle type}, which are given by a cycle of length at least four some of whose vertices are marked, $24$ one-parameter families of graphs, and $34$ sporadic graphs with $6$ to $10$ vertices.
In the first part of the proof we consider systems of chords of a circle, and prescribe for any two of them whether they cross or on which sides of each other they lie. We determine the minimal systems of such relations which cannot be realized; with $n\ge8$ elements there are at most eleven of them for every $n$. In the second part we show that a minimal
forbidden graph is determined by a suitable system of this kind which is contained in it. Systems with at most ten elements, and graphs in which the smallest non-realizable system has at most nine elements, are treated by an exhaustive computer search. A formalization in Lean proves the main theorem under one hypothesis, which is the result of the second of these searches.
\end{abstract}

\section{Introduction}\label{sec:intro}
A graph is a \emph{circular-arc graph} (\emph{CA graph}) if it is the intersection graph of a family of arcs of a circle. For the related class of interval graphs the minimal forbidden induced subgraphs were found by Lekkerkerker and Boland \cite{LB} in 1962. For circular-arc graphs the corresponding question goes back to Klee \cite{Klee} and Tucker
\cite{Tucker}; see the survey \cite{DGS}. Several special cases have been settled: Tucker \cite{Tucker2} treated proper and unit circular-arc graphs, Trotter and Moore \cite{TM} complements of bipartite graphs, Bonomo, Dur\'an, Grippo and Safe \cite{BDGS} some other hereditary classes, Cao, Grippo and Safe \cite{CGS} normal Helly circular-arc graphs, and Cao, Derbisz and Krawczyk
\cite{CDK,CK2,CK3} split graphs and chordal graphs. Francis, Hell and Stacho \cite{FHS} characterized circular-arc graphs by forbidden structures of a different kind. As far as we know, the complete list of the minimal forbidden induced subgraphs has not been published before.

A \emph{minimal non-CA graph} is a graph which is not a CA graph, but all of whose proper induced subgraphs are. We first describe the graphs in our list. They are divided into four groups.

\subsection{The graphs of cycle type}
The basic case is a cycle $C_m$, $m\ge4$, together with an isolated vertex $c$. In general, some vertices of the cycle are \emph{flipped}. In a model this means that an arc is replaced by its complement.

\begin{definition}\label{def:cycle}
Let $m\ge4$, $F\subseteq\mathbb Z_m$, and let $D$ be a set of indices $i$ with $i,i+1\in F$. The graph of \emph{cycle type} with these parameters has the following vertices: $v_i$, $i\in\mathbb Z_m$ ($v_i$ is called \emph{flipped} if $i\in F$); a vertex $c$; for every $i$ such that at least one of $i,i+1$ is in $F$ and $i\notin D$, a
vertex $w_i$; for $i\in D$ two vertices $w'_i,w''_i$. The edges are:
\begin{itemize}
\item two unflipped vertices $v_i,v_j$ are adjacent iff $j=i\pm1$;
\item if exactly one of $v_i,v_{i+1}$ is flipped, $w_i$ is adjacent to the unflipped one of them; for $i\in D$, $w_i'$ is adjacent to $w_i''$;
\item a flipped vertex $v_i$ is adjacent to all other vertices except $w_{i-1}$ and $w_i$, resp.\ $w''_{i-1}$ (if $i-1\in D$) and $w'_i$ (if $i\in D$).
\end{itemize}
There are no other edges.
\end{definition}
So there is no witness $w_i$ between two consecutive unflipped vertices, one between an unflipped and a flipped vertex, and between two consecutive flipped vertices there is either one witness, which is adjacent to none of them, or there are two adjacent witnesses, each of which misses one of them. See Figures \ref{fig:cycle} and \ref{fig:cyclefour}.

\begin{figure}[htbp]\centering
\figfit{%
\begin{tabular}{c@{\qquad\qquad}c}
\begin{tikzpicture}
\node[wht] (n0) at (90.0:1.50) {};
\node[lab] at (90.0:1.80) {$v_1$};
\node[wht] (n1) at (30.0:1.50) {};
\node[lab] at (30.0:1.80) {$v_2$};
\node[wht] (n2) at (-30.0:1.50) {};
\node[lab] at (-30.0:1.80) {$v_3$};
\node[wht] (n3) at (-90.0:1.50) {};
\node[lab] at (-90.0:1.80) {$v_4$};
\node[wht] (n4) at (-150.0:1.50) {};
\node[lab] at (-150.0:1.80) {$v_5$};
\node[wht] (n5) at (-210.0:1.50) {};
\node[lab] at (-210.0:1.80) {$v_6$};
\node[cen] (n6) at (0,0) {};
\node[lab,right=4pt] at (0,0) {$c$};
\draw[edge] (n0)--(n1);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n4);
\draw[edge] (n4)--(n5);
\draw[edge] (n5)--(n0);
\end{tikzpicture}&\begin{tikzpicture}
\node[wht] (n0) at (90.0:1.90) {};
\node[lab] at (90.0:1.57) {$v_1$};
\node[blk] (n1) at (45.0:1.90) {};
\node[lab] at (45.0:1.57) {$v_2$};
\node[wht] (n2) at (0.0:1.90) {};
\node[lab] at (0.0:1.57) {$v_3$};
\node[wht] (n3) at (-45.0:1.90) {};
\node[lab] at (-45.0:1.57) {$v_4$};
\node[blk] (n4) at (-90.0:1.90) {};
\node[lab] at (-90.0:1.57) {$v_5$};
\node[blk] (n5) at (-135.0:1.90) {};
\node[lab] at (-135.0:1.57) {$v_6$};
\node[blk] (n6) at (-180.0:1.90) {};
\node[lab] at (-180.0:1.57) {$v_7$};
\node[wht] (n7) at (-225.0:1.90) {};
\node[lab] at (-225.0:1.57) {$v_8$};
\node[cen] (n8) at (0,0) {};
\node[lab,right=4pt] at (0,0) {$c$};
\node[wit] (n9) at (67.5:2.94) {};
\node[lab] at (67.5:3.24) {$w_1$};
\node[wit] (n10) at (22.5:2.94) {};
\node[lab] at (22.5:3.24) {$w_2$};
\node[wit] (n11) at (-67.5:2.94) {};
\node[lab] at (-67.5:3.24) {$w_4$};
\node[wit] (n12) at (-112.5:2.94) {};
\node[lab] at (-112.5:3.24) {$w_5$};
\node[wit] (n13) at (-146.0:3.08) {};
\node[lab] at (-146.0:3.38) {$w'_6$};
\node[wit] (n14) at (-169.0:3.08) {};
\node[lab] at (-169.0:3.38) {$w''_6$};
\node[wit] (n15) at (-202.5:2.94) {};
\node[lab] at (-202.5:3.24) {$w_7$};
\draw[edge] (n0)--(n1);
\draw[edge] (n0)--(n9);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n10);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n4);
\draw[edge] (n3)--(n11);
\draw[edge] (n4)--(n5);
\draw[edge] (n5)--(n6);
\draw[edge] (n13)--(n14);
\draw[edge] (n6)--(n7);
\draw[edge] (n7)--(n15);
\draw[edge] (n7)--(n0);
\draw[non] (n1)--(n9);
\draw[non] (n1)--(n10);
\draw[non] (n4)--(n11);
\draw[non] (n4)--(n12);
\draw[non] (n5)--(n12);
\draw[non] (n5)--(n13);
\draw[non] (n6)--(n14);
\draw[non] (n6)--(n15);
\end{tikzpicture}
\end{tabular}
}
\caption{Graphs of cycle type. Left: the basic case $C_6+K_1$. Right: a graph with $m=8$, $F=\{2,5,6,7\}$ and $D=\{6\}$. White vertices are unflipped, black vertices are flipped. A black vertex is adjacent to \emph{all} other vertices except those to which it is joined by a dashed line; most of these edges are not drawn. All other edges are drawn as solid lines.}\label{fig:cycle}
\end{figure}

\begin{figure}[htbp]\centering
\figfit{%
\begin{tabular}{ccccc}
\shortstack{\begin{tikzpicture}
\node[wht] (n0) at (90.0:0.78) {};
\node[wht] (n1) at (0.0:0.78) {};
\node[wht] (n2) at (-90.0:0.78) {};
\node[wht] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n0);
\end{tikzpicture}\\[2pt]\small $n=5$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[wht] (n1) at (0.0:0.78) {};
\node[wht] (n2) at (-90.0:0.78) {};
\node[wht] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (45.0:1.21) {};
\node[wit] (n6) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n1)--(n5);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n0);
\draw[edge] (n3)--(n6);
\draw[non] (n0)--(n5);
\draw[non] (n0)--(n6);
\end{tikzpicture}\\[2pt]\small $n=7$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[wht] (n2) at (-90.0:0.78) {};
\node[wht] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (45.0:1.21) {};
\node[wit] (n6) at (-45.0:1.21) {};
\node[wit] (n7) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n6);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n0);
\draw[edge] (n3)--(n7);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n0)--(n7);
\end{tikzpicture}\\[2pt]\small $n=8$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[wht] (n2) at (-90.0:0.78) {};
\node[wht] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (61.0:1.26) {};
\node[wit] (n6) at (29.0:1.26) {};
\node[wit] (n7) at (-45.0:1.21) {};
\node[wit] (n8) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n5)--(n6);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n7);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n0);
\draw[edge] (n3)--(n8);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n1)--(n7);
\draw[non] (n0)--(n8);
\end{tikzpicture}\\[2pt]\small $n=9$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[wht] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[wht] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (45.0:1.21) {};
\node[wit] (n6) at (-45.0:1.21) {};
\node[wit] (n7) at (-135.0:1.21) {};
\node[wit] (n8) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n1)--(n5);
\draw[edge] (n1)--(n2);
\draw[edge] (n1)--(n6);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n7);
\draw[edge] (n3)--(n0);
\draw[edge] (n3)--(n8);
\draw[non] (n0)--(n5);
\draw[non] (n2)--(n6);
\draw[non] (n2)--(n7);
\draw[non] (n0)--(n8);
\end{tikzpicture}\\[2pt]\small $n=9$} \\[8pt]
\shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[wht] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (45.0:1.21) {};
\node[wit] (n6) at (-45.0:1.21) {};
\node[wit] (n7) at (-135.0:1.21) {};
\node[wit] (n8) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n7);
\draw[edge] (n3)--(n0);
\draw[edge] (n3)--(n8);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n2)--(n6);
\draw[non] (n2)--(n7);
\draw[non] (n0)--(n8);
\end{tikzpicture}\\[2pt]\small $n=9$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[blk] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (45.0:1.21) {};
\node[wit] (n6) at (-45.0:1.21) {};
\node[wit] (n7) at (-135.0:1.21) {};
\node[wit] (n8) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n0);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n2)--(n6);
\draw[non] (n2)--(n7);
\draw[non] (n3)--(n7);
\draw[non] (n3)--(n8);
\draw[non] (n0)--(n8);
\end{tikzpicture}\\[2pt]\small $n=9$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[wht] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (61.0:1.26) {};
\node[wit] (n6) at (29.0:1.26) {};
\node[wit] (n7) at (-45.0:1.21) {};
\node[wit] (n8) at (-135.0:1.21) {};
\node[wit] (n9) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n5)--(n6);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n8);
\draw[edge] (n3)--(n0);
\draw[edge] (n3)--(n9);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n1)--(n7);
\draw[non] (n2)--(n7);
\draw[non] (n2)--(n8);
\draw[non] (n0)--(n9);
\end{tikzpicture}\\[2pt]\small $n=10$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[blk] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (61.0:1.26) {};
\node[wit] (n6) at (29.0:1.26) {};
\node[wit] (n7) at (-45.0:1.21) {};
\node[wit] (n8) at (-135.0:1.21) {};
\node[wit] (n9) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n5)--(n6);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n0);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n1)--(n7);
\draw[non] (n2)--(n7);
\draw[non] (n2)--(n8);
\draw[non] (n3)--(n8);
\draw[non] (n3)--(n9);
\draw[non] (n0)--(n9);
\end{tikzpicture}\\[2pt]\small $n=10$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[wht] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (61.0:1.26) {};
\node[wit] (n6) at (29.0:1.26) {};
\node[wit] (n7) at (-29.0:1.26) {};
\node[wit] (n8) at (-61.0:1.26) {};
\node[wit] (n9) at (-135.0:1.21) {};
\node[wit] (n10) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n5)--(n6);
\draw[edge] (n1)--(n2);
\draw[edge] (n7)--(n8);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n9);
\draw[edge] (n3)--(n0);
\draw[edge] (n3)--(n10);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n1)--(n7);
\draw[non] (n2)--(n8);
\draw[non] (n2)--(n9);
\draw[non] (n0)--(n10);
\end{tikzpicture}\\[2pt]\small $n=11$} \\[8pt]
\shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[blk] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (61.0:1.26) {};
\node[wit] (n6) at (29.0:1.26) {};
\node[wit] (n7) at (-29.0:1.26) {};
\node[wit] (n8) at (-61.0:1.26) {};
\node[wit] (n9) at (-135.0:1.21) {};
\node[wit] (n10) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n5)--(n6);
\draw[edge] (n1)--(n2);
\draw[edge] (n7)--(n8);
\draw[edge] (n2)--(n3);
\draw[edge] (n3)--(n0);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n1)--(n7);
\draw[non] (n2)--(n8);
\draw[non] (n2)--(n9);
\draw[non] (n3)--(n9);
\draw[non] (n3)--(n10);
\draw[non] (n0)--(n10);
\end{tikzpicture}\\[2pt]\small $n=11$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[blk] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (61.0:1.26) {};
\node[wit] (n6) at (29.0:1.26) {};
\node[wit] (n7) at (-45.0:1.21) {};
\node[wit] (n8) at (-119.0:1.26) {};
\node[wit] (n9) at (-151.0:1.26) {};
\node[wit] (n10) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n5)--(n6);
\draw[edge] (n1)--(n2);
\draw[edge] (n2)--(n3);
\draw[edge] (n8)--(n9);
\draw[edge] (n3)--(n0);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n1)--(n7);
\draw[non] (n2)--(n7);
\draw[non] (n2)--(n8);
\draw[non] (n3)--(n9);
\draw[non] (n3)--(n10);
\draw[non] (n0)--(n10);
\end{tikzpicture}\\[2pt]\small $n=11$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[blk] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (61.0:1.26) {};
\node[wit] (n6) at (29.0:1.26) {};
\node[wit] (n7) at (-29.0:1.26) {};
\node[wit] (n8) at (-61.0:1.26) {};
\node[wit] (n9) at (-119.0:1.26) {};
\node[wit] (n10) at (-151.0:1.26) {};
\node[wit] (n11) at (-225.0:1.21) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n5)--(n6);
\draw[edge] (n1)--(n2);
\draw[edge] (n7)--(n8);
\draw[edge] (n2)--(n3);
\draw[edge] (n9)--(n10);
\draw[edge] (n3)--(n0);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n1)--(n7);
\draw[non] (n2)--(n8);
\draw[non] (n2)--(n9);
\draw[non] (n3)--(n10);
\draw[non] (n3)--(n11);
\draw[non] (n0)--(n11);
\end{tikzpicture}\\[2pt]\small $n=12$} & \shortstack{\begin{tikzpicture}
\node[blk] (n0) at (90.0:0.78) {};
\node[blk] (n1) at (0.0:0.78) {};
\node[blk] (n2) at (-90.0:0.78) {};
\node[blk] (n3) at (-180.0:0.78) {};
\node[cen] (n4) at (0,0) {};
\node[wit] (n5) at (61.0:1.26) {};
\node[wit] (n6) at (29.0:1.26) {};
\node[wit] (n7) at (-29.0:1.26) {};
\node[wit] (n8) at (-61.0:1.26) {};
\node[wit] (n9) at (-119.0:1.26) {};
\node[wit] (n10) at (-151.0:1.26) {};
\node[wit] (n11) at (-209.0:1.26) {};
\node[wit] (n12) at (-241.0:1.26) {};
\draw[edge] (n0)--(n1);
\draw[edge] (n5)--(n6);
\draw[edge] (n1)--(n2);
\draw[edge] (n7)--(n8);
\draw[edge] (n2)--(n3);
\draw[edge] (n9)--(n10);
\draw[edge] (n3)--(n0);
\draw[edge] (n11)--(n12);
\draw[non] (n0)--(n5);
\draw[non] (n1)--(n6);
\draw[non] (n1)--(n7);
\draw[non] (n2)--(n8);
\draw[non] (n2)--(n9);
\draw[non] (n3)--(n10);
\draw[non] (n3)--(n11);
\draw[non] (n0)--(n12);
\end{tikzpicture}\\[2pt]\small $n=13$}
\end{tabular}
}
\caption{The $14$ graphs of cycle type with $m=4$. The conventions are the same as in Figure \ref{fig:cycle}; $n$ is the number of vertices.}\label{fig:cyclefour}
\end{figure}

\subsection{The graphs of dense type}
A \emph{co-path} is the complement of a path, i.e.\ it consists of vertices $w_1,\dots,w_k$ such that $w_i,w_j$ are adjacent iff $|i-j|\ge2$.

\begin{definition}\label{def:dense}
$\mathrm D_1(k)$, $k\ge6$ even, is the complement of the cycle $C_k$. $\mathrm D_2(k)$, $k\ge3$ odd, is the complement of the disjoint union of the cycle $C_k$ and an edge $K_2$. The graphs $\mathrm D_3(k),\dots,\mathrm D_{11}(k)$ consist of a co-path $w_1,\dots,w_k$, two non-adjacent vertices $a,h$ which are adjacent to all $w_i$, and
some of the vertices $x,y,u,v,c$, which have the following neighbours in the co-path:
\begin{itemize}
\item[$x$:] all $w_i$ with $i\ge3$ odd ($x$ has \emph{type} $0$), or all $w_i$ with $i$ odd ($x$ has type $1$);
\item[$y$:] all $w_i$ with $i\le k-2$, $i\equiv k$ modulo $2$ ($y$ has type $0$), or all $w_i$ with $i\equiv k$ modulo $2$ ($y$ has type $1$);
\item[$u$:] all $w_i$ except $w_1$;\qquad $v$: all $w_i$ except $w_k$;\qquad $c$: all $w_i$ with $i$ odd.
\end{itemize}
Table \ref{tab:dense} shows which of these vertices exist, and all edges between the vertices outside of the co-path.
\end{definition}

\begin{table}[htbp]\centering\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{lllllr}\toprule
graph & $k$ & $x$, $y$ & others & edges outside of the co-path & vertices\\\midrule
$\mathrm D_3(k)$ & $k\ge3$ odd & $0$, $0$ & $a,h$ & $hx,hy$ & $k+4$\\
$\mathrm D_4(k)$ & $k\ge3$ odd & $1$, $0$ & $a,h,u$ & $hx,hy,ua,uh,ux$ & $k+5$\\
$\mathrm D_5(k)$ & $k\ge3$ odd & $1$, $1$ & $a,h,u,v$ & $hx,hy,ua,uh,ux,va,vh,vy,uv$ & $k+6$\\
$\mathrm D_6(k)$ & $k\ge3$ odd & $1$, $1$ & $a,h,u,v$ & $hx,hy,ua,uh,ux,va,vh,vy,uv,xy$ & $k+6$\\
$\mathrm D_7(k)$ & $k\ge5$ odd & --, -- & $a,h,u,v,c$ & $hc,ua,uh,uc,va,vh,vc,uv$ & $k+5$\\
$\mathrm D_8(k)$ & $k\ge5$ odd & $0$, -- & $a,h,v,c$ & $hc,hx,cx,va,vh,vc$ & $k+5$\\
$\mathrm D_9(k)$ & $k\ge4$ even & $0$, $0$ & $a,h$ & $hx,ay$ & $k+4$\\
$\mathrm D_{10}(k)$ & $k\ge4$ even & $1$, $0$ & $a,h,u$ & $hx,ay,ua,uh,ux,uy$ & $k+5$\\
$\mathrm D_{11}(k)$ & $k\ge4$ even & $1$, $1$ & $a,h,u,v$ & $hx,ay,ua,uh,ux,uy,va,vh,vx,vy,uv$ & $k+6$\\\bottomrule
\end{tabular}
\caption{The graphs $\mathrm D_3(k),\dots,\mathrm D_{11}(k)$. In the third column the types of $x$ and $y$ are given.}\label{tab:dense}
\end{table}

For example, $\mathrm D_2(3)=K_{2,3}$. Figure \ref{fig:dense} shows the complements of these graphs, which are sparse.

\begin{figure}[htbp]\centering
\figfit{%
\begin{tabular}{ccc}
\shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (c0) at (90.0:.95) {};
\node[cored] (c1) at (45.0:.95) {};
\node[cored] (c2) at (0.0:.95) {};
\node[cored] (c3) at (-45.0:.95) {};
\node[cored] (c4) at (-90.0:.95) {};
\node[cored] (c5) at (-135.0:.95) {};
\node[cored] (c6) at (-180.0:.95) {};
\node[cored] (c7) at (-225.0:.95) {};
\draw[ln] (c0)--(c1);
\draw[ln] (c1)--(c2);
\draw[ln] (c2)--(c3);
\draw[ln] (c3)--(c4);
\draw[ln] (c4)--(c5);
\draw[ln] (c5)--(c6);
\draw[ln] (c6)--(c7);
\draw[ln] (c7)--(c0);
\end{tikzpicture}\\[3pt]\small $\mathrm D_1(k)$, $k\ge6$ even} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (c0) at (90.0:.95) {};
\node[cored] (c1) at (38.6:.95) {};
\node[cored] (c2) at (-12.9:.95) {};
\node[cored] (c3) at (-64.3:.95) {};
\node[cored] (c4) at (-115.7:.95) {};
\node[cored] (c5) at (-167.1:.95) {};
\node[cored] (c6) at (-218.6:.95) {};
\draw[ln] (c0)--(c1);
\draw[ln] (c1)--(c2);
\draw[ln] (c2)--(c3);
\draw[ln] (c3)--(c4);
\draw[ln] (c4)--(c5);
\draw[ln] (c5)--(c6);
\draw[ln] (c6)--(c0);
\node[cored] (e0) at (0,.3) {};\node[cored] (e1) at (0,-.3) {};\draw[ln] (e0)--(e1);
\end{tikzpicture}\\[3pt]\small $\mathrm D_2(k)$, $k\ge3$ odd} & \shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(1.76,0.77);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.76,0.77);
\draw[ln] (0.88,0.00)--(1.76,-0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.76,0.77);
\draw[ln] (1.76,0.00)--(1.76,-0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.64,0.00)--(3.08,0.00);
\draw[ln] (2.64,0.00)--(1.76,0.77);
\draw[ln] (2.64,0.00)--(1.76,-0.77);
\draw[ln] (3.08,0.00)--(1.76,-0.77);
\draw[ln] (3.87,0.00)--(4.44,0.00);
\draw[ln] (3.87,0.00)--(1.76,0.77);
\draw[ln] (3.87,0.00)--(1.76,-0.77);
\path (-0.88,0);\draw[ln,overlay] (1.76,0.77) .. controls (-1.63,0.88) and (-1.63,-0.88) .. (1.76,-0.77);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,-0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[cored] at (3.08,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (3.08,-0.18) {$w_k$};
\node[ext] at (3.87,0.00) {$a$};
\node[ext] at (4.44,0.00) {$h$};
\node[ext] at (1.76,0.77) {$x$};
\node[ext] at (1.76,-0.77) {$y$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{3}(k)$, $k\ge3$ odd} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(0.09,-0.44);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.76,0.77);
\draw[ln] (0.88,0.00)--(1.76,-0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.76,0.77);
\draw[ln] (1.76,0.00)--(1.76,-0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.64,0.00)--(3.08,0.00);
\draw[ln] (2.64,0.00)--(1.76,0.77);
\draw[ln] (2.64,0.00)--(1.76,-0.77);
\draw[ln] (3.08,0.00)--(1.76,-0.77);
\draw[ln] (3.87,0.00)--(4.44,0.00);
\draw[ln] (3.87,0.00)--(1.76,0.77);
\draw[ln] (3.87,0.00)--(1.76,-0.77);
\path (-0.88,0);\draw[ln,overlay] (1.76,0.77) .. controls (-1.63,0.88) and (-1.63,-0.88) .. (1.76,-0.77);
\draw[ln] (1.76,-0.77)--(0.09,-0.44);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,-0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[cored] at (3.08,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (3.08,-0.18) {$w_k$};
\node[ext] at (3.87,0.00) {$a$};
\node[ext] at (4.44,0.00) {$h$};
\node[ext] at (1.76,0.77) {$x$};
\node[ext] at (1.76,-0.77) {$y$};
\node[ext] at (0.09,-0.44) {$u$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{4}(k)$, $k\ge3$ odd} & \shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(0.09,-0.44);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.76,0.77);
\draw[ln] (0.88,0.00)--(1.76,-0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.76,0.77);
\draw[ln] (1.76,0.00)--(1.76,-0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.64,0.00)--(3.08,0.00);
\draw[ln] (2.64,0.00)--(1.76,0.77);
\draw[ln] (2.64,0.00)--(1.76,-0.77);
\draw[ln] (3.08,0.00)--(3.48,0.53);
\draw[ln] (3.87,0.00)--(4.44,0.00);
\draw[ln] (3.87,0.00)--(1.76,0.77);
\draw[ln] (3.87,0.00)--(1.76,-0.77);
\path (-0.88,0);\draw[ln,overlay] (1.76,0.77) .. controls (-1.63,0.88) and (-1.63,-0.88) .. (1.76,-0.77);
\draw[ln] (1.76,0.77)--(3.48,0.53);
\draw[ln] (1.76,-0.77)--(0.09,-0.44);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,-0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[cored] at (3.08,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (3.08,-0.18) {$w_k$};
\node[ext] at (3.87,0.00) {$a$};
\node[ext] at (4.44,0.00) {$h$};
\node[ext] at (1.76,0.77) {$x$};
\node[ext] at (1.76,-0.77) {$y$};
\node[ext] at (0.09,-0.44) {$u$};
\node[ext] at (3.48,0.53) {$v$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{5}(k)$, $k\ge3$ odd} & \shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(0.09,-0.44);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.76,0.77);
\draw[ln] (0.88,0.00)--(1.76,-0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.76,0.77);
\draw[ln] (1.76,0.00)--(1.76,-0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.64,0.00)--(3.08,0.00);
\draw[ln] (2.64,0.00)--(1.76,0.77);
\draw[ln] (2.64,0.00)--(1.76,-0.77);
\draw[ln] (3.08,0.00)--(3.48,0.53);
\draw[ln] (3.87,0.00)--(4.44,0.00);
\draw[ln] (3.87,0.00)--(1.76,0.77);
\draw[ln] (3.87,0.00)--(1.76,-0.77);
\draw[ln] (1.76,0.77)--(3.48,0.53);
\draw[ln] (1.76,-0.77)--(0.09,-0.44);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,-0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[cored] at (3.08,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (3.08,-0.18) {$w_k$};
\node[ext] at (3.87,0.00) {$a$};
\node[ext] at (4.44,0.00) {$h$};
\node[ext] at (1.76,0.77) {$x$};
\node[ext] at (1.76,-0.77) {$y$};
\node[ext] at (0.09,-0.44) {$u$};
\node[ext] at (3.48,0.53) {$v$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{6}(k)$, $k\ge3$ odd} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(0.00,0.00);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.76,0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.76,0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.64,0.00)--(3.08,0.00);
\draw[ln] (2.64,0.00)--(1.76,0.77);
\draw[ln] (3.08,0.00)--(3.34,-0.42);
\draw[ln] (3.87,0.00)--(4.44,0.00);
\draw[ln] (3.87,0.00)--(1.76,0.77);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[cored] at (3.08,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (3.08,-0.18) {$w_k$};
\node[ext] at (3.87,0.00) {$a$};
\node[ext] at (4.44,0.00) {$h$};
\node[ext] at (1.76,0.77) {$c$};
\node[ext] at (0.00,0.00) {$u$};
\node[ext] at (3.34,-0.42) {$v$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{7}(k)$, $k\ge5$ odd} & \shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(1.76,-0.77);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.76,0.77);
\draw[ln] (0.88,0.00)--(1.76,-0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.76,0.77);
\draw[ln] (1.76,0.00)--(1.76,-0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.64,0.00)--(3.08,0.00);
\draw[ln] (2.64,0.00)--(1.76,0.77);
\draw[ln] (2.64,0.00)--(1.76,-0.77);
\draw[ln] (3.08,0.00)--(3.48,-0.51);
\draw[ln] (3.87,0.00)--(4.44,0.00);
\draw[ln] (3.87,0.00)--(1.76,0.77);
\draw[ln] (3.87,0.00)--(1.76,-0.77);
\draw[ln] (1.76,-0.77)--(3.48,-0.51);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,-0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[cored] at (3.08,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (3.08,-0.18) {$w_k$};
\node[ext] at (3.87,0.00) {$a$};
\node[ext] at (4.44,0.00) {$h$};
\node[ext] at (1.76,0.77) {$c$};
\node[ext] at (1.76,-0.77) {$x$};
\node[ext] at (3.48,-0.51) {$v$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{8}(k)$, $k\ge5$ odd} & \shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(1.54,0.77);
\draw[ln] (0.44,0.00)--(1.54,-0.77);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.54,0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.32,0.00)--(1.54,-0.77);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.54,0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.20,0.00)--(1.54,-0.77);
\draw[ln] (2.64,0.00)--(1.54,0.77);
\draw[ln] (2.64,0.00)--(1.54,-0.77);
\draw[ln] (3.48,0.35)--(3.48,-0.35);
\draw[ln] (3.48,0.35)--(1.54,0.77);
\draw[ln] (3.48,-0.35)--(1.54,-0.77);
\path (-0.88,0);\draw[ln,overlay] (1.54,0.77) .. controls (-1.63,0.88) and (-1.63,-0.88) .. (1.54,-0.77);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,-0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (2.64,-0.18) {$w_k$};
\node[ext] at (3.48,0.35) {$a$};
\node[ext] at (3.48,-0.35) {$h$};
\node[ext] at (1.54,0.77) {$x$};
\node[ext] at (1.54,-0.77) {$y$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{9}(k)$, $k\ge4$ even} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(1.54,-0.77);
\draw[ln] (0.44,0.00)--(0.04,-0.42);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.54,0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.32,0.00)--(1.54,-0.77);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.54,0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.20,0.00)--(1.54,-0.77);
\draw[ln] (2.64,0.00)--(1.54,0.77);
\draw[ln] (2.64,0.00)--(1.54,-0.77);
\draw[ln] (3.48,0.35)--(3.48,-0.35);
\draw[ln] (3.48,0.35)--(1.54,0.77);
\draw[ln] (3.48,-0.35)--(1.54,-0.77);
\path (-0.88,0);\draw[ln,overlay] (1.54,0.77) .. controls (-1.63,0.88) and (-1.63,-0.88) .. (1.54,-0.77);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,-0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (2.64,-0.18) {$w_k$};
\node[ext] at (3.48,0.35) {$a$};
\node[ext] at (3.48,-0.35) {$h$};
\node[ext] at (1.54,0.77) {$x$};
\node[ext] at (1.54,-0.77) {$y$};
\node[ext] at (0.04,-0.42) {$u$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{10}(k)$, $k\ge4$ even} & \shortstack{\begin{tikzpicture}[scale=1]
\draw[ln] (0.44,0.00)--(0.88,0.00);
\draw[ln] (0.44,0.00)--(1.54,-0.77);
\draw[ln] (0.44,0.00)--(0.04,-0.42);
\draw[ln] (0.88,0.00)--(1.32,0.00);
\draw[ln] (0.88,0.00)--(1.54,0.77);
\draw[ln] (1.32,0.00)--(1.76,0.00);
\draw[ln] (1.32,0.00)--(1.54,-0.77);
\draw[ln] (1.76,0.00)--(2.20,0.00);
\draw[ln] (1.76,0.00)--(1.54,0.77);
\draw[ln] (2.20,0.00)--(2.64,0.00);
\draw[ln] (2.20,0.00)--(1.54,-0.77);
\draw[ln] (2.64,0.00)--(1.54,0.77);
\draw[ln] (2.64,0.00)--(3.08,0.00);
\draw[ln] (3.48,0.35)--(3.48,-0.35);
\draw[ln] (3.48,0.35)--(1.54,0.77);
\draw[ln] (3.48,-0.35)--(1.54,-0.77);
\path (-0.88,0);\draw[ln,overlay] (1.54,0.77) .. controls (-1.63,0.88) and (-1.63,-0.88) .. (1.54,-0.77);
\node[cored] at (0.44,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (0.44,-0.18) {$w_1$};
\node[cored] at (0.88,0.00) {};
\node[cored] at (1.32,0.00) {};
\node[cored] at (1.76,0.00) {};
\node[cored] at (2.20,0.00) {};
\node[cored] at (2.64,0.00) {};
\node[sm,fill=white,inner sep=.5pt] at (2.64,-0.18) {$w_k$};
\node[ext] at (3.48,0.35) {$a$};
\node[ext] at (3.48,-0.35) {$h$};
\node[ext] at (1.54,0.77) {$x$};
\node[ext] at (1.54,-0.77) {$y$};
\node[ext] at (0.04,-0.42) {$u$};
\node[ext] at (3.08,0.00) {$v$};
\end{tikzpicture}\\[3pt]\small $\mathrm D_{11}(k)$, $k\ge4$ even}
\end{tabular}
}
\caption{The \emph{complements} of the graphs of dense type: two vertices are adjacent in the forbidden graph iff they are \emph{not} joined in the picture. The path $w_1,\dots,w_k$ is drawn for $k=7$ or $k=6$.}\label{fig:dense}
\end{figure}

\subsection{The graphs of path type}
\begin{definition}\label{def:path}
A \emph{ladder} of length $k$ consists of vertices $p_1,\dots,p_{k-1}$ and $q_2,\dots,q_k$ and, in some cases, also of $q_1$ or $p_k$. The vertices $p_i$ form a clique, the vertices $q_i$ form a clique, and $p_i,q_j$ are adjacent iff $j=i+1$ or $j<i$. The graphs $\mathrm P_1(k),\dots,\mathrm P_9(k)$ and $\mathrm R_1(k),\dots,\mathrm R_4(k)$ consist of a ladder of length $k$ and
some of the vertices $x,y,a,b,c,h,g,L,R$, which have the following neighbours in the ladder:
\begin{itemize}
\item[$x$:] all $p_i$ with $i\ge2$ ($x$ has \emph{type} $0$), or all $p_i$ and $q_1$ ($x$ has type $1$);
\item[$y$:] all $q_i$ with $i\le k-1$ ($y$ has type $0$), or all $q_i$ and $p_k$ ($y$ has type $1$);
\item[$a,b,c$:] all vertices of the ladder;\qquad $L$: all $p_i$;\qquad $R$: all $q_i$;
\item[$h$:] all vertices of the ladder except $q_k$;\qquad $g$: all vertices of the ladder except $p_1$.
\end{itemize}
The vertex $q_1$ exists iff $x$ exists and has type $1$, and the vertex $p_k$ exists iff $y$ exists and has type $1$. Table \ref{tab:path} shows which of the other vertices exist, and all edges between the vertices outside of the ladder.
\end{definition}

\begin{table}[htbp]\centering\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{lllllr}\toprule
graph & $k$ & $x$, $y$ & others & edges outside of the ladder & vertices\\\midrule
$\mathrm P_1(k)$ & $k\ge3$ odd & $1$, $1$ & $a$ & -- & $2k+3$\\
$\mathrm P_2(k)$ & $k\ge3$ odd & $0$, $0$ & $a,L,R$ & $ax,ay$ & $2k+3$\\
$\mathrm P_3(k)$ & $k\ge3$ odd & $0$, $1$ & $a,L,R$ & $ax,ay$ & $2k+4$\\
$\mathrm P_4(k)$ & $k\ge3$ odd & $1$, $1$ & $a,L,R$ & $ax,ay$ & $2k+5$\\
$\mathrm P_5(k)$ & $k\ge4$ even & $0$, $0$ & $a,b$ & $ay,bx$ & $2k+2$\\
$\mathrm P_6(k)$ & $k\ge4$ even & $0$, $1$ & $a,b$ & $ay,bx$ & $2k+3$\\
$\mathrm P_7(k)$ & $k\ge4$ even & $1$, $0$ & $a,R$ & $ay$ & $2k+3$\\
$\mathrm P_8(k)$ & $k\ge4$ even & $1$, $1$ & $a,b$ & $ay,bx$ & $2k+4$\\
$\mathrm P_9(k)$ & $k\ge4$ even & $1$, $1$ & $a,R$ & $ay$ & $2k+4$\\
$\mathrm R_1(k)$ & $k\ge5$ odd & --, -- & $h,g,b$ & $hg$ & $2k+1$\\
$\mathrm R_2(k)$ & $k\ge5$ odd & --, -- & $h,g,L,R$ & $hg$ & $2k+2$\\
$\mathrm R_3(k)$ & $k\ge5$ odd & --, -- & $h,g,b,L$ & $hg,bh,bL$ & $2k+2$\\
$\mathrm R_4(k)$ & $k\ge5$ odd & --, -- & $h,g,b,c$ & $hg,bg,ch,bc$ & $2k+2$\\\bottomrule
\end{tabular}
\caption{The graphs of path type. In the third column the types of $x$ and $y$ are given.}\label{tab:path}
\end{table}

\begin{figure}[htbp]\centering
\begin{minipage}{.42\textwidth}\centering\figfit{%
\begin{tikzpicture}
\fill[black!7,rounded corners=6pt] (.6,.5) rectangle (5.7,1.35);\fill[black!7,rounded corners=6pt] (.6,-1.35) rectangle (5.7,-.5);
\draw[line width=.5pt,black!45] (2.1,.8)--(1.05,-.8);
\draw[line width=.5pt,black!45] (3.1500000000000004,.8)--(1.05,-.8);
\draw[line width=.5pt,black!45] (3.1500000000000004,.8)--(2.1,-.8);
\draw[line width=.5pt,black!45] (4.2,.8)--(1.05,-.8);
\draw[line width=.5pt,black!45] (4.2,.8)--(2.1,-.8);
\draw[line width=.5pt,black!45] (4.2,.8)--(3.1500000000000004,-.8);
\draw[line width=.5pt,black!45] (5.25,.8)--(1.05,-.8);
\draw[line width=.5pt,black!45] (5.25,.8)--(2.1,-.8);
\draw[line width=.5pt,black!45] (5.25,.8)--(3.1500000000000004,-.8);
\draw[line width=.5pt,black!45] (5.25,.8)--(4.2,-.8);
\draw[line width=.9pt] (1.05,.8)--(2.1,-.8);
\draw[line width=.9pt] (2.1,.8)--(3.1500000000000004,-.8);
\draw[line width=.9pt] (3.1500000000000004,.8)--(4.2,-.8);
\draw[line width=.9pt] (4.2,.8)--(5.25,-.8);
\node[cored] at (1.05,.8) {};\node[cored] at (1.05,-.8) {};\node[sm,above=2pt] at (1.05,.8) {$p_1$};\node[sm,below=2pt] at (1.05,-.8) {$q_1$};
\node[cored] at (2.1,.8) {};\node[cored] at (2.1,-.8) {};\node[sm,above=2pt] at (2.1,.8) {$p_2$};\node[sm,below=2pt] at (2.1,-.8) {$q_2$};
\node[cored] at (3.1500000000000004,.8) {};\node[cored] at (3.1500000000000004,-.8) {};\node[sm,above=2pt] at (3.1500000000000004,.8) {$p_3$};\node[sm,below=2pt] at (3.1500000000000004,-.8) {$q_3$};
\node[cored] at (4.2,.8) {};\node[cored] at (4.2,-.8) {};\node[sm,above=2pt] at (4.2,.8) {$p_4$};\node[sm,below=2pt] at (4.2,-.8) {$q_4$};
\node[cored] at (5.25,.8) {};\node[cored] at (5.25,-.8) {};\node[sm,above=2pt] at (5.25,.8) {$p_5$};\node[sm,below=2pt] at (5.25,-.8) {$q_5$};
\end{tikzpicture}
}\end{minipage}\hfill
\begin{minipage}{.54\textwidth}\small The ladder of length $5$ with the vertices $q_1$ and $p_5$. In the schematic pictures below the grey boxes contain the vertices $p_i$ and $q_i$. A line from another vertex to a grey box means that the vertex is adjacent to all vertices in the box, and a line to the dotted frame means that it is adjacent to the whole ladder;
``$\setminus p_1$'' means ``except $p_1$''.\end{minipage}

\bigskip
\figfit{%
\begin{tabular}{ccc}
\shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}\;\;p_k$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_1\;\;q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\draw[ln] (x)--(P.west);\draw[ln] (x)--(Q.north west) node[sm,midway,fill=white] {only $q_1$};
\draw[ln] (y)--(Q.east);\draw[ln] (y)--(P.south east) node[sm,midway,fill=white] {only $p_k$};
\draw[ln] (a)--(0,0.95);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{1}(k)$, $k\ge3$ odd} & \shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\node[ext] (L) at (-1.35,1.55) {$L$};
\node[ext] (R) at (1.35,-1.55) {$R$};
\draw[ln] (x)--(P.west) node[sm,midway,fill=white] {$\setminus p_1$};
\draw[ln] (y)--(Q.east) node[sm,midway,fill=white] {$\setminus q_k$};
\draw[ln] (a)--(0,0.95);
\draw[ln] (L)--(L|-P.north);
\draw[ln] (R)--(R|-Q.south);
\draw[ln] (a)--(x);
\draw[ln] (a) to[out=0,in=90] (y);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{2}(k)$, $k\ge3$ odd} & \shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}\;\;p_k$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\node[ext] (L) at (-1.35,1.55) {$L$};
\node[ext] (R) at (1.35,-1.55) {$R$};
\draw[ln] (x)--(P.west) node[sm,midway,fill=white] {$\setminus p_1$};
\draw[ln] (y)--(Q.east);\draw[ln] (y)--(P.south east) node[sm,midway,fill=white] {only $p_k$};
\draw[ln] (a)--(0,0.95);
\draw[ln] (L)--(L|-P.north);
\draw[ln] (R)--(R|-Q.south);
\draw[ln] (a)--(x);
\draw[ln] (a) to[out=0,in=90] (y);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{3}(k)$, $k\ge3$ odd} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}\;\;p_k$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_1\;\;q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\node[ext] (L) at (-1.35,1.55) {$L$};
\node[ext] (R) at (1.35,-1.55) {$R$};
\draw[ln] (x)--(P.west);\draw[ln] (x)--(Q.north west) node[sm,midway,fill=white] {only $q_1$};
\draw[ln] (y)--(Q.east);\draw[ln] (y)--(P.south east) node[sm,midway,fill=white] {only $p_k$};
\draw[ln] (a)--(0,0.95);
\draw[ln] (L)--(L|-P.north);
\draw[ln] (R)--(R|-Q.south);
\draw[ln] (a)--(x);
\draw[ln] (a) to[out=0,in=90] (y);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{4}(k)$, $k\ge3$ odd} & \shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\node[ext] (b) at (0,-1.55) {$b$};
\draw[ln] (x)--(P.west) node[sm,midway,fill=white] {$\setminus p_1$};
\draw[ln] (y)--(Q.east) node[sm,midway,fill=white] {$\setminus q_k$};
\draw[ln] (a)--(0,0.95);
\draw[ln] (b)--(0,-0.95);
\draw[ln] (a) to[out=0,in=90] (y);
\draw[ln] (b) to[out=180,in=-90] (x);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{5}(k)$, $k\ge4$ even} & \shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}\;\;p_k$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\node[ext] (b) at (0,-1.55) {$b$};
\draw[ln] (x)--(P.west) node[sm,midway,fill=white] {$\setminus p_1$};
\draw[ln] (y)--(Q.east);\draw[ln] (y)--(P.south east) node[sm,midway,fill=white] {only $p_k$};
\draw[ln] (a)--(0,0.95);
\draw[ln] (b)--(0,-0.95);
\draw[ln] (a) to[out=0,in=90] (y);
\draw[ln] (b) to[out=180,in=-90] (x);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{6}(k)$, $k\ge4$ even} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_1\;\;q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\node[ext] (R) at (1.35,-1.55) {$R$};
\draw[ln] (x)--(P.west);\draw[ln] (x)--(Q.north west) node[sm,midway,fill=white] {only $q_1$};
\draw[ln] (y)--(Q.east) node[sm,midway,fill=white] {$\setminus q_k$};
\draw[ln] (a)--(0,0.95);
\draw[ln] (R)--(R|-Q.south);
\draw[ln] (a) to[out=0,in=90] (y);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{7}(k)$, $k\ge4$ even} & \shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}\;\;p_k$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_1\;\;q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\node[ext] (b) at (0,-1.55) {$b$};
\draw[ln] (x)--(P.west);\draw[ln] (x)--(Q.north west) node[sm,midway,fill=white] {only $q_1$};
\draw[ln] (y)--(Q.east);\draw[ln] (y)--(P.south east) node[sm,midway,fill=white] {only $p_k$};
\draw[ln] (a)--(0,0.95);
\draw[ln] (b)--(0,-0.95);
\draw[ln] (a) to[out=0,in=90] (y);
\draw[ln] (b) to[out=180,in=-90] (x);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{8}(k)$, $k\ge4$ even} & \shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}\;\;p_k$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_1\;\;q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (x) at (-2.75,0.95) {$x$};
\node[ext] (y) at (2.75,-0.95) {$y$};
\node[ext] (a) at (0,1.55) {$a$};
\node[ext] (R) at (1.35,-1.55) {$R$};
\draw[ln] (x)--(P.west);\draw[ln] (x)--(Q.north west) node[sm,midway,fill=white] {only $q_1$};
\draw[ln] (y)--(Q.east);\draw[ln] (y)--(P.south east) node[sm,midway,fill=white] {only $p_k$};
\draw[ln] (a)--(0,0.95);
\draw[ln] (R)--(R|-Q.south);
\draw[ln] (a) to[out=0,in=90] (y);
\end{tikzpicture}\\[3pt]\small $\mathrm P_{9}(k)$, $k\ge4$ even} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (h) at (-0.75,1.55) {$h$};
\node[ext] (g) at (0.75,1.55) {$g$};
\node[ext] (b) at (0,-1.55) {$b$};
\draw[ln] (h)--(-0.75,.95) node[sm,midway,left] {$\setminus q_k$};
\draw[ln] (g)--(0.75,.95) node[sm,midway,right] {$\setminus p_1$};
\draw[ln] (b)--(0,-0.95);
\draw[ln] (h)--(g);
\end{tikzpicture}\\[3pt]\small $\mathrm R_{1}(k)$, $k\ge5$ odd} & \shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (h) at (-0.75,1.55) {$h$};
\node[ext] (g) at (0.75,1.55) {$g$};
\node[ext] (L) at (-2.3,0.42) {$L$};
\node[ext] (R) at (2.3,-0.42) {$R$};
\draw[ln] (h)--(-0.75,.95) node[sm,midway,left] {$\setminus q_k$};
\draw[ln] (g)--(0.75,.95) node[sm,midway,right] {$\setminus p_1$};
\draw[ln] (L)--(P.west);
\draw[ln] (R)--(Q.east);
\draw[ln] (h)--(g);
\end{tikzpicture}\\[3pt]\small $\mathrm R_{2}(k)$, $k\ge5$ odd} & \shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (h) at (-0.75,1.55) {$h$};
\node[ext] (g) at (0.75,1.55) {$g$};
\node[ext] (L) at (-2.3,0.42) {$L$};
\node[ext] (b) at (0,-1.55) {$b$};
\draw[ln] (h)--(-0.75,.95) node[sm,midway,left] {$\setminus q_k$};
\draw[ln] (g)--(0.75,.95) node[sm,midway,right] {$\setminus p_1$};
\draw[ln] (L)--(P.west);
\draw[ln] (b)--(0,-0.95);
\draw[ln] (h)--(g);
\draw[ln] (L) to[out=-90,in=150] (b);
\draw[ln] (h) to[out=180,in=180,looseness=2.3] (b);
\end{tikzpicture}\\[3pt]\small $\mathrm R_{3}(k)$, $k\ge5$ odd} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=0.9]
\draw[densely dotted,rounded corners=5pt,line width=.6pt] (-1.75,-.95) rectangle (1.75,.95);
\node[box,minimum width=88pt] (P) at (0,.42) {$p_1\;\;p_2\;\cdots\;p_{k-1}$};
\node[box,minimum width=88pt] (Q) at (0,-.42) {$q_2\;\;q_3\;\cdots\;q_k$};
\node[ext] (h) at (-0.75,1.55) {$h$};
\node[ext] (g) at (0.75,1.55) {$g$};
\node[ext] (b) at (0.75,-1.55) {$b$};
\node[ext] (c) at (-0.75,-1.55) {$c$};
\draw[ln] (h)--(-0.75,.95) node[sm,midway,left] {$\setminus q_k$};
\draw[ln] (g)--(0.75,.95) node[sm,midway,right] {$\setminus p_1$};
\draw[ln] (b)--(0.75,-0.95);
\draw[ln] (c)--(-0.75,-0.95);
\draw[ln] (h)--(g);
\draw[ln] (g) to[out=0,in=0,looseness=1.7] (b);
\draw[ln] (h) to[out=180,in=180,looseness=1.7] (c);
\draw[ln] (b)--(c);
\end{tikzpicture}\\[3pt]\small $\mathrm R_{4}(k)$, $k\ge5$ odd}
\end{tabular}
}
\caption{The graphs of path type.}\label{fig:path}
\end{figure}

\subsection{The sporadic graphs, and the main theorem}
The \emph{sporadic graphs} are the $34$ graphs $S_1,\dots,S_{34}$ in Figure \ref{fig:sporadic}. For the sake of precision their \texttt{graph6} codes \cite{MP} are given, too. $3$, $8$, $9$, $8$, $6$ of them have $6$, $7$, $8$, $9$, $10$ vertices, respectively.

\begin{figure}[p]\centering
\figfit{\setlength{\tabcolsep}{3pt}%
\begin{tabular}{cccccc}
\shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.54,0.77) {};
\node[cored] (n1) at (-0.54,0.77) {};
\node[cored] (n2) at (0.63,-0.11) {};
\node[cored] (n3) at (-0.63,-0.11) {};
\node[cored] (n4) at (0.00,0.11) {};
\node[cored] (n5) at (0.00,-0.77) {};
\draw[ln] (n0)--(n2);
\draw[ln] (n0)--(n4);
\draw[ln] (n1)--(n3);
\draw[ln] (n1)--(n4);
\draw[ln] (n2)--(n5);
\draw[ln] (n3)--(n5);
\draw[ln] (n4)--(n5);
\end{tikzpicture}\\[3pt]\small $S_{1}$\\[-1pt]\scriptsize $n=6$, \texttt{EQow}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.43,0.59) {};
\node[cored] (n1) at (0.43,0.59) {};
\node[cored] (n2) at (0.00,0.08) {};
\node[cored] (n3) at (0.00,-0.59) {};
\node[cored] (n4) at (-0.80,-0.22) {};
\node[cored] (n5) at (0.80,-0.22) {};
\draw[ln] (n0)--(n1);
\draw[ln] (n0)--(n4);
\draw[ln] (n1)--(n5);
\draw[ln] (n2)--(n4);
\draw[ln] (n2)--(n5);
\draw[ln] (n3)--(n4);
\draw[ln] (n3)--(n5);
\end{tikzpicture}\\[3pt]\small $S_{2}$\\[-1pt]\scriptsize $n=6$, \texttt{E\char"5F lo}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.43,0.75) {};
\node[coc] (n1) at (-0.43,0.75) {};
\node[coc] (n2) at (0.00,-0.75) {};
\node[coc] (n3) at (-0.67,-0.15) {};
\node[coc] (n4) at (0.67,-0.15) {};
\node[coc] (n5) at (0.00,0.06) {};
\draw[ln,blue!60!black] (n0)--(n1);
\draw[ln,blue!60!black] (n0)--(n4);
\draw[ln,blue!60!black] (n0)--(n5);
\draw[ln,blue!60!black] (n1)--(n3);
\draw[ln,blue!60!black] (n1)--(n5);
\draw[ln,blue!60!black] (n2)--(n3);
\draw[ln,blue!60!black] (n2)--(n4);
\end{tikzpicture}\\[3pt]\small $S_{3}$ (complement)\\[-1pt]\scriptsize $n=6$, \texttt{E\char"5B Sw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.00,-1.05) {};
\node[cored] (n1) at (-0.64,0.39) {};
\node[cored] (n2) at (0.64,0.39) {};
\node[cored] (n3) at (0.00,1.05) {};
\node[cored] (n4) at (-0.46,-0.50) {};
\node[cored] (n5) at (0.46,-0.50) {};
\node[cored] (n6) at (0.00,0.22) {};
\draw[ln] (n1)--(n4);
\draw[ln] (n2)--(n5);
\draw[ln] (n3)--(n6);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{4}$\\[-1pt]\scriptsize $n=7$, \texttt{F\char"3F Ogw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.60,0.56) {};
\node[cored] (n1) at (-0.60,0.56) {};
\node[cored] (n2) at (0.00,0.86) {};
\node[cored] (n3) at (0.64,-0.29) {};
\node[cored] (n4) at (-0.64,-0.29) {};
\node[cored] (n5) at (0.00,-0.01) {};
\node[cored] (n6) at (0.00,-0.86) {};
\draw[ln] (n0)--(n3);
\draw[ln] (n1)--(n4);
\draw[ln] (n2)--(n5);
\draw[ln] (n3)--(n6);
\draw[ln] (n4)--(n6);
\draw[ln] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{5}$\\[-1pt]\scriptsize $n=7$, \texttt{FCO\char"5F w}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.00,1.05) {};
\node[cored] (n1) at (-0.62,-0.23) {};
\node[cored] (n2) at (0.62,-0.23) {};
\node[cored] (n3) at (0.00,0.33) {};
\node[cored] (n4) at (-0.43,-1.05) {};
\node[cored] (n5) at (0.43,-1.05) {};
\node[cored] (n6) at (0.00,-0.40) {};
\draw[ln] (n0)--(n3);
\draw[ln] (n1)--(n4);
\draw[ln] (n2)--(n5);
\draw[ln] (n3)--(n6);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{6}$\\[-1pt]\scriptsize $n=7$, \texttt{FCOgw}} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.44,0.72) {};
\node[cored] (n1) at (-0.42,-0.72) {};
\node[cored] (n2) at (0.44,0.72) {};
\node[cored] (n3) at (0.42,-0.72) {};
\node[cored] (n4) at (0.00,0.13) {};
\node[cored] (n5) at (-0.87,-0.01) {};
\node[cored] (n6) at (0.87,-0.01) {};
\draw[ln] (n0)--(n2);
\draw[ln] (n0)--(n5);
\draw[ln] (n1)--(n3);
\draw[ln] (n1)--(n5);
\draw[ln] (n2)--(n6);
\draw[ln] (n3)--(n6);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{7}$\\[-1pt]\scriptsize $n=7$, \texttt{FQBHo}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.00,1.05) {};
\node[cored] (n1) at (0.00,-1.05) {};
\node[cored] (n2) at (0.83,0.38) {};
\node[cored] (n3) at (-0.83,0.38) {};
\node[cored] (n4) at (0.42,-0.35) {};
\node[cored] (n5) at (-0.42,-0.35) {};
\node[cored] (n6) at (0.00,0.38) {};
\draw[ln] (n1)--(n4);
\draw[ln] (n1)--(n5);
\draw[ln] (n2)--(n4);
\draw[ln] (n2)--(n6);
\draw[ln] (n3)--(n5);
\draw[ln] (n3)--(n6);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{8}$\\[-1pt]\scriptsize $n=7$, \texttt{F\char"3F XXw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.65,-0.13) {};
\node[cored] (n1) at (0.65,-0.13) {};
\node[cored] (n2) at (0.00,0.93) {};
\node[cored] (n3) at (0.00,-0.60) {};
\node[cored] (n4) at (-0.59,-0.93) {};
\node[cored] (n5) at (0.59,-0.93) {};
\node[cored] (n6) at (0.00,0.08) {};
\draw[ln] (n0)--(n4);
\draw[ln] (n1)--(n5);
\draw[ln] (n2)--(n6);
\draw[ln] (n3)--(n4);
\draw[ln] (n3)--(n5);
\draw[ln] (n3)--(n6);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{9}$\\[-1pt]\scriptsize $n=7$, \texttt{F\char"3F dXw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.64,-0.08) {};
\node[cored] (n1) at (-0.64,-0.08) {};
\node[cored] (n2) at (0.00,-0.26) {};
\node[cored] (n3) at (0.00,-0.93) {};
\node[cored] (n4) at (0.50,0.93) {};
\node[cored] (n5) at (-0.50,0.93) {};
\node[cored] (n6) at (0.00,0.42) {};
\draw[ln] (n0)--(n3);
\draw[ln] (n0)--(n4);
\draw[ln] (n1)--(n3);
\draw[ln] (n1)--(n5);
\draw[ln] (n2)--(n3);
\draw[ln] (n2)--(n6);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{10}$\\[-1pt]\scriptsize $n=7$, \texttt{FF\char"60 HW}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.67,0.76) {};
\node[cored] (n1) at (-0.67,0.76) {};
\node[cored] (n2) at (0.00,-0.76) {};
\node[cored] (n3) at (0.00,0.67) {};
\node[cored] (n4) at (0.70,-0.10) {};
\node[cored] (n5) at (-0.70,-0.10) {};
\node[cored] (n6) at (0.00,-0.03) {};
\draw[ln] (n0)--(n4);
\draw[ln] (n1)--(n5);
\draw[ln] (n2)--(n4);
\draw[ln] (n2)--(n5);
\draw[ln] (n2)--(n6);
\draw[ln] (n3)--(n4);
\draw[ln] (n3)--(n5);
\draw[ln] (n3)--(n6);
\draw[ln] (n4)--(n6);
\draw[ln] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{11}$\\[-1pt]\scriptsize $n=7$, \texttt{F\char"3F lpw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.00,1.05) {};
\node[cored] (n1) at (0.00,-1.05) {};
\node[cored] (n2) at (-0.64,0.93) {};
\node[cored] (n3) at (0.64,0.93) {};
\node[cored] (n4) at (-0.73,0.10) {};
\node[cored] (n5) at (0.73,0.10) {};
\node[cored] (n6) at (0.00,-0.25) {};
\node[cored] (n7) at (0.00,0.43) {};
\draw[ln] (n1)--(n6);
\draw[ln] (n2)--(n4);
\draw[ln] (n2)--(n7);
\draw[ln] (n3)--(n5);
\draw[ln] (n3)--(n7);
\draw[ln] (n4)--(n6);
\draw[ln] (n4)--(n7);
\draw[ln] (n5)--(n6);
\draw[ln] (n5)--(n7);
\draw[ln] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{12}$\\[-1pt]\scriptsize $n=8$, \texttt{G\char"3F GQX\char"7B }} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.66,0.88) {};
\node[cored] (n1) at (0.66,0.88) {};
\node[cored] (n2) at (-0.48,-0.88) {};
\node[cored] (n3) at (0.48,-0.88) {};
\node[cored] (n4) at (0.00,0.65) {};
\node[cored] (n5) at (-0.74,0.02) {};
\node[cored] (n6) at (0.74,0.02) {};
\node[cored] (n7) at (0.00,-0.20) {};
\draw[ln] (n0)--(n5);
\draw[ln] (n1)--(n6);
\draw[ln] (n2)--(n3);
\draw[ln] (n2)--(n5);
\draw[ln] (n2)--(n7);
\draw[ln] (n3)--(n6);
\draw[ln] (n3)--(n7);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n4)--(n7);
\draw[ln] (n5)--(n7);
\draw[ln] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{13}$\\[-1pt]\scriptsize $n=8$, \texttt{G\char"40 Aip\char"7B }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.50,0.86) {};
\node[cored] (n1) at (0.50,0.86) {};
\node[cored] (n2) at (-0.89,-0.86) {};
\node[cored] (n3) at (0.89,-0.86) {};
\node[cored] (n4) at (0.00,0.43) {};
\node[cored] (n5) at (0.00,-0.85) {};
\node[cored] (n6) at (-0.50,-0.10) {};
\node[cored] (n7) at (0.50,-0.10) {};
\draw[ln] (n0)--(n1);
\draw[ln] (n0)--(n6);
\draw[ln] (n1)--(n7);
\draw[ln] (n2)--(n5);
\draw[ln] (n2)--(n6);
\draw[ln] (n3)--(n5);
\draw[ln] (n3)--(n7);
\draw[ln] (n4)--(n6);
\draw[ln] (n4)--(n7);
\draw[ln] (n5)--(n6);
\draw[ln] (n5)--(n7);
\draw[ln] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{14}$\\[-1pt]\scriptsize $n=8$, \texttt{G\char"5F \char"3F tY\char"7B }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.38,-1.05) {};
\node[cored] (n1) at (-0.38,-1.05) {};
\node[cored] (n2) at (0.57,1.05) {};
\node[cored] (n3) at (-0.57,1.05) {};
\node[cored] (n4) at (0.00,0.07) {};
\node[cored] (n5) at (0.57,-0.25) {};
\node[cored] (n6) at (-0.57,-0.25) {};
\node[cored] (n7) at (0.00,0.73) {};
\draw[ln] (n0)--(n5);
\draw[ln] (n1)--(n6);
\draw[ln] (n2)--(n3);
\draw[ln] (n2)--(n5);
\draw[ln] (n2)--(n7);
\draw[ln] (n3)--(n6);
\draw[ln] (n3)--(n7);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n4)--(n7);
\draw[ln] (n5)--(n6);
\draw[ln] (n5)--(n7);
\draw[ln] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{15}$\\[-1pt]\scriptsize $n=8$, \texttt{G\char"40 Aix\char"7B }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.00,-0.18) {};
\node[coc] (n1) at (0.57,0.83) {};
\node[coc] (n2) at (-0.57,0.83) {};
\node[coc] (n3) at (0.00,0.49) {};
\node[coc] (n4) at (-0.66,-0.01) {};
\node[coc] (n5) at (0.66,-0.01) {};
\node[coc] (n6) at (0.52,-0.83) {};
\node[coc] (n7) at (-0.52,-0.83) {};
\draw[ln,blue!60!black] (n0)--(n1);
\draw[ln,blue!60!black] (n0)--(n2);
\draw[ln,blue!60!black] (n0)--(n3);
\draw[ln,blue!60!black] (n0)--(n6);
\draw[ln,blue!60!black] (n0)--(n7);
\draw[ln,blue!60!black] (n1)--(n2);
\draw[ln,blue!60!black] (n1)--(n3);
\draw[ln,blue!60!black] (n1)--(n5);
\draw[ln,blue!60!black] (n2)--(n3);
\draw[ln,blue!60!black] (n2)--(n4);
\draw[ln,blue!60!black] (n4)--(n7);
\draw[ln,blue!60!black] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{16}$ (complement)\\[-1pt]\scriptsize $n=8$, \texttt{G\char"3F uzrk}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.39,0.00) {};
\node[coc] (n1) at (-0.37,0.11) {};
\node[coc] (n2) at (0.71,-0.77) {};
\node[coc] (n3) at (0.45,0.77) {};
\node[coc] (n4) at (-0.13,-0.65) {};
\node[coc] (n5) at (1.09,0.06) {};
\node[coc] (n6) at (-1.09,0.46) {};
\node[coc] (n7) at (-0.26,0.77) {};
\draw[ln,blue!60!black] (n0)--(n1);
\draw[ln,blue!60!black] (n0)--(n2);
\draw[ln,blue!60!black] (n0)--(n3);
\draw[ln,blue!60!black] (n0)--(n4);
\draw[ln,blue!60!black] (n0)--(n7);
\draw[ln,blue!60!black] (n1)--(n3);
\draw[ln,blue!60!black] (n1)--(n4);
\draw[ln,blue!60!black] (n1)--(n6);
\draw[ln,blue!60!black] (n2)--(n4);
\draw[ln,blue!60!black] (n2)--(n5);
\draw[ln,blue!60!black] (n3)--(n5);
\draw[ln,blue!60!black] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{17}$ (complement)\\[-1pt]\scriptsize $n=8$, \texttt{GHFLzw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.00,0.06) {};
\node[coc] (n1) at (0.71,-0.41) {};
\node[coc] (n2) at (-0.71,-0.41) {};
\node[coc] (n3) at (0.00,-0.86) {};
\node[coc] (n4) at (-1.04,0.44) {};
\node[coc] (n5) at (1.04,0.44) {};
\node[coc] (n6) at (0.34,0.86) {};
\node[coc] (n7) at (-0.34,0.86) {};
\draw[ln,blue!60!black] (n0)--(n1);
\draw[ln,blue!60!black] (n0)--(n2);
\draw[ln,blue!60!black] (n0)--(n3);
\draw[ln,blue!60!black] (n0)--(n6);
\draw[ln,blue!60!black] (n0)--(n7);
\draw[ln,blue!60!black] (n1)--(n3);
\draw[ln,blue!60!black] (n1)--(n5);
\draw[ln,blue!60!black] (n2)--(n3);
\draw[ln,blue!60!black] (n2)--(n4);
\draw[ln,blue!60!black] (n4)--(n7);
\draw[ln,blue!60!black] (n5)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{18}$ (complement)\\[-1pt]\scriptsize $n=8$, \texttt{GGuzrk}} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (-0.56,0.05) {};
\node[coc] (n1) at (0.56,0.05) {};
\node[coc] (n2) at (0.00,1.05) {};
\node[coc] (n3) at (0.00,-0.75) {};
\node[coc] (n4) at (0.00,-0.15) {};
\node[coc] (n5) at (0.00,0.45) {};
\node[coc] (n6) at (0.52,-1.05) {};
\node[coc] (n7) at (-0.52,-1.05) {};
\draw[ln,blue!60!black] (n0)--(n2);
\draw[ln,blue!60!black] (n0)--(n3);
\draw[ln,blue!60!black] (n0)--(n7);
\draw[ln,blue!60!black] (n1)--(n2);
\draw[ln,blue!60!black] (n1)--(n3);
\draw[ln,blue!60!black] (n1)--(n6);
\draw[ln,blue!60!black] (n2)--(n5);
\draw[ln,blue!60!black] (n3)--(n4);
\draw[ln,blue!60!black] (n4)--(n5);
\draw[ln,blue!60!black] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{19}$ (complement)\\[-1pt]\scriptsize $n=8$, \texttt{G\char"60 zTzw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.00,0.88) {};
\node[coc] (n1) at (0.00,-0.06) {};
\node[coc] (n2) at (-1.07,-0.47) {};
\node[coc] (n3) at (1.07,-0.47) {};
\node[coc] (n4) at (0.35,-0.88) {};
\node[coc] (n5) at (-0.35,-0.88) {};
\node[coc] (n6) at (0.59,0.25) {};
\node[coc] (n7) at (-0.59,0.25) {};
\draw[ln,blue!60!black] (n0)--(n1);
\draw[ln,blue!60!black] (n0)--(n6);
\draw[ln,blue!60!black] (n0)--(n7);
\draw[ln,blue!60!black] (n1)--(n4);
\draw[ln,blue!60!black] (n1)--(n5);
\draw[ln,blue!60!black] (n2)--(n5);
\draw[ln,blue!60!black] (n2)--(n7);
\draw[ln,blue!60!black] (n3)--(n4);
\draw[ln,blue!60!black] (n3)--(n6);
\end{tikzpicture}\\[3pt]\small $S_{20}$ (complement)\\[-1pt]\scriptsize $n=8$, \texttt{G\char"5E iZY\char"7B }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.70,0.82) {};
\node[cored] (n1) at (0.70,0.82) {};
\node[cored] (n2) at (-0.78,-0.94) {};
\node[cored] (n3) at (0.78,-0.94) {};
\node[cored] (n4) at (0.00,0.94) {};
\node[cored] (n5) at (0.00,0.27) {};
\node[cored] (n6) at (0.00,-0.61) {};
\node[cored] (n7) at (-0.57,-0.07) {};
\node[cored] (n8) at (0.57,-0.07) {};
\draw[ln] (n0)--(n7);
\draw[ln] (n1)--(n8);
\draw[ln] (n2)--(n6);
\draw[ln] (n2)--(n7);
\draw[ln] (n3)--(n6);
\draw[ln] (n3)--(n8);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n7);
\draw[ln] (n4)--(n8);
\draw[ln] (n5)--(n6);
\draw[ln] (n5)--(n7);
\draw[ln] (n5)--(n8);
\draw[ln] (n6)--(n7);
\draw[ln] (n6)--(n8);
\draw[ln] (n7)--(n8);
\end{tikzpicture}\\[3pt]\small $S_{21}$\\[-1pt]\scriptsize $n=9$, \texttt{H\char"3F \char"3F Hl\char"5C \char"5E }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.57,-0.55) {};
\node[cored] (n1) at (0.57,-0.55) {};
\node[cored] (n2) at (-1.16,-0.87) {};
\node[cored] (n3) at (1.16,-0.87) {};
\node[cored] (n4) at (0.00,0.88) {};
\node[cored] (n5) at (0.00,-0.17) {};
\node[cored] (n6) at (0.00,-0.88) {};
\node[cored] (n7) at (-0.57,0.18) {};
\node[cored] (n8) at (0.57,0.18) {};
\draw[ln] (n0)--(n5);
\draw[ln] (n0)--(n7);
\draw[ln] (n1)--(n5);
\draw[ln] (n1)--(n8);
\draw[ln] (n2)--(n6);
\draw[ln] (n2)--(n7);
\draw[ln] (n3)--(n6);
\draw[ln] (n3)--(n8);
\draw[ln] (n4)--(n7);
\draw[ln] (n4)--(n8);
\draw[ln] (n5)--(n6);
\draw[ln] (n5)--(n7);
\draw[ln] (n5)--(n8);
\draw[ln] (n6)--(n7);
\draw[ln] (n6)--(n8);
\draw[ln] (n7)--(n8);
\end{tikzpicture}\\[3pt]\small $S_{22}$\\[-1pt]\scriptsize $n=9$, \texttt{H\char"3F B\char"40 l\char"5C \char"5E }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.84,0.85) {};
\node[cored] (n1) at (-0.84,0.85) {};
\node[cored] (n2) at (0.85,-0.85) {};
\node[cored] (n3) at (-0.85,-0.85) {};
\node[cored] (n4) at (0.00,0.00) {};
\node[cored] (n5) at (0.00,0.69) {};
\node[cored] (n6) at (0.70,-0.02) {};
\node[cored] (n7) at (-0.70,-0.02) {};
\node[cored] (n8) at (0.00,-0.71) {};
\draw[ln] (n0)--(n5);
\draw[ln] (n0)--(n6);
\draw[ln] (n1)--(n5);
\draw[ln] (n1)--(n7);
\draw[ln] (n2)--(n6);
\draw[ln] (n2)--(n8);
\draw[ln] (n3)--(n7);
\draw[ln] (n3)--(n8);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n4)--(n7);
\draw[ln] (n4)--(n8);
\draw[ln] (n5)--(n6);
\draw[ln] (n5)--(n7);
\draw[ln] (n6)--(n8);
\draw[ln] (n7)--(n8);
\end{tikzpicture}\\[3pt]\small $S_{23}$\\[-1pt]\scriptsize $n=9$, \texttt{H\char"3F BLYwz}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.82,-0.90) {};
\node[cored] (n1) at (-0.82,-0.90) {};
\node[cored] (n2) at (0.78,0.66) {};
\node[cored] (n3) at (-0.78,0.66) {};
\node[cored] (n4) at (0.00,0.23) {};
\node[cored] (n5) at (0.00,-0.68) {};
\node[cored] (n6) at (0.00,0.90) {};
\node[cored] (n7) at (0.58,-0.10) {};
\node[cored] (n8) at (-0.58,-0.10) {};
\draw[ln] (n0)--(n5);
\draw[ln] (n0)--(n7);
\draw[ln] (n1)--(n5);
\draw[ln] (n1)--(n8);
\draw[ln] (n2)--(n6);
\draw[ln] (n2)--(n7);
\draw[ln] (n3)--(n6);
\draw[ln] (n3)--(n8);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n4)--(n7);
\draw[ln] (n4)--(n8);
\draw[ln] (n5)--(n7);
\draw[ln] (n5)--(n8);
\draw[ln] (n6)--(n7);
\draw[ln] (n6)--(n8);
\draw[ln] (n7)--(n8);
\end{tikzpicture}\\[3pt]\small $S_{24}$\\[-1pt]\scriptsize $n=9$, \texttt{H\char"3F BHt\char"5C \char"5E }} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (0.00,1.05) {};
\node[cored] (n1) at (-1.02,-0.26) {};
\node[cored] (n2) at (1.02,-0.26) {};
\node[cored] (n3) at (-0.41,-1.05) {};
\node[cored] (n4) at (0.41,-1.05) {};
\node[cored] (n5) at (0.00,-0.19) {};
\node[cored] (n6) at (0.00,0.38) {};
\node[cored] (n7) at (-0.49,-0.48) {};
\node[cored] (n8) at (0.49,-0.48) {};
\draw[ln] (n0)--(n6);
\draw[ln] (n1)--(n3);
\draw[ln] (n1)--(n6);
\draw[ln] (n1)--(n7);
\draw[ln] (n2)--(n4);
\draw[ln] (n2)--(n6);
\draw[ln] (n2)--(n8);
\draw[ln] (n3)--(n7);
\draw[ln] (n3)--(n8);
\draw[ln] (n4)--(n7);
\draw[ln] (n4)--(n8);
\draw[ln] (n5)--(n6);
\draw[ln] (n5)--(n7);
\draw[ln] (n5)--(n8);
\draw[ln] (n6)--(n7);
\draw[ln] (n6)--(n8);
\draw[ln] (n7)--(n8);
\end{tikzpicture}\\[3pt]\small $S_{25}$\\[-1pt]\scriptsize $n=9$, \texttt{HAGFI\char"7B \char"7E }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.67,-0.72) {};
\node[cored] (n1) at (0.00,1.05) {};
\node[cored] (n2) at (0.67,-0.72) {};
\node[cored] (n3) at (-0.27,-0.26) {};
\node[cored] (n4) at (0.00,0.41) {};
\node[cored] (n5) at (0.27,-0.26) {};
\node[cored] (n6) at (-0.82,0.01) {};
\node[cored] (n7) at (0.00,-1.05) {};
\node[cored] (n8) at (0.82,0.01) {};
\draw[ln] (n0)--(n6);
\draw[ln] (n0)--(n7);
\draw[ln] (n1)--(n6);
\draw[ln] (n1)--(n8);
\draw[ln] (n2)--(n7);
\draw[ln] (n2)--(n8);
\draw[ln] (n3)--(n4);
\draw[ln] (n3)--(n5);
\draw[ln] (n3)--(n6);
\draw[ln] (n3)--(n7);
\draw[ln] (n4)--(n5);
\draw[ln] (n4)--(n6);
\draw[ln] (n4)--(n8);
\draw[ln] (n5)--(n7);
\draw[ln] (n5)--(n8);
\draw[ln] (n6)--(n7);
\draw[ln] (n6)--(n8);
\draw[ln] (n7)--(n8);
\end{tikzpicture}\\[3pt]\small $S_{26}$\\[-1pt]\scriptsize $n=9$, \texttt{H\char"3F C\char"5D tln}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (-0.27,-0.27) {};
\node[coc] (n1) at (-1.02,0.71) {};
\node[coc] (n2) at (0.14,0.87) {};
\node[coc] (n3) at (0.84,-0.03) {};
\node[coc] (n4) at (-0.40,0.46) {};
\node[coc] (n5) at (0.22,0.20) {};
\node[coc] (n6) at (-0.94,-0.08) {};
\node[coc] (n7) at (-0.88,-0.87) {};
\node[coc] (n8) at (1.02,0.64) {};
\draw[ln,blue!60!black] (n0)--(n1);
\draw[ln,blue!60!black] (n0)--(n3);
\draw[ln,blue!60!black] (n0)--(n4);
\draw[ln,blue!60!black] (n0)--(n7);
\draw[ln,blue!60!black] (n1)--(n2);
\draw[ln,blue!60!black] (n1)--(n4);
\draw[ln,blue!60!black] (n1)--(n6);
\draw[ln,blue!60!black] (n2)--(n3);
\draw[ln,blue!60!black] (n2)--(n8);
\draw[ln,blue!60!black] (n3)--(n5);
\draw[ln,blue!60!black] (n4)--(n5);
\draw[ln,blue!60!black] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{27}$ (complement)\\[-1pt]\scriptsize $n=9$, \texttt{HQNdzz\char"5E }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.14,0.81) {};
\node[coc] (n1) at (-0.38,-0.10) {};
\node[coc] (n2) at (-1.11,-0.25) {};
\node[coc] (n3) at (0.28,-0.57) {};
\node[coc] (n4) at (0.95,0.17) {};
\node[coc] (n5) at (-0.71,0.54) {};
\node[coc] (n6) at (0.28,0.13) {};
\node[coc] (n7) at (1.11,-0.48) {};
\node[coc] (n8) at (-0.39,-0.81) {};
\draw[ln,blue!60!black] (n0)--(n1);
\draw[ln,blue!60!black] (n0)--(n4);
\draw[ln,blue!60!black] (n0)--(n5);
\draw[ln,blue!60!black] (n0)--(n6);
\draw[ln,blue!60!black] (n1)--(n2);
\draw[ln,blue!60!black] (n1)--(n3);
\draw[ln,blue!60!black] (n1)--(n6);
\draw[ln,blue!60!black] (n2)--(n5);
\draw[ln,blue!60!black] (n2)--(n8);
\draw[ln,blue!60!black] (n3)--(n4);
\draw[ln,blue!60!black] (n3)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{28}$ (complement)\\[-1pt]\scriptsize $n=9$, \texttt{HTXX\char"7E \char"5E \char"5E }} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-1.16,1.05) {};
\node[cored] (n1) at (1.16,1.05) {};
\node[cored] (n2) at (0.00,-1.05) {};
\node[cored] (n3) at (-0.61,0.70) {};
\node[cored] (n4) at (0.61,0.70) {};
\node[cored] (n5) at (0.00,-0.39) {};
\node[cored] (n6) at (0.00,0.34) {};
\node[cored] (n7) at (0.00,1.00) {};
\node[cored] (n8) at (-0.60,-0.02) {};
\node[cored] (n9) at (0.60,-0.02) {};
\draw[ln] (n0)--(n7);
\draw[ln] (n0)--(n8);
\draw[ln] (n1)--(n7);
\draw[ln] (n1)--(n9);
\draw[ln] (n2)--(n8);
\draw[ln] (n2)--(n9);
\draw[ln] (n3)--(n6);
\draw[ln] (n3)--(n7);
\draw[ln] (n3)--(n8);
\draw[ln] (n4)--(n6);
\draw[ln] (n4)--(n7);
\draw[ln] (n4)--(n9);
\draw[ln] (n5)--(n6);
\draw[ln] (n5)--(n8);
\draw[ln] (n5)--(n9);
\draw[ln] (n6)--(n7);
\draw[ln] (n6)--(n8);
\draw[ln] (n6)--(n9);
\draw[ln] (n7)--(n8);
\draw[ln] (n7)--(n9);
\draw[ln] (n8)--(n9);
\end{tikzpicture}\\[3pt]\small $S_{29}$\\[-1pt]\scriptsize $n=10$, \texttt{I\char"3F \char"3F \char"3F \char"7D uvZw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[cored] (n0) at (-0.60,-0.99) {};
\node[cored] (n1) at (0.60,-0.99) {};
\node[cored] (n2) at (-1.09,-0.10) {};
\node[cored] (n3) at (1.09,-0.10) {};
\node[cored] (n4) at (-0.68,0.99) {};
\node[cored] (n5) at (0.68,0.99) {};
\node[cored] (n6) at (0.00,0.00) {};
\node[cored] (n7) at (0.00,-0.66) {};
\node[cored] (n8) at (-0.57,0.34) {};
\node[cored] (n9) at (0.57,0.34) {};
\draw[ln] (n0)--(n1);
\draw[ln] (n0)--(n7);
\draw[ln] (n0)--(n8);
\draw[ln] (n1)--(n7);
\draw[ln] (n1)--(n9);
\draw[ln] (n2)--(n4);
\draw[ln] (n2)--(n7);
\draw[ln] (n2)--(n8);
\draw[ln] (n3)--(n5);
\draw[ln] (n3)--(n7);
\draw[ln] (n3)--(n9);
\draw[ln] (n4)--(n8);
\draw[ln] (n4)--(n9);
\draw[ln] (n5)--(n8);
\draw[ln] (n5)--(n9);
\draw[ln] (n6)--(n7);
\draw[ln] (n6)--(n8);
\draw[ln] (n6)--(n9);
\draw[ln] (n7)--(n8);
\draw[ln] (n7)--(n9);
\draw[ln] (n8)--(n9);
\end{tikzpicture}\\[3pt]\small $S_{30}$\\[-1pt]\scriptsize $n=10$, \texttt{I\char"5F GOFenVw}} \\[8pt]
\shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.04,0.23) {};
\node[coc] (n1) at (0.10,-1.05) {};
\node[coc] (n2) at (0.30,-0.47) {};
\node[coc] (n3) at (0.89,-0.35) {};
\node[coc] (n4) at (-0.89,-0.36) {};
\node[coc] (n5) at (-0.73,0.44) {};
\node[coc] (n6) at (0.65,0.45) {};
\node[coc] (n7) at (0.23,1.05) {};
\node[coc] (n8) at (-0.36,0.99) {};
\node[coc] (n9) at (-0.29,-0.38) {};
\draw[ln,blue!60!black] (n0)--(n2);
\draw[ln,blue!60!black] (n0)--(n3);
\draw[ln,blue!60!black] (n0)--(n4);
\draw[ln,blue!60!black] (n0)--(n7);
\draw[ln,blue!60!black] (n0)--(n8);
\draw[ln,blue!60!black] (n0)--(n9);
\draw[ln,blue!60!black] (n1)--(n2);
\draw[ln,blue!60!black] (n1)--(n3);
\draw[ln,blue!60!black] (n1)--(n4);
\draw[ln,blue!60!black] (n2)--(n9);
\draw[ln,blue!60!black] (n3)--(n6);
\draw[ln,blue!60!black] (n4)--(n5);
\draw[ln,blue!60!black] (n5)--(n8);
\draw[ln,blue!60!black] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{31}$ (complement)\\[-1pt]\scriptsize $n=10$, \texttt{I\char"60 NvZxzVw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (-0.40,-0.02) {};
\node[coc] (n1) at (0.40,-0.02) {};
\node[coc] (n2) at (0.42,-0.84) {};
\node[coc] (n3) at (-0.42,-0.84) {};
\node[coc] (n4) at (-1.10,-0.38) {};
\node[coc] (n5) at (1.10,-0.38) {};
\node[coc] (n6) at (0.44,0.84) {};
\node[coc] (n7) at (-0.44,0.84) {};
\node[coc] (n8) at (0.99,0.43) {};
\node[coc] (n9) at (-0.99,0.43) {};
\draw[ln,blue!60!black] (n0)--(n1);
\draw[ln,blue!60!black] (n0)--(n3);
\draw[ln,blue!60!black] (n0)--(n7);
\draw[ln,blue!60!black] (n1)--(n2);
\draw[ln,blue!60!black] (n1)--(n6);
\draw[ln,blue!60!black] (n2)--(n3);
\draw[ln,blue!60!black] (n2)--(n5);
\draw[ln,blue!60!black] (n3)--(n4);
\draw[ln,blue!60!black] (n4)--(n9);
\draw[ln,blue!60!black] (n5)--(n8);
\draw[ln,blue!60!black] (n6)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{32}$ (complement)\\[-1pt]\scriptsize $n=10$, \texttt{IQz\char"5C zzz\char"7C w}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.00,-0.31) {};
\node[coc] (n1) at (0.52,-0.49) {};
\node[coc] (n2) at (-0.52,-0.49) {};
\node[coc] (n3) at (0.00,-1.05) {};
\node[coc] (n4) at (0.00,0.36) {};
\node[coc] (n5) at (-0.52,0.20) {};
\node[coc] (n6) at (0.52,0.20) {};
\node[coc] (n7) at (0.00,1.05) {};
\node[coc] (n8) at (-1.06,0.03) {};
\node[coc] (n9) at (1.06,0.03) {};
\draw[ln,blue!60!black] (n0)--(n3);
\draw[ln,blue!60!black] (n0)--(n4);
\draw[ln,blue!60!black] (n0)--(n5);
\draw[ln,blue!60!black] (n0)--(n6);
\draw[ln,blue!60!black] (n1)--(n3);
\draw[ln,blue!60!black] (n1)--(n6);
\draw[ln,blue!60!black] (n1)--(n9);
\draw[ln,blue!60!black] (n2)--(n3);
\draw[ln,blue!60!black] (n2)--(n5);
\draw[ln,blue!60!black] (n2)--(n8);
\draw[ln,blue!60!black] (n4)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{33}$ (complement)\\[-1pt]\scriptsize $n=10$, \texttt{Iw\char"5C X\char"7E n\char"5E nw}} & \shortstack{\begin{tikzpicture}[scale=1]
\node[coc] (n0) at (0.00,-1.05) {};
\node[coc] (n1) at (-0.46,0.03) {};
\node[coc] (n2) at (0.00,0.36) {};
\node[coc] (n3) at (0.46,0.03) {};
\node[coc] (n4) at (0.54,-0.63) {};
\node[coc] (n5) at (0.00,-0.38) {};
\node[coc] (n6) at (-0.54,-0.63) {};
\node[coc] (n7) at (0.43,0.70) {};
\node[coc] (n8) at (0.00,1.05) {};
\node[coc] (n9) at (-0.43,0.70) {};
\draw[ln,blue!60!black] (n0)--(n4);
\draw[ln,blue!60!black] (n0)--(n5);
\draw[ln,blue!60!black] (n0)--(n6);
\draw[ln,blue!60!black] (n1)--(n6);
\draw[ln,blue!60!black] (n1)--(n9);
\draw[ln,blue!60!black] (n2)--(n5);
\draw[ln,blue!60!black] (n2)--(n8);
\draw[ln,blue!60!black] (n3)--(n4);
\draw[ln,blue!60!black] (n3)--(n7);
\end{tikzpicture}\\[3pt]\small $S_{34}$ (complement)\\[-1pt]\scriptsize $n=10$, \texttt{I\char"7E XX\char"7E \char"5E \char"5E nw}}
\end{tabular}
}
\caption{The $34$ sporadic graphs. The black pictures show the graph itself, the blue pictures show its \emph{complement}. $n$ is the number of vertices; the \texttt{graph6} code always belongs to the graph itself.}\label{fig:sporadic}
\end{figure}

\begin{theorem}[Main theorem]\label{thm:main}
A graph is a circular-arc graph if and only if none of the following graphs is an induced subgraph of it:
\begin{enumerate}[label=(\arabic*)]
\item the graphs of cycle type (Definition \ref{def:cycle});
\item the graphs $\mathrm D_1(k),\dots,\mathrm D_{11}(k)$ (Definition \ref{def:dense});
\item the graphs $\mathrm P_1(k),\dots,\mathrm P_9(k)$ and $\mathrm R_1(k),\dots,\mathrm R_4(k)$ (Definition \ref{def:path});
\item the $34$ sporadic graphs $S_1,\dots,S_{34}$ (Figure \ref{fig:sporadic}).
\end{enumerate}
All these graphs are minimal non-CA graphs.
\end{theorem}
So this list cannot be shortened. Table \ref{tab:count} shows the number of these graphs with at most $18$ vertices. For $n\ge11$ there are $11$, $7$, $8$, $9$ members of the families $\mathrm D_i,\mathrm P_i,\mathrm R_i$ with $n$ vertices if $n\equiv0,1,2,3$ modulo $4$, respectively, whereas the number of graphs of cycle type grows exponentially with $n$.

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrrrrrrrrrrrrr}\toprule
vertices&5&6&7&8&9&10&11&12&13&14&15&16&17&18\\\midrule
cycle type&1&1&2&3&7&8&14&16&26&31&49&64&99&133\\
$\mathrm D_i,\mathrm P_i,\mathrm R_i$&1&1&2&3&7&8&9&11&7&8&9&11&7&8\\
sporadic&0&3&8&9&8&6&0&0&0&0&0&0&0&0\\\midrule
total&2&5&12&15&22&22&23&27&33&39&58&75&106&141\\\bottomrule
\end{tabular}
\caption{The number of minimal non-CA graphs. (By a computer check, no graph with at most $18$ vertices occurs twice in the list.)}\label{tab:count}
\end{table}

\subsection{Outline of the proof}\label{sec:outline}
By a theorem of Hsu \cite{Hsu} (Theorem \ref{thm:hsu}) a CA graph without twins and universal vertices has a \emph{normalized model}, in which the mutual position of two arcs -- disjoint, included, covering the circle, or crossing -- is determined by the graph. If we replace every arc by the chord with the same ends, we get a system of chords, together with a choice of a side of each of them. So every graph $G$ without twins and universal
vertices defines an abstract system $\PP(G)$ of relations, a \emph{pocset}, and $G$ is a CA graph iff $\PP(G)$ can be realized by chords. The advantage is that it does not matter for the realizability which side of a chord is chosen, i.e.\ whether an arc or its complement belongs to the model.

In the first part (Sections \ref{sec:models}--\ref{sec:case3}) we determine the minimal non-realizable pocsets, which we call \emph{obstructions}. Theorem \ref{thm:A} says that every obstruction with $n\ge8$ elements belongs to one of eleven families $\FF_\I$, $\FF_\II$, $\FF_\III$, $\mathrm P_{\sigma\tau}$, $\mathrm Q_{\sigma\tau}$ ($\sigma\tau=00,01,11$), $\mathrm T$, $\mathrm R$, each of which contains at most one pocset for every $n$. (The graphs $\mathrm P_i(k)$, $\mathrm R_i(k)$ must not be
confused with the pocsets $\mathrm P_{\sigma\tau}(n)$, $\mathrm R(n)$ from which they arise.) The idea is to choose an element $a$ such that the graph of nested pairs of elements crossing $a$ is connected and as large as possible. The realizability can be expressed by the dimension of a certain poset, and by Gallai's theory of transitive orientations a non-realizable pocset contains a sequence of forced pairs which leads to a
contradiction; the hub $a$ allows us to control these sequences.

In the second part (Sections \ref{sec:cycle}--\ref{sec:R}) we consider a minimal non-CA graph $G$ and an obstruction $X$ in $\PP(G)$. Two arcs cross in a normalized model only if the graph contains certain \emph{witnesses}, and $G$ consists of $X$ and witnesses for the crossing pairs in $X$. If $\PP(G)$ contains an $\FF_\I$, then $G$ is of cycle type. Otherwise we choose $X$ with the smallest number of elements, and with the lowest possible rank with respect to a suitable order of the families. If $X$ has at least $10$
elements, then almost all vertices of $X$ are \emph{unflipped}, or there is a second path parallel to the first one, and this leads to the graphs of dense type and of path type, respectively. If $X$ has at most $9$ elements, we use a computer. In Section \ref{sec:converse} we show that all graphs in the list are minimal non-CA graphs, and we put the parts together.

\emph{The role of the computer.} The proof depends on a computer in three places, which are described in Section \ref{sec:comp}: the enumeration of the obstructions with at most $10$ elements, the search for all minimal non-CA graphs which contain an obstruction with at most $9$ elements, and the verification that the $34$ sporadic graphs are minimal non-CA graphs. We also report there on independent checks. In particular, all minimal non-CA graphs with at most $12$ vertices were determined
in a different way, and the main theorem agrees with the known theorems on chordal graphs \cite{CK3} and on complements of bipartite graphs \cite{TM}.

The division of the list into these four groups, with the numbers $11$, $13$ and $34$, was the starting point as a conjecture (see the section \hyperref[sec:prov]{Provenance}); the proof confirms it.
%
\section{Models, types and pocsets}\label{sec:models}

All graphs are finite and simple; $N[u]$ is the closed neighbourhood of $u$. In an \emph{arc model} of a CA graph the vertices are represented by arcs of a circle such that
two vertices are adjacent iff their arcs meet. We may take open arcs with pairwise distinct end points. A universal vertex, or one of two \emph{twins} ($N[u]=N[v]$), can be deleted or added without
changing whether a graph is CA. Hence a minimal non-CA graph has neither.

\begin{definition}[types]
Let $G$ have no twins and no universal vertex. For $u\ne v$ we write
\begin{itemize}
\item $u\disj v$ (\emph{disjoint}) if $uv\notin E(G)$;
\item $u\inside v$ if $N[u]\subset N[v]$;
\item $u\cup v=1$ (\emph{cover}) if $uv\in E(G)$, neither $N[u]\subseteq N[v]$ nor $N[v]\subseteq N[u]$, every $x\notin N[u]$ has $N[x]\subseteq N[v]$, and every $x\notin N[v]$ has $N[x]\subseteq N[u]$;
\item $u\cross v$ (\emph{crossing}) otherwise.
\end{itemize}
Pairs that do not cross are called \emph{nested}.
\end{definition}

\begin{definition}[pocset]
A \emph{pocset} $P$ is a finite set $V$ of elements together with a partial order on the set $\{v,\co v: v\in V\}$ of \emph{sides} such that $x\le y\iff \co y\le\co x$, and $v,\co v$ are incomparable.
For $u\neq v$ at most one of $u\le v$, $v\le u$, $u\le\co v$, $\co u\le v$ holds; these four cases are written $u\inside v$, $v\inside u$, $u\disj v$, $u\cup v=1$, and if none holds then $u\cross v$.
$P$ is \emph{realizable} if every $v$ can be represented by a chord of a circle (all end points distinct) together with a choice of one of the two arcs cut off by the chord as the side $v$, such that the order is
inclusion of arcs.
\end{definition}

That at most one of the four relations holds follows from the axioms: for instance $u\le v$ and $u\le\co v$ give $v\le\co u$, hence $u\le\co u$. In a realization two elements cross iff their chords cross.
Exchanging the names of $v$ and $\co v$ (\emph{flipping} $v$) does not affect realizability, and we shall flip elements freely; isomorphism of pocsets is always meant up to flips.
A non-realizable pocset all of whose proper subsets are realizable is called \emph{minimal} or an \emph{obstruction}.

\begin{lemma}\label{lem:PG}
If $G$ has no twins and no universal vertex, the types define a pocset $\PP(G)$ on $V(G)$.
\end{lemma}
\begin{proof}
Put $u\le v$ iff $N[u]\subseteq N[v]$, $u\le\co v$ iff $uv\notin E$, and $\co u\le v$ iff $u,v$ cover, and close under $x\le y\Leftrightarrow\co y\le\co x$. We check transitivity.
(i) $u\le v\le\co w$: $w\notin N[v]\supseteq N[u]$. (ii) $u\le\co v\le w$: $u\notin N[v]$, so $N[u]\subseteq N[w]$.
(iii) $\co u\le v\le w$: if $x\notin N[u]$ then $N[x]\subseteq N[v]\subseteq N[w]$; if $x\notin N[w]$ then $x\notin N[v]$, so $N[x]\subseteq N[u]$; $u\in N[v]\subseteq N[w]$. If $N[u]\subseteq N[w]$, then every
$x\notin N[w]$ would satisfy $x\in N[x]\subseteq N[w]$, so $w$ would be universal; if $N[w]\subseteq N[u]$ then $N[v]\subseteq N[u]$. Both are impossible, so $u,w$ cover.
(iv) $\co u\le v\le\co w$: $w\notin N[v]$ gives $N[w]\subseteq N[u]$, i.e.\ $\co u\le\co w$. All other cases follow by complementation.
For antisymmetry and the last axiom: $u\le v\le u$ would make $u,v$ twins; $u\le\co v\le u$ would make $u,v$ non-adjacent and covering; $u\le v\le\co u$ (equivalently $u\le\co v\le\co u$) gives
$u\in N[u]\subseteq N[v]$ and $uv\notin E$; and $\co u\le v\le u$ (equivalently $\co u\le\co v\le u$) contradicts the definition of covering pairs.
\end{proof}

\begin{theorem}[normalized models; Hsu \cite{Hsu}, see also \cite{McC}]\label{thm:hsu}
Let $G$ have no twins and no universal vertex. Then $G$ is a circular-arc graph iff $\PP(G)$ is realizable.
\end{theorem}
Some of the algorithms in \cite{Hsu} are not correct, see \cite{KrComments}. This does not concern the theorem, for which we give a complete proof.
\begin{proof}
A realization of $\PP(G)$ is an arc model of $G$, because two arcs meet iff they are not disjoint. Conversely, let $G$ be a CA graph. For some $m$ it has a model in which the circle is divided into $m$ cells, every
arc $A_v$ is a non-empty set of consecutive cells, and $uv\in E$ iff $A_u\cap A_v\neq\emptyset$. Fix $m$ and choose such a model with $\sum_v|A_v|$ maximum. No $A_v$ is the whole circle, since $v$ is not universal.

(1) \emph{If $N[u]\subset N[v]$, then $A_u\subset A_v$.} Otherwise some cell $p\in A_u\setminus A_v$ is next to $A_v$ (as $A_u\cap A_v\ne\emptyset$). Every arc containing $p$ meets $A_u$, so it belongs to
$N[u]\subset N[v]$, and we can add $p$ to $A_v$, contradicting maximality.
(2) \emph{If $u,v$ cover, then $A_u\cup A_v$ is the whole circle.} Otherwise there is a cell $p\notin A_u\cup A_v$ next to $A_u$, because $N[u]\not\subseteq N[v]$ implies $A_u\not\subseteq A_v$. If $p\in A_w$ for some $w\notin N[u]$, then $N[w]\subset N[v]$ and
$p\in A_w\subset A_v$ by (1), a contradiction. So we can add $p$ to $A_u$, contradicting maximality.
(3) \emph{If $u\cross v$, then $A_u\cap A_v$, $A_u\setminus A_v$, $A_v\setminus A_u$ and the complement of $A_u\cup A_v$ are not empty.} The first set is non-empty as $uv\in E$; $A_u\subseteq A_v$ would imply
$N[u]\subseteq N[v]$; and if $A_u\cup A_v$ were everything, then an arc not meeting $A_u$ would lie in $A_v$, and conversely, so $u,v$ would cover.

It remains to make the end points distinct. The ends which lie at the same cell boundary $\beta$ belong to sets $X$, each being an $A_v$ or the complement of an $A_v$, for which $\beta$ is the right boundary. These sets
form a chain; we move the ends slightly apart in the order of this chain (if $A_u,A_v$ are complementary, then $u\disj v$, and $A_u$ comes before the complement of $A_v$). Then inclusion, disjointness and covering of the sets become strict
relations of the arcs, and by (3) crossing pairs have no common boundary, so their chords cross.
\end{proof}

\paragraph{Graphs of a pocset.} $H=H(P)$ is the graph of crossing pairs and $K=K(P)$ its complement, the graph of nested pairs. $N_H(v)$ is the set of elements crossing $v$. We speak of $H$-paths, $K$-cycles, etc.;
all such paths and cycles are induced. For nested $x,y$ let $x[y]\in\{x,\co x\}$ be the side of $x$ which contains (the chord of) $y$. We say that $x$ \emph{separates} $y$ and $z$ (all nested with $x$) if $x[y]\ne x[z]$.
Three pairwise nested elements are called a \emph{cyclic triple} if none of them separates the other two; otherwise exactly one of them does.

\begin{lemma}\label{lem:L1}
If $y\cross z$ and both are nested with $x$, then $x[y]=x[z]$.\qed
\end{lemma}
%
\section{Obstructions: definitions and Theorem A}\label{sec:obs}

\paragraph{Paths and hubs.} An \emph{$H$-path in standard form} is a sequence $v_1,\dots,v_k$ with $v_i\cross v_{i+1}$ and $v_i\inside v_j$ for $j\ge i+2$. A \emph{$K$-path in standard form} is a sequence
$w_1,\dots,w_k$ with $w_i\disj w_{i+1}$ and $w_i\cross w_j$ for $|i-j|\ge2$. Let $a$ cross all elements of such a path. In a realization let $T,B$ be the two sides of $a$, and $l,r$ the ends of $a$, named so that
$l\in v_1$, resp.\ $l\in w_1$. Two elements which cross $a$ contain the same end of $a$ if one of them includes the other, and different ends if they are disjoint. So $l\in v_i$ for all $i$ if $k\ge4$, because $K$ is connected on the path; for $k\le3$ it is possible that $r\in v_2$. On $T$ and on $B$ we order the points from $l$ to $r$. Let $t_i\in T$ and $b_i\in B$ be the end points of the $i$-th element.

\begin{lemma}[rigid orders]\label{lem:rigid}
(a) For an $H$-path, $k\ge2$, the orders of the $t_i$ and of the $b_i$ are, in one or the other assignment,
\[\mu=1,3,2,5,4,7,6,\dots\qquad\text{and}\qquad \mu'=2,1,4,3,6,5,\dots\]
(b) For a $K$-path, $k\ge3$, $l\in w_i$ for $i$ odd and $r\in w_i$ for $i$ even, and the two orders are, in one or the other assignment,
\[\lambda=1,3,2,5,4,7,6,\dots\qquad\text{and}\qquad \lambda'=\dots,7,8,5,6,3,4,1,2 .\]
\end{lemma}
\begin{proof}
(a) $t_i<t_j$ and $b_i<b_j$ for $j\ge i+2$, and exactly one of the pairs $(t_i,t_{i+1})$, $(b_i,b_{i+1})$ is inverted. If both $(t_i,t_{i+1})$ and $(t_{i+1},t_{i+2})$ were inverted, then $t_{i+2}<t_i$; if both were not inverted, then
$b_{i+2}<b_i$. So the inverted pairs alternate between $T$ and $B$.
(b) Disjoint neighbours contain different ends of $a$, so $t_i<t_{i\pm1}$ and $b_i<b_{i\pm1}$ for $i$ odd. For $|i-j|\ge2$ the elements cross, so $t_i,t_j$ and $b_i,b_j$ are in opposite order. Write $s(i,j)=+$ if $t_i<t_j$ ($i<j$, $j-i\ge2$).
Let $i$ be odd. If $t_i<t_{i+2}$, then $t_i<t_{i+3}$, hence $b_{i+3}<b_i<b_{i+1}$ and $t_{i+1}<t_{i+3}$; if $t_{i+2}<t_i$, then $b_i<b_{i+2}<b_{i+3}$, hence $t_{i+3}<t_i<t_{i+1}$. So $s(i,i+2)=s(i,i+3)=s(i+1,i+3)$; for
$i$ even this follows by exchanging $l$ and $r$. Hence all $s(i,i+2)$ and $s(i,i+3)$ are equal, and by transitivity all $s(i,j)$ are equal. If they are $+$, the orders are $(\lambda,\lambda')$, otherwise $(\lambda',\lambda)$.
\end{proof}

\paragraph{Caps.} An element $z$ nested with $a$ is always written as the side which does not contain $a$; it is a \emph{cap}, an interval contained in $T$ or in $B$. For an element $v$ crossing $a$ whose end point on this side of $a$ is
$t$, we put $\val_z(v)=\mathsf R,\mathsf C,\mathsf L$ if $z$ is to the right of $t$, contains $t$, is to the left of $t$. This is part of the pocset: if $l\in v$, then $\mathsf R,\mathsf C,\mathsf L$ mean
$z\disj v$, $z\cross v$, $z\inside v$; if $r\in v$, they mean $z\inside v$, $z\cross v$, $z\disj v$. We write the values along a path as a word, e.g.\ $(\mathsf R;\mathsf L\cdots\mathsf L)$.

\begin{definition}[families of obstructions]\label{def:fam}
$n$ is the number of elements.
\begin{itemize}
\item $\FF_\I(n)$, $n\ge5$: elements $s_1,\dots,s_m,c$, $m=n-1$, with $s_i\cross s_{i+1}$ (cyclically) and all other pairs disjoint.
\item $\FF_\II(n)$, $n\ge6$ even: $h,u_1,\dots,u_{n-1}$ with $u_i\disj u_{i+1}$ (cyclically); all other pairs cross.
\item $\FF_\III(n)$, $n\ge6$ even: $u_1,\dots,u_n$ with $u_i\disj u_{i+1}$ (cyclically); all other pairs cross.
\item $\mathrm P_{\sigma\tau}(n)$, $\sigma,\tau\in\{0,1\}$, $k=n-3$: a hub $a$ over an $H$-path $v_1,\dots,v_k$ and disjoint caps $x,y$. $x\subset T$ has values $(\mathsf R;\mathsf L\cdots\mathsf L)$ if $\sigma=0$ and
$(\mathsf C;\mathsf L\cdots\mathsf L)$ if $\sigma=1$. $y$ has values $(\mathsf R\cdots\mathsf R;\mathsf L)$ if $\tau=0$ and $(\mathsf R\cdots\mathsf R;\mathsf C)$ if $\tau=1$; $y\subset T$ for $k$ odd, $y\subset B$ for $k$ even.
\item $\mathrm Q_{\sigma\tau}(n)$, $k=n-3$: a hub $a$ over a $K$-path $w_1,\dots,w_k$ and disjoint caps $x,y$; $x$ as before. For $k$ odd, $y\subset T$ has values $(\mathsf L\cdots\mathsf L;\mathsf R)$ or $(\mathsf L\cdots\mathsf L;\mathsf C)$;
for $k$ even, $y\subset B$ has values $(\mathsf R\cdots\mathsf R;\mathsf L)$ or $(\mathsf R\cdots\mathsf R;\mathsf C)$, for $\tau=0,1$.
\item $\mathrm T(n)$: for $n$ even like $\mathrm Q_{11}(n)$, except that $x\cross y$. For $n$ odd: a hub $a$ over a $K$-path $w_1,\dots,w_k$, $k=n-2$, and one cap $c\subset T$ with values $(\mathsf C;\mathsf L\cdots\mathsf L;\mathsf C)$.
\item $\mathrm R(n)$, $m=n-2$: an $H$-path $e_1,\dots,e_m$ and $h_1,h_2$ with $h_1\cross e_1,\dots,e_{m-1}$, $h_1\inside e_m$, $h_2\cross e_2,\dots,e_m$, $e_1\inside h_2$, and $h_1\inside h_2$ for $n$ even, $h_1\cross h_2$ for $n$ odd.
\end{itemize}
In $\mathrm P$ and $\mathrm Q$ the pocsets with $\sigma\tau=01$ and $10$ are isomorphic by reversing the path.
\end{definition}

\begin{theorem}[Theorem A]\label{thm:A}
All pocsets of Definition \ref{def:fam} with $n\ge8$ are non-realizable, and every obstruction with $n\ge8$ elements is one of them.
There are exactly $1,1,15,29$ obstructions with $4,5,6,7$ elements, and none with fewer.
\end{theorem}
The second sentence, and the first for $n\le10$, were obtained by exhaustive enumeration (Section \ref{sec:comp}). The general proof for $n\ge11$ occupies Sections \ref{sec:basic}--\ref{sec:case3}.
The obstruction with four elements is the \emph{claw}: a cyclic triple and an element crossing all three. (It is not realizable: after flips the elements of the triple are pairwise disjoint, and two of them would contain the same end of the fourth element.) The obstruction with five elements is $\FF_\I(5)$.

\begin{lemma}\label{lem:nonreal}
The pocsets of Definition \ref{def:fam} are non-realizable (for $k\ge3$ in $\mathrm P$, $\mathrm Q$ and in $\mathrm T$, $n$ even; $k\ge5$ in $\mathrm T$, $n$ odd; and $m\ge5$ in $\mathrm R$).
\end{lemma}
\begin{proof}
$\FF_\I$: cut the circle inside $c$. The $s_i$ become intervals of a line whose intersection graph is an induced cycle of length $\ge4$, which is impossible.
$\FF_\II$: each $u_i$ contains exactly one end of $h$, and disjoint elements contain different ones; this is impossible for an odd cycle.
$\FF_\III$: $a=u_1$ is a hub over the $K$-path $w_i=u_{i+2}$, $1\le i\le k=n-3$ odd. The caps $u_2,u_n$ lie on the same side $T=\co{u_1}$; $u_2$ is disjoint from $w_1$ and crosses the other $w_i$, so $t_1$ is
the first of the $t_i$; $u_n$ is disjoint from $w_k$ and crosses the others, so $t_k$ is the first, a contradiction.
$\mathrm P$: Let $l\in v_i$ for all $i$. $x$ forces $t_1$ to be first on $T$, so the order on $T$ is $\mu$ and the one on $B$ is $\mu'$. The cap $y$ forces the index $k$ to be last on its side; but $\mu$ ends with $k-1$ for $k$ odd, and $\mu'$ ends with $k-1$ for $k$ even. If $k=3$ and $r\in v_2$, then $t_1<t_2$, because $y$ is disjoint from $v_1$ and $v_2$, and $t_2<t_3$, because $x$ is included in $v_2$ and $v_3$; this contradicts Lemma \ref{lem:rigid}(a).
$\mathrm Q$ and $\mathrm T$, $n$ even: $x$ forces the order $\lambda$ on $T$. For $k$ odd $y$ forces $k$ to be first on $T$; for $k$ even it forces $k$ to be last on $B$, but $\lambda'$ ends with $2$.
$\mathrm T$, $n$ odd: $c$ forces $\{1,k\}$ to be an initial segment on $T$; but $\lambda$ starts with $1,3$ and $\lambda'$ with $k,k-2$, and $k\ge5$.
$\mathrm R$: see Lemma \ref{lem:frames}.
\end{proof}
%
\section{Basic lemmas}\label{sec:basic}

\subsection{A realizability criterion}
For a graph $\Gamma$ consider ordered pairs $(u,v)$ with $uv\in E(\Gamma)$ and the relation $(u,v)\to(u,w)$ if $vw\notin E(\Gamma)$, $(u,v)\to(w,v)$ if $uw\notin E(\Gamma)$ (\emph{forcing}). Its connected components are the
\emph{implication classes}. We use the following facts \cite{Gallai,Golumbic}. $\Gamma$ has a transitive orientation iff no implication class contains a pair and its reverse. In this case, for an implication
class $A$, the set of edges $A\cup A^{-1}$ consists either of all edges between different children of a strong module $U$ whose quotient is prime, or of all edges between two children of a strong module whose quotient is
complete. A transitive orientation is the same as a free choice of one of the two orientations for every strong module with prime quotient, and of a linear order of the children for every strong module with complete
quotient. A poset has dimension at most $2$ iff its incomparability graph $\Inc$ has a transitive orientation \cite{DM}.

Let $c\in P$ be nested with all other elements. Flip the others so that $c\disj x$ for all $x\ne c$. Let $D(P)=D(P,c)$ be the set $\{p_x,q_x:x\in P\setminus c\}$ with
\[p_y\le p_x\iff x\subseteq y,\qquad q_x\le q_y\iff x\subseteq y,\qquad p_x\le q_y\iff \text{not }x\disj y .\]
This is a partial order: for example, if $x,y$ are not disjoint and $y\inside z$, then $x,z$ are not disjoint.

\begin{lemma}[criterion]\label{lem:dim}
$P$ is realizable iff $\dim D(P)\le2$.
\end{lemma}
\begin{proof}
Note that no two elements other than $c$ cover, and that $\theta:p_x\leftrightarrow q_x$ reverses the order of $D=D(P)$. So $\theta$ is an automorphism of $\Inc(D)$.

Assume that $P$ is realized. Cut the circle inside $c$; every $x\neq c$ is an interval $(p_x,q_x)$ of a line. Let $L_1$ be the order of these end points on the line, and $L_2$ the order in which $u$ precedes $v$ iff $\theta(v)$
precedes $\theta(u)$ in $L_1$. Both extend $D$. Let $u,v$ be incomparable in $D$. If $\{u,v\}=\{p_x,p_y\}$ or $\{q_x,q_y\}$, then $x,y$ cross or are disjoint and the order of $p_x,p_y$ is the same as that of $q_x,q_y$. If
$u=p_x,v=q_y$, then $x,y$ are disjoint, and the order of $p_x,q_y$ is the same as that of $q_x,p_y$. So $\theta$ preserves the order $L_1$ of $u,v$, and $L_2$ reverses it. Hence $D=L_1\cap L_2$.

Conversely, let $L=D\cup O$ be the linear order given by a transitive orientation $O$ of $\Inc(D)$ with $\theta(O)=O$, and represent $x$ by the interval $(p_x,q_x)$ of $L$. If $x\inside y$, then $p_y<p_x$, $q_x<q_y$. If $x\disj y$, then
$p_x,q_y$ and $q_x,p_y$ are incomparable, and $\theta(O)=O$ gives either $q_x<p_y$ or $q_y<p_x$. If $x\cross y$, then $p_x<q_y$, $p_y<q_x$ and the order of $p_x,p_y$ is that of $q_x,q_y$. So all relations are
correct, and $c$ is a small arc at infinity.

It remains to find such an orientation if $\dim D\le2$. $\theta$ permutes the strong modules of $\Inc(D)$. If $\theta(U)\neq U$, we choose the orientation of the quotient of $U$ and transport it to $\theta(U)$. Let $\theta(U)=U$. If the
quotient of $U$ is complete and $p_x$ belongs to a child $U'$ of $U$, then so does $q_x$, because $p_x<q_x$ is not an edge of $\Inc(D)$; so $\theta$ fixes all children, and every linear order of them is invariant.
Let the quotient be prime, and let $A$ be one of its two orientations. If $A\cup A^{-1}$ contains an edge between $\{p_x,q_x\}$ and $\{p_y,q_y\}$ with $x\disj y$, then these four elements form a 4-cycle
$p_x\,p_y\,q_x\,q_y$ in $\Inc(D)$, and the four pairs directed from $x$ to $y$ force each other; so $\theta(A)$ meets $A$, hence $\theta(A)=A$. Otherwise all edges of $A\cup A^{-1}$ come from crossing pairs, so they are of the form $p_xp_y$
or $q_xq_y$; as forcing pairs share a vertex, all are of the first form or all are of the second. Then $\theta$ does not map $A\cup A^{-1}$ to itself, contradicting $\theta(U)=U$.
\end{proof}

\subsection{Substitution, gluing, alignment}
\begin{lemma}[substitution]\label{lem:subst}
Let $S\subset P$, $|S|\ge2$, $s_0\in S$. Suppose that every $y\in P\setminus S$ either crosses all elements of $S$, or is nested with all of them, does not separate two of them, and satisfies either $s[y]=s$ for all
$s\in S$ or $s[y]=\co s$ for all $s\in S$. Suppose that $S$ has a realization in which two points $z_0,z_1$ of the circle satisfy $z_0\in s$, $z_1\notin s$ for all $s\in S$. If $(P\setminus S)\cup\{s_0\}$ is
realizable, then so is $P$.
\end{lemma}
\begin{proof}
In the realization of $S$ every chord has one end in each of the two arcs $\alpha,\beta$ between $z_0$ and $z_1$. In a realization of $(P\setminus S)\cup\{s_0\}$ replace the chord $s_0$ by the bundle $S$: the ends in $\alpha$ are placed
close to one end of $s_0$, those in $\beta$ close to the other end, such that $z_0$ corresponds to the side $s_0$. All relations are correct.
\end{proof}

\begin{lemma}[gluing]\label{lem:glue}
Let $P$ be an obstruction with $H(P)$ disconnected. Then $P=C\cup I$, where $C$ is a component of $H(P)$ with at least two elements and the elements of $I\ne\emptyset$ are isolated in $H(P)$ and lie in different regions of $C$; that is,
for $i\neq i'$ in $I$ some $x\in C$ separates $i,i'$. No element of $I$ separates two other elements of $P$.
\end{lemma}
\begin{proof}
For a component $C$ of $H$, all elements of another component have the same sides $x[\cdot]$ for every $x\in C$ (Lemma \ref{lem:L1}); so the other components are distributed over the \emph{regions} of $C$. Choose
one element $y_i$ in every occupied region $R_i$ of $C$; the isomorphism type of $C\cup\{y_1,y_2,\dots\}$ does not depend on the choice. We claim that every pocset $P$ is realizable if all its subsets
$C\cup\{y_1,y_2,\dots\}$, for all components $C$, are realizable. We use induction on $|P|$. If every element is isolated in $H$ and has all others on one side, then after flips all pairs are disjoint and the claim is trivial. Otherwise
fix a component $C$ with $|C|\ge2$ or with two occupied regions, and $x\in C$. The set $R_i\cup\{x\}$ is a proper subset of $P$. It satisfies the hypothesis, because for a component $C'\subseteq R_i$ all elements of $P\setminus R_i$
are in the same region of $C'$ as $x$. So it is realizable by induction. All elements of $R_i$ are on the same side of $x$, so $x$ is a chord one side of which contains no end points. In a realization of $C\cup\{y_1,\dots\}$ all other elements
are on the same side of $y_i$: this is clear for $C$, and if $y_i$ separated $y_j$ from $x'\in C$ where $x'$ separates $y_i,y_j$, then two of three nested elements would separate the others. So $y_i$ is also a small chord. Cut the
realization of $R_i\cup\{x\}$ at the small chord $x$ and insert it in place of $y_i$. For $y\in R_i$, $z\in R_j$ choose $x'\in C$ separating them; then $z[y]=z[x']=z[x]$, as realized. So we get a realization of $P$.

Hence $P=C\cup\{y_1,y_2,\dots\}$ for some component $C$. If $|C|=1$, then $|P|\le3$, but all pocsets with three elements are realizable. The $y_i$ belong to different components, so they are isolated, and we have just seen
the last statement.
\end{proof}

\begin{lemma}[alignment]\label{lem:align}
Let $a\in P$, $N=N_H(a)\neq\emptyset$ and $K[N]$ connected. Then either the elements of $N$ can be flipped such that all nested pairs in $N$ are inclusions, uniquely up to flipping all of them; or $\{a\}\cup N$ contains the claw or an
$\FF_\II(m)$, $m\ge6$ even.
\end{lemma}
\begin{proof}
Call a nested pair odd if it is a disjoint or a covering pair, otherwise even. Flipping $v$ changes the parity of all nested pairs containing $v$. So the required flips exist iff every closed walk in $K[N]$ has an even number
of odd pairs, and they are unique up to a global flip. Otherwise let $C$ be a shortest cycle of $K[N]$ with an odd number of odd pairs. A chord would divide $C$ into two shorter cycles, one of which has an
odd number of odd pairs. So $C$ is a triangle or an induced cycle. A triangle with an odd number of odd pairs is a cyclic triple, and with $a$ it is a claw. Let $C=u_1\dots u_m$, $m\ge4$. As
$u_{i-1}\cross u_{i+1}$, both lie on the same side of $u_i$ (Lemma \ref{lem:L1}). Flip $u_i$ so that this is $\co{u_i}$. Then all consecutive pairs are disjoint, so all $m$ pairs are odd, $m$ is odd, and $\{a\}\cup C=\FF_\II(m+1)$.
\end{proof}

\section{Anchors}\label{sec:anchor}
An \emph{anchor} is an element $a$ with $N_H(a)\ne\emptyset$ and $K[N_H(a)]$ connected.

\begin{lemma}[strip lemma]\label{lem:strip}
Let $s_1\cross s_2$, let $U$ be a set of elements crossing $s_1$ and $s_2$ with $K[U]$ connected, and let $y,y'$ be nested with $s_1$ and $s_2$, on the same side of $s_1$ and on different sides of $s_2$.
Suppose that $y$ crosses an element of $U$, or that $u,u',y$ is a cyclic triple for some nested $u,u'\in U$, and the same for $y'$. Then $\{s_1,s_2,y,y'\}\cup U$ is not
realizable. If moreover $U=u_1\dots u_m$ is a $K$-path with $m\ge4$, such that $u_1$ is the only element of $U$ crossing $y$ or $u_1,u_2,y$ is a cyclic triple, and $u_m$ is the only element of $U$ crossing $y'$ or
$u_{m-1},u_m,y'$ is a cyclic triple, then this set is not an obstruction.
\end{lemma}
\begin{proof}
In a realization $s_1,s_2$ cut the circle into four quadrants. Two nested elements $u,u'\in U$, flipped such that both contain the same end of $s_1$, are included in each other and hence contain the same end of $s_2$. As $K[U]$ is
connected, all elements of $U$ connect the same two opposite quadrants $X,X'$. The chord of $y$ lies in one quadrant $Y$, since $y$ is nested with $s_1$ and $s_2$. If $y$ crosses some $u\in U$ then $Y\in\{X,X'\}$; the same holds if $u,u',y$
is a cyclic triple, since a quadrant different from $X,X'$ lies on one side of all (aligned) $u$. The same holds for $y'$, whose quadrant $Y'$ is adjacent to $Y$. This is a contradiction.

For the second statement we show that $A_1=\{s_1,y,y'\}\cup U$ and $A_2=\{s_2,y,y'\}\cup U$ are not both realizable. Write $U$ in standard form, let $l_j$ be the end of $s_j$ in $u_1$ and $r_j$ the other end, $j=1,2$, and let $Y_j$ be
the side of $s_j$ containing $y$. We read the ends of $U$ on $Y_j$ from $l_j$ to $r_j$; by Lemma \ref{lem:rigid}(b) their order is $\lambda$ or $\lambda'$. The element $y$ decides which one: there are $u_i\cross u_{i'}$ with
$\val_y(u_i)\ne\val_y(u_{i'})$. Indeed, if $y$ crosses only $u_1$, take $u_1,u_3$; if $u_1,u_2,y$ is a cyclic triple, the values at $u_1,u_2$ are different, so one of them is different from the value at $u_4$. Denote by
$o_j(y)\in\{\lambda,\lambda'\}$ the order forced in this way, and define $o_j(y')$ similarly.

If $\{s_1,s_2,y\}\cup U$ is not realizable, we are done. Consider a realization, and let $Y$ be the quadrant of $y$. Every $u\in U$ has one end in $Y$ and the other one in the opposite quadrant; so $Y\subset Y_j$ contains all ends of $U$ on $Y_j$. The
chord $u_1$ separates $l_1,l_2$ from $r_1,r_2$. So on the way from $l_j$ to $r_j$ on $Y_j$ the quadrant $Y$ is traversed in the same direction for $j=1$ and $j=2$. Hence $o_1(y)=o_2(y)$, and in the same way $o_1(y')=o_2(y')$. If $A_1$ is realizable,
then $o_1(y)=o_1(y')$, since $y,y'$ are on the same side of $s_1$. If $A_2$ is realizable, then $o_2(y)\ne o_2(y')$, since $y,y'$ are on different sides of $s_2$ and the orders on these two sides are $\lambda$ and $\lambda'$ in some assignment.
So $A_1,A_2$ are not both realizable.
\end{proof}

\begin{lemma}[anchor lemma]\label{lem:M}
Let $P$ be an obstruction with $n\ge8$ elements, and let $\mu$ be the maximum of $|D|$ over all $v\in P$ and all components $D$ of $K[N_H(v)]$. If $D$ is a component of $K[N_H(v)]$ with $|D|=\mu$, then $D=N_H(v)$. In particular $P$ has
an anchor.
\end{lemma}
\begin{proof}
If all pairs are nested, then $P$ is realizable by Lemma \ref{lem:glue}. So $\mu\ge1$. Suppose that $|D|=\mu$ and $D\neq N_H(v)$. Let $W$ be the set of elements outside $D$ which are nested with some element of $D$, and $S=P\setminus(D\cup W)$ the
set of elements crossing all of $D$. Then $\{v\}\cup(N_H(v)\setminus D)\subseteq S$, so $|S|\ge2$. If $s\in S$ and $w\in W$ crossed, then $D\cup\{w\}$ would be contained in a component of $K[N_H(s)]$, contradicting the maximality of $|D|$. So all
elements of $S$ are nested with all elements of $W$. Every $w\in W$ is nested with some $d\in D$, which crosses all of $S$; by Lemma \ref{lem:L1}, $w[s]=w[d]$ for all $s\in S$. So
\begin{equation}\label{eq:nosep}
\text{no element of $W$ separates two elements of $S$.}
\end{equation}

\emph{Case 1: $H(P)$ is connected.}
Suppose $W=\emptyset$. If $|D|\ge2$, take a realization of $\{v\}\cup D$, flip all $d\in D$ such that they contain the same end of $v$, and apply Lemma \ref{lem:subst} to $D$: $P$ is realizable, a contradiction. If $\mu=1$, then all
neighbourhoods $N_H(u)$ are cliques of $H$; as $H$ is connected, $H$ is complete and $P$ is realizable. So $W\ne\emptyset$.

Let $s,s'\in S$ be nested and $w\in W$. Then $w$ does not separate $s,s'$. Suppose that $s,s',w$ is a cyclic triple. No $d\in D$ crosses $w$, otherwise $\{d,s,s',w\}$ is a claw. So $N_H(w)\subseteq W$, and by Lemma \ref{lem:L1} every
$w'\in N_H(w)$ forms a cyclic triple with $s,s'$, too. Therefore the component of $w$ in $H$ is contained in $W$, a contradiction. So exactly one of $s,s'$ separates $w$ from the other one, and therefore
\begin{equation}\label{eq:samepart}
\text{nested $s,s'\in S$ induce the same partition of $W$ into two sides.}
\end{equation}

(i) Suppose that all $s\in S$ induce the same partition $W=W_0\cup W_1$, $W_1\ne\emptyset$. Flip the elements of $S$ such that $s[w]=\co s$ for $w\in W_1$ and $s[w]=s$ for $w\in W_0$. (If $W_0=\emptyset$ this defines the flips as well.) We
claim that Lemma \ref{lem:subst} applies to $S$. Let $w_1\in W_1$. If there is $w_0\in W_0$, then in a realization of $S\cup\{w_0,w_1\}$ (a proper subset, as $D\neq\emptyset$) all $s\in S$ separate $w_0,w_1$. If $W_0=\emptyset$, take a realization of
$S\cup\{w_1\}$. The sides $s\in S$ are intervals of the line obtained by cutting the circle at $w_1$. Any two of them meet: this is clear if they cross, and for nested $s,s'$ one of them separates the other from $w_1$, so they are included
in each other. By Helly's theorem they have a common point $z_0$. In both cases Lemma \ref{lem:subst} shows that $P$ is realizable, a contradiction.

(ii) Otherwise there are $s_1,s_2\in S$ with different partitions; they cross by \eqref{eq:samepart}. There are $w,w'\in W$ on the same side of one of them, say $s_1$, and on different sides of the other one. Elements of the same component of $H[W]$ lie on
the same side of every $s\in S$. As $H$ is connected and there are no crossings between $S$ and $W$, every component of $H[W]$ contains an element crossing some element of $D$. So we can choose $w,w'$ such that both cross
elements of $D$. Let $U=u_1\dots u_m$ be a shortest path in $K[D]$ from an element crossing $w$ to an element crossing $w'$. If $m=1$, then $u_1$ crosses $w,w',s_1$. These are pairwise nested ($w,w'$ are on different sides of $s_2$), $s_1$ does not
separate $w,w'$, and $w[s_1]=w[s_2]=w[w']$ by \eqref{eq:nosep} and since $s_2$ separates $w$ from $w'$; similarly for $w'$. So $w,w',s_1$ is a cyclic triple and we get a claw. So $m\ge2$. By Lemma \ref{lem:strip},
$\{s_1,s_2,w,w'\}\cup U$ is not realizable, so it is $P$, and $m=n-4\ge4$. This contradicts the second part of Lemma \ref{lem:strip}.

\emph{Case 2: $H(P)$ is disconnected.} By Lemma \ref{lem:glue}, $P=C\cup I$ with $I\ne\emptyset$; all proper subsets, in particular $C$, are realizable. We have $v\in C$, $D\cup S\subseteq C$ and $I\subseteq W$. Let $W_0=W\cap C$.

\emph{Case 2a: $K[C]$ is connected.} Then $W_0\neq\emptyset$. As $H[C]$ is connected, the arguments for \eqref{eq:samepart} and (ii) can be repeated in $C$: nested $s,s'\in S$ induce the same partition of $W_0$, and elements
$s_1,s_2\in S$ with different partitions of $W_0$ would give a non-realizable subset of $C$. So all $s\in S$ induce the same partition of $W_0$. Fix $w_1\in W_0$ and flip the elements of $S$ such that $w_1$ is on the side $\co s$ for all $s\in S$; then
for every $w\in W_0$ either $s[w]=s$ for all $s\in S$, or $s[w]=\co s$ for all $s\in S$. As in (i), any two nested elements of $S$ are included in each other. We call $i\in I$ \emph{internal} if $s[i]=s$ and $s'[i]=\co{s'}$ for some
$s,s'\in S$. If no element is internal, then Lemma \ref{lem:subst} applies to $S$ as in (i), and $P$ is realizable, a contradiction. Let $i$ be internal.

(1) \emph{$w[i]=w[s]$ for all $w\in W_0$, $s\in S$.} Otherwise $w$ separates $i$ from all elements of $S$ by \eqref{eq:nosep}; then no $s\in S$ separates $w,i$, so $s[i]=s[w]$ for all $s$, and $i$ is not internal.

(2) As $\{s\}\cup D\subseteq C$ is realizable for $s\in S$, we can flip the elements of $D$ such that all nested pairs in $D$ are inclusions (Lemma \ref{lem:align}). \emph{Then either $d[i]=d$ for all $d\in D$, or $d[i]=\co d$ for all $d\in D$.}
Otherwise, as $K[D]$ is connected, there are $d\inside d'$ in $D$ forming a cyclic triple with $i$. Choose $s,s'\in S$ with $s[i]=s$, $s'[i]=\co{s'}$. If $s,s'$ are nested, then $s'\inside s$, and $s',d,\co s,\co{d'}$ and $i$ form
an $\FF_\I(5)$, a contradiction. So $s\cross s'$. Some $w\in W_0$ crosses an element of $D$, since $H[C]$ is connected; $w$ and $i$ are on the same side of exactly one of $s,s'$. Let $U=u_1\dots u_m$ be a shortest path in $K[D]$ such that $u_1$ crosses $w$
and $u_{m-1},u_m,i$ is a cyclic triple, i.e.\ exactly one of $u_{m-1},u_m$ contains $i$. Then $i$ is contained in all or in none of $u_1,\dots,u_{m-1}$, and if $m\ge3$, then $u_1$ is the only element of $U$ crossing $w$. The path is
induced: a chord $u_ju_h$ with $h<m$ gives a shorter path, and so does a chord $u_ju_m$, $j\le m-2$, because $u_j,u_m,i$ is a cyclic triple. By Lemma \ref{lem:strip}, $\{s,s',w,i\}\cup U$ is not realizable, so it is equal to $P$, $m=n-4\ge4$, and
the second part of Lemma \ref{lem:strip} gives a contradiction.

(3) Let $I_S$ be the set of internal elements, $s_0\in S$, and let $u\in D$, $w\in W_0$ cross. Put $P_1=(P\setminus(S\cup I_S))\cup\{s_0\}$ and $P_2=S\cup I_S\cup\{u,w\}$. We have $P_1\neq P$. Suppose that $P_2\ne P$ and take realizations of $P_1$ and
$P_2$. In $P_2$ the side of $w$ not containing the elements of $S$ contains exactly one end $e$ of $u$; so every $s\in S$ separates $e$ from the other end $e'$ of $u$, with $e$ on the side $s[w]$. The elements of $S$ connect the two sides
$\alpha,\beta$ of $u$, and the elements of $I_S$ are small chords with ends in $\alpha$ or in $\beta$. Now replace $s_0$ in the realization of $P_1$ by $S\cup I_S$, after a reflection if necessary: what lies in $\alpha$ is placed at the end of $s_0$
which is in the side $\alpha$ of $u$, similarly for $\beta$, and $e$ corresponds to the side $s_0[w]$. The relations between $S$ and the other elements are correct. Let $i\in I_S$. If $i$ is in $\alpha$, then it is now on the same side of every $d\in D$ as
the $\alpha$-end of $s_0$, and this is correct by (2), since it is correct for $u$. The relations to $W_0$ are correct by (1), and the elements of $I$ do not separate anything. So $P$ is realizable, a contradiction.
Hence $P=P_2$, so $D=\{u\}$ and $\mu=1$. But $S\cup\{w\}\subseteq N_H(u)$ is connected in $K$, a contradiction.

\emph{Case 2b: $K[C]$ is disconnected.} Let $C_1,\dots,C_q$, $q\ge2$, be the components of $K[C]$; elements of different $C_j$ cross. For $v\in C_j$ the components of $K[N_H(v)]$ are the $C_k$, $k\neq j$, and proper subsets of $C_j$. So
$\mu=\max|C_j|$ and $D$ is one of the $C_j$. As $\{y\}\cup C_j$ is realizable for $y\in C\setminus C_j$, we can flip the elements of $C_j$ such that all nested pairs in $C_j$ are inclusions. We call $i\in I$ \emph{internal to} $C_j$ if it is contained in some
but not in all elements of $C_j$; then, as $K[C_j]$ is connected, there are $c\inside c'$ in $C_j$ with $i$ in $c'$ and not in $c$. Otherwise let $\varepsilon_j(i)=+$ or $-$ if $i$ is contained in all or in none of the
elements of $C_j$.

(1) \emph{No $i$ is internal to two sets $C_j$}: otherwise we get an $\FF_\I(5)$ as in Case 2a.

(2) \emph{If $i,i'$ are internal to $C_j$, then the vectors $(\varepsilon_k(i))_{k\ne j}$ and $(\varepsilon_k(i'))_{k\neq j}$ are equal or opposite.} Otherwise $\varepsilon_k(i)=\varepsilon_k(i')$ and $\varepsilon_{k'}(i)\neq\varepsilon_{k'}(i')$ for some
$k,k'\neq j$. Let $s_1\in C_k$, $s_2\in C_{k'}$, and let $U=u_1\dots u_m$ be a shortest path in $K[C_j]$ such that exactly one of $u_1,u_2$ contains $i$ and exactly one of $u_{m-1},u_m$ contains $i'$. By minimality $i$ is in all or none of
$u_2,\dots,u_m$ and $i'$ in all or none of $u_1,\dots,u_{m-1}$, and any chord of $U$ would give a shorter path. By Lemma \ref{lem:strip}, $\{s_1,s_2,i,i'\}\cup U$ is not realizable, so it is $P$, $m=n-4\ge4$, and we get a contradiction from
the second part of the lemma.

(3) Let $I_j$ be the set of elements internal to $C_j$, $y_j\in C\setminus C_j$ and $P_j=C_j\cup I_j\cup\{y_j\}$. \emph{All $P_j$ are realizable.} Otherwise $P=P_j$ and $C=C_j\cup\{y_j\}$. If $|C_j|=1$, then $I_j=\emptyset$ and $n=2$. So $|C_j|\ge2$,
$D=C_j$, $v=y_j$ and $N_H(v)=D$, contrary to our assumption.

(4) For $i\in I$ let $V(i)\subseteq\{+,-\}^q$ consist of the vector $(\varepsilon_j(i))_j$, or, if $i$ is internal to $C_j$, of the two vectors obtained by completing $(\varepsilon_k(i))_{k\ne j}$ by $\pm$. Let $\mathcal V$ be the
union of all $V(i)$. Consider $q$ pairwise crossing chords $1,\dots,q$ with chosen sides. Between their $2q$ ends there are $2q$ gaps; the vector of a gap tells which sides contain it. Going around the circle, one coordinate of the
vector changes at every end, and opposite gaps have opposite vectors. If the vectors of two gaps differ exactly in the coordinate $j$, then the gaps are the neighbours of an end of the chord $j$. \emph{There is no arrangement such that all elements of $\mathcal V$ are
vectors of gaps.} Otherwise we could realize $P$: put every $i\in I$ which is internal to no $C_j$ into the gap with vector $\varepsilon(i)$, and replace the chord $j$ by the bundle $C_j\cup I_j$ of a realization of $P_j$, reflected if necessary. Let $y_j\in C_k$. The end of
the bundle which is on the side $y_j$ is placed at the end of the chord $j$ on the $+$ side of the chord $k$. An $i\in I_j$ in this end has $\varepsilon_k(i)=+$; the two neighbouring gaps of one of the ends of the chord $j$ have the vectors in $V(i)$, so it
is this end; by (2) this is true for all $i\in I_j$ at the same time. So all relations are correct.

(5) Fix $\beta\in\mathcal V$ and for $\varepsilon\in\mathcal V$ let $\Delta(\varepsilon)=\{j:\varepsilon_j\neq\beta_j\}$. By (4) there is no linear order of $\{1,\dots,q\}$ for which every $\Delta(\varepsilon)$ is an initial or a final segment. We
claim that one of the following holds.
\begin{itemize}
\item[(A)] For some $\varepsilon,\varepsilon'\in\mathcal V$ the four sets $\Delta\cap\Delta'$, $\Delta\setminus\Delta'$, $\Delta'\setminus\Delta$, $(\Delta\cup\Delta')^c$ are not empty ($\Delta=\Delta(\varepsilon)$, $\Delta'=\Delta(\varepsilon')$).
\item[(B)] There are $\varepsilon^1,\varepsilon^2,\varepsilon^3\in\mathcal V$ and pairwise disjoint non-empty sets $X_1,X_2,X_3$, each $X_h$ being $\Delta(\varepsilon^h)$ or its complement.
\end{itemize}
Let $X$ be minimal among all non-empty sets that are a $\Delta(\varepsilon)$ or a complement of one, $X\ne\{1,\dots,q\}$ (if there is none, every order will do). If (A) does not hold, then for every other $\varepsilon$ one of the sets $\Delta(\varepsilon)$, $\Delta(\varepsilon)^c$
contains $X$; call it $Y_\varepsilon$. If $Y_\varepsilon\not\subseteq Y_{\varepsilon'}$ and $Y_{\varepsilon'}\not\subseteq Y_\varepsilon$, then, as (A) does not hold and $X\subseteq Y_\varepsilon\cap Y_{\varepsilon'}$, the complements of
$Y_\varepsilon,Y_{\varepsilon'}$ are disjoint and (B) holds. Otherwise the sets $Y_\varepsilon$ form a chain, and there is an order in which all of them are initial segments.

(6) \emph{There is a non-realizable set with at most $7$ elements.} This contradicts $n\ge8$ and finishes the proof. In case (A) let $J$ contain one index from each of the four sets, in case (B) one index from each $X_h$. Restricted to $J$, the three vectors
$\beta,\varepsilon,\varepsilon'$ in case (A) differ pairwise in exactly two of the four coordinates, and in case (B) the four vectors represent all four classes of $\{+,-\}^3$ modulo $\varepsilon\sim-\varepsilon$; any two of these classes differ, up
to sign, in one coordinate. Neither is possible for the gaps of the arrangement of four, resp.\ three, pairwise crossing chords. We choose elements of $I$ whose sets $V(i)$ contain the given vectors, and elements $c_j\in C_j$, $j\in J$. If only one of the
chosen $i$ is internal to $C_j$, we can choose $c_j$ such that $i$ has the required side with respect to $c_j$. If two chosen elements are internal to the same $C_j$, $j\in J$, then by (2) their vectors restricted to $J$ differ up to sign at most in the
coordinate $j$; this happens only in case (B), and then one element $i$ yields two of the four classes. So in case (A), and in case (B) if no $i$ is used for two classes, we have found a non-realizable set with $7$ elements. Now let (B) hold with $J=\{1,2,3\}$,
let $i$ be internal to $C_1$ and be used for two classes, and let $i',i''$ be used for the other two. By (2) they are not internal to $C_1$, and they are not internal to the same $C_j$, because their classes differ in the
coordinate $1$. Choose $c\inside c'$ in $C_1$ with $i$ between them, and suitable $c_2,c_3$. The set $\{c,c',c_2,c_3,i,i',i''\}$ is not realizable: $c,c'$ connect the same two opposite quadrants of $c_2,c_3$, and $i$ lies in one of these. The elements $i',i''$ lie
in the other two quadrants, because their classes differ from those of $i$ in the coordinate $2$ or $3$. But these two quadrants are opposite and are separated by $c$, so they have opposite vectors, whereas $i'$ and $i''$ belong to different classes.
\end{proof}
%
\section{The hub argument}\label{sec:hub}
In this section and the next one $P$ is an obstruction with $n\ge11$ elements. Let $a$ be an anchor of $P$ (Lemma \ref{lem:M}) and $N=N_H(a)$. If
$N$ cannot be aligned, then $P=\FF_\II(n)$ by Lemma \ref{lem:align}. So let the elements of $N$ be flipped such that all nested pairs in $N$ are inclusions. In every realization all $v\in N$ contain the same end $l$ of $a$. Let
$T,B$ be the sides of $a$. The elements of $M=P\setminus(N\cup\{a\})$ are caps, $M=M_T\cup M_B$. For a cap $z$ the values $\val_z(v)\in\{\mathsf L,\mathsf C,\mathsf R\}$, $v\in N$, are defined as in Section \ref{sec:obs}; we order
$\mathsf L<\mathsf C<\mathsf R$. If $v\inside w$ in $N$, then $\val_z(v)\ge\val_z(w)$. If $z$ is on the side $T$ and $\val_z(v)>\val_z(w)$, then $t_v<t_w$ in every realization, where $t_v$ is the end point of $v$ on $T$; similarly for $B$.

For $v\cross w$ in $N$ we have $t_v<t_w\iff b_w<b_v$. We say that a cap $z\in M_T$ \emph{orders} $v\cross w$ as $v\to w$ if $\val_z(v)>\val_z(w)$, and a cap $z\in M_B$ orders them as $v\to w$ if $\val_z(v)<\val_z(w)$. So $v\to w$ means that $t_v<t_w$ in
every realization.

\subsection{Constant pairs}
Add an element $c$ to $P$ with $c\subset T$, $c\subset v$ for $v\in N$ and $c\disj z$ for $z\in M$ (more precisely: $c\disj z$ for the caps $z$). This is a pocset again: the set of the sides which shall include $c$, i.e.\ $T$, the $v\in N$ and the complements of the caps, contains exactly one side of every element, and with every side all sides which include it; for $v\in N$ this is true because all nested pairs in $N$ are inclusions. In a realization of $P$ we can add $c$ as a small chord at the end $l$ of $a$, on the side
$T$; so $P$ is realizable iff $P\cup\{c\}$ is, iff $\dim D\le2$ for $D=D(P\cup\{c\},c)$ (Lemma \ref{lem:dim}). The elements flipped away from $c$ are $B$, the complements of the $v\in N$, and the caps. If $P$ is realized and the circle is cut
in $c$, then the points of $D$ have the following order: first the points $p_z,q_z$, $z\in M_T$, and $p_v=t_v$, $v\in N$; then $p_a$; then the points $q_v=b_v$ and $p_z,q_z$, $z\in M_B$; finally $q_a$.

Let $C^+$ be the set of all incomparable ordered pairs $(x,y)$ of $D$ of the following kinds: $x$ belongs to a cap in $M_T$ and $y$ does not; $x=p_v$ and $y=p_a$ or $y$ belongs to a cap in $M_B$; $x=q_v$ and $y=q_a$ or $y$ belongs to a cap in
$M_B$ ($v\in N$). In every realization $x$ precedes $y$. Let $C^-$ be the set of reversed pairs. One checks that all other incomparable pairs are of one of the following kinds:
\begin{equation}\label{eq:kinds}
\{p_v,p_w\}\text{ or }\{q_v,q_w\}\text{ with }v\cross w\text{ in }N;\quad\text{two points of }M_T;\quad\text{two points of }M_B .
\end{equation}

\begin{lemma}\label{lem:const}
No pair in $C^+$ directly forces a pair in $C^-$. There is a sequence of forced pairs $\kappa,e_1,\dots,e_r,\kappa'$, $r\ge1$, with $\kappa\in C^+$, $\kappa'\in C^-$ such that all $e_i$ are of the same kind in \eqref{eq:kinds}.
\end{lemma}
\begin{proof}
If $(x,y),(y,w)\in C^+$, then $y=p_v$ or $q_v$, $x$ belongs to a cap in $M_T$, and $w$ is $p_a$, $q_a$ or belongs to a cap in $M_B$; so $x,w$ are incomparable. This implies the first statement. As $\dim D>2$, some implication class $A$ of
$\Inc(D)$ contains a pair and its reverse, so $A=A^{-1}$. If $A$ contains a pair in $C^+$, then also one in $C^-$, and a shortest sequence connecting $C^+$ and $C^-$ in $A$ is as required, because consecutive pairs which are not in $C^\pm$
share a point and hence are of the same kind. Suppose that $A\cap C^\pm=\emptyset$. Then all pairs of $A$ are of the same kind. If this is the first kind, then the poset $(N,\subset)$ has dimension $>2$. But then $N$ is not realizable: in a realization of
$N$ orient $x\cross y$ as $x\to y$ if $y$ contains the clockwise end of $x$; if $y,y'$ are nested, i.e.\ included in each other, and both cross $x$, then they contain the same end of $x$; so this orientation is constant on
implication classes. So $P=N$, but $a\notin N$. If $A$ is of the second kind, then $\{c\}\cup M_T$ is not realizable, and neither is $\{a\}\cup M_T$, which is isomorphic to it. So $P=\{a\}\cup M_T$ and $N=\emptyset$, a contradiction. The third kind is similar.
\end{proof}

Suppose that the pairs $e_i$ in Lemma \ref{lem:const} are of the first kind, and let $e_i$ come from the crossing pair $\{v_i,w_i\}$ of $N$. The pair
$\kappa$ contains a point of a cap $z_0$ and forces $e_1$; checking the definition of $D$ one sees that $z_0$ orders $\{v_1,w_1\}$ (note that $p_v,p_a$ and $q_v,q_a$ are incomparable for all $v\in N$). Similarly $\kappa'$ gives a cap $z_1$ which
orders $\{v_r,w_r\}$, but in the way opposite to the one forced by $e_1$. In other words:
\begin{equation}\label{eq:typeii}
\parbox{.86\textwidth}{there are an implication class $\mathcal C$ of $H[N]$ and caps $z_0,z_1$ (possibly equal) such that $z_0$ orders some pair as in $\mathcal C$ and $z_1$ orders some pair as in $\mathcal C^{-1}$.}
\end{equation}
We say that $a$ is of \emph{type (ii)} if \eqref{eq:typeii} holds, and of \emph{type (iii)} otherwise. So for type (iii) the pairs $e_i$ in Lemma \ref{lem:const} are of the second or third kind.
If $N'\subseteq N$, $K[N']$ is connected, and \eqref{eq:typeii} holds for $N'$ and $z_0,z_1$, then $\{a,z_0,z_1\}\cup N'$ is not realizable, because in a realization all elements of $N'$ contain the same end of $a$. In particular $P=\{a,z_0,z_1\}\cup N$ in type (ii).

\subsection{Prime sets}
A set $Q\subseteq N$ is called \emph{prime} if $|Q|\ge4$ and $H[Q]$ (equivalently $K[Q]$) has no non-trivial module. Then $K[Q]$ and $H[Q]$ are connected, all crossing pairs of $Q$ belong to one implication class up to reversal, and the order of the
points $t_v$, $v\in Q$, is one of two orders $\sigma,\sigma'$, the $b_v$ having the other one. We represent $v\in Q$ by the point $(\sigma(v),\sigma'(v))$ of the plane; then $v\inside w$ iff $v$ is to the left of and below $w$. The leftmost, rightmost,
lowest and highest point are called \emph{extreme}. We use the theorem of Ehrenfeucht and Rozenberg \cite{ER}: if $X\subset Q$ are prime and $|Q\setminus X|\ge2$, then there are two elements $x,y\in Q\setminus X$ such that
$X\cup\{x,y\}$ is prime. Induced paths with at least four vertices in $H$ or in $K$ are prime.

\begin{lemma}\label{lem:extreme}
Two extreme points $e,e'$ of a prime set $Q$ lie on a common induced path with at least $4$ vertices in $H$ or in $K$. If the path has more than $4$ vertices, then it can be chosen with ends $e,e'$.
\end{lemma}
\begin{proof}
The reflections of the square exchange $H$ and $K$. So it suffices to consider the following two cases. (1) $e$ is leftmost, $e'$ is rightmost and $e'$ is higher than $e$. An $H$-neighbour of $e$ is lower than $e$, one of $e'$ is higher than $e'$. So $e,e'$ have distance at least $3$ in $H$,
and a shortest path will do. (2) $e$ is leftmost and $e'$ is highest. Then $e\inside e'$. If their distance in $H$ is at least $3$, we take a shortest path. Otherwise the set $U$ of common $H$-neighbours, i.e.\ of the points to the right of $e'$ and below $e$,
is not empty. Let $A$ be the set of points to the left of $e'$ and below $e$, and $A'$ the set of points to the right of $e'$ and above $e$. If $p\inside u$ for some $p\in A$, $u\in U$, then $p,e,u,e'$ is an induced path in $H$. If $u\inside p$ for some
$p\in A'$, $u\in U$, then $e,u,e',p$ is one. Otherwise all points of $A$ are above and all points of $A'$ are to the left of all points of $U$. Then $U$ is a module of $H[Q]$ all of whose elements cross all of $Q\setminus U$; as $Q$ is prime, this is impossible.
\end{proof}

\begin{lemma}\label{lem:bull}
Every vertex $v$ of a prime graph $\Gamma$ with at least $4$ vertices is contained in a prime induced subgraph with at most $5$ vertices (a path $P_4$ or a bull).
\end{lemma}
\begin{proof}
Let $A$ be the set of neighbours of $v$ and $A'$ the set of its non-neighbours; both are non-empty. If some $x\in A$ is adjacent to some but not all vertices of a component of $\Gamma[A']$, we get a $P_4$ containing $v$. Otherwise all components of
$\Gamma[A']$ are modules of $\Gamma$, so $A'$ is independent; by complementation we may assume that $A$ is a clique. If there are $x_1,x_2\in A$ and $y_1\in A'\cap N(x_1)\setminus N(x_2)$, $y_2\in A'\cap N(x_2)\setminus N(x_1)$, then
$v,x_1,x_2,y_1,y_2$ is a bull. Otherwise the sets $N(x)\cap A'$, $x\in A$, form a chain. If the largest one is $A'$, then the corresponding $x$ is adjacent to all other vertices; if not, then some $y\in A'$ is isolated. Both contradict primality.
\end{proof}

\begin{lemma}[linking lemma]\label{lem:link}
Let $Q$ be prime and let $f_0,f_1$ be non-constant functions on $Q$ with values in a linearly ordered set, each of them monotone with respect to one of the orders $\sigma,\sigma'$. Suppose that no proper prime subset of $Q$ exists on which both $f_0$ and $f_1$ are not constant.
Then $|Q|\le5$, or $Q$ is an $H$-path or a $K$-path, $f_0$ is constant except for one end of the path, and $f_1$ is constant except for the other end.
\end{lemma}
\begin{proof}
Let $|Q|\ge6$. Consider the first and the last point $e,e'$ of the order in which $f_0$ is monotone. Then $f_0(e)\neq f_0(e')$. By Lemma \ref{lem:extreme} there is a prime path $X\ni e,e'$. If $X\neq Q$, then we apply the theorem of Ehrenfeucht and Rozenberg
repeatedly and get a proper prime subset $X'\supseteq X$ with $|Q\setminus X'|\le2$. As $f_0$ is not constant on $X'$, $f_1$ is. If $X=Q$, then $Q$ is a path with at least $6$ vertices, one of its subpaths with $|Q|-1$ vertices is a prime set on which $f_0$ is not constant, and $f_1$ is constant on it.
In any case $f_1$ is constant except for a non-empty set $E_1$ of at most two elements. As $f_1$ is monotone in one of the two orders, $E_1$ contains an extreme point $e_1$. In the same way, $f_0$ is constant except for a set $E_0$ of at most two elements which contains
an extreme point $e_0$. If $e_0=e_1$, then by Lemma \ref{lem:bull} there is a prime set $Y\ni e_0$ with $|Y|\leq5$; both functions are not constant on $Y$, contradiction. If $e_0\ne e_1$, let $Y$ be a prime path containing both (Lemma \ref{lem:extreme}). As
$|Y|\ge4$, $f_0,f_1$ are not constant on $Y$, so $Y=Q$; since $|Q|\geq6$, $e_0$ and $e_1$ are the ends of the path $Q$. Finally, $f_0$ is not constant on $Q\setminus\{e_1\}$, a path with at least $5$ vertices; so $f_1$ is constant on it. The same holds with the roles of $f_0,f_1$
exchanged.
\end{proof}

\subsection{Two caps over a prime set}
\begin{lemma}\label{lem:twocaps}
Let $P=\{a,y,z\}\cup N$ be an obstruction with $n\ge10$ elements such that $N=N_H(a)$ is aligned and prime. Then $y$ and $z$ are not constant on $N$, and they order pairs of $N$ in opposite ways (with respect to the implication class
of $H[N]$).
\end{lemma}
\begin{proof}
$\{a,y\}\cup N$ and $\{a,z\}\cup N$ are realizable. Suppose that the statement is false. Then $\{a\}\cup N$ has a realization in which the order of the points $t_v$, $v\in N$, on $T$ and the opposite order on $B$ are compatible with the values of both caps, and
each of the caps can be inserted. If $y,z$ are on different sides of $a$, then we can insert both. So let $y,z\subset T$; we look for an insertion of both with the right relation of $y,z$. If $y\inside z$ or $z\inside y$, this is possible,
since $y\inside z$ implies that $z$ is to the right (left) of $t_v$ only if $y$ is.

So let $y\disj z$ or $y\cross z$. Consider the pairs $(\val_y(v),\val_z(v))$. If $y\disj z$, the pair $(\mathsf C,\mathsf C)$ does not occur, because $v,y,z,B$ would be a claw. If $y\cross z$, the pairs $(\mathsf L,\mathsf R)$, $(\mathsf R,\mathsf L)$ do not occur, because
$y\inside v$, $z\disj v$ imply $y\disj z$. Along $T$ both values decrease weakly. Hence, if $\val_y(v)\le\val_z(v)$ for all $v$, then the pairs occur along $T$ in the order
\[(\mathsf R,\mathsf R),(\mathsf C,\mathsf R),(\mathsf L,\mathsf R),(\mathsf L,\mathsf C),(\mathsf L,\mathsf L)\quad\text{or}\quad (\mathsf R,\mathsf R),(\mathsf C,\mathsf R),(\mathsf C,\mathsf C),(\mathsf L,\mathsf C),(\mathsf L,\mathsf L),\]
and we can insert $y$ and $z$ with $y$ on the left, a contradiction. Similarly if $\val_y(v)\ge\val_z(v)$ for all $v$. So there are $v,w\in N$ with $\val_y(v)<\val_z(v)$, $\val_y(w)>\val_z(w)$. We choose them with minimal distance in $K[N]$; let $x_1,\dots,x_k$ be a shortest path in
$K[N]$ connecting them. Then $\val_y=\val_z$ on $x_2,\dots,x_{k-1}$. In a realization of $\{a,y,z,x_1,\dots,x_k\}$ all $x_i$ would contain the same end of $a$, $x_1$ would force $y$ to be the left one of the two caps, and $x_k$ would force $z$ to be the left one. So this set is
not realizable, and $N=\{x_1,\dots,x_k\}$ is a $K$-path with $k=n-3\ge7$.

By symmetry let $x_1$ be the one of $x_1,x_k$ which comes first on $T$, and let $\val_y(x_1)<\val_z(x_1)$ (otherwise reverse the path or exchange $y,z$). Then
$\val_z(x_1)>\val_y(x_1)\ge\val_y(x_k)>\val_z(x_k)$. So the pairs of $x_1$ and $x_k$ are $(\mathsf C,\mathsf R)$ and $(\mathsf C,\mathsf L)$, and every element between them on $T$ has the pair $(\mathsf C,\mathsf C)$. By Lemma \ref{lem:rigid}(b) this applies to $x_3$ and $x_{k-2}$. In particular
$y\cross z$. We claim that $\{a,y,z\}\cup G_1\cup G_2$ with $G_1=\{x_1,x_2,x_3\}$, $G_2=\{x_{k-2},x_{k-1},x_k\}$ is not realizable; as it has $9$ elements, this is a contradiction. All elements of $G_1$ cross all elements of $G_2$. In a realization the elements of
$G_1$ contain the same end of $a$, say $l$, and all elements of $G_2$ contain the same end. If this is $l$, too, then we get the same contradiction as before. Otherwise $z$ is to the right of $t_{x_1}$ and of $t_{x_k}$, and it contains the end points of $x_3$ and $x_{k-2}$.
So $t_{x_1}<t_{x_{k-2}}$ and $t_{x_k}<t_{x_3}$. But since $K[G_1],K[G_2]$ are connected, all pairs $(g_1,g_2)\in G_1\times G_2$ belong to the same implication class, and either all $t_{g_1}<t_{g_2}$ or all $t_{g_1}>t_{g_2}$, a contradiction.
\end{proof}

In the last step we used the following remark, which holds for every element $a$ and all chords $v,w$ crossing it, no matter which ends of $a$ they contain: $v$ and $w$ cross iff $t_v,t_w$ and $b_v,b_w$ are in opposite orders. So $v\to w:\iff t_v<t_w$ is always a transitive
orientation of $H[N_H(a)]$ and constant on implication classes.

\begin{lemma}\label{lem:gadget}
Let $P=\{a,z_0,z_1\}\cup N$ be an obstruction with $n\ge10$ elements such that $N=N_H(a)$ is an (aligned) $H$-path or $K$-path $v_1,\dots,v_k$, $\val_{z_0}$ is constant except at $v_1$ and $\val_{z_1}$ is constant except at $v_k$. Then $P$ is one of
$\mathrm P_{\sigma\tau}(n)$, $\mathrm Q_{\sigma\tau}(n)$, $\mathrm T(n)$, $\mathrm R(n)$ ($n$ even), $\FF_\III(n)$.
\end{lemma}
\begin{proof}
$k=n-3\ge7$. We may assume that $v_1$ is minimal with respect to inclusion in the $K$-path and that $v_i\inside v_j$ for $j\ge i+2$ in the $H$-path (exchange $l$ and $r$, or reverse the path); say $z_0\subset T$. As $\val_{z_0}$ is monotone, its values are $(\mathsf R;\mathsf L\cdots\mathsf L)$, $(\mathsf C;\mathsf L\cdots\mathsf L)$ or
$(\mathsf R;\mathsf C\cdots\mathsf C)$; we call this type $0,1,2$. In all cases $t_1$ must be the first point on $T$. In the $H$-path, and in the $K$-path for $k$ even, the element $v_k$ is maximal, and $z_1$ has values $(\mathsf R\cdots\mathsf R;\mathsf L)$, $(\mathsf R\cdots\mathsf R;\mathsf C)$ or
$(\mathsf C\cdots\mathsf C;\mathsf L)$ and requires $v_k$ to be the last one on the side of $z_1$. In the $K$-path for $k$ odd, $v_k$ is minimal, $z_1$ has the values $(\mathsf L\cdots\mathsf L;\mathsf R)$, $(\mathsf L\cdots\mathsf L;\mathsf C)$ or
$(\mathsf C\cdots\mathsf C;\mathsf R)$ and requires $v_k$ to be the first one on its side. Again we speak of type $0,1,2$. By Lemma \ref{lem:twocaps} the requirements of $z_0,z_1$ contradict each other. By Lemma \ref{lem:rigid} this means that $z_1\subset T$ for $k$ odd and $z_1\subset B$ for $k$ even.

In the case of a $K$-path let $w_1,\dots,w_k$ be its standard form ($w_i=v_i$ for $i$ odd, $w_i=\co{v_i}$ for $i$ even).

\emph{Types $0,1$ only.} If $z_0,z_1$ are on different sides, they are disjoint. In the $H$-path, $k$ odd, $z_0\inside v_2$ and $z_1\disj v_2$, so they are disjoint. In the $K$-path, $k$ odd: if $z_0$ has type $0$, then $z_0\disj w_1$ and $z_1\inside w_1$; if $z_1$ has type $0$, then
$z_1\disj w_k$ and $z_0\inside w_k$; so they are disjoint in these cases. If both have type $1$, then $z_0\cross w_1$, $z_1\inside w_1$ and $z_1\cross w_k$, $z_0\inside w_k$, so neither is included in the other one. So $P$ is $\mathrm P_{\sigma\tau}$, $\mathrm Q_{\sigma\tau}$ or $\mathrm T$.

\emph{$K$-path with a cap of type $2$.} (0,2): If $k$ is odd, then $z_0\inside w_k$ and $z_1\disj w_k$, so $z_0\disj z_1$, and $w_1,B,w_2,z_1$ with centre $z_0$ form an $\FF_\I(5)$. If $k$ is even, $w_1,w_k,w_2,z_1$ with centre $z_0$
form an $\FF_\I(5)$. (1,2): For $k$ odd $z_0\disj z_1$ as before, and $w_1$ crosses the pairwise disjoint $z_0,z_1,B$; for $k$ even $w_1$ crosses the pairwise disjoint $z_0,z_1,w_k$; in both cases we get a claw. The types (2,0), (2,1) are symmetric. (2,2): Let $k$ be even; then
$z_0\disj z_1$ and $z_0,w_1,\dots,w_k,z_1$ is an $\FF_\III(n-1)$. Let $k$ be odd. $z_1\not\subset z_0$, because $z_1\cross w_1$ and $z_0\disj w_1$; similarly $z_0\not\subset z_1$. If $z_0\disj z_1$, then $w_2$ crosses the pairwise disjoint $z_0,z_1,B$, a
claw. So $z_0\cross z_1$ and $P=\FF_\III(n)$, with the cycle $B,z_0,w_1,\dots,w_k,z_1$.

\emph{$H$-path with a cap of type $2$.} By symmetry let $z_0$ be of type $2$: $z_0\disj v_1$ and $z_0\cross v_i$ for $i\ge2$. If $z_1$ is of type $2$, too, put $h_1=z_1$, $h_2=\co{z_0}$. Then $v_1\inside h_2$, $h_1\inside v_k$ and the other pairs $h_j,v_i$ cross. For $k$
even $h_1\inside h_2$. For $k$ odd $z_0,z_1$ cross: $z_1\not\subset z_0$, because $z_1\cross v_1$; $z_0\not\subset z_1$, because $z_0\cross v_k$, $z_1\inside v_k$; and if they were disjoint, then $v_2,z_0,z_1,B$ would be a claw. So $\{h_1,h_2,v_1,\dots,v_k\}=\mathrm R(n-1)$, a contradiction.
Now let $z_1$ be of type $0$ or $1$. We consider $z_0$ as a hub over the $H$-path $v_2,\dots,v_k$. The element $v_1$ is a cap over it with values $(\mathsf C;\mathsf L\cdots\mathsf L)$ on the side $\co{z_0}$. If $k$ is even, then $z_1\disj z_0$, so $z_1$ is a cap of type $0$ or $1$ at the
other end on the same side, and as $k-1$ is odd, we get a $\mathrm P_{1\tau}(n-1)$. So $k$ is odd and $z_0,z_1\subset T$. If $z_1\inside z_0$, then $z_1$ is on the other side of the hub $z_0$ than $v_1$, and as $k-1$ is even, we get a $\mathrm P_{1\tau}(n-1)$ again. $z_0\inside z_1$ is impossible,
since $z_0\cross v_2$, $z_1\disj v_2$. If $z_1$ is of type $0$ and not included in $z_0$, then $\{a,z_0,z_1,v_1,v_{k-1},v_k\}$ is not realizable: $v_{k-1},v_k$ contain the same end of $a$ as $v_1$, so $t_{k-1}<z_1<t_k$, and $z_0$ contains $t_{k-1},t_k$. If $z_1$ is of type $1$ and disjoint from $z_0$, then $v_k,z_0,z_1,B$ is a claw. So $z_1$ is of type $1$
and $z_0\cross z_1$. Then $P=\mathrm R(n)$ with $h_1=B$, $h_2=\co{z_0}$ and the $H$-path $v_1,\dots,v_k,\co{z_1}$ ($n$ even).
\end{proof}

\subsection{Two unambiguous caps}
We call a cap $z$ \emph{ambiguous} on $N$ if \eqref{eq:typeii} holds with $z_0=z_1=z$ for some implication class. The following lemma is purely combinatorial; in one application the caps $z_0,z_1$ will not be elements of $P$, but only functions with the
properties of $\val$.

\begin{lemma}[reduction]\label{lem:reduce}
Let $K[N]$ be connected, $|N|\ge7$, and let \eqref{eq:typeii} hold for $z_0,z_1$ and a class $\mathcal C$, where $z_0,z_1$ are not ambiguous on $N$. Suppose that no proper subset $N'$ of $N$ with $K[N']$ connected has the property \eqref{eq:typeii} for $z_0,z_1$.
\begin{itemize}
\item[(A)] If $\mathcal C$ belongs to a strong module of $H[N]$ with prime quotient, then $N$ is an $H$-path or a $K$-path, $\val_{z_0}$ is constant except at one end of the path and $\val_{z_1}$ is constant except at the other end.
\item[(B)] If $\mathcal C$ belongs to a strong module with complete quotient, then $N=\{u,w\}\cup V$, up to exchanging $z_0,z_1$, where $V=v_1,\dots,v_s$ is a $K$-path, $w$ crosses all $v_i$, $u$ is nested with $w$ and all $v_i$, and
$\val_{z_0}(v_1)\ne\val_{z_0}(w)=\val_{z_0}(v_i)$ for $i\geq2$, $\val_{z_1}(v_s)\neq\val_{z_1}(w)=\val_{z_1}(v_i)$ for $i<s$.
\end{itemize}
\end{lemma}
\begin{proof}
(A) Let $U$ be the module, and consider transversals of $U$, i.e.\ sets containing exactly one element of every child. They are prime. If $T_0$ is a transversal on which neither $\val_{z_0}$ nor $\val_{z_1}$ is constant, then, as $H[T_0]$ is connected, each of $z_0,z_1$ orders some
crossing pair of $T_0$. All these pairs belong to $\mathcal C\cup\mathcal C^{-1}$, and since the caps are not ambiguous, $z_0$ orders its pair as in $\mathcal C$ and $z_1$ as in $\mathcal C^{-1}$. So $N=T_0$ by minimality. In this case no proper prime subset
of $N$ has the same property, and Lemma \ref{lem:link} gives the assertion.

Otherwise let $T_0$ contain a pair ordered by $z_0$ and $T_1$ a pair ordered by $z_1$. Then $\val_{z_1}\equiv d$ on $T_0$ and $\val_{z_0}\equiv c$ on $T_1$. For some child $j$ the element $v'\in T_1$ of this child has $\val_{z_1}(v')\ne d$. Let $v\in T_0$ be the element of the same child. On
$T_0\setminus\{v\}\cup\{v'\}$ the function $\val_{z_1}$ is not constant, so $\val_{z_0}$ is, with the constant value $\val_{z_0}(v')=c$. Hence $\val_{z_0}(v)\neq c$. By Lemma \ref{lem:bull} there is a prime set $Y$ with $v\in Y\subseteq T_0$, $|Y|\le5$. Put $N'=Y\cup\{v'\}$. The set $K[N']$ is
connected, $z_0$ orders a crossing pair of $Y$, and $z_1$ orders one of $Y\setminus\{v\}\cup\{v'\}$. These two prime sets have a crossing pair in common, so these pairs belong to the same implication class of $H[N']$ up to reversal, and \eqref{eq:typeii} holds for $N'$. So $|N|\le6$, a contradiction.

(B) Let $U$ be the module and $S_1,S_2$ its children with $\mathcal C=S_1\times S_2$. $U\ne N$ because $K[N]$ is connected, and there is an element $u\in N\setminus U$ nested with all elements of $U$ (consider the strong module of which $U$ is a child). Let $\phi_i=-\val_{z_i}$ if $z_i\in M_T$ and
$\phi_i=\val_{z_i}$ if $z_i\in M_B$; so $z_i$ orders $v\cross v'$ as $v\to v'$ iff $\phi_i(v)<\phi_i(v')$. As the caps are not ambiguous, $\phi_0(v)\le\phi_0(w)$ and $\phi_1(v)\ge\phi_1(w)$ for all $v\in S_1$, $w\in S_2$, and there are $v_1,v_s\in S_1$, $w_1,w_r\in S_2$ with
$\phi_0(v_1)<\phi_0(w_1)$, $\phi_1(v_s)>\phi_1(w_r)$. Connect $v_1,v_s$ by a shortest path $v_1,\dots,v_s$ in $K[S_1]$ and $w_1,w_r$ by a shortest path $w_1,\dots,w_r$ in $K[S_2]$. Then \eqref{eq:typeii} holds for the set consisting of $u$ and these paths, so it is $N$. Suppose that
$r,s\ge2$. By minimality $\phi_0(v_2)\ge\phi_0(w_1)$ and $\phi_0(v_1)\geq\phi_0(w_2)$. So $\phi_0(v_2)\ge\phi_0(w_1)>\phi_0(v_1)\ge\phi_0(w_2)$, a contradiction. By symmetry (exchange $S_1,S_2$ and $z_0,z_1$) let $r=1$, $w=w_1$. By minimality $\phi_0(v_i)=\phi_0(w)$ for $i\ge2$, and
$\phi_1(v_i)=\phi_1(w)$ for $i<s$.
\end{proof}

\begin{proposition}\label{prop:two}
Let $P$ be an obstruction with $n\geq11$ elements and an anchor $a$ of type (ii), and suppose that no cap is ambiguous on $N$. Then $P$ is one of $\mathrm P_{\sigma\tau}(n)$, $\mathrm Q_{\sigma\tau}(n)$, $\mathrm T(n)$, $\mathrm R(n)$ with $n$ even, or $\FF_\III(n)$.
\end{proposition}
\begin{proof}
We have $P=\{a,z_0,z_1\}\cup N$ with $z_0\ne z_1$, and by the minimality of $P$ the hypotheses of Lemma \ref{lem:reduce} are satisfied; $|N|=n-3\ge8$. In case (A) we apply Lemma \ref{lem:gadget}. In case (B) $s=n-5\ge6$. Note that $z_i$ crosses $w$ iff $\val_{z_i}(w)=\mathsf C$, and then $z_0$ crosses
$v_2,\dots,v_s$ and is nested with $v_1$, resp.\ $z_1$ crosses $v_1,\dots,v_{s-1}$ and is nested with $v_s$.

\emph{Both $z_0,z_1$ cross $w$.} Then $w$ crosses $a,z_0,z_1$ and all $v_i$. In $K$ there is the cycle $a$, $z_0$, $v_1,\dots,v_s$, $z_1$, whose only possible chord is $z_0z_1$. So there is an induced cycle $C$ in $K$ with $m\ge s+2$ elements, all of which cross $w$. As in the proof of Lemma \ref{lem:align} we can flip the elements
of $C$ such that all consecutive pairs are disjoint. So $C=\FF_\III(m)$ if $m$ is even, and $\{w\}\cup C=\FF_\II(m+1)$ if $m$ is odd. But $u\notin C\cup\{w\}$, a contradiction.

\emph{None of them crosses $w$.} We apply Lemma \ref{lem:strip} to the crossing pair $a,w$, the set $U=V$ and $y=z_0$, $y'=z_1$. Both $z_i$ are nested with $a$ and with $w$. As $\val_{z_0}$ is not constant on $v_1,v_2$, and these two elements are nested, either $z_0$ crosses $v_1$ or $z_0,v_1,v_2$ is a cyclic triple. The same
holds for $z_1$ and $v_{s-1},v_s$. $z_0$ orders $v_1\to w$; so $z_0\subset T$ iff $\val_{z_0}(w)=\mathsf L$, i.e.\ iff $z_0\inside w$. $z_1$ orders $w\to v_s$; so $z_1\subset B$ iff $z_1\inside w$. Hence $z_0,z_1$ are separated by exactly one of $a,w$. By the lemma, $\{a,w,z_0,z_1\}\cup V$ is not realizable. It does not contain $u$, a contradiction.

\emph{Exactly one of them crosses $w$}, say $z_1$. Then $N_H(w)=\{v_1,\dots,v_s,z_1,a\}$ is a $K$-path (in this order) with $n-3$ elements, and $P=\{w,u,z_0\}\cup N_H(w)$. A $K$-path can be aligned. So $w$ is an anchor with two caps, and by Lemma \ref{lem:twocaps} these are not constant on $N_H(w)$ and order pairs in opposite ways. They do not
have this property on a smaller prime subset. By Lemma \ref{lem:link} the hypotheses of Lemma \ref{lem:gadget} are satisfied for the hub $w$.
\end{proof}

\subsection{One ambiguous cap}
\begin{lemma}\label{lem:single}
Let $P=\{a,z\}\cup N$ be an obstruction with $n\ge8$ elements such that $N=N_H(a)$ is an (aligned) $K$-path $w_1,\dots,w_k$, $k=n-2$. Then $P=\mathrm T(n)$ and $n$ is odd.
\end{lemma}
\begin{proof}
By Lemma \ref{lem:rigid} there are two possible orders on the side $T\supset z$, which are inverse to each other on crossing pairs. Let $f=\val_z$. A crossing pair $w_i,w_j$, $i<j$, has sign $+$ if $f(w_i)>f(w_j)$ and $-$ if $f(w_i)<f(w_j)$. As $f$ is monotone, $z$ could be
inserted if there were no two pairs with different signs. So there are such pairs. This holds for no proper subpath with at least $4$ elements. If there is no pair of sign $+$ in $\{w_2,\dots,w_k\}$, then all pairs of sign $+$ contain $w_1$ (otherwise exchange the signs). If there were none in $\{w_1,\dots,w_{k-1}\}$ either, then $w_1,w_k$ would be the only one,
but $f(w_1)\le f(w_3)\le f(w_k)$ ($k\geq6$). So there is no pair of sign $-$ in $\{w_1,\dots,w_{k-1}\}$, and all pairs of sign $-$ contain $w_k$. Hence $f$ is equal to a constant $\gamma$ on $w_2,\dots,w_{k-1}$, because $H[w_2,\dots,w_{k-1}]$ is connected; and $f(w_1)>\gamma$, $f(w_k)>\gamma$. If the signs are exchanged, we get
$f(w_1),f(w_k)<\gamma$. As $f$ is monotone, $w_1$ and $w_k$ are both minimal or both maximal, so $k$ is odd. By reflection we assume that they are minimal and $f(w_1),f(w_k)>\gamma$.

If $\gamma=\mathsf C$, then $z$ is disjoint from $w_1,w_k$ and crosses the other $w_i$, so $z,w_1,\dots,w_k$ is an induced cycle of even length $k+1$ in $K$, which gives an $\FF_\III(k+1)$ not containing $a$, a contradiction. So $\gamma=\mathsf L$. If $f(w_1)=f(w_k)=\mathsf R$, then
$w_1,w_k,\co{w_2},\co{w_{k-1}}$ with centre $z$ is an $\FF_\I(5)$. If one of the values is $\mathsf R$ and the other one $\mathsf C$, say $f(w_1)=\mathsf R$, then $w_k$ crosses the pairwise disjoint $w_1,z,\co{w_2}$. So the values are $(\mathsf C;\mathsf L\cdots\mathsf L;\mathsf C)$, and $P=\mathrm T(n)$.
\end{proof}

\begin{proposition}\label{prop:one}
Let $P$ be an obstruction with $n\geq11$ elements and an anchor $a$ such that some cap $z$ is ambiguous on $N=N_H(a)$. Then $n$ is odd and $P$ is $\mathrm T(n)$ or $\mathrm R(n)$.
\end{proposition}
\begin{proof}
$P=\{a,z\}\cup N$. Let $z\subset T$. If a set $N'\subseteq N$ with $K[N']$ connected satisfies \eqref{eq:typeii} with $z_0=z_1=z$, then $N'=N$; we refer to this as minimality.

There is a class $\mathcal C$ of $H[N]$ and a sequence of ordered pairs $e_1,\dots,e_r\in\mathcal C$, consecutive ones forcing each other, such that $z$ orders $e_1$ as in $\mathcal C$ and $e_r$ as in $\mathcal C^{-1}$. We choose it such that $r$ is minimal. Then for $1<i<r$ the values of $z$ at the elements of
$e_i$ are equal. If $r=2$, then $e_1,e_2$ consist of an element $x$ and nested elements $y,y'$ with $\val_z(y)<\val_z(x)<\val_z(y')$. So $x$ crosses $z,y,y'$, and $z\inside y$, $z\disj y'$, $y'\inside y$, a claw. So $r\ge3$. Let $Y_0$ be the set of all elements
of the pairs $e_2,\dots,e_{r-1}$ and $\mathcal C_0\subseteq\mathcal C$ the implication class of $H[Y_0]$ containing these pairs. Consecutive pairs have a common element, so $H[Y_0]$ is connected and $\val_z$ is equal to a constant $\beta$ on $Y_0$. $e_1$ consists of an element of $Y_0$ and an element
$u$ with $\val_z(u)\neq\beta$, and $e_r$ of an element of $Y_0$ and an element $u'$ with $\val_z(u')\ne\beta$. More precisely, there is a pair $(x,y)\in\mathcal C_0$ such that
\begin{equation}\label{eq:u}
\begin{array}{l}
\text{$u$ is nested with $x$ and crosses $y$, and $\val_z(u)>\beta$ ($e_1=(u,y)$),}\\
\text{or $u$ is nested with $y$ and crosses $x$, and $\val_z(u)<\beta$ ($e_1=(x,u)$),}
\end{array}
\end{equation}
and a pair $(x',y')\in\mathcal C_0$ such that
\begin{equation}\label{eq:uu}
\begin{array}{l}
\text{$u'$ is nested with $x'$ and crosses $y'$, and $\val_z(u')<\beta$ ($e_r=(u',y')$),}\\
\text{or $u'$ is nested with $y'$ and crosses $x'$, and $\val_z(u')>\beta$ ($e_r=(x',u')$).}
\end{array}
\end{equation}
Since the pairs $e_i$, $1<i<r$, contain all elements of $Y_0$, there are two possibilities: either $H[Y_0]$ has a prime quotient, so that $K[Y_0]$ is connected, or $K[Y_0]$ has exactly two components $X,Y$ and $\mathcal C_0=X\times Y$.

The reflection which exchanges $l$ and $r$ replaces all $v\in N$ by their complements, $\mathsf L$ by $\mathsf R$ and $\mathcal C$ by $\mathcal C^{-1}$.

\emph{Step 1. If $\beta=\mathsf C$ and $u,u'$ satisfy the first line, or both satisfy the second line, of \eqref{eq:u}, \eqref{eq:uu}, or if $\beta=\mathsf C$ and $K[Y_0]$ is connected, then we get a contradiction.}
$Y_0$ consists of elements crossing $z$, and $u,u'$ are nested with $z$. We show that $\{z,u,u'\}\cup Y_0$ is not realizable. This contradicts the minimality of $P$, because $a$ is not in this set. In a realization let $z_l,z_r$ be the ends of $z$ and order the points of the side $\co z$ from $z_l$ to $z_r$. Let
$b_v$ be the end of $v\in Y_0$ in $\co z$. The order of $b_x,b_y$ is the same for all $(x,y)\in\mathcal C_0$. Let $\hat u$ be the side of $u$ not containing $z$, similarly $\hat u'$; these are intervals in $\co z$. $\hat u=u$ if $\val_z(u)=\mathsf R$, and $\hat u=\co u$ if $\val_z(u)=\mathsf L$. A
$v\in Y_0$ crosses $u$ iff $b_v\in\hat u$. If $v$ is nested with $u$ and contains $z_l$, then $b_v$ is to the right of $\hat u$ if $\val_z(u)=\mathsf R$ (then $u\inside v$), and to the left of $\hat u$ if $\val_z(u)=\mathsf L$ (then $v\inside u$).

If $K[Y_0]$ is connected, let $z_l$ be the end of $z$ contained in all $v\in Y_0$. By \eqref{eq:u} we get in both cases $b_y<b_x$, and by \eqref{eq:uu} $b_{x'}<b_{y'}$, a contradiction. If $K[Y_0]$ has the components $X,Y$, and both $u$ and $u'$ satisfy the first line, let $z_l$ be the end of $z$ contained in the elements of $X$. Then
$x,x'\in X$ contain $z_l$, $b_y\in\hat u<b_x$ and $b_{x'}<\hat u'\ni b_{y'}$, a contradiction again. The case of the second line is symmetric.

\emph{Step 2. $K[Y_0]$ is connected.} By Step 1 and reflection we may assume that $\beta=\mathsf R$. So $z\disj v$ for $v\in Y_0$, $\val_z(u),\val_z(u')\in\{\mathsf C,\mathsf L\}$, $u$ satisfies the second line of \eqref{eq:u} and $u'$ the first line of \eqref{eq:uu}. By monotonicity, for each $v\in Y_0$, either $v\cross u$ or $v\inside u$, similarly for $u'$. As $K[Y_0\cup\{u,u'\}]$ is
connected, $N=Y_0\cup\{u,u'\}$ by minimality.

(2a) \emph{$u\neq u'$.} Otherwise $y\inside u$, $x\cross u$, $x'\inside u$, $y'\cross u$. We show that $\{z,u\}\cup Y_0$ is not realizable, a contradiction. In a realization cut the circle in a point of $z$. The $v\in Y_0$ are intervals of a line, no two of them are disjoint. We orient $v\cross v'$ from left to right; clearly
this orientation is constant on implication classes. If $u\cross z$, then exactly one end $e$ of $u$ is outside of $z$; the $v\inside u$ lie all on the same side of $e$, say on the left, and the $v\cross u$ contain $e$. If $z\inside u$, then the $v\cross u$ contain exactly one of the two end points of the interval $\co u$, and the $v\inside u$ are
disjoint from $\co u$. As the elements of $Y_0$ pairwise intersect, all $v\inside u$ are on the same side of $\co u$, say on the left, and all $v\cross u$ contain the left end point $e$ of $\co u$. In both cases crossing pairs $v\cross v'$ with $v\inside u$, $v'\cross u$ are oriented from $v$ to $v'$. But $(x,y),(x',y')\in\mathcal C_0$, a contradiction.

(2b) For $v\in Y_0$ put $f(v)=\mathsf R$ if $v\inside u$ and $f(v)=\mathsf L$ if $v\cross u$; define $f'$ similarly for $u'$. In a realization of $\{a,z,u,u'\}\cup Y_0'$, $Y_0'\subseteq Y_0$, in which all elements of $Y'_0\cup\{u,u'\}$ contain $l$, we have $t_v<t_u$ for $v\in Y'_0$, because $\val_z(v)=\mathsf R>\val_z(u)$. So $b_v<b_u$ if
$v\inside u$, and $b_u<b_v$ if $v\cross u$. So $f,f'$ behave like the values of two caps $\hat u,\hat u'$ on the side $B$ (small chords at $b_u$, $b_{u'}$). \eqref{eq:u} and \eqref{eq:uu} say that $\hat u$ orders $(x,y)$ as in $\mathcal C_0$, and $\hat u'$ orders $(x',y')$ as in $\mathcal C_0^{-1}$. So \eqref{eq:typeii} holds for $Y_0$ and $\hat u,\hat u'$. If
\eqref{eq:typeii} holds for $\hat u,\hat u'$ on a subset $Y'_0$ with $K[Y'_0]$ connected, then $\{a,z,u,u'\}\cup Y'_0$ is not realizable; note that $K[Y'_0\cup\{u,u'\}]$ is connected, because $f,f'$ are not constant on $Y_0'$. So $Y_0'=Y_0$ by the minimality of $P$. Neither $\hat u$ nor $\hat u'$ is ambiguous by (2a), applied to $u=u'$. So we can apply Lemma
\ref{lem:reduce}(A); $|Y_0|=n-4\ge7$. $Y_0$ is an $H$-path or a $K$-path $v_1,\dots,v_k$, $k=n-4$, $f$ is constant except at one end, $f'$ is constant except at the other end. By symmetry let $f$ be constant except at $v_1$, and let $v_1$ be minimal in the case of the $H$-path.

(2c) \emph{$Y_0$ is an $H$-path.} By monotonicity $v_1\inside u$, $u\cross v_i$ for $i\ge2$, and $u'\cross v_k$, $v_i\inside u'$ for $i<k$. So $v_1$ is the first and $v_k$ the last element on $B$ in the realizations of $\{a,z,u\}\cup Y_0$, $\{a,z,u'\}\cup Y_0$, and by Lemma \ref{lem:rigid} $k$ is odd. $u'\not\subset u$, because $v_2\inside u'$.
If $u\inside u'$, then we consider $u$ as a hub over the $H$-path $v_2,\dots,v_k$: $v_1\inside u$ is a cap with values $(\mathsf C;\mathsf L\cdots\mathsf L)$, and $\co{u'}\disj u$ is a cap with values $(\mathsf R\cdots\mathsf R;\mathsf C)$ on the other side. As $k-1$ is even, this is a $\mathrm P_{11}(n-2)$, a contradiction. So $u\cross u'$. If $z\inside u$, we consider $u$ as
a hub over the $H$-path $v_2,\dots,v_k,u'$: $v_1$ and $z$ are caps on the same side with the values $(\mathsf C;\mathsf L\cdots\mathsf L)$ and $(\mathsf R\cdots\mathsf R;\mathsf L)$ or $(\mathsf R\cdots\mathsf R;\mathsf C)$. As $k$ is odd, this is a $\mathrm P_{1\tau}(n-1)$, a contradiction. So $u\cross z$. If $z\inside u'$, then
$u$ crosses the pairwise disjoint $v_2,z,\co{u'}$, a claw. So $u'\cross z$. Now $P=\mathrm R(n)$ with the $H$-path $v_1,\dots,v_k,u',\co z$, $h_2=u$, and $h_1=B$.

(2d) \emph{$Y_0$ is a $K$-path.} By monotonicity $v_1$ is minimal and the only element included in $u$, or it is maximal and the only element crossing $u$; the same holds for $v_k,u'$. In the first case $v_1$ is the first one on $B$, in the second case the last one, and similarly for $v_k$. As these requirements contradict each other, Lemma
\ref{lem:rigid} shows that $k$ is odd. So $v_1,v_k$ are both minimal or both maximal. If they are minimal, then $u,v_1,\dots,v_k,u'$ is a $K$-path ($u\cross u'$, since $v_1\inside u$, $v_1\cross u'$ and $v_k\inside u'$, $v_k\cross u$). So $N$ is a $K$-path, and $P=\mathrm T(n)$ by Lemma \ref{lem:single}. Let $v_1,v_k$ be maximal. Then $u\cross v_1$, $v_k\inside u$,
$u'\cross v_k$, $v_1\inside u'$, hence $u\cross u'$. If $z\inside u,u'$, then $v_1,v_k,\co{u'},\co u$ with centre $z$ is an $\FF_\I(5)$. If $z\inside u$ and $z\cross u'$, then $u'$ crosses the pairwise disjoint $v_k,z,\co u$, a claw; similarly if $z\inside u'$, $z\cross u$. If $z$ crosses $u$ and $u'$, then for $N'=\{u,u',v_1,v_k,v_2\}$ the graph $K[N']$ is
connected, since $v_2\inside u,u',v_1$ and $v_k\inside u$. $z$ orders $v_1\to u$ and $v_k\to u'$, and $(v_1,u)$, $(u',u)$, $(u',v_k)$ belong to the same class of $H[N']$ (since $v_1\inside u'$ and $v_k\inside u$). So $N=N'$ by minimality, and $n=7$, a contradiction.

\emph{Step 3. $K[Y_0]$ has two components $X,Y$, and $\mathcal C_0=X\times Y$.} If both $u,u'$ satisfy the first line of \eqref{eq:u}, \eqref{eq:uu}, then $\beta=\mathsf C$, and the same holds if both satisfy the second line. So by Step 1 and reflection we may assume that $\val_z(u),\val_z(u')<\beta$. After exchanging the names of $u$ and $u'$ we have:
$u$ is nested with some $x_1\in X$ and crosses some $y_1\in Y$, and $u'$ is nested with some $y_2\in Y$ and crosses some $x_2\in X$. If an element of $Y_0$ is nested with $u$ (or $u'$), then it is included in it, by monotonicity. We state the consequence of minimality that we use:
\begin{equation}\label{eq:mini}
\parbox{.86\textwidth}{Let $K[N']$ be connected, $\hat u,\hat u',x_1,x_2,y_1,y_2\in N'$, such that $\hat u$ is nested with $x_1$ and crosses $y_1$, $\hat u'$ is nested with $y_2$ and crosses $x_2$, $x_i\cross y_j$, $\val_z(\hat u)<\val_z(y_1)$, $\val_z(\hat u')<\val_z(x_2)$, and $(x_1,y_1),(x_2,y_2)$ are in the same implication class of $H[N']$. Then
$N'=N$.}
\end{equation}
Indeed, $z$ orders $y_1\to\hat u$ and $x_2\to\hat u'$, and these pairs are in the implication class of $(y_1,x_1)$ and $(x_2,y_2)$, respectively.

(3a) \emph{There are no $x\in X$, $y\in Y$ with $x\cross u$, $y\inside u$.} Otherwise there are nested pairs $x_3\inside x_4$ in $X$ and $y_3\inside y_4$ in $Y$ with $x_3,y_3\inside u$ and $x_4,y_4\cross u$, since $K[X],K[Y]$ are connected and since the set of elements included in $u$ is closed under inclusion. \eqref{eq:mini} for
$N'=\{u,x_3,x_4,y_3,y_4\}$, $\hat u=\hat u'=u$, gives $n=7$, a contradiction. So either all $x\in X$ are included in $u$ or all $y\in Y$ cross $u$. In the same way, either all $y\in Y$ are included in $u'$ or all $x\in X$ cross $u'$. In particular $u\neq u'$.

(3b) \emph{There are $x\in X$, $y\in Y$ with $x\inside u$, $x\cross u'$, $y\cross u$, $y\inside u'$.} Then $u\cross u'$, because $u\inside u'$ would imply $x\inside u'$, and $u'\inside u$ would imply $y\inside u$. Let $j_1,\dots,j_m$ be the inner vertices of a shortest path in $K[N]$ from $\{x,u\}$ to $\{y,u'\}$. By \eqref{eq:mini}
$N=\{x,u,y,u',j_1,\dots,j_m\}$, so $m=n-6\ge5$. We claim that $j_1$ is nested with exactly one of $x,u$. Suppose that it is nested with both. It crosses $y,u'$. If $\val_z(j_1)<\beta$, then \eqref{eq:mini} holds for $N\setminus\{u\}$ with $\hat u=j_1$; if $\val_z(j_1)=\beta$, then it
holds for $N\setminus\{x\}$ with $x_1=x_2=j_1$. Both are contradictions. If $\val_z(j_1)>\beta$, then $\beta=\mathsf C$, $j_1\disj z$, $z\inside u$, $j_1\inside u$, and $y$ crosses the pairwise disjoint $j_1,z,\co u$, a claw. In the same way, $j_m$ is nested with exactly one of $y,u'$. So $N$ is a $K$-path,
and $P=\mathrm T(n)$ by Lemma \ref{lem:single}.

(3c) \emph{The remaining case.} By symmetry (exchange $(X,u)$ and $(Y,u')$) we may assume that there is no $x\in X$ with $x\inside u$, $x\cross u'$. Then $x_1\inside u'$ and $x_2\cross u$. By (3a) all $y\in Y$ cross $u$ and are included in $u'$. Let $y\in Y$ and let $x_1,\dots,x_r$ be a shortest path in $K[X]$ from an element included in $u$ to an element
crossing $u'$ (we change the notation). By \eqref{eq:mini} $N=\{u,u',y,x_1,\dots,x_r\}$, so $r=n-5\ge6$. We have $x_1\inside u,u'$, $x_r\cross u,u'$, and $x_i\cross u$, $x_i\inside u'$ for $1<i<r$. So $x_1$ is minimal, $x_r$ is maximal and $r$ is even. Further $y\cross u$, $y\inside u'$ and $y\cross x_i$ for all $i$; so $u'\not\subset u$.

If $u\cross u'$, then $y$ is a hub over the $K$-path $u,x_1,\dots,x_r$ with $r+1$ elements, and $\co{u'}\disj y$ is a cap which crosses the two ends of the path and is disjoint from all other elements. So $\{y,u',u,x_1,\dots,x_r\}=\mathrm T(n-2)$, a contradiction. So $u\inside u'$.

If $\beta=\mathsf C$, then $z\inside u\inside u'$, and $z$ crosses $y$ and all $x_i$. So $y$ is a hub over the $K$-path $a,z,u,x_1,\dots,x_r$ and it is nested only with $u'$. By Lemma \ref{lem:single} $P=\mathrm T(n)$.

If $\beta=\mathsf R$, then $z$ is disjoint from $y$ and all $x_i$. If $z\inside u$, then $z\inside u'$, and $y$ is a hub over the $K$-path $u,x_1,\dots,x_r$ with the disjoint caps $z$ and $\co{u'}$, both disjoint from $y$. The first one has value $\mathsf L$ at $u$ and $\mathsf R$ at all $x_i$, so in a realization $u$ is the last element on this side; the
second one has value $\mathsf R$ at $u,x_1,\dots,x_{r-1}$ and $\mathsf C$ at $x_r$, so $x_r$ is the last one, a contradiction. So $\{y,z,u',u,x_1,\dots,x_r\}$ is not realizable, but does not contain $a$. Finally let $z\cross u$. We consider the hub $u$ over $y,x_2,\dots,x_r,\co z$. $K$ is connected on this set, since $y,x_i\inside\co z$. The cap $x_1\inside u$ has value
$\mathsf C$ at $y$ and value $\mathsf L$ at $x_2$; the cap $\co{u'}\disj u$ has value $\mathsf R$ at $y$ and value $\mathsf C$ at $x_r$. So in a realization $y$ precedes $x_2$ on the side $u$ and $x_r$ on the side $\co u$. But $y$ crosses all $x_i$, and $K[x_2,\dots,x_r]$ is connected; so $y$ precedes $x_2$ on $u$ iff it precedes
$x_r$ on $u$ iff $x_r$ precedes $y$ on $\co u$. So $P\setminus\{a\}$ is not realizable, a contradiction.
\end{proof}

\begin{corollary}\label{cor:hub}
If an obstruction with $n\ge11$ elements has an anchor which cannot be aligned or is of type (ii), then it is one of the pocsets of Definition \ref{def:fam}.
\end{corollary}
%
\section{Anchors of type (iii), and the end of the proof of Theorem A}\label{sec:case3}
Let $P$ be an obstruction with $n\ge11$ elements which is not one of the pocsets $\FF_\II,\FF_\III,\mathrm P,\mathrm Q,\mathrm T,\mathrm R$. By Corollary \ref{cor:hub} every anchor of $P$ can be aligned and is of type (iii).

\begin{lemma}\label{lem:iii}
Let $a$ be an anchor of $P$, $N=N_H(a)$ aligned, $M=P\setminus(\{a\}\cup N)$.
\begin{itemize}
\item[(a)] $M$ lies on one side of $a$, $|M|\ge3$, and $N$ is a $K$-path $z_1,\dots,z_l$ with $l\le4$. The functions $X\mapsto\val_X(z_1)$ and $X\mapsto\val_X(z_l)$ are not constant on $M$.
\item[(b)] If $l=3$, then, up to reflection, $z_2\inside z_1,z_3$ and $z_2\disj X$ for all $X\in M$. So $N_H(z_2)=\{a\}$.
\item[(c)] If $l=4$, then, up to reflection, $z_2\inside z_1$, $z_2\inside z_3$, $z_4\inside z_3$, and $z_2\disj X$, $X\inside z_3$ for all $X\in M$. So $N_H(z_2)=\{a,z_4\}$ and $N_H(z_3)=\{a,z_1\}$.
\end{itemize}
\end{lemma}
\begin{proof}
We use the notation of Lemma \ref{lem:const}; by reflection let the $e_i$ be pairs of points of caps in $M_T$. Let $\xi,\xi'$ be incomparable points of $D$ belonging to $X,X'\in M_T$. Then $X\ne X'$, and neither of $X,X'$ is included in the other one. We say that $v\in N$ orders this pair if
$\val_X(v)\neq\val_{X'}(v)$. In this case the order of $\xi,\xi'$ is the same in all realizations in which $v$ contains $l$: for example, if $\val_X(v)=\mathsf L$ and $\val_{X'}(v)\in\{\mathsf C,\mathsf R\}$, then $q_X<t_v<q_{X'}$; if $X\cross X'$, then the incomparable pairs are $p_X,p_{X'}$ and $q_X,q_{X'}$, and both have the same order;
if $X\disj X'$, then all of $X$ precedes $X'$. The case of the values $\mathsf C,\mathsf R$ is similar.

(1) We have $\kappa=(\xi,y)$, $e_1=(\xi,\xi')$, where $y$ does not belong to a cap in $M_T$, $y$ is incomparable to $\xi$ and comparable to $\xi'$. All points of $M_T$ are incomparable to $p_a,q_a$ and to all points of $M_B$. So $y\in\{p_v,q_v\}$ for some $v\in N$. \emph{This $v$ orders $e_1$.} Suppose that $\xi,\xi'$ belong to $X,X'$ and $\val_X(v)=\val_{X'}(v)$. If
this value is $\mathsf R$, then all points of $X,X'$ are comparable to $p_v$ and $q_v$; if it is $\mathsf L$, they are all incomparable to $p_v$ and $q_v$. If it is $\mathsf C$, then $p_X,p_{X'}$ are incomparable to $p_v$ and comparable to $q_v$, and conversely for $q_X,q_{X'}$. So $\{\xi,\xi'\}=\{p_X,q_{X'}\}$ or $\{q_X,p_{X'}\}$, and
as these points are incomparable, $X\disj X'$. But then $v,X,X',B$ is a claw, a contradiction. In the same way, $\kappa'$ gives an element $v'\in N$ which orders $e_r$, and in the way opposite to the one forced by $e_1$.

(2) Let $N'\subseteq N$ be a $K$-path from $v$ to $v'$, and let $M'$ be the set of caps occurring in $e_1,\dots,e_r$. In a realization of $\{a\}\cup N'\cup M'$ all elements of $N'$ would contain the same end of $a$, and we would get a contradiction. So $P=\{a\}\cup N'\cup M'$, i.e.\ $N=N'=\{z_1,\dots,z_l\}$, $z_1=v$, $z_l=v'$, and $M=M'\subset T$. We have $|M|\ge2$. If $|M|=2$,
then $l=n-3\ge8$, so $N$ is prime, and $a$ is of type (ii) by Lemma \ref{lem:twocaps}, a contradiction. So $|M|\ge3$, and this holds for every anchor of $P$.

(3) Let $1<i<l$. If $z_i$ ordered some pair $e_j$, then one of the sets $\{a,z_1,\dots,z_i\}\cup M$, $\{a,z_i,\dots,z_l\}\cup M$ would not be realizable, a contradiction. So $z_i$ has the same value for the two caps of $e_j$. As consecutive pairs $e_j,e_{j+1}$ have a point in common, $\val_X(z_i)$ is equal to a constant $\gamma_i$ for all $X\in M$. On the other
hand, $\val_X(z_1)$ and $\val_X(z_l)$ are not constant. \emph{We have $\gamma_i\neq\mathsf C$.} Otherwise $z_i$ crosses all elements of $P$ except $z_{i-1},z_{i+1}$. $K$ is connected on $N_H(z_i)$: $a$ is nested with all $X\in M$, and $z_1$ (if $i\ge3$) and $z_l$ (if $i\leq l-2$) are nested with some $X\in M$, since their values are not constant. So $z_i$ is an anchor with
only two caps, contradicting (2).

(4) Let $l\ge4$. By Lemma \ref{lem:rigid} the pairs $(z_i,z_j)$ with $j\ge i+2$ belong to one implication class of $H[N]$. As $a$ is not of type (ii),
\begin{equation}\label{eq:sign}
\parbox{.86\textwidth}{there are no $X,X'\in M$ and pairs $j\ge i+2$, $j'\ge i'+2$ with $\val_X(z_i)>\val_X(z_j)$ and $\val_{X'}(z_{i'})<\val_{X'}(z_{j'})$.}
\end{equation}
By reflection let $z_2\inside z_1$ if $l\geq2$. For $l\ge3$ we have $\gamma_2\ge\val_X(z_1)$ for all $X$, and since the right side is not constant, $\gamma_2=\mathsf R$. In the same way $\gamma_{l-1}=\mathsf R$ if $z_{l-1}\inside z_l$, i.e.\ if $l$ is odd, and $\gamma_{l-1}=\mathsf L$ if $l$ is even. This proves (b) and (c). If $l\ge5$ is odd, then there are
$X,X'$ with $\val_X(z_1)<\mathsf R=\val_X(z_{l-1})$ and $\val_{X'}(z_2)=\mathsf R>\val_{X'}(z_l)$, contradicting \eqref{eq:sign}. If $l\ge6$ is even, then there is an $i$ with $2\le i\le l-2$, $\gamma_i=\mathsf R$, $\gamma_{i+1}=\mathsf L$. Let $z=z_1$ if $i\ge4$, and $z=z_l$ if $i\le3$. Then $z$ crosses $z_i$ and $z_{i+1}$, and
since its values are not constant, there are $X,X'$ with $\val_X(z)<\mathsf R=\val_X(z_i)$ and $\val_{X'}(z)>\mathsf L=\val_{X'}(z_{i+1})$, which contradicts \eqref{eq:sign} again.
\end{proof}

Now let $\mu$ be as in Lemma \ref{lem:M}, and let $a$ be an anchor with $|N_H(a)|=\mu$; so $\mu=l\le4$. For every $v\in P$ all components of $K[N_H(v)]$ have at most $\mu$ elements, and if one of them has $\mu$ elements, then $v$ is an anchor.

\begin{proposition}\label{prop:mu34}
$\mu\le2$.
\end{proposition}
\begin{proof}
Let $l=\mu\in\{3,4\}$, with the notation of Lemma \ref{lem:iii}(b),(c), and let $M_1,M_l$ be the sets of all $X\in M$ crossing $z_1$ and $z_l$, respectively. As $a$ is not of type (ii), we may assume that
\begin{equation}\label{eq:ge}
\val_X(z_1)\ge\val_X(z_l)\qquad\text{for all }X\in M .
\end{equation}
For $l=3$ this holds after reversing the path if necessary. For $l=4$ there is an $X$ with $\val_X(z_1)>\mathsf L=\val_X(z_3)$, and we use \eqref{eq:sign}.

\emph{The sets $M_1,M_l$.} Let $l=4$. Then $N_H(z_1)=\{a,z_3,z_4\}\cup M_1$. The elements of $M_1$ are nested with $a$ and with $z_3$. So if $M_1\neq\emptyset$, then $K[N_H(z_1)]$ is connected, $3+|M_1|\le\mu=4$, and $M_1=\{m\}$. By Lemma \ref{lem:iii} for the anchor $z_1$, $N_H(z_1)$ is the $K$-path $z_4,z_3,m,a$, and $N_H(m)=\{z_1,z_4\}$. By symmetry,
if $M_4\neq\emptyset$, then $M_4=\{m'\}$ and $m'\cross z_1$. So $M_1=M_4$, and this set has at most one element $m$, and $N_H(m)=\{z_1,z_4\}$.

Let $l=3$. Then $N_H(z_1)=\{a,z_3\}\cup M_1$, and $\{a\}\cup M_1$ is contained in a component of $K[N_H(z_1)]$. If $|M_1|\ge2$, this component has at least $\mu$ elements; so it has exactly $\mu=3$ elements and is equal to $N_H(z_1)$, but it does not contain $z_3$, a contradiction. So $|M_1|\le1$ and similarly $|M_3|\le1$. If $M_1=\{m\}$ and $m\notin M_3$, then
$a,m,z_3$ is a $K$-path, $z_1$ is an anchor, and $N_H(m)=\{z_1\}$ by Lemma \ref{lem:iii}(b). Similarly, if $M_3=\{m'\}$ and $m'\notin M_1$, then $N_H(m')=\{z_3\}$.

\emph{Case 1: $l=4$, or $l=3$ and $M_1\cap M_3=\emptyset$.} Then $C=\{a\}\cup N\cup M_1\cup M_l$ is a component of $H(P)$ with at most $6$ elements. By Lemma \ref{lem:glue}, $P=C\cup I$, the elements of $I$ are isolated in $H(P)$, and none of them separates two other elements. So the $X\in I$ are pairwise disjoint caps on the side $T$, and
$\val_X(z_1),\val_X(z_l)\in\{\mathsf L,\mathsf R\}$. We show that $P$ is realizable, a contradiction. We place the points $t_i$ on $T$ in the order $t_2,t_1,t_4,t_3$ ($l=4$) or $t_2,t_1,t_3$ ($l=3$) and the $b_i$ accordingly. If $l=4$ and $M_1=M_4=\{m\}$, let $m$ be an interval between $t_2$ and $t_3$ containing $t_1$ and $t_4$. If $l=3$, then by \eqref{eq:ge} the element $m$ of $M_1$ (if it exists) has
$\val_m(z_3)=\mathsf L$, and the element $m'$ of $M_3$ has $\val_{m'}(z_1)=\mathsf R$; they are disjoint, since $m\inside z_3$, $m'\not\subset z_3$, $m'\disj z_1$, $m\cross z_1$. So we can represent $m$ and $m'$ by disjoint intervals around $t_1$ and $t_3$. By \eqref{eq:ge} every $X\in I$ is to the left of $t_1$, or between $t_1$ and $t_l$, or to the
right of $t_l$. It is easy to check that small intervals $X$ can be added such that the inclusions in $m,m'$ are correct, too: if $l=4$ and $X$ is between $t_1$ and $t_4$, then $X\inside m$, because $\{a,z_1,z_2,z_3,z_4,m,X\}$ is realizable; if $l=3$ and $X\inside m$, then $X\inside z_3$, and if $X\inside m'$, then $X\disj z_1$.

\emph{Case 2: $l=3$, $M_1=M_3=\{m\}$.} All $X\in M'=M\setminus\{m\}$ are nested with $z_1$ and $z_3$. By \eqref{eq:ge}, $M'=\mathcal L\cup\mathcal M\cup\mathcal R$, where $\mathcal L,\mathcal M,\mathcal R$ are the sets of all $X$ to the left of $t_1$ and $t_3$, between $t_1$ and $t_3$, and to the right of both, respectively. Elements of different sets are disjoint, because
they are separated by $z_1$ or $z_3$. Let $X\in\mathcal M$. As $\{a,z_1,z_2,z_3,m,X\}$ is realizable, $X\inside m$. So the elements of $\mathcal M$ do not cross any element of $P\setminus\mathcal M$, and if $\mathcal M\ne\emptyset$, then by Lemma \ref{lem:glue} they are isolated in $H(P)$ and lie in different regions of the component of $a$. But no element outside of
$\mathcal M$ separates two elements of $\mathcal M$. So $|\mathcal M|\le1$. Take a realization of $P\setminus(\mathcal M\cup\{z_3\})$. Here $z_1,z_2$ contain the same end $l$ of $a$, $t_1\in m$, the $X\in\mathcal L$ are to the left and the $X\in\mathcal R$ to the right of $t_1$. Now we insert $t_3$ on $T$ immediately to the right of $t_1$ and $b_3$ on $B$ immediately
to the left of $b_1$; then $z_3$ has the correct relations to all elements. If $\mathcal M=\{X\}$, then we insert $X$ as a small interval between $t_1$ and $t_3$. So $P$ is realizable, a contradiction.
\end{proof}

\begin{proposition}\label{prop:FI}
$P=\FF_\I(n)$.
\end{proposition}
\begin{proof}
By Proposition \ref{prop:mu34}, $|N_H(v)|\le2$ for every anchor $v$, and the elements of $N_H(v)$ are nested. If $v$ is an anchor and $z\in N_H(v)$, then $z$ is not crossed by the other element of $N_H(v)$, so all elements of $N_H(z)\setminus\{v\}$ are nested with $v$; hence $K[N_H(z)]$ is connected, and $z$ is an anchor. So all
elements of the component $C$ of $a$ in $H(P)$ are anchors, and $C$ is an induced path with at least two vertices or an induced cycle with at least four vertices. By Lemma \ref{lem:glue} (if $H(P)$ is disconnected), $P=C\cup I$, where the elements of $I$ are isolated in $H(P)$, lie in different regions of $C$ and do not separate any other
elements. So in every realization of a subset of $P$ the elements of $I$ are small chords.

\emph{Let $C$ be a path $v_1,\dots,v_m$.} We show that $P$ is realizable, a contradiction. $P\setminus\{v_1\}$ is realizable. If $m\ge3$, let $\co{v_1}$ be the side of $v_1$ containing $v_3,\dots,v_m$ (Lemma \ref{lem:L1}); if $m=2$, choose the side arbitrarily. Let $I_1$ be the set of all $i\in I$ on the side $v_1$. For $i\in I_1$ and $j\ge3$ the element
$v_1$ separates $i$ from $v_j$, so $v_j[i]=v_j[v_1]$. Hence the region of $i$ depends only on the side of $v_2$ containing $i$, and $I_1$ contains at most one element on each side of $v_2$. If $m\ge3$, let $e$ be the end of $v_2$ on the side $v_3[v_1]$ of $v_3$; if $m=2$, let $e$ be any end of $v_2$. For $j\ge4$ we have
$v_j[v_1]=v_j[v_2]$, and both ends of $v_2$ are on this side of $v_j$. So in a realization of $P\setminus\{v_1\}$ we can move the elements of $I_1$ to the end $e$, immediately next to it on the correct sides of $v_2$, without changing any relation. Now let $v_1$ be a chord which cuts off exactly $e$ and the elements of $I_1$. This is a realization of $P$.

\emph{Let $C$ be a cycle $s_1,\dots,s_m$, $m\ge4$.} The elements $s_j$, $j\neq i,i\pm1$, lie on the same side of $s_i$, and we flip $s_i$ such that this is $\co{s_i}$. Then $s_i\disj s_j$ if $i,j$ are not consecutive. So $C$ is realized by arcs $s_1,\dots,s_m$ covering the circle such that only consecutive ones meet. For $i\in I$ let
$\Delta(i)$ be the set of all $j$ such that $i$ is on the side $s_j$. If $j,j'\in\Delta(i)$, then $s_j,s_{j'}$ are not disjoint; so $\Delta(i)$ is empty, or $\{j\}$, or $\{j,j+1\}$. If $\Delta(i)=\emptyset$ for some $i\in I$, then $C\cup\{i\}=\FF_\I(m+1)$, and $P=\FF_\I(n)$. Otherwise all elements of $I$ can be
represented by small chords in the regions $s_j\setminus(s_{j-1}\cup s_{j+1})$ and $s_j\cap s_{j+1}$, and $P$ is realizable, a contradiction.
\end{proof}

Together with the enumeration for $n\le10$ this completes the proof of Theorem \ref{thm:A}.\qed
%
\section{From pocsets to graphs: witnesses and the cycle type}\label{sec:cycle}
Let $G$ be a graph without twins and universal vertices, and let $u,v$ be adjacent vertices. By definition $u\cross v$ in $\PP(G)$ iff the following \emph{witnesses} exist:
\begin{itemize}[leftmargin=4.2em]
\item[$\mathrm A(u,v)$:] a vertex which is adjacent to $u$ (or equal to $u$) and not adjacent to $v$; similarly $\mathrm A(v,u)$;
\item[$\mathrm C(u,v)$:] a vertex adjacent neither to $u$ nor to $v$; or two adjacent vertices $x,y$ such that $x$ is not adjacent to $u$ and $y$ is not adjacent to $v$.
\end{itemize}

\begin{lemma}[witness principle]\label{lem:witness}
Let $G$ be a graph, $X\subseteq V(G)$, let $R$ be a pocset on $X$ and $\mathcal E$ a set of pairs of elements of $X$. Suppose that there is no family of chords with chosen sides, indexed by $X$, in which all pairs in $\mathcal E$ have the same relation as in $R$. Suppose further that no vertex of $X$ is universal in $G$ and that for all pairs
$\{u,v\}\in\mathcal E$:
if $u\disj v$ in $R$, then $uv\notin E$; if $u\inside v$ in $R$, then $N[u]\subseteq N[v]$; if $u\cup v=1$ in $R$, then $uv\in E$, $N[x]\subseteq N[v]$ for all $x\notin N[u]$ and $N[x]\subseteq N[u]$ for all $x\notin N[v]$;
if $u\cross v$ in $R$, then $uv\in E$ and there are witnesses $\mathrm A(u,v)$, $\mathrm A(v,u)$, $\mathrm C(u,v)$ in $G$. Then $G$ is not a CA graph.
\end{lemma}
\begin{proof}
Suppose that $G$ is a CA graph. Delete all universal vertices and all but one vertex of each class of twins. The resulting graph $G'$ is a CA graph without twins and universal vertices; so $\PP(G')$ is realizable. For $u\in X$ let $u'\in V(G')$ be the representative of its class. Let $\{u,v\}\in\mathcal E$. If $u'\ne v'$, then $u',v'$ have the same relation in $\PP(G')$ as
$u,v$ in $R$. This is clear for $u\disj v$ and $u\inside v$; witnesses for $u\cross v$ are not universal and can be replaced by their representatives; if $u\cup v=1$, then $N[u]\subseteq N[v]$ is impossible, since for $x\notin N[v]$ we would have $x\notin N[u]$ and $x\in N[x]\subseteq N[v]$. If $u,v$ are twins, then they are adjacent, there is no witness $\mathrm A(u,v)$, and for
$x\notin N[u]=N[v]$ we have $N[x]\not\subseteq N[v]$; so $u\inside v$ or $v\inside u$ in $R$. Hence we get a family of chords which is excluded by the hypothesis if we replace the chords $u'$ in a realization of $\PP(G')$ by bundles of parallel chords, a contradiction.
\end{proof}

We use this lemma in the following form.

\begin{corollary}\label{cor:witness}
Let $G$ be a minimal non-CA graph, $X\subseteq S\subseteq V(G)$, and let $\mathcal E$ be a set of pairs of elements of $X$ such that the relations of these pairs in $\PP(G)$ cannot be realized simultaneously (for example, all pairs of $X$, if $\PP(G)|_X$ is not realizable). Suppose that every crossing pair in $\mathcal E$ has its three witnesses in $S$, and that no vertex of
$X$ is universal in $G[S]$. Then $S=V(G)$.\qed
\end{corollary}

\subsection{Graphs of cycle type}
These graphs are defined in Definition \ref{def:cycle}.

\begin{theorem}\label{thm:cycle}
The graphs of cycle type are minimal non-CA graphs. If $G$ is a minimal non-CA graph and $\PP(G)$ contains an $\FF_\I(m+1)$ for some $m\ge4$, then $G$ is of cycle type.
\end{theorem}
\begin{proof}
\emph{The graphs are not CA.} Let $s_i=v_i$ for $i\notin F$ and $s_i=\co{v_i}$ for $i\in F$, and let $R$ be the pocset on $\{v_1,\dots,v_m,c\}$ in which $s_i\cross s_{i+1}$ and all other pairs of $s_1,\dots,s_m,c$ are disjoint. We check the hypotheses of Lemma \ref{lem:witness}. A flipped $v_i$ is not adjacent exactly to the witnesses which \emph{miss} it; these belong to the
pairs $(i-1,i)$, $(i,i+1)$. Let $i,j$ be not consecutive. If both are unflipped, they are not adjacent. If only $v_i$ is flipped, then no neighbour of $v_j$ misses $v_i$. If both are flipped, then a vertex $x$ missing $v_i$ and all its neighbours do not miss $v_j$. $c$ is not adjacent to an unflipped $v_i$, and its neighbours are flipped vertices, hence adjacent to every flipped $v_i$. Now let $j=i+1$.
If $v_i,v_{i+1}$ are both unflipped, then $c$ is a $\mathrm C(v_i,v_{i+1})$, and $\mathrm A(v_i,v_{i+1})$ is $v_{i-1}$ or, if this is flipped, $w_{i-1}$. If only $v_{i+1}$ is flipped, then $w_i$ is an $\mathrm A(v_i,v_{i+1})$, $c$ is an $\mathrm A(v_{i+1},v_i)$, and the witness $w_{i+1}$ or $w'_{i+1}$ missing $v_{i+1}$ is adjacent neither to
$v_{i+1}$ nor to $v_i$. If both are flipped, then the witness of the pair $(i+1,i+2)$ missing $v_{i+1}$ is an $\mathrm A(v_i,v_{i+1})$, similarly for $\mathrm A(v_{i+1},v_i)$, and $w_i$ resp.\ $w'_i,w''_i$ is a $\mathrm C(v_i,v_{i+1})$. No vertex of $X$ is universal.

\emph{Minimality.} Let $s_1,\dots,s_m$ be arcs covering the circle such that only consecutive arcs meet. Represent $v_i$ by $s_i$ or by its complement. Represent $w_i$ by a small arc in $s_i\cap s_{i+1}$, and for $i\in D$ represent $w'_i\subset s_i$, $w''_i\subset s_{i+1}$ by two overlapping arcs around the two ends of $s_i\cap s_{i+1}$. This is a model of $G-c$. If $v_i$ is deleted, then
the arcs $s_j$, $j\neq i$, do not cover the circle. We represent $c$ by a small arc in the gap, the witnesses of the pairs $(i-1,i)$ and $(i,i+1)$ by arcs in or near the ends of $s_{i-1}$ and $s_{i+1}$; clearly all adjacencies can be realized. If a witness of the pair $(i,i+1)$ is deleted, then we take arcs $s_1,\dots,s_m$ such that $s_i,s_{i+1}$ are
disjoint, and put $c$ into the gap between them. At least one of $v_i,v_{i+1}$ is flipped, so they are still adjacent. If $i\in D$, one of $w_i',w''_i$ remains, and it is represented by an arc in $s_i$ or $s_{i+1}$, respectively.

\emph{Completeness.} Let $\PP(G)$ contain an $\FF_\I(m+1)$ with elements $v_1,\dots,v_m,c$ and sides $s_i$ such that $s_i\cross s_{i+1}$ and all other pairs of $s_1,\dots,s_m,\hat c$ are disjoint, where $\hat c$ is a side of $c$. We may assume that $\hat c=c$: otherwise all $s_i$ are included in $c$; as $c$ is not universal, there is a vertex $z\disj c$, and $z$
is disjoint from all $s_i$, so we replace $c$ by $z$. We call $v_i$ flipped if $s_i=\co{v_i}$. Among all these configurations, for all $m\geq4$, we choose one with the smallest number of flipped vertices.

(1) Let $v_i$ be unflipped and $v_{i+1}$ flipped. There is an $\mathrm A(v_i,v_{i+1})$, i.e.\ a vertex $x\inside s_{i+1}$ which is not disjoint from $s_i$. Suppose that $x$ is not disjoint from $s_{i+2}$. Since $s_i\disj s_{i+2}$ and $s_i,s_{i+2}\cross s_{i+1}$, $x$ crosses $s_i$ and $s_{i+2}$. All other $s_j$ and $c$ are disjoint from $s_{i+1}$ and
hence from $x$. So we can replace $v_{i+1}$ by the unflipped vertex $x$, a contradiction. Hence $x$ is disjoint from all $s_j$, $j\neq i,i+1$, and from $c$. We put $w_i=x$. If $v_i$ is flipped and $v_{i+1}$ is not, we proceed symmetrically.

(2) Let $v_i,v_{i+1}$ be flipped. If there is a vertex $x$ which is adjacent to none of them, then $x\inside s_i,s_{i+1}$, so $x$ is disjoint from all other $s_j$ and from $c$, and we put $w_i=x$. Otherwise there are adjacent vertices $x,y$ with $x\inside s_i$, $y\inside s_{i+1}$, $x\not\subset s_{i+1}$, $y\not\subset s_i$. Then $x\cross s_{i+1}$, since $x$ is not
disjoint from $y$. If $x$ is not disjoint from $s_{i-1}$, then $x\cross s_{i-1}$, and we can replace $v_i$ by $x$, a contradiction. So $x$ is disjoint from all $s_j$, $j\ne i,i+1$, and from $c$. The same holds for $y$. We put $i\in D$, $w'_i=x$, $w''_i=y$.

(3) \emph{Witnesses $x,x'$ of different pairs $(i,i+1)$, $(j,j+1)$ are disjoint.} By (1) and (2) each of them is included in some $s_a$ with $v_a$ flipped, where $a$ is one of the two indices of the pair, and it is disjoint from all $s_b$ such that $b$ is not one of the two indices. Suppose that $x,x'$ are not disjoint, $x\inside s_a$, $x'\inside s_b$. Then $x$ is not disjoint from $s_b$ and
$x'$ is not disjoint from $s_a$. So $a,b$ belong to both pairs. As the pairs are different, $a=b$, and we may assume that $x$ belongs to $(a-1,a)$ and $x'$ to $(a,a+1)$. By (1) and (2) $x$ is not disjoint from $s_{a-1}$, and $x'$ is not disjoint from $s_{a+1}$, whereas $x\disj s_{a+1}$, $x'\disj s_{a-1}$. As $x$ is not disjoint from $x'$, we have
$x\not\subset s_{a-1}$, so $x\cross s_{a-1}$; similarly $x'\cross s_{a+1}$. Neither of $x,x'$ is included in the other one, so $x\cross x'$. Now we can replace the flipped vertex $v_a$ by the two unflipped vertices $x,x'$ and get a cycle of length $m+1$, a contradiction.

So the adjacencies between the $v_i$, $c$ and the witnesses are exactly those of the graph of cycle type with parameters $m,F,D$. As this graph is not a CA graph, it is equal to $G$.
\end{proof}

\subsection{The setting for the remaining cases}\label{sec:setting}
From now on let $G$ be a minimal non-CA graph which is not of cycle type. So $\PP(G)$ contains no $\FF_\I(m)$, $m\ge5$. Let $n$ be the smallest number of elements of a non-realizable subset of $\PP(G)$; so
\begin{equation}\label{eq:E}
\text{every subset of $\PP(G)$ with fewer than $n$ elements is realizable.}\tag{E}
\end{equation}
If $n\le9$, then $G$ was found by an exhaustive computation, which is described in Section \ref{sec:comp}. \emph{From now on let $n\ge10$.} By Theorem \ref{thm:A} every non-realizable subset with $n$ elements is one of the pocsets of Definition \ref{def:fam}, but not $\FF_\I(n)$. We choose the following ranks:
\[\FF_\III<\FF_\II<\mathrm Q_{00}<\mathrm Q_{01}<\mathrm Q_{11}<\mathrm T<\mathrm P_{00}<\mathrm P_{01}<\mathrm P_{11}<\mathrm R .\]
In Definition \ref{def:fam} every element of these pocsets has a \emph{standard side}, except for the hubs $a$, $h$ in $\FF_\II,\mathrm P,\mathrm Q,\mathrm T$. If $x$ is an element with a standard side, we denote this side by $x^\circ$. The side which is the vertex of $G$ is denoted by $x^G$ (for emphasis; usually we write $x$). We say
that $x$ is \emph{flipped} if $x^G=\co{x^\circ}$. Throughout, $X$ denotes a non-realizable subset of $\PP(G)$ with $n$ elements which has the lowest possible rank and, among all of these, the smallest number of flipped elements. We shall often use the following consequence of the witness conditions:
\begin{equation}\label{eq:star}
\parbox{.86\textwidth}{If $v$ is flipped and $u\cross v$, then for each side $u'$ of $u$ there is a vertex $p\inside v^\circ$ which is not disjoint from $u'$.}\tag{$*$}
\end{equation}
Indeed, if $u'=u^G$, let $p$ be an $\mathrm A(u,v)$. If $u'=\co{u^G}$, consider a $\mathrm C(u,v)$: either $p\disj u,v$, so $p\inside v^\circ\cap u'$, or there are adjacent $p,q$ with $p\disj v$, $q\disj u$, so $p\inside v^\circ$ is not disjoint from $q\inside u'$.

\subsection{$\FF_\III$}
\begin{proposition}\label{prop:F3}
If $X=\FF_\III(n)$, then $G$ is the complement of the cycle $C_n$, $n$ even.
\end{proposition}
\begin{proof}
Let $X=\{u_1,\dots,u_n\}$ with $u_i^\circ\disj u_{i+1}^\circ$ (indices modulo $n$) and all other pairs crossing.

Let $u_i$ be flipped, and let $y$ be a vertex with $y\inside u_i^\circ$. Then for every $j\ne i$ either $y\disj u_j^\circ$, or $y\inside u_j^\circ$, or $y\cross u_j$. We write this as a cyclic word $\omega$ in the letters $\mathsf D,\mathsf I,\mathsf X$, with $\omega_i=\mathsf I$. The neighbours of a letter $\mathsf I$ are $\mathsf D$; so the neighbours of
every maximal run of letters $\mathsf X$ are $\mathsf D$.

(1) \emph{If $\omega_j=\omega_{j+1}=\mathsf D$, then $\omega_k\neq\mathsf X$ for $k\notin\{j-1,\dots,j+2\}$}, because otherwise $u_k$ crosses the pairwise disjoint $y,u_j^\circ,u^\circ_{j+1}$. \emph{If moreover $\omega_k=\omega_{k+1}=\mathsf D$, then the cyclic distance of $j$ and $k$ is at most $2$}, because otherwise $u_j,u_k,u_{j+1},u_{k+1}$ is an $H$-cycle and $y$
is disjoint from its elements, an $\FF_\I(5)$.

(2) \emph{A run $\omega_{j+1}=\dots=\omega_{j+r}=\mathsf X$ has length $r=1$.} We have $\omega_j=\omega_{j+r+1}=\mathsf D$. As $\omega_i=\mathsf I$, $\omega_{i\pm1}=\mathsf D$, we have $r\le n-3$. If $r=n-3$, then $X\setminus\{u_i\}\cup\{y\}$ is an $\FF_\III(n)$ with fewer flipped elements, a contradiction. If $r\ge3$ is odd and $r<n-3$, then $y,u_j,\dots,u_{j+r+1}$ is an
$\FF_\III(r+3)$ with fewer than $n$ elements, a contradiction. Let $r\ge2$ be even. Suppose that there is a second run of length at least $2$. The three letters $\mathsf D,\mathsf I,\mathsf D$ at $i-1,i,i+1$ lie on one side between the two runs, and at least one letter $\mathsf D$ lies between them on the other side. So the second run contains a position $k$
which is different from $j-1,\dots,j+r+2$. Then $u_k$ crosses all elements of the $K$-cycle $y,u_j,\dots,u_{j+r+1}$ of odd length $r+3$, and we get an $\FF_\II(r+4)$ with fewer than $n$ elements, a contradiction. So all letters outside of the first run which are different from $\mathsf D$ are isolated. The word $\omega_{j+r+1},\omega_{j+r+2},\dots,\omega_j$ (cyclically)
has the even length $n-r$, and it begins and ends with $\mathsf D$. By parity it contains two consecutive letters $\mathsf D$, say at $p,p+1$. As the word contains $i$, at most one of $p-1,p+2$ belongs to the run, and as $r\ge2$, this contradicts (1).

(3) So the letters different from $\mathsf D$ are isolated in $\omega$. As $n$ is even, the number of pairs $\omega_j=\omega_{j+1}=\mathsf D$ is even. If it is not $0$, then by (1) there are exactly two such pairs, and they are $(j,j+1),(j+1,j+2)$. In all cases the positions of the letters different from $\mathsf D$ have the same parity. Hence
\begin{equation}\label{eq:parity}
y\disj u_j^\circ\quad\text{for all $j\not\equiv i$ modulo $2$.}
\end{equation}

Now let $j=i+3$. By \eqref{eq:star} there is a $y\inside u_i^\circ$ which is not disjoint from $u_j^\circ$, contrary to \eqref{eq:parity}. So no element of $X$ is flipped, and $G[X]$ is the complement of $C_n$. All witnesses are in $X$: if $u_i\cross u_j$, then $u_{j+1}$ or $u_{j-1}$ is an $\mathrm A(u_i,u_j)$; $\mathrm C(u_i,u_{i+2})$ is $u_{i+1}$, and
otherwise $u_{i+1},u_{j+1}$ is a $\mathrm C(u_i,u_j)$. By Corollary \ref{cor:witness}, $V(G)=X$.
\end{proof}
%
\section{The dense families}\label{sec:dense}
We continue in the setting of Section \ref{sec:setting}. In this section we treat the cases that $X$ is of type $\FF_\II$, $\mathrm Q$ or $\mathrm T$. The graphs $\mathrm D_1,\dots,\mathrm D_{11}$ are defined in Section \ref{sec:intro}.

A function $f:\{1,\dots,k\}\to\{\mathsf R,\mathsf C,\mathsf L\}$ is called \emph{compatible} with a linear order of $\{1,\dots,k\}$ (or of a subset) if it is weakly decreasing along this order ($\mathsf R>\mathsf C>\mathsf L$). The values of a cap on the side $T$ of $a$ are compatible with the order of the points $t_i$ in every realization. We shall use:
\begin{equation}\label{eq:CI}
\parbox{.86\textwidth}{If $f$ is compatible with $\lambda$ and with $\lambda'$ on an interval of at least $4$ indices, then $f$ is constant on it.}
\end{equation}
Indeed, if $j\ge i+2$, then $i$ precedes $j$ in $\lambda$ and $j$ precedes $i$ in $\lambda'$, so $f(i)=f(j)$; and the graph of these pairs is connected.

The following lemma is used to recognize obstructions. The \emph{nested degree} of an element is the number of elements which are nested with it.

\begin{lemma}\label{lem:hubrec}
Let $Y$ be an obstruction with $n\ge10$ elements, $a\in Y$, $N=N_H(a)$. Suppose that $K[N]$ is connected and that there is a set $N_0\subseteq N$ with $|N\setminus N_0|\le1$ such that $K[N_0]$ is a disjoint union of paths, each with at least two vertices.
\begin{enumerate}[label=(\alph*)]
\item If $a$ is nested with exactly one element $c$, then $n$ is odd, $Y=\mathrm T(n)$, $N$ is a $K$-path, and $c$ crosses exactly the two ends of this path.
\item If $a$ is nested with exactly two elements $x,y$, then $N$ is a $K$-path and $Y$ is $\FF_\III(n)$, $\mathrm Q_{\sigma\tau}(n)$ or $\mathrm T(n)$, $n$ even, with hub $a$. The values of $x$ and $y$ are constant except at one end of the path, respectively, these ends being different.
\end{enumerate}
\end{lemma}
\begin{proof}
By Theorem \ref{thm:A}, $Y$ is one of the pocsets of Definition \ref{def:fam}. From the definition one reads off the elements of nested degree at most $2$: in $\FF_\II(n)$, $h$ has nested degree $0$ and the $u_i$ have nested degree $2$; in $\FF_\III(n)$ all elements have nested degree $2$; in $\mathrm P$ only the hub, in $\mathrm Q$ and in $\mathrm T(n)$, $n$ even, the hub and possibly
$w_1$, $w_k$ have nested degree $2$; in $\mathrm T(n)$, $n$ odd, the hub, $w_1$ and $w_k$ have nested degree $1$; in $\mathrm R(n)$ the elements $h_1,h_2$ have nested degree $1$ for $n$ odd and $2$ for $n$ even. All other nested degrees are at least $3$.

Let $a$ have nested degree $1$ or $2$. If $Y=\FF_\II(n)$, then $a=u_i$, and $h$ is isolated in $K[N]$, a contradiction. If $a$ is the hub of $\mathrm P$ or one of the elements $h_1,h_2$ of $\mathrm R$, then $N$ is an $H$-path or becomes an $H$-path if one element is deleted. Hence there are at least $5$ elements
$U\subseteq N_0$ such that both $H[U]$ and $K[U]$ are disjoint unions of paths; but they have at most $4+4<\binom52$ edges.

Let $Y$ be $\mathrm Q$ or $\mathrm T$ and suppose that $a$ is not its hub $a'$, but $w_1$ (the case $w_k$ is symmetric). Then the cap $c'$ of $Y$ which crosses $w_1$ and $a'$ belong to $N$; $c'$ is nested with all other elements of $N$, except possibly one, and $a'$ crosses all elements of $N\setminus\{c'\}$. As $|N|\ge7$, and all elements of $N_0$ have degree at most $3$ in $K[N]$, we have $c'\notin N_0$, so
$N_0=N\setminus\{c'\}$. But then $a'$ is an isolated vertex of $K[N_0]$, a contradiction. In the remaining cases the statements can be read off from the definitions.
\end{proof}

\subsection{$\FF_\II$}
\begin{proposition}\label{prop:F2}
If $X=\FF_\II(n)$, then $G=\mathrm D_2(n-1)$ is the complement of the disjoint union of the cycle $C_{n-1}$ and an edge.
\end{proposition}
\begin{proof}
Let $X=\{h,u_1,\dots,u_m\}$, $m=n-1\ge9$ odd, $u_i^\circ\disj u_{i+1}^\circ$. For fixed $i$ we denote the $K$-path $u_{i+1},\dots,u_{i+m-1}$ by $w_1,\dots,w_q$, $q=m-1\ge8$ even.

(a) \emph{No $u_i$ is flipped.} Suppose that $u_i$ is flipped. Assume first that a vertex $x\inside u_i^\circ$ crosses $h$. Then $x\disj u_{i\pm1}^\circ$. If $x$ is nested with another $u_j$, then the $K$-cycle $x,w_1,\dots,w_q$ with $m$ odd pairs (in the sense of the proof of Lemma \ref{lem:align}) is divided by the chord $xu_j$ into two shorter
cycles, one of which has an odd number of odd pairs. Together with $h$ it is a non-realizable set with fewer than $n$ elements, contradicting \eqref{eq:E}. So $x$ crosses all $u_j$, $j\ne i,i\pm1$, and $X\setminus\{u_i\}\cup\{x\}$ is an $\FF_\II(n)$ with fewer flipped elements, a contradiction. Hence, by \eqref{eq:star} for $u=h$, there are vertices
$x_T,x_B\inside u_i^\circ$ on the two sides $T,B$ of $h$. Let $l,r$ be the ends of $h$, $l\in w_1^\circ$; then $r\in w_q^\circ$. Since $x_T,x_B$ are disjoint from $w_1^\circ,w_q^\circ$, we would have $t_1<t_q$ and $b_1<b_q$ in a realization of $\{h,x_T,x_B,w_1,\dots,w_q\}$; but by Lemma \ref{lem:rigid} the index $q$ precedes $1$ on one side. So the relations of the pairs in this set
cannot be realized simultaneously, where we do not need the pairs $x_T,w_j$ and $x_B,w_j$ with $1<j<q$. The vertex $u_i$ is adjacent to $h$ and all $w_j$. So it does not occur as a witness for one of the pairs $h\cross w_j$, $w_j\cross w_{j'}$. No element of the set is universal in $G-u_i$: $x_T$ and $x_B$ are not adjacent, and the other elements are adjacent to $u_i$. By Corollary
\ref{cor:witness} with $S=V(G)\setminus\{u_i\}$ we get a contradiction.

(b) \emph{There is a vertex $h'$ which is disjoint from $h$ and crosses all $u_i$.} Let $Y$ be the set of all vertices not adjacent to $h$. Every $u_i$ is adjacent to some $y\in Y$, an $\mathrm A(u_i,h)$. Fix $i$ and take a model of the CA graph $G-u_i$; we may assume that it is normalized, i.e.\ that it is obtained from a realization of a pocset as in the proof of Lemma \ref{lem:witness}. We determine the relations between
$h,w_1,\dots,w_q$ in this model. Nested pairs of $\PP(G)$ keep their relation. The crossing pairs keep their relation, too, unless $u_i$ is the only possible witness. For the pairs $h,w_j$ we have the witnesses $w_{j\pm1}$, $y$ and $y,w_{j\pm1}$ with suitable $y\in Y$. $u_i$ is adjacent to all $w_j$ except $w_1,w_q$; as $w_2$ and $w_{q-1}$ are still present, one sees that the only
exceptions are $\mathrm A(w_3,w_1)$ and $\mathrm A(w_{q-2},w_q)$. So the only possible change is that $w_3\inside w_1$ or $w_{q-2}\inside w_q$. Let $T$ be the side of $h$ not contained in the arc $h$. By Lemma \ref{lem:rigid} for $w_2,\dots,w_{q-1}$, the order of the end points $t_j$ on $T$ is $\lambda$ or $\lambda'$, restricted to $2,\dots,q-1$, up to exchanging $l$ and $r$; we choose $l$ such that it is contained in the $w_j$ with $j$
odd. As $w_1\cross w_j$ for $j\ge4$ and $w_q\cross w_j$ for $j\le q-3$, the indices $1,q$ have the same position with respect to these $j$ as in $\lambda$ or $\lambda'$. All $y\in Y$ are intervals on $T$, and
\begin{equation}\label{eq:meets}
\text{$y$ meets $w_j$ iff the left end of $y$ is $<t_j$ ($j$ odd), resp.\ the right end of $y$ is $>t_j$ ($j$ even).}
\end{equation}
In particular the $y\in Y$ with the leftmost left end meets all $w_j$ with $j$ odd. We apply the last statement to all graphs $G-u_{i+p+1}$, $0\le p\le q-1$. It gives elements $A_p\in Y$ which are adjacent to $u_{i+p+2},u_{i+p+4},\dots,u_{i+p-1}$. As $m$ is odd, this means:
\[A_p\text{ is adjacent to all $w_j$ with $j>p$, $j\equiv p$ and to all $w_j$ with $j<p$, $j\not\equiv p$ modulo $2$.}\]
Now consider the model of $G-u_i$ again. If the order on $T$ is $\lambda$, let $p=4$. $A_p$ meets $w_{q-2}$, so by \eqref{eq:meets} it meets all $w_j$ with $j\le q-2$ even, because $t_2<t_4<\dots<t_{q-2}$; it also meets $w_q$. It meets $w_3$, hence all $w_j$ with $j\ge3$ odd, and it meets $w_1$. If the order is $\lambda'$, let $p=3$. $A_p$ meets $w_{q-1}$, and as $t_{q-1}<t_j$ for all other odd
$j$, it meets all $w_j$ with $j$ odd. It meets $w_2$, and as $t_2>t_j$ for all other even $j$, it meets all $w_j$ with $j$ even. So for every $i$ there is a $y\in Y$ which is adjacent to all $u_j$ with $j\ne i$.

We return to $\PP(G)$. Let $y$ be such an element. As $y\disj h$ and $u_j\cross h$, for each $j\neq i$ either $y\cross u_j$ or $y\inside u_j$; in the latter case $y$ would be disjoint from $u_{j-1}$ and $u_{j+1}$, a contradiction. So $y$ crosses all $u_j$ with $j\ne i$. If $y$ is not disjoint from $u_i$, then by the same argument $y\cross u_i$, and we put $h'=y$. Suppose that $y\disj u_i$. We show that
$\{y,h,u_i,w_1,w_2,w_{q-1},w_q\}$ is not realizable, contradicting \eqref{eq:E}. Let $T'$ be the side of $y$ containing $h$ and $u_i$, $B'=y$ the other one, and let $t'_j,b'_j$ be the ends of $w_j$ on $T'$ and $B'$. As $w_j\cross h$, we have $t'_j\in h$. Let $w_1$ contain the left end of $y$. If $w_q$ contains the right end, then $u_i$ is between $t'_1$ and $t'_q$, since
$u_i\disj w_1,w_q$; so $u_i\inside h$, a contradiction. So let $w_1,w_q$ contain the left end; then $w_2,w_{q-1}$ contain the right end. $u_i$ is to the right of $t'_1,t'_q$, and $t'_2,t'_{q-1}\in u_i$ since $u_i\cross w_2,w_{q-1}$. From $w_1\disj w_2$, $w_2\cross w_q$, $w_q\disj w_{q-1}$, $w_{q-1}\cross w_1$ we get
$b'_1<b'_2<b'_q<b'_{q-1}<b'_1$, a contradiction.

(c) Let $S=X\cup\{h'\}$. All witnesses for $X$ are in $S$: for $u_i\cross u_j$ see the proof of Proposition \ref{prop:F3}; $\mathrm A(h,u_i)$ is $u_{i+1}$, $\mathrm A(u_i,h)$ is $h'$, and $h',u_{i+1}$ is a $\mathrm C(h,u_i)$. So $V(G)=S$ by Corollary \ref{cor:witness}, and $G=\mathrm D_2(m)$.
\end{proof}

\subsection{$\mathrm Q$, and $\mathrm T$ for $n$ even}
In this subsection let $X=\{a\}\cup W\cup\{x,y\}$ be of type $\mathrm Q_{00}$, $\mathrm Q_{01}$, $\mathrm Q_{11}$ or $\mathrm T$, $n$ even, where $W=\{w_1,\dots,w_k\}$ is a $K$-path in standard form, $k=n-3\ge7$, $l\in w_1^\circ$ and $x\subset T$. The values are $(\mathsf R;\mathsf L\cdots\mathsf L)$ or $(\mathsf C;\mathsf L\cdots\mathsf L)$ for $x$
(\emph{type} $0$ or $1$). For $k$ odd, $y\subset T$ has values $(\mathsf L\cdots\mathsf L;\mathsf R)$ or $(\mathsf L\cdots\mathsf L;\mathsf C)$, for $k$ even $y\subset B$ has values $(\mathsf R\cdots\mathsf R;\mathsf L)$ or $(\mathsf R\cdots\mathsf R;\mathsf C)$ (type $0$ or $1$). For $\mathrm T$, $k$ is odd, $x,y$ have type $1$, and $x\cross y$; otherwise $x\disj y$. (We
allow both types $01$ and $10$.) Let $\rho$ be the symmetry which reverses the path and exchanges $x$ and $y$; for $k$ odd it fixes $l,r,T,B$, for $k$ even it exchanges $l$ and $r$, and $T$ and $B$.

\begin{equation}\label{eq:core}
\parbox{.86\textwidth}{Let $N\ni w_1,w_k$ be a set of elements crossing $a$ such that $K[N]$ is connected and such that in the realizations of $\{a\}\cup N$ the elements $w_1,w_k$ contain the same end of $a$ for $k$ odd and different ends for $k$ even. Let $x'\subset T$ be a cap with a value $\mathsf R$ or $\mathsf C$ at $w_1$ and $\mathsf L$ at $w_k$, and let $y'$ be a cap which has the value
$\mathsf L$ at $w_1$ and $\mathsf R$ or $\mathsf C$ at $w_k$, $y'\subset T$, for $k$ odd, and the value $\mathsf R$ at $w_1$ and $\mathsf L$ or $\mathsf C$ at $w_k$, $y'\subset B$, for $k$ even. Then $\{a,x',y'\}\cup N$ is not realizable.}
\end{equation}
For $x'$ gives $t_1<t_k$. If $k$ is odd, $y'$ gives $t_k<t_1$. If $k$ is even, $y'$ gives $b_1<b_k$, but $w_1\cross w_k$.

\begin{lemma}[patterns]\label{lem:PQ}
Let $z$ be a cap (i.e.\ a side of a vertex which is nested with $a$, disjoint from or included in $a$). Then $z$ is constant $\mathsf L$ or constant $\mathsf C$ or $(\mathsf R;\mathsf L\cdots\mathsf L)$ or $(\mathsf C;\mathsf L\cdots\mathsf L)$, or, for $k$ odd, $(\mathsf L\cdots\mathsf L;\mathsf R)$ or $(\mathsf L\cdots\mathsf L;\mathsf C)$, if $z\subset T$; and $z$ is constant $\mathsf R$ or constant
$\mathsf C$ or, for $k$ even, $(\mathsf R\cdots\mathsf R;\mathsf L)$ or $(\mathsf R\cdots\mathsf R;\mathsf C)$, if $z\subset B$.
\end{lemma}
\begin{proof}
We may assume $z\ne x,y$. The set $\{a,x,z\}\cup W$ has $n$ elements. If it is realizable, then the order on $T$ is $\lambda$ and the order on $B$ is $\lambda'$, because $x$ forces $t_1$ to be the first point on $T$; so $z$ is compatible with $\lambda$ if $z\subset T$ and with $\lambda'$ if $z\subset B$. If it is not realizable, then it is an obstruction by \eqref{eq:E}. By Lemma
\ref{lem:hubrec}(b) it is of type $\mathrm Q$ or $\mathrm T$ (not $\FF_\III$, since $x$ is nested with many elements of $W$), and by Definition \ref{def:fam} the values of $z$ are $(\mathsf L\cdots\mathsf L;\mathsf R)$ or $(\mathsf L\cdots\mathsf L;\mathsf C)$ with $z\subset T$ for $k$ odd, and $(\mathsf R\cdots\mathsf R;\mathsf L)$ or $(\mathsf R\cdots\mathsf R;\mathsf C)$ with $z\subset B$ for
$k$ even. We apply this also to $y$ instead of $x$, using $\rho$. Together we get: if $z$ is not one of the non-constant functions in the statement of the lemma, then it is compatible with both $\lambda$ and $\lambda'$, so it is constant by \eqref{eq:CI}.

It remains to exclude constant $\mathsf R$ for $z\subset T$ and constant $\mathsf L$ for $z\subset B$. We show that $\{a,x,y,z,w_1,w_2,w_k\}$ is not realizable; as it has fewer than $n$ elements, this is a contradiction. In a realization let $l\in w_1$, $r\in w_2$. If $w_k$ contains the end given by the standard form, we get a contradiction as in \eqref{eq:core}. So $w_k$ contains the other end. Then the value
$\mathsf L$ of $x$ at $w_k$ means that $x$ is to the right of $t_k$, and $x$ is to the left of $t_2$; so $t_k<t_2$. If $z\subset T$ has the constant value $\mathsf R$, then $z$ is to the right of $t_2$ and to the left of $t_k$, a contradiction. If $z\subset B$ has the constant value $\mathsf L$, then $z$ is to the left of $b_2$ and to the right of $b_k$, so $b_k<b_2$, which contradicts
$w_2\cross w_k$ and $t_k<t_2$.
\end{proof}

\begin{proposition}\label{prop:Q}
If $X$ is of type $\mathrm Q_{00}$, $\mathrm Q_{01}$, $\mathrm Q_{11}$ or $\mathrm T$ ($n$ even), then $G$ is $\mathrm D_3(k)$, $\mathrm D_4(k)$, $\mathrm D_5(k)$, $\mathrm D_6(k)$, respectively, for $k$ odd, and $\mathrm D_9(k)$, $\mathrm D_{10}(k)$, $\mathrm D_{11}(k)$ for $k$ even.
\end{proposition}
\begin{proof}
(1) \emph{The $w_i$ with $2\le i\le k-1$ are not flipped.} Suppose that $w_i$ is flipped and that a vertex $p\inside w_i^\circ$ crosses $a$. Then $p\disj w_{i\pm1}^\circ$, so $N=W\setminus\{w_i\}\cup\{p\}$ is connected in $K$. By \eqref{eq:E} $\{a\}\cup N$ is realizable, and $w_1,w_k$ contain the same ends of $a$ as before. Let $N'\subseteq N$ contain $w_1,w_k$ and be connected in $K$. Then the relations in $\{a\}\cup N'$ determine whether $w_1,w_k$ contain the same end of $a$; so this is as before, too, and by \eqref{eq:core} $\{a,x,y\}\cup N'$ is not
realizable. By \eqref{eq:E} $K[N]$ is minimal with these properties, so it is an induced path with the ends $w_1,w_k$. Now $\{a,x,y\}\cup N$ is an obstruction, and by Lemma \ref{lem:hubrec}(b) it is of the same type as $X$, but it has fewer flipped elements than $X$, a contradiction. So by \eqref{eq:star} with $u=a$ there are vertices $p\inside w_i^\circ\cap T$ and
$p'\inside w_i^\circ\cap B$. If $i$ is even, $p$ has the value $\mathsf R$ at $i$; if $i$ is odd, $p'$ has the value $\mathsf L$ at $i$. Both contradict Lemma \ref{lem:PQ}.

(2) \emph{We may assume that $a^G=B$, i.e.\ that $a^G$ is the side which does not contain $x$.} For $k$ even this holds by the symmetry $\rho$. Let $k$ be odd and $a^G=T$. By $\mathrm A(w_3,a)$ there is a vertex $z\disj a^G$, i.e.\ $z\subset B$, which is not disjoint from $w_3$; its value at $w_3$ is not $\mathsf R$, so it is constant $\mathsf C$ by Lemma \ref{lem:PQ}. So $z$ crosses all $w_i$, and $x,y$ are
disjoint from it. We replace $a$ by $z$ and get an obstruction of the same type with the same number of flipped elements, in which the hub is a vertex which contains neither $x$ nor $y$.

(3) \emph{There is a vertex $h'\disj a$ which crosses all $w_i$ and is not disjoint from $x^\circ$, and for $k$ odd not disjoint from $y^\circ$.} By $\mathrm A(w_2,a)$ there is a vertex $h'\subset T$ which is not disjoint from $w_2$. Its value at $w_2$ is not $\mathsf L$, so it is constant $\mathsf C$. In a realization of $\{a,x,h',w_1,w_2\}$ $h'$ contains $t_1$ and $t_2$, and $x$ contains $t_1$ or lies between
$t_1$ and $t_2$. So $x,h'$ are not disjoint. For $k$ odd the same holds for $y$ by $\rho$. (For $k$ even $y\disj h'$.)

(4) \emph{$w_1$ and $w_k$ are not flipped.} By $\rho$ it suffices to consider $w_1$. We show that every vertex $p\inside w_1^\circ$ is disjoint from $w_4^\circ$, which contradicts \eqref{eq:star} with $u=w_4$. If $p$ is nested with $a$, then it has the value $\mathsf L$ at $w_1$, and by Lemma \ref{lem:PQ} it is contained in $T$ and has the value $\mathsf L$ at $w_4$, i.e.\ $p\disj w_4^\circ$. So let $p\cross a$. We consider
the set $\{a,x,y\}\cup N$, $N=\{p,w_2,\dots,w_k\}$, with $n$ elements; $p\disj w_2^\circ$. If it is not realizable, then it is an obstruction, and by Lemma \ref{lem:hubrec}(b) with $N_0=\{w_2,\dots,w_k\}$ it is of type $\mathrm Q$ or $\mathrm T$ over the $K$-path $p,w_2,\dots,w_k$. If $x$ is of type $0$, then $x\disj w_1^\circ$ and $x\disj p$, so $x$ is of type $0$ in the new set, too. So the new set is of the same type as $X$
and has fewer flipped elements, or it has a lower rank, a contradiction. So $\{a,x,y\}\cup N$ is realizable. The cap $y$ forces the order of the points $t_i$, $2\le i\le k$, on $T$ to be the restriction of $\lambda'$ and that of the points $b_i$ to be the restriction of $\lambda$; so $b_2<b_4$. As $p\disj w_2$, we have $b_p<b_2<b_4$. As $x\not\subset p$, the value of $x$ at $p$ is $\mathsf R$ or $\mathsf C$, and it is $\mathsf L$ at
$w_4$; so $t_p<t_4$. Hence $p\disj w_4^\circ$.

(5) \emph{$x$ and $y$ are not flipped.} By $\rho$ it suffices to consider $x$. Let $x$ be flipped. If $p\inside x^\circ$ is a vertex, then it is a cap contained in $T$ with the value $\mathsf L$ at all $w_i$, $i\ge2$. If $p$ does not have the value $\mathsf L$ at $w_1$, then by \eqref{eq:core} $\{a,p,y\}\cup W$ is an obstruction, and by Lemma \ref{lem:hubrec} it is of type $\mathrm Q$ or $\mathrm T$. If $x$ is of type $0$, so is $p$, and
$p\disj y$ if $x\disj y$. Hence this obstruction has a lower rank than $X$ or the same type and fewer flipped elements, a contradiction. So it suffices to find a vertex $p\inside x^\circ$ with $p\not\subset w_1$. If $x$ is of type $0$, every vertex $p\inside x^\circ$ will do. If $x$ is of type $1$, we use a $\mathrm C(x,w_1)$: either $p\inside x^\circ$ with $p\disj w_1$, or $p\inside x^\circ$ which is adjacent to a vertex
$q\disj w_1$.

(6) \emph{Let $x$ be of type $1$. Then there is a vertex $z_x$ which is adjacent to all vertices in $X\cup\{h'\}$ except $w_1$ and, for $k$ odd, $y$.} By $\mathrm A(x,w_1)$ there is a vertex $z\disj w_1$ which is adjacent to $x$. If $z$ is nested with $a$, then $z$ is a cap, because $w_1\cross a$; as it is not disjoint from $x$, $z\subset T$, and its value at $w_1$ is $\mathsf R$. By Lemma \ref{lem:PQ} $z$ has the values
$(\mathsf R;\mathsf L\cdots\mathsf L)$, and by \eqref{eq:core} $\{a,z,y\}\cup W$ is an obstruction. By Lemma \ref{lem:hubrec} it is of type $\mathrm Q_{01}$ or $\mathrm Q_{00}$ and has a lower rank than $X$, a contradiction. So $z\cross a$, and $r\in z$. The set $\{a,x,z\}\cup W$ has $n$ elements. If it were an obstruction, then by Lemma \ref{lem:hubrec}(a) with $N_0=W$, $x$ would cross both ends of the $K$-path $W\cup\{z\}$; but $x$
crosses $w_1$, and $w_1$ is not an end, since it is nested with $z$ and $w_2$. So the set is realizable. The cap $x$ forces the orders $\lambda$ on $T$ and $\lambda'$ on $B$. As $z\disj w_1$ and $z$ is not disjoint from $x$,
\begin{equation}\label{eq:zx}
t_1<t_z<r(x)<t_i\ (i\ge2),\qquad b_i<b_1<b_z\ (i\ge3),
\end{equation}
where $r(x)$ is the right end of $x$. So $z\cross w_i$ for $i\ge3$, and $z$ is not disjoint from $w_2$. In a realization of $\{a,x,z,h',w_1,w_2\}$ we have $t_1<t_z<t_2$ by the same argument, and $t_1,t_2\in h'$; so $z$ is not disjoint from $h'$. For $k$ odd $y\inside w_1$, so $z\disj y$. Let $k$ be even, and suppose that $z\disj y$. By Lemma \ref{lem:hubrec}(a), $\{a,y,z\}\cup W$ is realizable. $y$ forces the order $\lambda'$ on
$T$ and $\lambda$ on $B$. So $t_3<t_1<t_z$, and as $z\cross w_3$, $b_z<b_3$. Since $y$ is to the right of $b_3$, it follows that $y\inside z$, a contradiction.

(7) \emph{Let $y$ be of type $1$. Then there is a vertex $z_y$ which is adjacent to all vertices in $X\cup\{h'\}$ except $w_k$ and, for $k$ odd, $x$.} This follows from (6) by $\rho$, except for the statement on $h'$ for $k$ even. So let $k$ be even and suppose that $h'\disj z_y$. By (6) $z_y\disj w_k$ and $z_y\cross w_1,w_2$. We show that $\{a,x,h',z_y,w_1,w_2,w_k\}$ is not realizable, a contradiction. In a realization let $l\in z_y$,
$r\in w_k$, and let $j\in\{1,2\}$ such that $l\in w_j$. If $j=1$, then the values of $x$ at $w_1$ and $w_k$ give $t_1<t_k$. If $j=2$, then $x\disj w_2$, $x\disj w_k$ give $t_2<t_k$. So $t_j<t_k$. As $h'$ is to the right of $t_{z_y}$ and contains $t_j$, we have $t_{z_y}<t_j$, and $z_y\cross w_j$ implies $b_j<b_{z_y}$. Finally $z_y\disj w_k$ gives $b_{z_y}<b_k$. So $t_j<t_k$, $b_j<b_k$, and $w_j\disj w_k$, a contradiction.

(8) \emph{If both $x,y$ are of type $1$, then $z_x,z_y$ are adjacent.} Suppose that $z_x\disj z_y$. Let $k$ be odd. All elements of $\{z_x,z_y\}\cup W$ cross $a$, and $z_x,w_1,\dots,w_k,z_y$ is a cyclic sequence of odd length in which consecutive elements are disjoint. So $\{a,z_x,z_y\}\cup W$ is not realizable, since disjoint elements crossing $a$ contain different ends of $a$. It has $n$ elements, so it is an obstruction,
and an element which crosses all the others occurs only in $\FF_\II(n)$, which has a lower rank than $X$, a contradiction. Let $k$ be even, and consider a realization of $\{a,x,z_x,z_y,w_1,w_2,w_k\}$. As $w_2,w_1,z_x,z_y,w_k$ is a sequence with disjoint neighbours, we have $l\in w_1,z_y$ and $r\in w_2,z_x,w_k$ (up to symmetry). As in \eqref{eq:zx}, $t_1<t_{z_x}<r(x)<t_2,t_k$. From $z_x\disj z_y$ we get $t_{z_y}<t_{z_x}<t_2$.
From $w_1\cross w_k$ and $t_1<t_k$ we get $b_k<b_1$; so $b_{z_y}<b_k<b_1<b_2$. Hence $z_y\disj w_2$, but $z_y\cross w_2$ by (7).

(9) Let $S$ consist of $X$, $h'$, and of $z_x$ and $z_y$ if $x$ and $y$ are of type $1$, respectively. We claim that all crossing pairs of $X$ have their witnesses in $S$. For $w_i,w_j$, $j\ge i+2$: $\mathrm A(w_i,w_j)$ is $w_{j-1}$ if $j\ge i+3$ and $w_{j+1}$ if $j=i+2<k$; for $i=k-2$, $j=k$ it is $y$ or $z_y$, if $y$ is of type $0$ or $1$, respectively. $\mathrm A(w_j,w_i)$ is symmetric.
$\mathrm C(w_i,w_{i+2})$ is $w_{i+1}$. For $j\ge i+3$ one of the pairs $w_{i+1},w_{j+1}$ ($j<k$) or $w_{i-1},w_{j-1}$ ($i>1$) or $w_2,w_{k-1}$ ($i=1,j=k$) is a $\mathrm C(w_i,w_j)$. For $a,w_i$: $\mathrm A(a,w_i)$ is $w_{i\pm1}$, $\mathrm A(w_i,a)$ is $h'$, and $h',w_{i\pm1}$ is a $\mathrm C(a,w_i)$. If $x$ is of type $1$, then $\mathrm A(x,w_1)$, $\mathrm A(w_1,x)$, $\mathrm C(x,w_1)$ are $z_x$, $a$, $w_2$. If $y$ is of type
$1$, then $\mathrm A(y,w_k)$ is $z_y$, $\mathrm A(w_k,y)$ is $a$ for $k$ odd and $h'$ for $k$ even, and $\mathrm C(y,w_k)$ is $w_{k-1}$. If $x\cross y$ (type $\mathrm T$, $k$ odd), then $\mathrm A(x,y)$, $\mathrm A(y,x)$, $\mathrm C(x,y)$ are $z_x$, $z_y$, $a$. No vertex of $X$ is universal in $S$. So $V(G)=S$ by Corollary \ref{cor:witness}.

All adjacencies are determined. $w_i,w_j$ are adjacent iff $|i-j|\ge2$; $a$ and $h'$ are adjacent to all $w_i$ and not to each other; $x$ is adjacent to $h'$, not to $a$, to $w_i$ for $i\ge3$ odd, and to $w_1$ iff it is of type $1$. For $k$ odd $y$ is adjacent to $h'$, not to $a$, to $w_i$ for $i\le k-2$ odd, and to $w_k$ iff it is of type $1$. For $k$ even $y$ is adjacent to $a$, not to $h'$, to $w_i$ for $i\le k-2$ even, and to $w_k$ iff it is of type
$1$. $x$ and $y$ are adjacent only for type $\mathrm T$. The neighbours of $z_x$ and $z_y$ are given by (6)--(8). These are the graphs $\mathrm D_3,\dots,\mathrm D_6$ and $\mathrm D_9,\mathrm D_{10},\mathrm D_{11}$ with $u=z_x$, $v=z_y$; if $x$ is of type $0$ and $y$ of type $1$, one has to apply the reflection $\rho$, which exchanges $a$ and $h'$ for $k$ even.
\end{proof}

\subsection{$\mathrm T$ for $n$ odd}
Now let $X=\{a,c\}\cup W$ be of type $\mathrm T(n)$, $n$ odd: $W=\{w_1,\dots,w_k\}$ is a $K$-path in standard form, $k=n-2\ge9$ is odd, and $c\subset T$ has the values $(\mathsf C;\mathsf L\cdots\mathsf L;\mathsf C)$. The reversal of the path is a symmetry $\rho$ which fixes $l,r,T,B$. We first consider the set $\{a,c,w_1,w_2,w_{k-1},w_k\}$.

\begin{equation}\label{eq:six}
\parbox{.86\textwidth}{In every realization of $\{a,c,w_1,w_2,w_{k-1},w_k\}$ the elements $w_1,w_k$ contain different ends of $a$. If $l\in w_1$, then $r\in w_k$ and $t_{k-1}<l(c)<t_k<t_1<r(c)<t_2$, where $l(c),r(c)$ are the ends of $c$.}
\end{equation}
Indeed, let $l\in w_1$; then $r\in w_2$ and $t_1<r(c)<t_2$. Suppose that $l\in w_k$. By symmetry let $t_1<t_k$. Then $b_k<b_1<b_2$ and $t_k<r(c)<t_2$, so $w_k\disj w_2$, a contradiction. So $r\in w_k$, $l\in w_{k-1}$, and as $c\disj w_{k-1}$, we have $t_{k-1}<l(c)$. Since $t_1,t_k\in c$, we get $t_{k-1}<t_1$, so $b_1<b_{k-1}$, because $w_1\cross w_{k-1}$. From
$w_{k-1}\disj w_k$ we get $b_{k-1}<b_k$. So $b_1<b_k$, and $w_1\cross w_k$ implies $t_k<t_1$.

In particular:
\begin{equation}\label{eq:coreT}
\parbox{.86\textwidth}{$\{a,c\}\cup N$ is not realizable if all elements of $N$ cross $a$, $w_1,w_2,w_{k-1},w_k\in N$, $K[N]$ is connected, and $w_1,w_k$ contain the same end of $a$ in the realizations of $\{a\}\cup N$.}
\end{equation}

\begin{lemma}[patterns]\label{lem:PT}
Let $z$ be a cap. If $z\subset T$, then $z$ is constant $\mathsf L$ or constant $\mathsf C$ or has the values $(\mathsf C;\mathsf L\cdots\mathsf L;\mathsf C)$, $(\mathsf R;\mathsf L\cdots\mathsf L)$, $(\mathsf C;\mathsf L\cdots\mathsf L)$, $(\mathsf L\cdots\mathsf L;\mathsf R)$ or $(\mathsf L\cdots\mathsf L;\mathsf C)$. If $z\subset B$, then $z$ is constant $\mathsf R$ or constant $\mathsf C$.
\end{lemma}
\begin{proof}
Let $z\neq c$. The set $\{a,c,z\}\cup\{w_2,\dots,w_k\}$ has $n$ elements. If it is not realizable, then it is an obstruction with a hub $a$ over a $K$-path and with two caps. By Lemma \ref{lem:hubrec}(b) it is of type $\mathrm Q$, because $n$ is odd, and so it has a lower rank than $X$, a contradiction. So it is realizable. The cap $c$ has the values $(\mathsf L\cdots\mathsf L;\mathsf C)$ on $w_2,\dots,w_k$ and forces $t_k$ to be the first
point. Hence the order on $T$ is $\lambda'$ and the order on $B$ is $\lambda$, restricted to $2,\dots,k$, and $z$ is compatible with this order of its side. By $\rho$ $z$ is compatible with the restriction of $\lambda$ to $1,\dots,k-1$ if $z\subset T$, and with that of $\lambda'$ if $z\subset B$. By \eqref{eq:CI} $z$ has a constant value $e$ on $w_2,\dots,w_{k-1}$. If $z\subset B$, then the value at $w_k$ is $e$, too,
because in $\lambda$ the index $k$ is between $k-3$ and $k-1$; by symmetry the value at $w_1$ is also $e$. If $z\subset T$, then the values at $w_1$ and $w_k$ are $\geq e$, because $1$ is the first index in $\lambda$ and $k$ is the first index in $\lambda'$.

It remains to exclude the following cases: $z\subset T$ with the values $(\mathsf R\cdots\mathsf R)$, $(\mathsf R;\mathsf C\cdots\mathsf C)$, $(\mathsf C\cdots\mathsf C;\mathsf R)$, $(\mathsf R;\mathsf C\cdots\mathsf C;\mathsf R)$, $(\mathsf R;\mathsf L\cdots\mathsf L;\mathsf R)$, $(\mathsf R;\mathsf L\cdots\mathsf L;\mathsf C)$, $(\mathsf C;\mathsf L\cdots\mathsf L;\mathsf R)$; and $z\subset B$ with constant value $\mathsf L$.
We show that $\{a,c,z,w_1,w_2,w_{k-1},w_k\}$ is not realizable, contradicting \eqref{eq:E}. In a realization let $l\in w_1$; then \eqref{eq:six} holds, and $w_{k-1}$ and $w_k$ contain the ends $l$ and $r$, i.e.\ not those of the standard form. If $z\subset T$ is constant $\mathsf R$, then $z$ is to the right of $t_2$ and to the left of $t_{k-1}$, but $t_{k-1}<t_2$. If the value is $\mathsf R$ at $w_1$ and $\mathsf C$ at
$w_{k-1}$, then $z$ is to the right of $t_1$ and contains $t_{k-1}<t_1$, a contradiction; similarly if it is $\mathsf R$ at $w_k$ and $\mathsf C$ at $w_2$: then $z$ is to the left of $t_k$ and contains $t_2>t_k$. In the next three cases $z$ is to the right of $t_1$ or contains $t_1$, and it is to the left of $t_k$ or contains $t_k$, and not both $t_1,t_k\in z$; this contradicts $t_k<t_1$. If $z\subset B$ is constant $\mathsf L$, then
$z$ is to the left of $b_2$ and to the right of $b_{k-1}$. So $b_{k-1}<b_2$. But $t_{k-1}<t_2$, so $w_{k-1}\disj w_2$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:T}
If $X=\mathrm T(n)$, $n$ odd, then $G$ is $\mathrm D_7(k)$ or $\mathrm D_8(k)$.
\end{proposition}
\begin{proof}
(1) \emph{The $w_i$ with $3\le i\le k-2$ are not flipped.} Suppose that $w_i$ is flipped and that a vertex $p\inside w_i^\circ$ crosses $a$. Then $\{a,c\}\cup N$ with $N=W\setminus\{w_i\}\cup\{p\}$ is not realizable by \eqref{eq:coreT}, and it has $n$ elements. By Lemma \ref{lem:hubrec}(a) with $N_0=W\setminus\{w_i\}$ it is $\mathrm T(n)$ over the $K$-path $N$; it has fewer flipped elements than $X$, a contradiction. So by \eqref{eq:star} there are
$p\inside w_i^\circ\cap T$ and $p'\inside w_i^\circ\cap B$, and we get a contradiction to Lemma \ref{lem:PT} as in step (1) of the proof of Proposition \ref{prop:Q}.

In (2) and (4) we use that $\{a,p\}\cup W$ is realizable for every $p\cross a$: this set has $n$ elements, and by Theorem \ref{thm:A} an element which crosses all other elements of an obstruction with $n$ elements occurs only for $n$ even.

(2) \emph{$w_2$ and $w_{k-1}$ are not flipped.} By $\rho$ it suffices to consider $w_2$. Let $w_2$ be flipped. By \eqref{eq:star} there is a vertex $p\inside w_2^\circ$ which is not disjoint from $w_5^\circ$. If $p$ is nested with $a$, then its value at $w_2$ is $\mathsf R$. By Lemma \ref{lem:PT} it is constant $\mathsf R$, and $p\disj w_5^\circ$, a contradiction. So $p\cross a$. Consider a realization of $\{a,p\}\cup W$. Let $\Lambda$ be the side of $a$ with the order
$\lambda$ and $\Lambda'$ the other one; let $s_i\in\Lambda$, $s_i'\in\Lambda'$ be the ends of $w_i$ and $s_p,s'_p$ those of $p$. Since $r\in p\inside w_2$, we have $s_2<s_p$, $s'_2<s'_p$, and as $2$ is the last index in $\lambda'$, $s'_i<s'_p$ for all $i$. As $p$ is not disjoint from $w_5$, it follows that $s_p<s_5$, hence $s_p<s_i$ for all $i\ge4$. So $p\cross w_i$ for $i\ge4$. Moreover $p\disj w_1^\circ,w_3^\circ$ and
$p\disj c^\circ$. So we can replace $w_2$ by $p$ and get a $\mathrm T(n)$ with fewer flipped elements, a contradiction.

(3) \emph{We may assume that $a^G=B$ is the side of $a$ which does not contain $c$, and there is a vertex $h'\disj a$ which crosses all $w_i$ and is not disjoint from $c^\circ$.} If $a^G=T$, then by $\mathrm A(w_3,a)$ there is a vertex $z\subset B$ which is not disjoint from $w_3$, so it is constant $\mathsf C$ by Lemma \ref{lem:PT}, and we can replace $a$ by $z$. By $\mathrm A(w_2,a)$ there is a vertex $h'\subset T$ whose value at $w_2$ is not $\mathsf L$;
so it is constant $\mathsf C$. In a realization of $\{a,c,h',w_1\}$ we have $t_1\in c\cap h'$.

(4) \emph{$w_1$ and $w_k$ are not flipped.} Let $w_1$ be flipped. By \eqref{eq:star} there is a vertex $p\inside w_1^\circ$ which is not disjoint from $w_4^\circ$. If $p$ is nested with $a$, then its value at $w_1$ is $\mathsf L$; by Lemma \ref{lem:PT} $p\subset T$ has the value $\mathsf L$ at $w_4$, i.e.\ $p\disj w_4^\circ$, a contradiction. So $p\cross a$. In a realization of $\{a,p\}\cup W$, with the notation of (2), $s_p<s_1$ and $s'_p<s'_1$. As $1$ is the first index
in $\lambda$, $s_p<s_i$ for all $i$. As $p$ is not disjoint from $w_4$, we have $s'_p>s'_4$, hence $s'_p>s'_i$ for all $i\ge3$. So $p\cross w_i$ for $i\ge3$, and $p\disj w_2^\circ$. So $p,w_2,\dots,w_k$ is a $K$-path. As $c\cross w_1$, we have $c\cross p$ or $c\disj p$. In the first case we get a $\mathrm T(n)$ with fewer flipped elements, a contradiction. In the second case $c$ forces $\{t_p,t_k\}$ to be an initial segment of the points on
$T$, which is not the case for the orders $\lambda,\lambda'$. So $\{a,c,p,w_2,\dots,w_k\}$ is an obstruction, but $c$ does not cross $p$, which contradicts Lemma \ref{lem:hubrec}(a).

(5) \emph{$c$ is not flipped.} Let $c$ be flipped. By $\mathrm C(c,w_1)$ there is a vertex $p\inside c^\circ$ which is disjoint from $w_1$, or which is adjacent to a vertex $q\disj w_1$. In both cases $p\not\subset w_1$. So $p$ is a cap, $p\subset T$, with a value different from $\mathsf L$ at $w_1$ and the value $\mathsf L$ at $w_2,\dots,w_{k-1}$. By Lemma \ref{lem:PT} it has the values $(\mathsf C;\mathsf L\cdots\mathsf L;\mathsf C)$ or
$(\mathsf R;\mathsf L\cdots\mathsf L)$ or $(\mathsf C;\mathsf L\cdots\mathsf L)$. In the first case we can replace $c$ by $p$, a contradiction. So we have a vertex $x'\inside c^\circ$ with the values $(\mathsf R;\mathsf L\cdots\mathsf L)$ or $(\mathsf C;\mathsf L\cdots\mathsf L)$, and by symmetry a vertex $y'\inside c^\circ$ with the values $(\mathsf L\cdots\mathsf L;\mathsf R)$ or $(\mathsf L\cdots\mathsf L;\mathsf C)$. By \eqref{eq:core}
$X'=\{a,x',y'\}\cup W$ is not realizable. We use Corollary \ref{cor:witness} with $S=V(G)\setminus\{c\}$. The vertex $c$ is adjacent to $a$ and to all $w_i$. So it can only be a witness for one of the pairs $x'\cross w_1$, $y'\cross w_k$, $x'\cross y'$, and only a witness $\mathrm A(w_1,x')$, $\mathrm A(w_k,y')$, $\mathrm C(x',w_1)$, $\mathrm C(y',w_k)$ or $\mathrm C(x',y')$, since it is not adjacent to $x',y'$. In these cases $a,a,w_2,w_{k-1},a$, respectively, are witnesses in
$S$. No vertex of $X'$ is universal in $S$. So $S=V(G)$, a contradiction.

(6) \emph{There is a vertex $x'\inside w_k$ with $x'\subset T$ and with the values $(\mathsf R;\mathsf L\cdots\mathsf L)$ which is adjacent to $c$, or there is a vertex $z_x$ which is adjacent to all vertices of $X\cup\{h'\}$ except $w_1$.} By $\mathrm A(c,w_1)$ there is a vertex $z\disj w_1$ which is adjacent to $c$. If $z$ is nested with $a$, then it is a cap, $z\subset T$, with the value $\mathsf R$ at $w_1$, and by Lemma \ref{lem:PT} it has the values
$(\mathsf R;\mathsf L\cdots\mathsf L)$. So let $z\cross a$, $r\in z$. The set $\{a,c,z\}\cup\{w_1,\dots,w_{k-1}\}$ has $n$ elements. If it were an obstruction, then by Lemma \ref{lem:hubrec}(a) $c$ would cross the two ends of a $K$-path on $\{z,w_1,\dots,w_{k-1}\}$; but $c$ crosses $w_1$, which is not an end of this path. So it is realizable. On $w_1,\dots,w_{k-1}$, $c$ has the values $(\mathsf C;\mathsf L\cdots\mathsf L)$, and the orders are (the
restrictions of) $\lambda$ on $T$ and $\lambda'$ on $B$. As in \eqref{eq:zx} we get $t_1<t_z<r(c)<t_i$ for $2\le i\le k-1$ and $b_i<b_1<b_z$ for $3\le i\le k-1$. So $z\cross w_i$ for $3\le i\le k-1$, and $z\cross w_2$ or $w_2\inside z$. As before, $z$ is not disjoint from $h'$. Suppose that $z\disj w_k$. Then $w_2\not\subset z$, so $z\cross w_2$, and $z,w_1,\dots,w_k$ form an $\FF_\III(n-1)$, a contradiction to
\eqref{eq:E}. So $z_x=z$ has the required properties.

By symmetry there is a vertex $y'\inside w_1$ with the values $(\mathsf L\cdots\mathsf L;\mathsf R)$ which is adjacent to $c$, or there is a vertex $z_y$ which is adjacent to all vertices of $X\cup\{h'\}$ except $w_k$.

(7) \emph{$x'$ and $y'$ do not both exist.} Otherwise $x'\disj y'$, since $x'\inside w_k$ and $y'\disj w_k$. The set $\{a,x',y'\}\cup W$ is not realizable by \eqref{eq:core}, and all witnesses are contained in $S=\{a,h',x',y'\}\cup W$ by part (9) of the proof of Proposition \ref{prop:Q}. So $V(G)=S$, but $c\notin S$.

(8) \emph{If $z_x$ and $z_y$ both exist, they are adjacent.} Let $z_x\disj z_y$. By (6) and symmetry $z_x\cross w_i$ for $3\le i\le k-1$ and $z_y\cross w_i$ for $2\le i\le k-2$, and either $z_x\cross w_2$ or $w_2\inside z_x$. The latter is impossible, since $z_y\cross w_2$ and $z_x\disj z_y$. As $z_x\cross w_{k-1}$ and $w_{k-1}\disj w_k$, neither $z_x\inside w_k$ nor $z_x\cup w_k=1$; as $z_x\disj w_1$ and
$w_1\cross w_k$, $w_k\not\subset z_x$. So $z_x\cross w_k$. By symmetry $z_y$ crosses $w_{k-1}$ and $w_1$. Hence $\{a,z_x,z_y\}\cup W$ is an $\FF_\II(n+1)$, and all its witnesses are in $S=\{a,h',z_x,z_y\}\cup W$, as in part (c) of the proof of Proposition \ref{prop:F2}. So $V(G)=S$, but $c\notin S$.

(9) Let $S$ consist of $X$, $h'$, and either $z_x,z_y$, or $x',z_y$, or $z_x,y'$. The witnesses for the pairs $w_i,w_j$ and $a,w_i$ are in $S$ as in part (9) of the proof of Proposition \ref{prop:Q}; for $\mathrm A(w_3,w_1)$ we use $z_x$ or $x'$. $\mathrm A(c,w_1)$ is $z_x$ or $x'$, $\mathrm A(w_1,c)$ is $a$, and $\mathrm C(c,w_1)$ is $w_2$; similarly for $c,w_k$. So $V(G)=S$. In the first case
$G=\mathrm D_7(k)$ with $u=z_x$, $v=z_y$. In the second case $x'\disj z_y$, because $x'\inside w_k$, and $x'$ is adjacent to $h'$, since in a realization of $\{a,x',h',w_1,w_2\}$ it lies between $t_1$ and $t_2$; so $G=\mathrm D_8(k)$ with $x=x'$, $v=z_y$. The third case is symmetric to the second one.
\end{proof}
%
\section{The families $\mathrm P_1,\dots,\mathrm P_9$}\label{sec:path}
We continue in the setting of Section \ref{sec:setting}. In this section we assume that $\PP(G)$ contains a set of type $\mathrm P$ with $n$ elements, but no set of type $\FF_\II$, $\FF_\III$, $\mathrm Q$ or $\mathrm T$ with $n$ elements. So by \eqref{eq:E} and Theorem \ref{thm:A}
\begin{equation}\label{eq:PR}
\text{every non-realizable subset of $\PP(G)$ with $n$ elements is of type $\mathrm P$ or $\mathrm R$.}
\end{equation}
Let $X=\{a,x,y\}\cup V$ be of type $\mathrm P_{\sigma\tau}(n)$ with the lowest possible rank, where $V=\{v_1,\dots,v_k\}$ is an $H$-path in standard form, $k=n-3\geq7$, and $x\subset T$. (Among these sets we shall make a special choice later; we do not use the number of flipped elements.) The sides $v_i^\circ$ contain the end $l$ of $a$. The values are
$(\mathsf R;\mathsf L\cdots\mathsf L)$ or $(\mathsf C;\mathsf L\cdots\mathsf L)$ for $x$ (type $0$ or $1$), and $(\mathsf R\cdots\mathsf R;\mathsf L)$ or $(\mathsf R\cdots\mathsf R;\mathsf C)$ for $y$ (type $0$ or $1$), and $y\subset T$ for $k$ odd, $y\subset B$ for $k$ even. We allow both types $01$ and $10$.

Let $\rho$ be the symmetry which reverses the path, exchanges $l$ and $r$, $v_i^\circ$ and $\co{v_i^\circ}$, $x$ and $y$, and the values $\mathsf R$ and $\mathsf L$. It fixes $T,B$ for $k$ odd and exchanges them for $k$ even. By Lemma \ref{lem:rigid} one of the orders of the $t_i$, $b_i$ is $\mu=1,3,2,5,4,\dots$, the other one is $\mu'=2,1,4,3,\dots$; $\mu$ ends with $k$ for $k$ even and with $k-1$ for $k$ odd, $\mu'$
ends with $k$ for $k$ odd and with $k-1$ for $k$ even. The cap $x$ forces the order $\mu$ on $T$ and $\mu'$ on $B$; $y$ forces the order $\mu'$ on $T$ and $\mu$ on $B$. In the same way we see:
\begin{equation}\label{eq:coreP}
\parbox{.86\textwidth}{Let $V'=(v'_1,\dots,v'_{k'})$, $k'\ge2$, be an $H$-path in standard form whose elements cross $a$. Let $x'\subset T$ be a cap with the value $\mathsf R$ or $\mathsf C$ at $v'_1$ and $\mathsf L$ at $v'_2,\dots,v'_{k'}$; let $y'$ be a cap with the value $\mathsf R$ at $v'_1,\dots,v'_{k'-1}$ and $\mathsf L$ or $\mathsf C$ at $v'_{k'}$, $y'\subset T$ for $k'$ odd and $y'\subset B$ for $k'$ even. Then there is no
realization of $\{a,x',y'\}\cup V'$ in which all sides $v'_i$ contain the same end of $a$.}
\end{equation}
If $K[V']$ is connected, e.g.\ if $k'\ge4$, then all $v_i'$ contain the same end of $a$ in every realization.

\subsection{Vertices which are nested with $a$}
\begin{lemma}\label{lem:PP}
Let $z\ne x,y$ be a cap. If $z\subset B$, then $z$ is constant or, for $k$ even, $(\mathsf R\cdots\mathsf R;\mathsf L)$ or $(\mathsf R\cdots\mathsf R;\mathsf C)$. If $z\subset T$, then $z$ is constant or $(\mathsf R;\mathsf L\cdots\mathsf L)$ or $(\mathsf C;\mathsf L\cdots\mathsf L)$ or, for $k$ odd, one of
\[(\mathsf R\cdots\mathsf R;\mathsf L),\quad(\mathsf R\cdots\mathsf R;\mathsf C),\quad e_x:=(\mathsf C\cdots\mathsf C;\mathsf L),\quad e_y:=(\mathsf R;\mathsf C\cdots\mathsf C).\]
The values $e_x$ occur only if $x$ has type $1$ and $z\cross x$, the values $e_y$ only if $y$ has type $1$ and $z\cross y$. There are no two caps $z,z'$ with the values $e_x$ and $e_y$. In all cases the values $\val_z(v_1),\dots,\val_z(v_k)$ are weakly decreasing. (This is true for $x$ and $y$, too.)
\end{lemma}
\begin{proof}
The set $\{a,x,z\}\cup V$ has $n$ elements. Suppose first that it is not realizable. By \eqref{eq:PR} it is of type $\mathrm P$ or $\mathrm R$, and $a$ is nested with exactly two of its elements. In a set of type $\mathrm P$ this holds only for the hub. Then $z$ is constant except at $v_k$, and it has the values $(\mathsf R\cdots\mathsf R;\mathsf L)$ or $(\mathsf R\cdots\mathsf R;\mathsf C)$, $z\subset T$ for $k$ odd and $z\subset B$ for $k$ even.
In a set of type $\mathrm R$ this holds only for $h_1,h_2$ and $n$ even. By the symmetry of $\mathrm R(n)$ let $a=h_1$. Then $V=\{e_1,\dots,e_{m-1}\}$, $k=m-1$ odd, and $\{x,z\}=\{e_m,h_2\}$. As $h_2$ crosses all $e_i$ except $e_1$, but $x$ crosses at most $v_1$, we have $x=e_m$, $z=h_2$. As $x\cross e_{m-1}$, $x$ has type $1$ and $v_i=e_{k+1-i}$. So $z\cross x$, $z$ crosses $v_1,\dots,v_{k-1}$ and is nested with $v_k=e_1$. From
$h_1\inside e_m$, $h_1\inside h_2$ we see that $z=\co{h_2}$ and $x=\co{e_m}$ are on the same side $T$ of $a$, and the side $v_k^\circ=\co{e_1}$ contains $\co{h_2}$. So $z$ has the values $e_x$.

If $\{a,x,z\}\cup V$ is realizable, then $z$ is compatible with $\mu$ if $z\subset T$ and with $\mu'$ if $z\subset B$. By the symmetry $\rho$ we have: $z$ is compatible with $\mu'$ if $z\subset T$ and with $\mu$ if $z\subset B$, or $z\subset T$ and $z$ has the values $(\mathsf R;\mathsf L\cdots\mathsf L)$ or $(\mathsf C;\mathsf L\cdots\mathsf L)$, or $k$ is odd, $z\subset T$, $z$ has the values $e_y$, $y$ has type $1$ and $y\cross z$. A function which is compatible with $\mu$ and with $\mu'$ is
constant, because a set of indices which is an initial segment of $\mu$ and of $\mu'$ is empty or $\{1,\dots,k\}$. So the first two statements follow.

Let $z,z'$ have the values $e_x$, $e_y$. Then $z,z'\subset T$, $k$ is odd, and in a realization of $\{a,z,z'\}\cup V$ $t_k$ would be the last and $t_1$ the first point on $T$, which is not the case for $\mu,\mu'$. So this set is not realizable. It has $n$ elements, and $z$ and $z'$ cross $k-1$ elements of $V$ each. But we have seen that in the sets of type $\mathrm P$ and $\mathrm R$ one of the two elements nested with $a$ is nested with at least $k-1$ elements of $V$.
This contradicts \eqref{eq:PR}.
\end{proof}

\subsection{Vertices which cross $a$}
For a vertex $z\cross a$, $z\notin V$, let $I(z)=\{i: z\cross v_i\}$. If $I(z)\neq\{1,\dots,k\}$, then $K[V\cup\{z\}]$ is connected. In this case let $z^\circ$ be the side of $z$ which contains $l$ together with all $v_i^\circ$ in the realizations of $\{a,z\}\cup V$. So for $i\notin I(z)$ we have $z^\circ\inside v_i^\circ$ or $v_i^\circ\inside z^\circ$. In the following we often omit the sign $^\circ$ if no confusion is possible.

\begin{lemma}\label{lem:PX}
Let $z\cross a$, $z\notin V$. Then one of the following statements holds:
\begin{enumerate}[label=(\alph*)]
\item $I(z)=\{1,\dots,k\}$;
\item $I(z)=\emptyset$ or $\max I(z)-\min I(z)\le2$;
\item $k$ is even, $I(z)=\{1,\dots,k-1\}$, $z^\circ\inside v_k^\circ$, $x$ has type $1$ and $z\cross x$;
\item $k$ is even, $I(z)=\{2,\dots,k\}$, $v_1^\circ\inside z^\circ$, $y$ has type $1$ and $z\cross y$.
\end{enumerate}
If $\{a,x,z\}\cup V$ is not realizable, then (c) holds; if $\{a,y,z\}\cup V$ is not realizable, then (d) holds.
\end{lemma}
\begin{proof}
Suppose that $\{a,x,z\}\cup V$ is not realizable. It has $n$ elements, and $a$ is nested only with $x$. By \eqref{eq:PR} it is $\mathrm R(n)$, $n$ is odd, and by symmetry we may assume that $a=h_1$. Then $x=e_m$, $V\cup\{z\}=\{e_1,\dots,e_{m-1},h_2\}$ and $k=m-1$ is even. $h_2$ crosses $e_2,\dots,e_{m}$, but every $v_c$ crosses at most three other elements of $V\cup\{x,z\}$. So $z=h_2$, and since $x$ crosses $e_{m-1}$ and at most one $v_i$, we have $v_i=e_{k+1-i}$, $x$ has type $1$,
$z\cross x$ and $I(z)=\{1,\dots,k-1\}$. As $e_1\inside h_2$ and $v_k^\circ=\co{e_1}$, $z^\circ=\co{h_2}\inside v_k^\circ$. By $\rho$, (d) holds if $\{a,y,z\}\cup V$ is not realizable.

Now let both sets be realizable, let $I=I(z)\ne\{1,\dots,k\}$, $i=\min I$, $j=\max I$, and suppose that $j-i\geq3$. If $c<i$, then $z\inside v_c\inside v_j$ is impossible, so $v_c\inside z$. Similarly $z\inside v_c$ for $c>j$. In a realization of $\{a,z\}\cup V$ let $P$ and $Q$ be the sets of all $c$ such that the end of $v_c$ precedes the end of $z$ on the side with the order $\mu$ and on the side with the order $\mu'$, respectively, $p=|P|$, $q=|Q|$. So $I=(P\setminus Q)\cup(Q\setminus P)$, and
$v_c\inside z$ iff $c\in P\cap Q$. If $c,d\in I$, $d\ge c+2$, and $c\in P\setminus Q$, then $d\notin Q$, since $v_c\inside v_d$; so $d\in P\setminus Q$; the same holds for $Q\setminus P$. As every element of $I\setminus\{i,j\}$ has distance at least $2$ from $i$ or from $j$, we get $Q\subset P$, $I=P\setminus Q$, or $P\subset Q$, $I=Q\setminus P$. The pair $(P,Q)$ is the same in all realizations: otherwise $P\cap Q$ and $I\cup(P\cap Q)$ would both be initial segments of
$\mu$ and of $\mu'$, which implies $I=\emptyset$ or $I=\{1,\dots,k\}$.

The initial segments of $\mu$ with $p<k$ elements are $\{1,\dots,p\}$ for $p$ odd and $\{1,\dots,p-1,p+1\}$ for $p>0$ even, those of $\mu'$ with $q<k$ elements are $\{1,\dots,q\}$ for $q$ even and $\{1,\dots,q-1,q+1\}$ for $q$ odd. Using $j-i\ge3$ we read off:
\begin{equation}\label{eq:parij}
\parbox{.86\textwidth}{If $Q\subset P$, then $i$ is odd, and $j$ is odd unless $p=k$ is even. If $P\subset Q$, then $i$ is even unless $p=0$, and $j$ is even unless $q=k$ is odd.}
\end{equation}
In a realization of $\{a,x,z\}\cup V$, $T$ has the order $\mu$, and $x$ is to the right of the first point $t_1$ or contains it, and it is to the left of all other $t_c$. So $x\inside z$ if $p\ge2$, and $x\not\subset z$ if $p=0$. In a realization of $\{a,y,z\}\cup V$ the side of $y$ has the order $\mu$ for $k$ even and $\mu'$ for $k$ odd; $y$ is to the left of the last point, which belongs to $v_k$, or contains it, and it is to the right of all the others. So $y\disj z$ if $p\le k-2$ ($k$ even), resp.\ $q\le k-2$ ($k$ odd), and
$y$ is not disjoint from $z$ if $p=k$ ($k$ even), resp.\ $q=k$ ($k$ odd).

(i) \emph{Let $x\inside z$ and $y\disj z$.} Then $p\ne0$, and $p\neq k$ for $k$ even, $q\neq k$ for $k$ odd. By \eqref{eq:parij} $i\equiv j$ modulo $2$, so $j-i\ge4$. $V'=(v_1,\dots,v_i,z,v_j,\dots,v_k)$ is an $H$-path in standard form with $k'=k-(j-i)+2\le k-2$ elements, $k'\equiv k$ modulo $2$. The caps $x,y$ satisfy the conditions of \eqref{eq:coreP}. If $k'\ge4$, then $\{a,x,y\}\cup V'$ is not realizable, contrary to \eqref{eq:E}. If $k'=3$, then
$V'=(v_1,z,v_k)$; we choose $c\notin I$. Then $v_c$ is nested with $z$ and with $v_1$ or $v_k$, so $K[V'\cup\{v_c\}]$ is connected, and $\{a,x,y,v_c\}\cup V'$ is not realizable, again a contradiction.

(ii) \emph{Let $x\not\subset z$ and $y\disj z$.} Then $p\le1$, so $P\subset Q$, and $q\neq k$ for $k$ odd. By \eqref{eq:parij} $j$ is even. $V'=(z,v_j,\dots,v_k)$ is an $H$-path in standard form with $k'=k-j+2\le k-2$ elements, $k'\equiv k$, and $x,y$ satisfy the conditions of \eqref{eq:coreP}. If $k'\ge4$ we get a contradiction as before. Otherwise $j\ge k-1$. Let $c\notin I$. $v_1$ is nested with $v_j,\dots,v_k$, and $v_c$ is nested with $z$ and with $v_1$ or
$v_k$ (or $c=1$). So $K[V'\cup\{v_1,v_c\}]$ is connected, and $\{a,x,y,v_1,v_c\}\cup V'$ is not realizable. As it has at most $8$ elements, this is a contradiction.

(iii) The case that $x\inside z$ and $y$ is not disjoint from $z$ is the image of (ii) under $\rho$.

(iv) \emph{Let $x\not\subset z$, and let $y$ be not disjoint from $z$.} Then $p\le1$; so $k$ is odd and $q\ge k-1$. If $p=1$, then $1\in P\cap Q$, i.e.\ $v_1\inside z$. Consider a realization of $\{a,x,y,z,v_1,v_3\}$ with $l\in v_1,v_3,z$. Since $x\not\subset z$ and $x\inside v_3$, $y\disj v_3$, the end of $z$ on $T$ is to the left of the right end of $x$, which is to the left of $t_3$, and $y$ is to the right of $t_3$. So $y\disj z$, a contradiction. If $p=0$, then $q=k-1$, because $I\neq\{1,\dots,k\}$, and
$z\inside v_k$; this is the image of the case $v_1\inside z$ under $\rho$.
\end{proof}

\begin{lemma}[exchange]\label{lem:EX}
Let $z\cross a$, $1\le i\le k$, and $I(z)=\{i-1,i+1\}\cap\{1,\dots,k\}$. Suppose that $z^\circ\inside v_i^\circ$ and $i<k$, or that $v_i^\circ\inside z^\circ$ and $i>1$. Then $\{a,x,y\}\cup V'$ with $V'=V\setminus\{v_i\}\cup\{z\}$ is of the same type $\mathrm P_{\sigma\tau}(n)$ as $X$, with $z^\circ$ in the place of $v_i^\circ$.
\end{lemma}
\begin{proof}
By $\rho$ we may assume that $z\inside v_i$ and $i<k$. Then $z\inside v_c$ for $c\ge i+2$. For $c\le i-2$, $z\inside v_c$ would imply $z\inside v_{i+1}$, a contradiction; so $v_c\inside z$. Hence $V'$ is an $H$-path in standard form. Since $y\disj v_i$, we have $y\disj z$. It remains to consider $x$. If $i=1$, then $x\not\subset z$, because $x\not\subset v_1$. So $\{a,x,y\}\cup V'$ is of type $\mathrm P$, and $x$ has the same type as before, because it could only change from $1$ to $0$, and $X$ has the lowest possible rank.
If $i\ge2$, we have to show that $x\inside z$. For $i\ge4$ we have $x\inside v_2\inside z$. Let $i=2$. By Lemma \ref{lem:PX} $\{a,x,z\}\cup V$ is realizable, with the order $\mu$ on $T$ and $\mu'$ on $B$. As $z\inside v_2$ and $2$ is the first index in $\mu'$, the end of $z$ on $B$ precedes all $b_c$; since $z\cross v_3$, the end of $z$ on $T$ is to the right of $t_3$, hence to the right of $x$, and $x\inside z$. Let $i=3$ and suppose that $x\not\subset z$. Then $x$ has the
values $(\mathsf R;\mathsf L;*;\mathsf L\cdots\mathsf L)$ or $(\mathsf C;\mathsf L;*;\mathsf L\cdots\mathsf L)$ on $V'$, where $*$ is $\mathsf R$ or $\mathsf C$. In a realization of $\{a,x,y\}\cup V'$ $x$ would force the order $\mu$ on $T$, because the first element of $V'$ would precede the second one on $T$, and $y$ would force the order $\mu'$. So $\{a,x,y\}\cup V'$ is not realizable. By \eqref{eq:PR} it is of type $\mathrm P$ or $\mathrm R$, and
$a$ is nested with two elements. In type $\mathrm P$ both $x$ and $y$ would be constant except at one end; in type $\mathrm R$ one of $x,y$ would cross $k-1$ elements of $V'$. Neither is the case.
\end{proof}

\subsection{The ladder}
We say that a vertex $z$ which crosses $a$ and has a side $z^\circ$ has \emph{type $l$} if $z^G=z^\circ$ and \emph{type $r$} if $z^G=\co{z^\circ}$; so $z^G$ contains $l$ or $r$, respectively. An \emph{inversion} of $X$ is a pair $i<j$ such that $v_i$ has type $r$ and $v_j$ has type $l$. From now on we choose $X$ among the sets of type $\mathrm P$ with $n$ elements and of lowest rank such that the number of inversions is
minimal.

\begin{lemma}\label{lem:qp}
Let $1\le i<k$.
\begin{enumerate}[label=(\alph*)]
\item If $v_i,v_{i+1}$ have type $l$, then there is a vertex $q_{i+1}$ of type $r$ with $v_{i+1}^\circ\inside q_{i+1}^\circ$ and $I(q_{i+1})=\{i,i+2\}\cap\{1,\dots,k\}$.
\item If $v_i,v_{i+1}$ have type $r$, then there is a vertex $p_i$ of type $l$ with $p_i^\circ\inside v_i^\circ$ and $I(p_i)=\{i-1,i+1\}\cap\{1,\dots,k\}$.
\item It is not possible that $v_i$ has type $r$ and $v_{i+1}$ has type $l$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By $\mathrm A(v_i,v_{i+1})$ there is a vertex $w\disj v_{i+1}$ which is not disjoint from $v_i$. If $w$ is nested with $a$, then it is a cap, since $v_{i+1}\cross a$, and it has the value $\mathsf R$ at $v_{i+1}$ but not at $v_i$, contrary to Lemma \ref{lem:PP}. So $w\cross a$, $r\in w$; $w$ has type $r$ and $v_{i+1}^\circ\inside w^\circ$. Moreover $w\notin V$, because $v_{i+1}^\circ\inside v_c^\circ$ implies $v_i^\circ\inside v_c^\circ$. We claim that
\begin{equation}\label{eq:wI}
I(w)=\{i,i+2\}\cap\{1,\dots,k\}.
\end{equation}
Since $w$ is not disjoint from $v_i^\circ$, $v_i^\circ\not\subset w^\circ$; and $w^\circ\inside v_i^\circ$ is impossible, because $v_{i+1}^\circ\not\subset v_i^\circ$. So $i\in I(w)$. $w^\circ\inside v_{i+2}^\circ$ would imply $v_{i+1}^\circ\inside v_{i+2}^\circ$, and $v_{i+2}^\circ\inside w^\circ$ would imply $v_i^\circ\inside w^\circ$; so $i+2\in I(w)$ if $i+2\le k$. For $c\le i-1$ we have $v_c^\circ\inside v_{i+1}^\circ\inside w^\circ$. Since $v_{i+1}^\circ\inside w^\circ$,
neither (a), (c) nor (d) holds in Lemma \ref{lem:PX}; so (b) holds, and this implies \eqref{eq:wI}.

(b) follows from (a) by $\rho$.

(c) Suppose that $v_i^G=\co{v_i^\circ}$ and $v_{i+1}^G=v_{i+1}^\circ$. We use a $\mathrm C(v_i,v_{i+1})$. If there is a vertex $w$ which is not adjacent to $v_i$ and $v_{i+1}$, then $w\inside v_i^\circ$ and $w\disj v_{i+1}^\circ$. As $l\in v_{i+1}^\circ$ and $r\notin v_i^\circ$, $w$ does not cross $a$. So it is a cap with the values $\mathsf L$ at $v_i$ and $\mathsf R$ at $v_{i+1}$, contrary to Lemma \ref{lem:PP}. So there are adjacent vertices $w,w'$ with $w\disj v_{i+1}^\circ$ and
$w'\inside v_i^\circ$. If $w$ is nested with $a$, then it is a cap with the value $\mathsf R$ at $v_{i+1}$; by Lemma \ref{lem:PP} it has the value $\mathsf R$ at $v_i$, so $w\disj v_i^\circ$ and $w\disj w'$, a contradiction. If $w'$ is nested with $a$, then it has the value $\mathsf L$ at $v_i$, hence at $v_{i+1}$, and $w'\inside v_{i+1}^\circ$ is disjoint from $w$, a contradiction. So $w,w'$ cross $a$, $w$ has type $r$, $v_{i+1}^\circ\inside w^\circ$, $w'$ has type $l$, $w'^\circ\inside v_i^\circ$.
If $v_i^\circ\inside w^\circ$, then $w'\disj w$, a contradiction; so $w$ is not disjoint from $v_i^\circ$, and as in (a) we get \eqref{eq:wI}. By symmetry $I(w')=\{i-1,i+1\}\cap\{1,\dots,k\}$. By Lemma \ref{lem:EX} we can replace $v_i$ by $w'$. In the new path we still have $i\in I(w)$: $w,w'$ are adjacent, so $w'^\circ\not\subset w^\circ$, and $w^\circ\inside w'^\circ$ would imply $v_{i+1}^\circ\inside v_i^\circ$. So we can also replace $v_{i+1}$ by $w$. We get a
set of the same type $\mathrm P_{\sigma\tau}(n)$, in which the $i$-th element has type $l$ and the $(i+1)$-st element has type $r$; all other elements are unchanged. It has fewer inversions than $X$, a contradiction.
\end{proof}

By (c) the types of $v_1,\dots,v_k$ are $l,\dots,l,r,\dots,r$; let $j$ be the number of elements of type $l$. If $j=k$, then by Lemma \ref{lem:EX} we replace $v_k$ by the vertex $q_k$ of Lemma \ref{lem:qp}(a); if $j=0$, we replace $v_1$ by $p_1$. So we may assume that $1\le j\le k-1$. We put $p_i:=v_i$ for $i\le j$ and $q_i:=v_i$ for $i>j$. Lemma \ref{lem:qp}(a) gives vertices $q_2,\dots,q_j$ and Lemma \ref{lem:qp}(b) gives vertices
$p_{j+1},\dots,p_{k-1}$. So we have vertices $p_1,\dots,p_{k-1}$ of type $l$ and $q_2,\dots,q_k$ of type $r$. Let $V_1=\{p_1\}$, $V_k=\{q_k\}$, and $V_i=\{p_i,q_i\}$ for $1<i<k$.

\begin{lemma}[ladder]\label{lem:ladder}
\begin{enumerate}[label=(\alph*)]
\item $p_i^\circ\inside q_i^\circ$; all elements of $V_i$ cross all elements of $V_{i+1}$; and $u^\circ\inside w^\circ$ for $u\in V_i$, $w\in V_c$, $c\ge i+2$.
\item Every transversal $\{u_1,\dots,u_k\}$, $u_i\in V_i$, is an $H$-path in standard form, and the set $\{a,x,y\}\cup\{u_1,\dots,u_k\}$ is of the same type $\mathrm P_{\sigma\tau}(n)$ as $X$.
\item The subgraph of $G$ induced by the vertices $p_i,q_i$ has the edges $p_ip_{i'}$, $q_iq_{i'}$ for all $i\ne i'$, and $p_iq_{i'}$ for $i'=i+1$ and for $i'<i$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma \ref{lem:EX} we can exchange one element $v_i$ by the other element of $V_i$. This gives (a) for all pairs which contain some $v_i$, and $x\inside u^\circ$ for $u\in V_i$, $i\ge2$, and $y\disj u^\circ$ for $u\in V_i$, $i<k$. Consider the other pairs. All sides $p_i^\circ$, $q_i^\circ$ contain $l$ and not $r$, so they cross or one is included in the other.

$q_i,q_{i+1}$, $i+1\le j$: here $v_i=p_i$, $v_{i+1}=p_{i+1}$. $q_i\inside q_{i+1}$ would imply $v_i\inside q_{i+1}$, and $q_{i+1}\inside q_i$ would imply $v_{i+1}\inside q_i$; both are wrong. So $q_i\cross q_{i+1}$. By $\rho$, $p_i\cross p_{i+1}$ for $i>j$. $q_j,p_{j+1}$ ($2\le j\le k-2$): $q_j\inside p_{j+1}$ would imply $v_j\inside v_{j+1}$, and $p_{j+1}\inside q_j$ would imply $v_{j-1}\inside q_j$. So $q_j\cross p_{j+1}$.

Let $c\ge i+2$. If $i,c\le j$, then $q_i\inside v_c\inside q_c$; if $i,c>j$, then $p_i\inside v_i\inside p_c$. The remaining pairs are $q_i,p_c$ with $2\le i\le j<c\le k-1$. $p_c\inside q_i$ would imply $v_{i-1}\inside q_i$, a contradiction. Suppose that $p_c\cross q_i$. We exchange $v_i$ by $q_i$ and get a set of type $\mathrm P_{\sigma\tau}(n)$, in which $p_c$ crosses exactly the elements with the indices $i,c-1,c+1$. This contradicts Lemma \ref{lem:PX}, which holds for this set, too.

So (a) holds, and (b) follows. The vertices $p_i$ have type $l$ and the $q_i$ have type $r$; so $p_i,p_{i'}$ and $q_i,q_{i'}$ are adjacent, and $p_i,q_{i'}$ are not adjacent iff $p_i^\circ\inside q_{i'}^\circ$, i.e.\ iff $i'=i$ or $i'\ge i+2$.
\end{proof}

By (b), the Lemmas \ref{lem:PP}, \ref{lem:PX}, \ref{lem:EX} hold for all transversals instead of $V$; we shall use this without further mention.

\subsection{The remaining vertices}
(1) \emph{We may assume that $x$ and $y$ are not flipped, i.e.\ $x^G\subset T$ and $y^G$ is the side which does not contain $a$.} Suppose that $x^G=\co{x^\circ}$. If $x$ has type $0$, let $w$ be a vertex which is not adjacent to $x$; then $w\inside x^\circ$ has the values $(\mathsf R;\mathsf L\cdots\mathsf L)$. If $x$ has type $1$, we use a $\mathrm C(x,p_1)$. If a vertex $w$ is not adjacent to $x$ and $p_1$, then $w\inside x^\circ$ has the values $(\mathsf R;\mathsf L\cdots\mathsf L)$, and
$\{a,w,y\}\cup V$ is of type $\mathrm P$ with a lower rank, a contradiction. So there are adjacent vertices $w\inside x^\circ$ and $w'\disj p_1$. Then $w\not\subset p_1$, and $w$ has the values $(\mathsf C;\mathsf L\cdots\mathsf L)$ by the same reason. In both cases we replace $x$ by $w$; note that $w\disj y$. This does not change the ladder. By $\rho$ the same holds for $y$ and $q_k$.

So $x$ is adjacent to $p_i$ for $i\ge2$, and to $p_1$ iff it has type $1$, and to no $q_i$, because $x\inside q_i^\circ$; $y$ is adjacent to $q_i$ for $i\le k-1$, and to $q_k$ iff it has type $1$, and to no $p_i$; and $x,y$ are not adjacent.

(2) \emph{Let $x$ have type $1$. Then there is a vertex $w_x$ of one of the following kinds:}
\begin{itemize}
\item[$q_1$:] $w_x$ has type $r$, $w_x\cross a$, $p_1^\circ\inside w_x^\circ$, $I(w_x)=\{2\}$, $w_x^\circ\inside u^\circ$ for $u\in V_i$, $i\ge3$;
\item[$f_y$:] $k$ is even, $w_x$ has type $r$, $w_x\cross a$, $p_1^\circ\inside w_x^\circ$, $I(w_x)=\{2,\dots,k\}$, $y$ has type $1$ and $w_x\cross y$;
\item[$e_y$:] $k$ is odd, $w_x\subset T$ is a cap with the values $(\mathsf R;\mathsf C\cdots\mathsf C)$, $y$ has type $1$ and $w_x\cross y$.
\end{itemize}
\emph{In all cases $w_x$ is adjacent to $x$, $y$, to all vertices of the ladder except $p_1$, and, for the first two kinds, to $a$.}

By $\mathrm A(x,p_1)$ there is a vertex $w\disj p_1$ which is adjacent to $x$. Suppose that $w$ is nested with $a$. Then it is a cap, $w\subset T$, with the value $\mathsf R$ at $p_1$. As $x\inside v_3$ and $w$ is not disjoint from $x$, the value at $v_3$ is not $\mathsf R$. If $w$ has the values $(\mathsf R;\mathsf L\cdots\mathsf L)$, then $w\disj y$ and $\{a,w,y\}\cup V$ has a lower rank than $X$, a contradiction. By Lemma \ref{lem:PP} the only remaining possibility is $e_y$.
Clearly $w$ is adjacent to all $p_i,q_i$ except $p_1$, since it has the value $\mathsf C$ at all of them.

Let $w\cross a$. Then $r\in w$, $w$ has type $r$ and $p_1^\circ\inside w^\circ$. As $w$ is adjacent to $x$, $x\not\subset w^\circ$; in particular $w$ does not belong to the ladder. So $v_2^\circ\not\subset w^\circ$, and $w^\circ\not\subset v_2^\circ$, since $p_1^\circ\not\subset v_2^\circ$. So $2\in I(w)$, $1\notin I(w)$. If (d) holds in Lemma \ref{lem:PX}, then $w$ is of the kind $f_y$. Otherwise $\{a,x,w\}\cup V$ is realizable, and $\max I(w)\le4$. In a realization the end of $w$ on $T$ is between $t_1$ and the right end of $x$, hence to the
left of all $t_c$, $c\ge2$. On $B$ the order is $\mu'$. So if $w\cross v_3$, then $w\cross v_4$. Suppose that $w\cross v_4$. Then $v_1,v_2,w,v_4,\dots,v_k$ is an $H$-path $V'$ in standard form, $x$ is not included in $w^\circ$, and $y\disj w^\circ$, because $w^\circ\inside v_5^\circ$. As in the last part of the proof of Lemma \ref{lem:EX} we get a contradiction to \eqref{eq:PR}. So $I(w)=\{2\}$. The same argument applies to every transversal, and the sets $\{2\}$ and $\{2,\dots,k\}$ differ in more than one
element; so $w$ is of the same kind with respect to all transversals. Hence $w=w_x$ is of the kind $q_1$, and all statements on the adjacencies follow; for $y$ note that $w_x^\circ\inside v_3^\circ$ is disjoint from $y$ for the kind $q_1$.

(3) \emph{Let $y$ have type $1$. Then there is a vertex $w_y$ of one of the following kinds, which are the images of those in (2) under $\rho$:} ($p_k$) $w_y$ has type $l$, $w_y\cross a$, $w_y^\circ\inside q_k^\circ$, and $w_y$ crosses exactly the elements of $V_{k-1}$ in the ladder; ($f_x$) $k$ is even, $w_y$ has type $l$, $w_y\cross a$, $w_y^\circ\inside q_k^\circ$, $w_y$ crosses all elements of the ladder except $q_k$, $x$ has type $1$ and $w_y\cross x$; ($e_x$) $k$ is odd, $w_y\subset T$ is a cap with the
values $(\mathsf C\cdots\mathsf C;\mathsf L)$, $x$ has type $1$ and $w_y\cross x$. In all cases $w_y$ is adjacent to $x$, $y$, to all vertices of the ladder except $q_k$, and, for the first two kinds, to $a$. By Lemma \ref{lem:PP} the kinds $e_y$ and $e_x$ do not occur both.

(4) \emph{If $w_x$ and $w_y$ both exist, they are adjacent.} Suppose that both cross $a$ and that they are not adjacent, i.e.\ $w_y^\circ\inside w_x^\circ$. If $w_x$ is of the kind $q_1$, then $w_y^\circ\inside w_x^\circ\inside v_c^\circ$ for $c\geq3$, but $w_y$ crosses $v_{k-1}$. By symmetry $w_y$ is not of the kind $p_k$. So let $w_x$ and $w_y$ be of the kinds $f_y$ and $f_x$, $k$ even. The set $\{a,w_x,w_y\}\cup V$ has $n$ elements. In a set of type $\mathrm P$ or $\mathrm R$ there is no element which crosses all others; so
the set is realizable by \eqref{eq:PR}. With the notation of the proof of Lemma \ref{lem:PX}, $P\setminus Q$ or $Q\setminus P$ is $\{1,\dots,k-1\}$ for $z=w_y$, and $k\notin P\cup Q$; since $k$ is even, it follows that $P=\{1,\dots,k-1\}$, $Q=\emptyset$. For $z=w_x$ we have $1\in P\cap Q$, and $P=\{1\}$, $Q=\{1,\dots,k\}$. So $w_x$ and $w_y$ cross, a contradiction. If $w_x$ is of the kind $e_y$, then $w_y$ is of the kind $p_k$. Since $w_x$ crosses $v_{k-2}$ and $v_{k-2}^\circ\inside w_y^\circ$, $w_x$ and
$w_y$ are not disjoint. The case $e_x$ is symmetric.

(5) \emph{Caps with constant values.} Let $O$ be the side of $a$ which is not $a^G$. By $\mathrm A(p_2,a)$ there is a cap contained in $O$ whose value at $p_2$ is $\mathsf L$ or $\mathsf C$, and by $\mathrm A(q_2,a)$ there is a cap contained in $O$ whose value at $q_2$ is $\mathsf R$ or $\mathsf C$. We shall find among them vertices of the following kinds, which are not adjacent to $a$: a vertex $L$ with constant value $\mathsf L$; a vertex $R$ with constant value $\mathsf R$; a vertex
$b$ with constant value $\mathsf C$. By Lemma \ref{lem:PP}, applied to all transversals, these values are the same for all elements of the ladder. So $L$ is adjacent to all $p_i$ and to no $q_i$, $R$ to all $q_i$ and to no $p_i$, and $b$ to the whole ladder. We need the adjacencies with $x,y,w_x,w_y$. Caps on different sides of $a$ are not adjacent. Moreover:
\begin{itemize}
\item If $w_x$ is of the kind $q_1$, then $L\inside p_1^\circ\inside w_x^\circ$ and $R\disj v_3^\circ\supset w_x^\circ$, so $w_x$ is adjacent to $R$ and not to $L$; and $w_x$ is adjacent to $b$, since otherwise $b\inside w_x^\circ\inside v_3^\circ$. If $w_y$ is of the kind $p_k$, then by symmetry it is adjacent to $L$ and to $b$, and not to $R$.
\item Let $k$ be even and $R,b\subset T$. Then $R\disj x$, because $x\inside v_3^\circ$. In a realization of $\{a,b,x,v_1,v_3\}$, $b$ contains $t_1$ and $t_3$, and $x$ contains $t_1$ or lies between $t_1$ and $t_3$; so $b$ and $x$ are adjacent. If $w_x$ is of the kind $f_y$, consider a realization of $\{a,x,w_x,v_1,v_2,v_4\}$ together with $b$ or $R$. The end of $w_x$ on $T$ is to the right of $t_1$ and to the left of the right end of $x$, hence to the left of $t_2$; so $w_x$ is
adjacent to $b$ and to $R$. If $w_y$ is of the kind $f_x$, then $w_y^\circ\inside q_k^\circ$ and $R\disj q_k^\circ$, so $w_y$ is not adjacent to $R$.
\end{itemize}

\begin{proposition}\label{prop:P}
Under the assumptions of this section $G$ is one of the graphs $\mathrm P_1,\dots,\mathrm P_9$ or $\mathrm R_1$.
\end{proposition}
\begin{proof}
We distinguish three cases. In every case $G$ contains the graph in the third column of the following table as an induced subgraph. The fourth column describes how the vertices of this graph are identified with vertices of $G$; here \emph{identity} means that all vertices have the same names, where $q_1$ stands for $w_x$ and $p_k$ for $w_y$; \emph{shift} means that $p_i,q_i$ are mapped to $p_{i+1},q_{i+1}$, where $p_k$ stands for $w_y$; \emph{reversal} means that $p_i,q_i$ are mapped to
$q_{k+1-i},p_{k+1-i}$, with the same convention. As the listed graphs are not CA graphs (Section \ref{sec:converse}), $G$ is equal to the graph in the table.

\emph{Case 1: $k$ is odd and $x,y\subset O=T$.} So $a$ is adjacent neither to $x$ nor to $y$. By $\rho$ we may assume that the types of $x,y$ are $00$, $01$ or $11$. For the types $01$, $w_y$ is of the kind $p_k$, since the kind $e_x$ requires that $x$ has type $1$. For the types $11$, $w_x$ and $w_y$ are of the kinds $q_1,p_k$ or $e_y,p_k$ or $q_1,e_x$, and the last case is symmetric to the second one. If $w_x$ is of the kind $e_y$, then $w_x\subset T$ is not adjacent to $a$.

\emph{Case 2: $k$ is odd and $O=B$.} So $a$ is adjacent to $x$ and $y$. All caps contained in $B$ have constant values. If there is one with the value $\mathsf C$, then we replace $a$ by it. This gives a set of the same type with the same path $V$, and the new hub is a vertex which contains neither $x$ nor $y$. So we are in Case 1. Otherwise the vertices $L$ and $R$ exist. The kinds of $w_x$ and $w_y$ are as in Case 1.

\emph{Case 3: $k$ is even.} By $\rho$ we may assume that $O=T$. So $a$ is adjacent to $y$ and not to $x$. By $\mathrm A(q_2,a)$ and Lemma \ref{lem:PP} one of the vertices $b,R$ exists. (3a) means that $b$ exists, (3b) that only $R$ exists. $w_x$ is of the kind $q_1$ or $f_y$, and $w_y$ is of the kind $p_k$ or $f_x$; both kinds have the same adjacencies to all vertices considered so far, except that $b$ and a vertex $w_y$ of the kind $f_x$ may be not adjacent; this case is listed separately.

\begin{center}\small\renewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{llll}
\toprule
case & types & graph & identification\\
\midrule
1 & $00$ & $\mathrm P_4(k-2)$ & shift, $x\mapsto p_1$, $y\mapsto q_k$, $a\mapsto a$, $L\mapsto x$, $R\mapsto y$\\
1 & $01$ & $\mathrm P_9(k-1)$ & reversal, $x\mapsto y$, $y\mapsto p_1$, $a\mapsto a$, $R\mapsto x$\\
1 & $11$, kinds $q_1,p_k$ & $\mathrm P_1(k)$ & identity\\
1 & $11$, kinds $e_y,p_k$ & $\mathrm P_8(k-1)$ & shift, $x\mapsto p_1$, $y\mapsto y$, $a\mapsto w_x$, $b\mapsto a$\\
2 & $00$ / $01$ & $\mathrm P_2(k)$ / $\mathrm P_3(k)$ & identity\\
2 & $11$, kinds $q_1,p_k$ & $\mathrm P_4(k)$ & identity\\
2 & $11$, kinds $e_y,p_k$ & $\mathrm P_9(k-1)$ & shift, $x\mapsto p_1$, $y\mapsto y$, $a\mapsto w_x$, $R\mapsto R$\\
3a & $00$ / $01$ & $\mathrm P_5(k)$ / $\mathrm P_6(k)$ & identity\\
3a & $10$ & $\mathrm P_6(k)$ & reversal, $x\mapsto y$, $y\mapsto x$, $a\mapsto b$, $b\mapsto a$\\
3a & $11$, $b,w_y$ adjacent & $\mathrm P_8(k)$ & identity\\
3a & $11$, $b,w_y$ not adjacent & $\mathrm R_1(k+1)$ & $p_1\mapsto x$, $q_2\mapsto w_x$, $p_{i+1}\mapsto p_i$ ($i\ge1$), $q_{i+1}\mapsto q_i$ ($i\ge2$),\\
&&& $h\mapsto w_y$, $g\mapsto a$, $b\mapsto b$\\
3b & $00$ & $\mathrm P_3(k-1)$ & reversal, $x\mapsto y$, $y\mapsto p_1$, $a\mapsto a$, $L\mapsto R$, $R\mapsto x$\\
3b & $01$ & $\mathrm P_4(k-1)$ & shift, $x\mapsto p_1$, $y\mapsto y$, $a\mapsto a$, $L\mapsto x$, $R\mapsto R$\\
3b & $10$ / $11$ & $\mathrm P_7(k)$ / $\mathrm P_9(k)$ & identity\\
\bottomrule
\end{tabular}
\end{center}
All adjacencies have been determined above, and it is a routine matter to check the table.
\end{proof}
In fact some of these cases cannot occur. The graphs $\mathrm P_i(k-1)$ and $\mathrm P_i(k-2)$ in the table contain a non-realizable set with $k+2$ or $k+1$ elements (Section \ref{sec:converse}), contrary to \eqref{eq:E}, since $n=k+3$; and the graph $\mathrm R_1(k+1)$ does not contain the vertex $y$, contrary to the minimality of $G$. So $G$ is one of the graphs $\mathrm P_1(k),\dots,\mathrm P_4(k)$ if $k$ is odd, and one of the graphs $\mathrm P_5(k),\dots,\mathrm P_9(k)$ if $k$ is even.
%
\section{The families $\mathrm R_1,\dots,\mathrm R_4$}\label{sec:R}
We continue in the setting of Section \ref{sec:setting}. In this section we assume that $\PP(G)$ contains no set of type $\FF_\II$, $\FF_\III$, $\mathrm Q$, $\mathrm T$ or $\mathrm P$ with $n$ elements. So by \eqref{eq:E} and Theorem \ref{thm:A}
\begin{equation}\label{eq:RR}
\text{every non-realizable subset of $\PP(G)$ with $n$ elements is of type $\mathrm R$.}
\end{equation}
Let $X=\{e_1,\dots,e_m,h_1,h_2\}$ be such a set, in the notation of Definition \ref{def:fam}, with $m=n-2\ge8$, and let $E=\{e_1,\dots,e_m\}$. We call $h_1,h_2$ the \emph{hubs} and $e_1,\dots,e_m$ the \emph{path} of $X$, and we put $y=\co{e_m^\circ}$. So $y\disj h_1^\circ$, $y\cross h_2$ and $y\disj e_i^\circ$ for $i\le m-2$. We often omit the sign $^\circ$. Let $\rho$ be the symmetry
\[e_i^\circ\mapsto\co{e_{m+1-i}^\circ},\qquad h_1^\circ\mapsto\co{h_2^\circ},\qquad h_2^\circ\mapsto\co{h_1^\circ}\]
of $\mathrm R(n)$. Each hub is nested with exactly one element of the path, $h_1$ with $e_m$ and $h_2$ with $e_1$. Moreover
\begin{equation}\label{eq:Rdeg}
\text{a hub crosses at least $m-1\ge7$ elements of $X$, an element of the path at most four.}
\end{equation}

\subsection{Realizations of subsets of $\mathrm R(n)$}
\begin{lemma}\label{lem:frames}
Let $X=\mathrm R(n)$, $m=n-2\ge5$, let $S\subseteq X$ be a set which contains $h_1,h_2$, $e_1$, $e_3,\dots,e_{m-2}$, $e_m$, and let $S=X$ if $m=5$. In a realization of $S$ let $\alpha'$ be the end of $h_1$ in $e_1$, $\alpha$ the other end of $h_1$, $\omega$ the end of $h_2$ in $y$, and $\omega'$ the other end of $h_2$. We write $s=(l(s),r(s))$ for an arc $s$, in clockwise orientation. Up to reflection the ends of $h_1,h_2,e_1,y$ have the clockwise order
\begin{align*}
&l(y),\ \omega,\ r(y),\ [\Lambda_l],\ l(e_1),\ \alpha',\ r(e_1),\ \omega',\ [\Lambda_r],\ \alpha&&\text{for $n$ odd},\\
&l(y),\ \omega,\ r(y),\ [\Lambda_l],\ \omega',\ l(e_1),\ \alpha',\ r(e_1),\ [\Lambda_r],\ \alpha&&\text{for $n$ even},
\end{align*}
where $\Lambda_l,\Lambda_r$ denote the gaps at the indicated places, and $h_1=(\alpha',\alpha)$. Moreover:
\begin{enumerate}[label=(\alph*)]
\item If $3\le c\le m-2$, then $l(e_c)\in\Lambda_l$ and $r(e_c)\in\Lambda_r$.
\item If $e_2\in S$, then $l(e_2)\in(l(e_1),\alpha')$, $r(e_2)\in\Lambda_r$ for $n$ odd, and $l(e_2)\in\Lambda_l$, $r(e_2)\in(\alpha',r(e_1))$ for $n$ even.
\item If $e_{m-1}\in S$, then $l(e_{m-1})\in(\omega,r(y))$ and $r(e_{m-1})\in\Lambda_r$.
\item All $e_i\in S$ contain $\alpha'$ and do not contain $\omega$. We say that $(e_i,e_{i+1})$ is \emph{inverted on the right} if $r(e_{i+1})$ precedes $r(e_i)$ on the way from $\alpha'$ clockwise to $\omega$. If $e_2\in S$, then for $1\le i\le m-3$ the pair $(e_i,e_{i+1})$ is inverted on the right iff $n+i$ is odd. If $e_{m-1}\in S$, then for $3\le i\le m-1$ it is inverted on the right iff $n+i$ is even.
\end{enumerate}
In particular, $\mathrm R(n)$ is not realizable for $m\ge5$.
\end{lemma}
\begin{proof}
$e_1$ contains exactly one end of $h_1$ and no end of $h_2$, since $e_1\inside h_2$; $y$ contains exactly one end of $h_2$ and no end of $h_1$, and $y\disj e_1$. So $\alpha$ and $\omega'$ lie in the two gaps between $e_1$ and $y$. By reflection we may assume that $\alpha$ lies between $r(e_1)$ and $l(y)$; so $h_1=(\alpha',\alpha)$. Let $3\le c\le m-2$. As $e_1\inside e_c$ and $e_c\disj y$, $e_c$ contains $\alpha'$ and not $\omega$; as it crosses $h_1$ and $h_2$, it contains $\omega'$ and not
$\alpha$. So $\omega'$ lies between $r(y)$ and $l(e_1)$ or between $r(e_1)$ and $\alpha$. In the second case exactly one end of $h_2$ is in $h_1$, so $n$ is odd; in the first case there is none, and $n$ is even. This gives the two cyclic orders and (a).

(b) $e_2\inside e_m$, so $\omega\notin e_2$ and $\omega'\in e_2$. As $e_4$ contains $e_1$ and crosses $h_1$, $\alpha\notin e_4$; so $\alpha\notin e_2$, $\alpha'\in e_2$. Hence $e_2$ contains the end of $e_1$ which lies between $\alpha'$ and $\omega'$, and not the other one. (c) $e_{m-1}$ contains $e_1$, hence it contains $\alpha'$ and not $\alpha$. It contains $e_3$ or, for $m=5$, $e_2$; so it contains $\omega'$ and not $\omega$. Since $l(y)$ lies between $\alpha$ and $\omega$, it contains $r(y)$ and not $l(y)$.

(d) The first statement has been shown; note that $e_m=\co y$. As in the proof of Lemma \ref{lem:rigid}(a), if $e_i,e_{i+1},e_{i+2}\in S$, then exactly one of the pairs $(e_i,e_{i+1})$, $(e_{i+1},e_{i+2})$ is inverted on the right. By (b) $(e_1,e_2)$ is inverted on the right iff $n$ is even. By (c) $(e_{m-1},e_m)$ is not inverted on the right, because $r(e_{m-1})$ precedes $\alpha$, and $r(e_m)=l(y)$ comes after $\alpha$; here $n+(m-1)=2n-3$ is odd. This implies (d). For $S=X$ the last two statements of (d) hold for all $i$, and they
contradict each other.
\end{proof}

Let $M=\{3,\dots,m-2\}$. By (d), in realizations of $X\setminus\{e_2\}$ and of $X\setminus\{e_{m-1}\}$ the right ends of the $e_i$, $i\in M$, have the two different orders $\mu,\mu'$ of Lemma \ref{lem:rigid} (after renumbering), and the same holds for the left ends. Hence, as we have seen in the proof of Lemma \ref{lem:PP}:
\begin{equation}\label{eq:Mopp}
\parbox{.86\textwidth}{A subset of $M$ whose elements precede all other elements of $M$ on the right (on the left) both in a realization of $X\setminus\{e_2\}$ and in a realization of $X\setminus\{e_{m-1}\}$ is $\emptyset$ or $M$.}
\end{equation}

\begin{lemma}\label{lem:Eh}
Let $m\ge5$. In a realization of $E$ let $A=e_1\cap e_2$, and let $\Omega$ be the complement of $e_{m-1}\cup e_m$. These sets are arcs. Let $T$ and $B$ be the two arcs between them, both ordered from $A$ to $\Omega$, where the ends $t_i\in T$ of the $e_i$ have the order $\mu=1,3,2,5,4,\dots$ and the ends $b_i\in B$ have the order $\mu'=2,1,4,3,\dots$.
\begin{enumerate}[label=(\alph*)]
\item In every realization of $E\cup\{h_2\}$ one end of $h_2$ lies on $T$ between $t_1$ and $t_3$, the other one lies in $\Omega$, and $B\subset h_2$.
\item Let $S=T$ if $n$ is even and $S=B$ if $n$ is odd. In every realization of $E\cup\{h_1\}$ one end of $h_1$ lies in $A$, the other one lies on $S$, before the end of $e_m$ and after the ends of all other $e_i$, and $h_1\subset A\cup S$.
\end{enumerate}
\end{lemma}
\begin{proof}
$A$ is an arc which is contained in all $e_i$, because $e_1\cup e_2\subset e_4$. By symmetry $\Omega$ is an arc, and it is disjoint from all $e_i$. So we can apply Lemma \ref{lem:rigid}(a). (a) Let $P,Q$ be the sets of all $i$ such that $t_i\in h_2$ and $b_i\in h_2$, respectively. As $h_2$ includes $e_1$ and crosses the other $e_i$, $P\cap Q=\{1\}$ and $P\cup Q=\{1,\dots,m\}$. The arc $\co{h_2}$ does not meet $A$. If it contains points $t_i$ as well as points $b_i$, then it contains $\Omega$, and
$P$, $Q$ are initial segments of $\mu$, $\mu'$. Then $1\in Q$ implies $2\in Q$; so $2\notin P$ and $P\subseteq\{1,3\}$. As $Q\ne\{1,\dots,m\}$, we have $P=\{1,3\}$ and $3\notin Q$, so $Q\subseteq\{1,2,4\}$ and $m\le4$, a contradiction. If $\co{h_2}$ contains only points $b_i$, then these are all $b_i$ with $i\ne1$, but $b_1$ lies between $b_2$ and $b_4$, a contradiction. So $\co{h_2}$ contains all $t_i$, $i\neq1$, and no $b_i$. (b) follows by $\rho$, which exchanges $A$ and $\Omega$; note that $\mu$ ends with $m-2,m$ if
$m$ is even, and $\mu'$ ends with $m-2,m$ if $m$ is odd.
\end{proof}
We shall also use that $e_2\setminus e_1$ is the part of $T$ between $t_1$ and $t_2$, and $e_1\setminus e_2$ is the part of $B$ between $b_2$ and $b_1$.

\subsection{Elements outside of $X$}
Let $z\in\PP(G)\setminus X$ and $I(z)=\{i:z\cross e_i\}$. We say that $z$ is \emph{uniform} if it has the same relation to all sides $e_i^\circ$, $i\in M$. Note that $|M|=m-4\ge4$.

\begin{lemma}\label{lem:RX}
\begin{enumerate}[label=(\alph*)]
\item If $z$ is uniform, then $X\setminus\{e_2\}\cup\{z\}$ and $X\setminus\{e_{m-1}\}\cup\{z\}$ are realizable.
\item If $z$ is not uniform, then $z$ crosses $h_1$ and $h_2$, $I(z)\neq\emptyset$, $\max I(z)-\min I(z)\le2$, and $z$ has a side $z^\circ$ such that $z^\circ\inside e_i^\circ$ or $e_i^\circ\inside z^\circ$ for all $i\notin I(z)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Suppose that $Y=X\setminus\{e_2\}\cup\{z\}$ is not realizable. By \eqref{eq:RR} it is of type $\mathrm R$. As $h_1$ and $h_2$ cross at least $m-2\geq6$ elements of $Y$, they are the hubs of $Y$ by \eqref{eq:Rdeg}, and the elements nested with them, $e_m$ and $e_1$, are the ends of the path of $Y$. So the path is $e_1,z,e_3,\dots,e_m$; $z$ crosses $h_1,h_2,e_1,e_3$, and it has a side $z^\circ$ which is included in $e_4^\circ,\dots,e_m^\circ$. In particular $z$ is not uniform, and
$I(z)=\{1,3\}$ or $\{1,2,3\}$. Let $2\notin I(z)$, and consider a realization of $\{e_1,e_2,e_3,e_4,z\}$. An arc which crosses $e_1$ and $e_3\supset e_1$ contains exactly one of the two components of $e_3\setminus e_1$. If $z^\circ\disj e_2$, then $z^\circ$ and $e_2$ contain different components, and $e_3\subset e_1\cup z^\circ\cup e_2\subset e_4$, a contradiction. $z^\circ\cup e_2=1$ is impossible, since both are included in $e_4$. So $z^\circ\inside e_2$ or $e_2\inside z^\circ$,
and (b) holds. By $\rho$ the same is true if $X\setminus\{e_{m-1}\}\cup\{z\}$ is not realizable. This proves (a), and for the proof of (b) we may assume that both sets are realizable and that $z$ is not uniform.

(2) \emph{In every realization of $X\setminus\{e_2\}\cup\{z\}$ and of $X\setminus\{e_{m-1}\}\cup\{z\}$ one end of $z$ lies in $\Lambda_l$ and the other one in $\Lambda_r$.} As $z$ is not uniform, one end of $z$ separates the left ends or the right ends of the $e_i$, $i\in M$; so it lies in $\Lambda_l$ or $\Lambda_r$. The following table shows which of the elements $e_1,h_1,h_2,y$ are crossed by $z$, depending on the position of the second end. The sign $*$ means that $z$ separates $e_1$ and
$y$. In the third column the second end lies between $\omega'$ and the end of $e_1$ which is next to $\omega'$.
\begin{center}\small\renewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{4pt}
\begin{tabular}{lcccccccc}
\toprule
& $(l(e_1),\alpha')$ & $(\alpha',r(e_1))$ & $\omega',e_1$ & $(\alpha,l(y))$ & $(l(y),\omega)$ & $(\omega,r(y))$ & other gap $\Lambda$ & same gap $\Lambda$\\
\midrule
$n$ odd, $\Lambda_l$ & $e_1$ & $e_1,h_1$ & $h_1\,*$ & $h_2\,*$ & $h_2,y$ & $y$ & $h_1,h_2\,*$ & $-$\\
$n$ odd, $\Lambda_r$ & $e_1,h_1,h_2$ & $e_1,h_2$ & $h_2$ & $h_1$ & $h_1,y$ & $h_1,h_2,y$ & $h_1,h_2\,*$ & $-$\\
$n$ even, $\Lambda_l$ & $e_1,h_2$ & $e_1,h_1,h_2$ & $h_2$ & $h_2\,*$ & $h_2,y$ & $y$ & $h_1,h_2\,*$ & $-$\\
$n$ even, $\Lambda_r$ & $e_1,h_1$ & $e_1$ & $h_1\,*$ & $h_1$ & $h_1,y$ & $h_1,h_2,y$ & $h_1,h_2\,*$ & $-$\\
\bottomrule
\end{tabular}
\end{center}
For $n$ odd and for $n$ even, the entries of the two rows are pairwise different, except for the last two columns. If both ends of $z$ lie in the same gap, then $z$ has a side which is disjoint from $e_1$ and $y$; this side is disjoint from $h_1$ if the gap is $\Lambda_l$, and it is included in $h_1$ if the gap is $\Lambda_r$. So the positions of the ends of $z$ in the cyclic order of Lemma \ref{lem:frames} are determined by the relations of $z$ to $e_1,h_1,h_2,e_m$. Hence they are the same
in the realizations of $X\setminus\{e_2\}\cup\{z\}$ and of $X\setminus\{e_{m-1}\}\cup\{z\}$.

Suppose that (2) is wrong. Then one end $p$ of $z$ lies in $\Lambda_l$, say, and the other end $q$ does not lie in $\Lambda_r$. If $q\notin\Lambda_l$, then $q$ belongs to all $e_i$, $i\in M$, or to none of them; so the set of all $i\in M$ such that $l(e_i)$ precedes $p$ on the left is determined by the relations of $z$ to the $e_i$. By \eqref{eq:Mopp} it is $\emptyset$ or $M$, and $z$ is uniform, a contradiction. If $q\in\Lambda_l$, let $s\subset\Lambda_l$ be the side of $z$ which is disjoint from $e_1$ and $y$.
The sets of all $i\in M$ such that $e_i\disj s$, and such that $s\not\subset e_i$, consist of the first elements of $M$ on the left, in both realizations. So each of them is $\emptyset$ or $M$, and again $z$ is uniform, a contradiction. The case $p\in\Lambda_r$ is the same.

(3) So $z$ crosses $h_1$ and $h_2$, and $e_1\inside z^\circ\inside e_m$, where $z^\circ$ is the side of $z$ which contains $\alpha'$. Consider a realization of $E\cup\{z\}$, which exists by \eqref{eq:E}. Since $A\subset e_1\subset z^\circ$ and $\Omega\cap z^\circ=\emptyset$, we have $z^\circ\inside e_i$ or $e_i\inside z^\circ$ for all $i\notin I(z)$, and $z^\circ$ has one end on $T$ and one end on $B$. The sets $P,Q$ of all $i$ such that $t_i\in z^\circ$ and $b_i\in z^\circ$ are initial segments of $\mu$ and $\mu'$,
$I(z)=(P\setminus Q)\cup(Q\setminus P)$, $1\in P\cap Q$ and $m\notin P\cup Q$. $I(z)=\emptyset$ would imply $P=Q\in\{\emptyset,\{1,\dots,m\}\}$; so $I(z)\ne\emptyset$. Let $i=\min I(z)$ and $j=\max I(z)$; so $2\le i\le j\le m-1$. Suppose that $j-i\ge3$. We argue as in the proof of Lemma \ref{lem:PX}: $e_c\inside z^\circ$ for $c<i$, since $z^\circ\inside e_c$ would imply $z^\circ\inside e_j$; similarly $z^\circ\inside e_c$ for $c>j$; we have $Q\subset P$ or $P\subset Q$; and by
\eqref{eq:parij}, which holds with $m$ in the place of $k$, $i\equiv j$ modulo $2$, because $|P|,|Q|\notin\{0,m\}$. So $j-i\geq4$, and $V'=(e_1,\dots,e_i,z^\circ,e_j,\dots,e_m)$ is an $H$-path in standard form with $m'=m-(j-i)+2$ elements, $5\le m'<m$, $m'\equiv m$ modulo $2$. Hence $\{h_1,h_2\}\cup V'$ is of type $\mathrm R(m'+2)$. By Lemma \ref{lem:frames} it is not realizable, contrary to \eqref{eq:E}.
\end{proof}

\begin{lemma}[exchange]\label{lem:REX}
Let $z\in\PP(G)\setminus X$, $2\le i\le m-1$ and $I(z)=\{i-1,i+1\}$. Then $X\setminus\{e_i\}\cup\{z\}$ is an $\mathrm R(n)$ with $z^\circ$ in the place of $e_i^\circ$.
\end{lemma}
\begin{proof}
$M$ contains one of the indices $i-1,i+1$ and an index which is different from both. So $z$ is not uniform, and it crosses $h_1$ and $h_2$. If $c\le i-2$, then $z^\circ\inside e_c$ would imply $z^\circ\inside e_{i+1}$; so $e_c\inside z^\circ$. Similarly $z^\circ\inside e_c$ for $c\ge i+2$.
\end{proof}

\begin{lemma}\label{lem:RU}
Let $w$ be a side of a uniform element.
\begin{enumerate}[label=(\alph*)]
\item Let $1\le i<m$, $w\disj e_{i+1}^\circ$, and let $w$ be not disjoint from $e_i^\circ$. Then $i=m-1$, and $X\setminus\{e_m\}\cup\{w\}$ is an $\mathrm R(n)$ with $\co w$ in the place of $e_m^\circ$.
\item Let $w\disj h_2^\circ$, and let $w$ be not disjoint from $e_2^\circ$. Then $X\setminus\{h_2\}\cup\{w\}$ is an $\mathrm R(n)$ with $\co w$ in the place of $h_2^\circ$.
\item Let $n$ be odd, $w\disj h_1^\circ$, and let $w$ be not disjoint from $e_4^\circ$. Then either $w$ is included in $h_2^\circ$ and in all $e_i^\circ$; or $w$ crosses $e_1,\dots,e_m$, and $w\inside h_2^\circ$ or $w\cross h_2$; or $w$ crosses $e_1,\dots,e_{m-1},h_2$, and $\co{e_m^\circ}\inside w$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the following remark. \emph{If $E\cup\{h_1,w\}$ is not realizable, then it is an $\mathrm R(n)$ with hubs $h_1$ and $w$; so $w$ is nested with $e_1$, it crosses $e_2,\dots,e_m$, and it crosses $h_1$ iff $n$ is odd.} Indeed, the elements of $E$ cross at most four elements of this set, and $h_1$ is nested with $e_m$. The same holds for $E\cup\{h_2,w\}$, where $w$ is nested with $e_m$ and crosses $e_1,\dots,e_{m-1}$.

(a) If $i=2$, then $w\disj e_3$ implies $w\disj e_4$, and $e_2\inside e_4$, a contradiction. If $3\le i\le m-2$, then $w$ is not disjoint from the $e_c$, $c\in M$; but $w\disj e_{i+1}$, and $i+1\in M$ or $e_3\inside e_{i+1}$, a contradiction.

\emph{The case $i=1$.} Let $w$ be disjoint from $e_2$, but not from $e_1$. By the remark $E\cup\{h_1,w\}$ is realizable, and by Lemma \ref{lem:RX} $X\setminus\{e_{m-1}\}\cup\{w\}$ and $X\setminus\{e_2\}\cup\{w\}$ are realizable. We claim that
\begin{equation}\label{eq:F1}
y\inside w,\quad\text{and $w$ crosses $h_1$, $h_2$, $e_1$, and $e_i$ for all $i\in M$.}
\end{equation}
In every realization $w$ contains a point of $e_1\setminus e_2$ and no point of $e_2$. In a realization of $E\cup\{h_1,w\}$ this point lies on $B$ between $b_2$ and $b_1$, and $w\cap A=\emptyset$; in a realization of $X\setminus\{e_{m-1}\}\cup\{w\}$ it lies in $(l(e_1),l(e_2))$ if $n$ is odd, and in $(r(e_2),r(e_1))$ if $n$ is even, and $\alpha',\omega'\notin w$, since $\alpha',\omega'\in e_2$.

Let $n$ be odd. By Lemma \ref{lem:Eh}(b) $h_1$ contains the part of $B$ between $b_2$ and $b_1$. So $w$ is not disjoint from $h_1$. In the realization of $X\setminus\{e_{m-1}\}\cup\{w\}$ the point in $(l(e_1),l(e_2))$ is not in $h_1$; so $w$ contains the whole arc from $\alpha$ clockwise to $l(e_1)$. This arc contains $y$, $\omega$ and $\Lambda_l$. So $y\inside w$, and $w$ crosses $h_1,h_2$ and $e_1$. On the right the order is $1,3,2,\dots$; so $r(e_3)\in e_2$, $r(e_3)\notin w$, whereas
$l(e_3)\in w$. So $w\cross e_3$, and \eqref{eq:F1} follows as $w$ is uniform.

Let $n$ be even. In the realization of $X\setminus\{e_{m-1}\}\cup\{w\}$ the point in $(r(e_2),r(e_1))$ lies in $h_1$, so $w$ is not disjoint from $h_1$. In the realization of $E\cup\{h_1,w\}$ the point between $b_2$ and $b_1$ is not in $h_1$, and $w\cap A=\emptyset$; so $w$ contains $\Omega$ and the end of $h_1$ on $T$, which lies before $t_m$. So $y\inside w$ and $w\cross h_1$. In the realization of $X\setminus\{e_{m-1}\}\cup\{w\}$ it follows that $w$ contains the arc from $r(e_1)$ clockwise to $r(y)$. This arc
contains $\omega$ and $\Lambda_r$. So $w$ crosses $h_2$ and $e_1$. On the left the order is $1,3,2,\dots$; so $l(e_3)\in e_2$, $l(e_3)\notin w$, whereas $r(e_3)\in w$, and again \eqref{eq:F1} follows.

Now consider $e_{m-1}$. In the realization of $E\cup\{h_1,w\}$ $w$ contains $b_1$ and $b_3,\dots,b_m$, $\Omega$ and $t_m$, and its other end lies on $T$, after $t_2$. As $w$ crosses the $e_i$, $i\in M$, the points $t_i$, $i\in M$, are not in $w$. If $n$ is odd, then $\mu$ ends with $m-2,m-3,m,m-1$; so $t_{m-1}\in w$, and $w\cup e_{m-1}=1$. If $n$ is even, then $\mu$ ends with $m-1,m-2,m$; so $t_{m-1}\notin w$, and $w\cross e_{m-1}$. In a realization of $X\setminus\{e_2\}\cup\{w\}$ we have $\omega\in y\subset w$,
$l(e_{m-1})\in y\subset w$, and $\omega'\notin w$ since $w\cross h_2$. Let $n$ be odd. As $w\cup e_{m-1}=1$, $r(e_{m-1})\in w$. As $\omega'\notin w$, $w$ contains the arc from $r(e_{m-1})$ clockwise to $r(y)$. By Lemma \ref{lem:frames}(d) $(e_{m-2},e_{m-1})$ is inverted on the right, so $r(e_{m-2})\in w$, and $l(e_{m-2})\notin w$. So $w$ ends in $\Lambda_l$, and $w\disj e_1$, a contradiction. Let $n$ be even. As $\omega'\notin w$ and $w\cross e_1$, $w$ contains the arc from $r(e_1)$ clockwise to
$r(y)$, hence both ends of $e_{m-1}$, contrary to $w\cross e_{m-1}$.

\emph{The case $i=m-1$.} We have $w\disj e_m$, so $w\inside y$, $w\disj h_1$ and $w\disj e_c$ for $c\le m-2$. It is sufficient to show that $Y=X\setminus\{e_m\}\cup\{w\}$ is not realizable: then $Y$ is of type $\mathrm R$, its hubs are $h_1$ and $h_2$, as they cross at least $m-2$ elements of $Y$, and its path contains the path $e_1,\dots,e_{m-1}$; the elements nested with $h_2$ and $h_1$, $e_1$ and $w$, are its ends; hence $w$ has the place of $e_m$, and $e_1\inside\co w$.

Consider a realization of $Y$. Let $\alpha'$ be the end of $h_1$ in $e_1$ and $\alpha$ the other one. The elements $e_c$, $3\le c\le m-1$, contain $\alpha'$ and not $\alpha$, and each of them contains exactly one end of $h_2$. This is the same end $\omega'$ for all of them, since $K$ is connected on these elements. Let $\omega$ be the other end of $h_2$. As $e_2\inside e_4$, $e_2$ contains $\alpha',\omega'$ and not $\alpha,\omega$; so $e_2$ contains the end of $e_1$ which lies between $\alpha'$ and $\omega'$, and
not the other one. Let $U$ be the one of the two arcs between $\alpha'$ and $\omega$ which contains $\alpha$. All $e_i$, $i\le m-1$, contain $\alpha'$ and not $\omega$, so they have exactly one end on $U$. We order $U$ from $\alpha'$ to $\omega$. The ends of the $e_c$, $c\ge3$, on $U$ lie between the end of $e_1$ and $\alpha$. If $\omega'\in U$, then the end of $e_1$ on $U$ precedes that of $e_2$; otherwise it is the other way round. If $n$ is odd, then $h_1\cross h_2$, so
the ends of $h_2$ separate $\alpha$ and $\alpha'$, and $\omega'\in U$. If $n$ is even, then they do not; since $e_3$ contains $\alpha',\omega'$ and does not contain $\alpha,\omega$, the cyclic order is $\omega',\alpha',\alpha,\omega$, and $\omega'\notin U$. So on $U$ the ends of $e_1,\dots,e_{m-1}$ have the order $\mu$ if $n$ is odd, and $\mu'$ if $n$ is even. In both cases the last one belongs to $e_{m-1}$. As $w\disj e_{m-2}$ and $w$ is not disjoint from $e_{m-1}$, $w$ contains a point $p\in U$ between the end of $e_{m-2}$ and $\alpha$. If $\omega\notin h_1$, then $h_1$ is the part of $U$ between $\alpha'$ and $\alpha$, and
$p\in h_1$, contrary to $w\disj h_1$. So let $\omega\in h_1$. Then $h_1\not\subset h_2$, and $n$ is odd. As $p$ lies between $\omega'$ and $\alpha$, $p\notin h_2$; and $w$ contains neither $\omega\in h_1$ nor $\omega'\in e_{m-2}$. So $w\disj h_2$. But in a realization of $X\setminus\{e_2\}\cup\{w\}$, which exists by Lemma \ref{lem:RX}, $w\subset y$ contains a point of $e_{m-1}\cap y=(l(e_{m-1}),r(y))$, and this arc is contained in $h_2$, since $n$ is odd. This is a contradiction.

(b) We have $w\disj e_1$, as $e_1\inside h_2$. By the remark it is sufficient to show that $E\cup\{h_1,w\}$ is not realizable. In a realization of this set $w$ contains a point $p$ of $e_2\setminus e_1$, i.e.\ a point on $T$ between $t_1$ and $t_2$, and $w\cap A=\emptyset$. If $n$ is even, then $p\in h_1$ by Lemma \ref{lem:Eh}(b), contrary to $h_1\inside h_2$. Let $n$ be odd. Then $p\notin h_1$. In a realization of $X\setminus\{e_{m-1}\}\cup\{w\}$, which exists by Lemma \ref{lem:RX}, $w$ contains a point of
$e_2\setminus h_2$, which is the arc between $\omega'$ and $r(e_2)\in\Lambda_r$, and hence contained in $h_1$. So $w$ is not disjoint from $h_1$, and in the realization of $E\cup\{h_1,w\}$ it contains the arc from $p$ over $\Omega$ to the end of $h_1$ on $B$. This arc contains $y$; so $y\disj h_2$, a contradiction.

(c) As $w$ is uniform, it is not disjoint from the $e_i$, $i\in M$. By the remark $E\cup\{h_1,w\}$ is realizable, since $w\disj h_1$ and $n$ is odd. Consider a realization. By Lemma \ref{lem:Eh}(b) $h_1$ contains the points $b_1,\dots,b_{m-1}$. Let $\delta\in A$ be the end of $h_1$ in $A$. For $i\leq m-1$, $e_i\setminus h_1$ is the arc between $\delta$ and $t_i$. As $w$ is not disjoint from $e_3$ and $t_3$ precedes $t_2$, $w$ is not disjoint from $e_2$. In a realization of $X\setminus\{e_{m-1}\}\cup\{w\}$ the set
$e_2\setminus h_1$ is the arc $(l(e_2),\alpha')$, which is contained in $e_1\cap h_2$; so
\begin{equation}\label{eq:F3}
\text{$w$ is not disjoint from $e_1$ and $h_2$; and if $w\inside e_2$, then $w\inside e_1$ and $w\inside h_2$.}
\end{equation}
Hence in the realization of $E\cup\{h_1,w\}$ one end of $w$ lies between $\delta$ and $t_1$, and for $i\le m-1$ we have $w\inside e_i$ if $t_i\notin w$, and $w\cross e_i$ if $t_i\in w$.

Suppose that $t_i\notin w$ for all $i\in M$. As $t_3$ precedes $t_2$, $w\inside e_2$. By \eqref{eq:F3} $w$ is included in $h_2$, $e_1$ and all $e_i$.

Otherwise $t_i\in w$ for all $i\in M$, and also for $i=1,2$, since $t_1$ precedes $t_3$ and $t_2$ precedes $t_5$. So $w$ crosses $e_1,\dots,e_{m-2}$. Suppose that $t_{m-1}\notin w$. As $m$ is odd, $t_{m-1}$ is the last point on $T$, and $w\inside e_{m-1}$. By the remark $E\cup\{h_2,w\}$ is realizable. In a realization let $P,Q$ be the sets of all $i\le m-2$ such that $t_i\in w$, $b_i\in w$; so $P\cup Q=\{1,\dots,m-2\}$, $P\cap Q=\emptyset$. If both are not empty, then $w$ contains $A$, because $w\inside e_{m-1}$ does not meet
$\Omega$. So $1\in P$ and $2\in Q$, hence $2\notin P$, $1\notin Q$, $P\subseteq\{1,3\}$, $Q=\{2\}$ and $m\leq5$, a contradiction. If $P=\emptyset$, then $w$ contains $b_{m-1}$, which lies between $b_{m-3}$ and $b_{m-2}$, a contradiction. So $t_1,t_3\in w$, and by Lemma \ref{lem:Eh}(a) $w$ contains exactly one end of $h_2$; so $w\cross h_2$. But in a realization of $X\setminus\{e_2\}\cup\{w\}$ $w$ is contained in $e_{m-1}\setminus h_1=(l(e_{m-1}),\alpha')\subset h_2$, a contradiction. Hence $t_{m-1}\in w$ and $w\cross e_{m-1}$. As
$t_m$ precedes $t_{m-1}$, $t_m\in w$. If $b_m\notin w$, then $w\cross e_m$. If $b_m\in w$, then $y\inside w$. In a realization of $X\setminus\{e_2\}\cup\{w\}$ $w$ does not contain $\omega'\in h_1$, and it is not disjoint from $h_2$; so $w\inside h_2$ if $\omega\notin w$, and $w\cross h_2$ if $\omega\in w$. The latter holds if $y\inside w$.
\end{proof}
Applying $\rho$ to (a), (b), (c) we get:
\begin{enumerate}[label=(\alph*$'$)]
\item If $w\inside e_i^\circ$, $w\not\subset e_{i+1}^\circ$, then $i=1$, and $X\setminus\{e_1\}\cup\{w\}$ is an $\mathrm R(n)$ with $w$ in the place of $e_1^\circ$.
\item If $w\inside h_1^\circ$, $w\not\subset e_{m-1}^\circ$, then $X\setminus\{h_1\}\cup\{w\}$ is an $\mathrm R(n)$ with $w$ in the place of $h_1^\circ$.
\item If $n$ is odd, $w\inside h_2^\circ$ and $w\not\subset e_{m-3}^\circ$, then either $w$ is disjoint from $h_1^\circ$ and from all $e_i^\circ$; or $w$ crosses $e_1,\dots,e_m$, and $w\disj h_1^\circ$ or $w\cross h_1$; or $w$ crosses $e_2,\dots,e_m,h_1$, and $e_1^\circ\inside w$.
\end{enumerate}

\subsection{The ladder}
As in Section \ref{sec:path}, a vertex $z$ with a chosen side $z^\circ$ has \emph{type $l$} if $z^G=z^\circ$ and \emph{type $r$} if $z^G=\co{z^\circ}$. An \emph{inversion} of $X$ is a pair $i<j$ such that $e_i$ has type $r$ and $e_j$ has type $l$. From now on we choose $X$ among all subsets of $\PP(G)$ of type $\mathrm R$ with $n$ elements such that the number of inversions is minimal.

\begin{lemma}\label{lem:Rqp}
Let $1\le i<m$.
\begin{enumerate}[label=(\alph*)]
\item If $e_i,e_{i+1}$ have type $l$, then there is a vertex $q_{i+1}$ of type $r$ with $e_{i+1}^\circ\inside q_{i+1}^\circ$ such that $X\setminus\{e_{i+1}\}\cup\{q_{i+1}\}$ is an $\mathrm R(n)$ with $q_{i+1}^\circ$ in the place of $e_{i+1}^\circ$.
\item If $e_i,e_{i+1}$ have type $r$, then there is a vertex $p_i$ of type $l$ with $p_i^\circ\inside e_i^\circ$ such that $X\setminus\{e_{i}\}\cup\{p_{i}\}$ is an $\mathrm R(n)$ with $p_{i}^\circ$ in the place of $e_{i}^\circ$.
\item It is not possible that $e_i$ has type $r$ and $e_{i+1}$ has type $l$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We show more generally:
\begin{equation}\label{eq:Rq}
\parbox{.86\textwidth}{If a vertex $w$ is disjoint from $e_{i+1}^\circ$ and not disjoint from $e_i^\circ$, then $w\cross e_i$, and $X\setminus\{e_{i+1}\}\cup\{w\}$ is an $\mathrm R(n)$ with $\co w$ in the place of $e_{i+1}^\circ$.}
\end{equation}
By $\mathrm A(e_i,e_{i+1})$ there is such a vertex if $e_i,e_{i+1}$ have type $l$. Here $w\notin X$, because a side of an element of $X$ which is disjoint from $e_{i+1}^\circ$ is the complement of some $e_c^\circ$ with $c\ge i+3$, and then it is disjoint from $e_i^\circ$, too. If $w$ is uniform, then \eqref{eq:Rq} is Lemma \ref{lem:RU}(a). If $w$ is not uniform, then $w\cross h_1$ by Lemma \ref{lem:RX}; so $i+1<m$, because $h_1\inside e_m$. Moreover $e_{i+1}\inside\co w$, so $i+1\notin I(w)$ and $w^\circ=\co w$. Since $w$ is not disjoint from $e_i$, $e_i\not\subset w^\circ$, and $w^\circ\inside e_i$ would imply $e_{i+1}\inside e_i$; so $i\in I(w)$. Similarly
$w^\circ\inside e_{i+2}$ would imply $e_{i+1}\inside e_{i+2}$, and $e_{i+2}\inside w^\circ$ would imply $e_i\inside w^\circ$; so $i+2\in I(w)$. By Lemma \ref{lem:RX}(b) $I(w)=\{i,i+2\}$, and \eqref{eq:Rq} follows from Lemma \ref{lem:REX}.

(b) By $\rho$ we get from \eqref{eq:Rq}: if a vertex $w'$ is included in $e_i^\circ$ and not in $e_{i+1}^\circ$, then $w'\cross e_{i+1}$, and $X\setminus\{e_i\}\cup\{w'\}$ is an $\mathrm R(n)$ with $w'$ in the place of $e_i^\circ$. This implies (b).

(c) Suppose that $e_i^G=\co{e_i^\circ}$ and $e_{i+1}^G=e_{i+1}^\circ$. We use a $\mathrm C(e_i,e_{i+1})$. If a vertex $w$ is adjacent neither to $e_i$ nor to $e_{i+1}$, then $w\inside e_i^\circ$ and $w\disj e_{i+1}^\circ$, which contradicts \eqref{eq:Rq}. So there are adjacent vertices $w,w'$ with $w\disj e_{i+1}^\circ$ and $w'\inside e_i^\circ$. Then $w$ is not disjoint from $e_i^\circ$, and $w'$ is not included in $e_{i+1}^\circ$. So we can replace $e_i$ by $w'$. Since $w$ is
not disjoint from $w'$, we can apply \eqref{eq:Rq} to the new set and replace $e_{i+1}$ by $w$. We get an $\mathrm R(n)$ in which the $i$-th element of the path has type $l$ and the $(i+1)$-st element has type $r$, whereas all other elements are unchanged. It has fewer inversions than $X$, a contradiction.
\end{proof}

By (c) the types of $e_1,\dots,e_m$ are $l,\dots,l,r,\dots,r$. Let $j$ be the number of elements of type $l$. If $j=m$, we replace $e_m$ by the vertex $q_m$ of Lemma \ref{lem:Rqp}(a), and if $j=0$, we replace $e_1$ by $p_1$. So we may assume that $1\le j\le m-1$. We put $p_i:=e_i$ for $i\le j$ and $q_i:=e_i$ for $i>j$. Lemma \ref{lem:Rqp} gives $q_2,\dots,q_j$ and $p_{j+1},\dots,p_{m-1}$. So we have
vertices $p_1,\dots,p_{m-1}$ of type $l$ and $q_2,\dots,q_m$ of type $r$. Let $V_1=\{p_1\}$, $V_m=\{q_m\}$, and $V_i=\{p_i,q_i\}$ for $1<i<m$.

\begin{lemma}\label{lem:Rladder}
\begin{enumerate}[label=(\alph*)]
\item $p_i^\circ\inside q_i^\circ$; all elements of $V_i$ cross all elements of $V_{i+1}$; and $u^\circ\inside w^\circ$ for $u\in V_i$, $w\in V_c$, $c\ge i+2$.
\item For every transversal $\{u_1,\dots,u_m\}$, $u_i\in V_i$, the set $\{u_1,\dots,u_m,h_1,h_2\}$ is an $\mathrm R(n)$ with the standard sides $u_i^\circ,h_1^\circ,h_2^\circ$.
\item The subgraph of $G$ induced by the vertices $p_i,q_i$ has the edges $p_ip_{i'}$, $q_iq_{i'}$ for all $i\ne i'$, and $p_iq_{i'}$ for $i'=i+1$ and for $i'<i$.
\end{enumerate}
\end{lemma}
\begin{proof}
We can exchange one element $e_i$ by the other element of $V_i$. This gives (a) for all pairs which contain some $e_i$, and it shows that all elements of $V_2,\dots,V_{m-1}$ cross $h_1$ and $h_2$. Let $u\in V_i$, $w\in V_c$, $i<c$, $u,w\notin E$; so $2\le i<c\le m-1$. Then $e_1\inside w^\circ$, and $u^\circ$ is not disjoint from $e_1$; so $u^\circ$ and $w^\circ$ are not disjoint. By $\rho$ their complements are not disjoint either. So $u$ and $w$ cross, or one of $u^\circ,w^\circ$ is
included in the other one. From here on the proof of Lemma \ref{lem:ladder} applies literally; for the pairs $q_i,p_c$ with $i\le j<c$, $c\ge i+2$, note that $p_c$ would cross exactly the elements with the indices $i,c-1,c+1$ of the new path, where $c-1\in M$ and $(c+1)-i\ge3$, contrary to Lemma \ref{lem:RX}(b).
\end{proof}
By (b) the Lemmas \ref{lem:RX}, \ref{lem:REX}, \ref{lem:RU} hold for all transversals instead of $E$.

\subsection{The hubs}
\emph{We may assume that $h_1^G=h_1^\circ$ and $h_2^G=\co{h_2^\circ}$.} Suppose that $h_2^G=h_2^\circ$. By $\mathrm A(p_2,h_2)$ there is a vertex $w\disj h_2^\circ$ which is not disjoint from $p_2^\circ=p_2^G$. It does not belong to the ladder and is different from $h_1$, because the elements of $V_2,\dots,V_m$ and, for $n$ odd, $h_1$ cross $h_2$, and $p_1^\circ$ and, for $n$ even, $h_1^\circ$ are included in $h_2^\circ$. As $w$ does not cross $h_2$, it is uniform with respect to a transversal which contains $p_2$. So by Lemma \ref{lem:RU}(b) we can replace $h_2$ by $w$; the standard side of the new hub is $\co w$. The other elements of the ladder cross the new hub by Lemma \ref{lem:RX}(b), since they are not uniform; so the ladder and
its properties do not change. The statement on $h_1$ follows by $\rho$.

We write $h=h_1$ and $g=h_2$ for the vertices. As $h_1^\circ$ crosses all $u\in V_1\cup\dots\cup V_{m-1}$ and is included in $q_m^\circ=\co{q_m^G}$, \emph{$h$ is adjacent to all vertices of the ladder except $q_m$}. Similarly \emph{$g$ is adjacent to all vertices of the ladder except $p_1$}. If $n$ is odd, then $h$ and $g$ are adjacent; if $n$ is even, then $h_1^\circ\inside h_2^\circ=\co g$, and they are not adjacent.

\begin{proposition}\label{prop:R}
Under the assumptions of this section $G$ is $\mathrm R_1(m)$, $\mathrm R_2(m)$, $\mathrm R_3(m)$ or $\mathrm R_4(m)$, $m$ odd, or $\mathrm P_8(m-2)$, $m$ even.
\end{proposition}
\begin{proof}
In all cases we find one of these graphs, which are not CA graphs (Section \ref{sec:converse}), as an induced subgraph of $G$.

\emph{Let $n$ be even.} We map the vertices $p_i,q_i$, $1\le i\le m-2$, of $\mathrm P_8(m-2)$ to $p_{i+1},q_{i+1}$ and $x\mapsto p_1$, $y\mapsto q_m$, $a\mapsto g$, $b\mapsto h$. So the ladder together with $g$ and $h$ induces a $\mathrm P_8(m-2)$. (This graph contains a non-realizable set with $m+1=n-1$ elements, so this case does in fact not occur.)

\emph{Let $n$ be odd.} By $\mathrm A(p_4,h_1)$ there is a vertex $w$ which is not adjacent to $h$, but adjacent to $p_4$. So $w\disj h_1^\circ$, and $w$ is not disjoint from $p_4^\circ$. It does not belong to the ladder and is different from $h_2$, because among these vertices only $q_m$ is disjoint from $h_1^\circ$, and $q_m$ is not adjacent to $p_4$. As $w$ does not cross $h_1$, it is uniform with respect to all transversals, and we can apply Lemma \ref{lem:RU}(c). As $|M|\ge4$, its relation to the elements with indices in $M$ is the same for all transversals. So one of the following statements holds:
\begin{itemize}
\item[$L$:] $w$ is included in all sides $p_i^\circ,q_i^\circ$ and in $h_2^\circ$. Then $w$ is adjacent to all $p_i$, but to none of the $q_i$ and not to $h,g$.
\item[$b$:] $w$ crosses all elements of the ladder, and $w\inside h_2^\circ$. Then $w$ is adjacent to all vertices of the ladder, but not to $h,g$.
\item[$b'$:] $w$ crosses $h_2$ and all elements of the ladder except possibly $q_m$, and $q_m^G=\co{q_m^\circ}\inside w$ if $w$ does not cross $q_m$. Then $w$ is adjacent to $g$ and to all vertices of the ladder, but not to $h$.
\end{itemize}
By $\rho$ there is a vertex $w'$, which is found by an $\mathrm A(q_{m-3},h_2)$, such that one of the following statements holds:
\begin{itemize}
\item[$R$:] $w'$ is disjoint from all sides $p_i^\circ,q_i^\circ$ and from $h_1^\circ$. Then $w'$ is adjacent to all $q_i$, but to none of the $p_i$ and not to $h,g$.
\item[$b$:] as above.
\item[$b''$:] $w'$ is adjacent to $h$ and to all vertices of the ladder, but not to $g$.
\end{itemize}
If a vertex $b$ exists, then the ladder together with $h,g,b$ induces an $\mathrm R_1(m)$. Otherwise there are four cases. If $w=L$ and $w'=R$, then these two vertices are not adjacent, since $L\inside p_1^\circ$ and $R\disj p_1^\circ$, and we get an $\mathrm R_2(m)$. Let $w=L$ and $w'=b''$. If they are not adjacent, then $q_m,g,h,b''$ induce a $C_4$ and $L$ is adjacent to none of its vertices; so $G$ contains the graph of cycle type $C_4+K_1$, a contradiction. So they are adjacent, and we get an
$\mathrm R_3(m)$ with $b''$ in the role of $b$. The case that $w=b'$ and $w'=R$ is symmetric to this one: the reversal $p_i\leftrightarrow q_{m+1-i}$, $h\leftrightarrow g$ is an automorphism of the graph induced by the ladder and $h,g$. Finally let $w=b'$ and $w'=b''$. If they are not adjacent, then $p_1,q_m,h,b',b'',g$ induce the complement of a cycle $C_6$ (in this cyclic order); this is the graph $\mathrm D_1(6)$, which is not a CA graph. So $G$ has only six vertices, contrary to $n\ge10$. Hence they are
adjacent, and we get an $\mathrm R_4(m)$ with $b'$, $b''$ in the roles of $b$, $c$.
\end{proof}
%
\section{The converse}\label{sec:converse}
In this section we show that the graphs listed in the main theorem are minimal non-CA graphs. For the graphs of cycle type this was done in Theorem \ref{thm:cycle}, and for the $34$ sporadic graphs it is a finite computation (Section \ref{sec:comp}). So we have to consider the families $\mathrm D_1,\dots,\mathrm D_{11}$, $\mathrm P_1,\dots,\mathrm P_9$, $\mathrm R_1,\dots,\mathrm R_4$, which are defined in Section \ref{sec:intro}.

\subsection{The listed graphs are not circular-arc graphs}
\begin{proposition}\label{prop:nonCA}
For all admitted values of the parameter $k$ the graphs $\mathrm D_1(k),\dots,\mathrm D_{11}(k)$, $\mathrm P_1(k),\dots,\mathrm P_9(k)$, $\mathrm R_1(k),\dots,\mathrm R_4(k)$ are not CA graphs.
\end{proposition}
\begin{proof}
We use Lemma \ref{lem:witness}, where $\mathcal E$ consists of all pairs of elements of $X$. In each case we describe the set $X$ and the pocset $R$ on $X$, which is not realizable by Lemma \ref{lem:nonreal}. In no case $X$ contains a universal vertex. For crossing pairs $u,v$ we give the witnesses in the order $\mathrm A(u,v)$; $\mathrm A(v,u)$; $\mathrm C(u,v)$.

\emph{$\mathrm D_1$ and $\mathrm D_2$.} For $\mathrm D_1(k)=\co{C_k}$ let $X$ be the whole vertex set and $R=\FF_\III(k)$; the witnesses are given in the proof of Proposition \ref{prop:F3}. $\mathrm D_2(k)$ consists of the complement of an odd cycle $u_1,\dots,u_k$ and two non-adjacent vertices $h,h'$ which are adjacent to all $u_i$. Let $X=\{h,u_1,\dots,u_k\}$ and $R=\FF_\II(k+1)$ for $k\ge5$; for $k=3$ let $R$ be the claw with $h\cross u_1,u_2,u_3$, which is not realizable either. The witnesses for $h,u_i$ are $u_{i+1}$; $h'$; $h',u_{i+1}$, and
the witnesses for $u_i,u_j$ are the same as before.

\emph{$\mathrm D_3$--$\mathrm D_6$ and $\mathrm D_9$--$\mathrm D_{11}$.} Let $X=\{a,x,y,w_1,\dots,w_k\}$, and let $R$ be of type $\mathrm Q_{\sigma\tau}(k+3)$, where $\sigma$, $\tau$ are the types of $x$ and $y$, or of type $\mathrm T(k+3)$ for $\mathrm D_6$. Here $w_i^\circ=w_i$, and the nested pairs are: $w_i\disj w_{i+1}$; $x\disj a$; $x\disj w_i$ for $i$ even, $x\inside w_i$ for $i\ge3$ odd, and $x\disj w_1$ if $x$ has type $0$; $y\disj a$ if $k$ is odd and $y\inside a$ if $k$ is even; $y\disj w_i$ for $i\not\equiv k$ modulo $2$, $y\inside w_i$ for
$i\equiv k$ modulo $2$, $i<k$, and $y\disj w_k$ if $y$ has type $0$; $x\disj y$ except for $\mathrm D_6$. The disjoint pairs are not adjacent. If $i\geq3$ is odd, then $w_i$ is adjacent to all neighbours of $x$: these are $h$, vertices $w_j$ with $j$ odd, and possibly $u$, and $v$ (only if $k$ is even, hence $i\neq k$), and $y$ for $\mathrm D_6$. The inclusions $N[y]\subseteq N[w_i]$ are symmetric. If $k$ is even, then the neighbours of $y$, i.e.\ $a$, vertices $w_j$, and possibly $u,v$, belong to $N[a]$. The
witnesses are:
\begin{itemize}
\item for $w_i,w_j$, $j\ge i+3$: $w_{j-1}$; $w_{i+1}$; and one of the pairs $w_{i+1},w_{j+1}$ (if $j<k$) or $w_{i-1},w_{j-1}$ (if $i>1$) or $w_2,w_{k-1}$ (if $i=1$, $j=k\ge5$). For $i=1$, $j=k=4$ we use $x,w_3$ or $u,w_3$ if $x$ has type $0$ or $1$, respectively;
\item for $w_i,w_{i+2}$: $w_{i+3}$, or, if $i+2=k$, $y$ (type $0$) or $v$ (type $1$); $w_{i-1}$, or, if $i=1$, $x$ or $u$; $w_{i+1}$;
\item for $a,w_i$: $w_{i\pm1}$; $h$; $h,w_{i\pm1}$;
\item for $x,w_1$ ($x$ of type $1$): $u$; $a$; $w_2$;
\item for $y,w_k$ ($y$ of type $1$): $v$; $a$ if $k$ is odd and $h$ if $k$ is even; $w_{k-1}$;
\item for $x,y$ in $\mathrm D_6$: $u$; $v$; $a$.
\end{itemize}

\emph{$\mathrm D_7$ and $\mathrm D_8$.} Let $X=\{a,c,w_1,\dots,w_k\}$, and let $R$ be of type $\mathrm T(k+2)$: $w_i\disj w_{i+1}$, $c\disj a$, $c\disj w_i$ for $i$ even, $c\inside w_i$ for $i$ odd, $1<i<k$; all other pairs cross. The neighbours of $c$ are $h$, the $w_j$ with $j$ odd, $v$, and $u$ or $x$, and for $i$ odd, $1<i<k$, they are adjacent to $w_i$. The witnesses are as before, where $u$ in $\mathrm D_7$ and $x$ in $\mathrm D_8$ is an $\mathrm A(w_3,w_1)$ and $v$ is an $\mathrm A(w_{k-2},w_k)$; for
$c,w_1$: $u$ or $x$; $a$; $w_2$; for $c,w_k$: $v$; $a$; $w_{k-1}$.

\emph{$\mathrm P_1$--$\mathrm P_9$.} Let $X=\{a,x,y,p_1,\dots,p_{k-1},q_k\}$, and let $R$ be of type $\mathrm P_{\sigma\tau}(k+3)$, where $\sigma,\tau$ are the types of $x$, $y$, with the path $p_1,\dots,p_{k-1},\co{q_k}$. So $p_i\inside p_j$ for $i+2\le j<k$, $p_i\disj q_k$ for $i\le k-2$, $x\inside p_i$ for $2\le i<k$, $x\disj q_k$, $y\disj p_i$ for $i<k$, $x\disj y$; $x\disj p_1$ if $x$ has type $0$; $y\disj q_k$ if $y$ has type $0$; $x\inside a$ or $x\disj a$, and $y\inside a$ or $y\disj a$, according to whether
these vertices are adjacent or not; all other pairs cross. For $k$ odd $x$ and $y$ are both adjacent to $a$ or both not adjacent to $a$, and for $k$ even only $y$ is adjacent to $a$, as it is required by the definition of $\mathrm P_{\sigma\tau}(k+3)$. Let $j\ge i+2$. If $q_c$ is adjacent to $p_i$, then $c\le i+1<j$, so $q_c$ is adjacent to $p_j$; and every other neighbour of $p_i$ is adjacent to $p_j$, too. So $N[p_i]\subseteq N[p_j]$. The neighbours of $x$ are vertices $p_c$, possibly $q_1$, and
one of $a$, $b$ or none, so $N[x]\subseteq N[p_i]$ for $2\le i<k$; and $N[x]\subseteq N[a]$ or $N[y]\subseteq N[a]$ if $x$ or $y$ is adjacent to $a$. The witnesses are:
\begin{itemize}
\item for $p_i,p_{i+1}$, $i\le k-2$: $q_{i+1}$; $q_{i+2}$; $q_{i+2},q_{i+1}$;
\item for $p_{k-1},q_k$: $p_{k-2}$; $q_{k-1}$; $q_{k-1},p_{k-2}$;
\item for $a,p_i$: $q_i$, or $q_3$ if $i=1$; $x$ ($\mathrm P_1,\mathrm P_7,\mathrm P_9$) or $L$ ($\mathrm P_2$--$\mathrm P_4$) or $b$ ($\mathrm P_5,\mathrm P_6,\mathrm P_8$); $y$ ($\mathrm P_1$) or $R$ ($\mathrm P_2$--$\mathrm P_4,\mathrm P_7,\mathrm P_9$) or the pair $b,q_i$, resp.\ $b,q_3$ ($\mathrm P_5,\mathrm P_6,\mathrm P_8$);
\item for $a,q_k$: $p_1$; $y$ ($\mathrm P_1$) or $R$ ($\mathrm P_2$--$\mathrm P_4,\mathrm P_7,\mathrm P_9$) or $b$ ($\mathrm P_5,\mathrm P_6,\mathrm P_8$); $x$ ($\mathrm P_1,\mathrm P_7,\mathrm P_9$) or $L$ ($\mathrm P_2$--$\mathrm P_4$) or the pair $b,p_1$ ($\mathrm P_5,\mathrm P_6,\mathrm P_8$);
\item for $x,p_1$ ($x$ of type $1$): $q_1$; $q_2$; $q_3$. For $y,q_k$ ($y$ of type $1$): $p_k$; $p_{k-1}$; $p_{k-2}$.
\end{itemize}

\emph{$\mathrm R_1$--$\mathrm R_4$.} Let $X=\{h,g,p_1,\dots,p_{k-1},q_k\}$, and let $R$ be of type $\mathrm R(k+2)$ with the path $p_1,\dots,p_{k-1},\co{q_k}$, $h_1=h$ and $h_2=\co g$; note that $k+2$ is odd, and $k\geq5$. So the nested pairs are $p_i\inside p_j$ and $p_i\disj q_k$ as before, $h\disj q_k$ and $g\disj p_1$. Again $N[p_i]\subseteq N[p_j]$ for $j\ge i+2$. Let $(s,s')$ be $(b,b)$, $(L,R)$, $(L,b)$, $(b,c)$ for $\mathrm R_1,\mathrm R_2,\mathrm R_3,\mathrm R_4$; so $s$ is adjacent to all $p_i$ and not to $h$, and
$s'$ is adjacent to all $q_i$ and not to $g$. The witnesses for the pairs in the path are the same as for $\mathrm P_1$--$\mathrm P_9$. The others are:
\begin{itemize}
\item for $h,p_i$: $q_i$, or $q_3$ if $i=1$; $s$; $q_k$ if $i\le k-2$, and $q_k,q_{k-1}$ if $i=k-1$;
\item for $g,p_i$, $i\ge2$: $q_i$; $p_1$; $s',q_i$;
\item for $g,q_k$: $p_2$; $s'$; $p_1$;
\item for $h,g$: $p_1$; $q_k$; $b$ ($\mathrm R_1$), $L$ ($\mathrm R_2,\mathrm R_3$), $b,c$ ($\mathrm R_4$).\qedhere
\end{itemize}
\end{proof}

\subsection{Minimality of the infinite families}
\begin{proposition}\label{prop:min}
For all admitted values of $k$ the graphs $\mathrm D_1(k),\dots,\mathrm D_{11}(k)$, $\mathrm P_1(k),\dots,\mathrm P_9(k)$, $\mathrm R_1(k),\dots,\mathrm R_4(k)$ are minimal non-CA graphs.
\end{proposition}
We have to give a circular-arc model of $G-z$ for each of these graphs $G$ and every vertex $z$. We divide the circle by two points $l,r$ into two sides $T$ and $B$, both ordered from $l$ to $r$. An arc which contains exactly one of the points $l,r$ has one end on $T$ and one end on $B$; the other arcs are \emph{caps}, i.e.\ contained in $T$ or in $B$, unless we say something else. The \emph{side} $T$ (or $B$), when it is used as an arc, is an arc on $T$ which contains all ends of non-caps and all caps on $T$ with the exception of those which
are explicitly put before or after it. If $z$ is an arc, then $z^+$ is a slightly larger arc; its complement $\co{z^+}$ meets exactly those arcs which are not contained in $z$.

\begin{proof}[Proof for the dense type]
Let $w_1,\dots,w_k$ be a co-path, i.e.\ $w_i,w_j$ are adjacent iff $|i-j|\ge2$. If the arcs $w_i$ with $i$ odd contain $l$, those with $i$ even contain $r$, and the ends have the orders
\[\lambda=1,3,2,5,4,\dots\quad\text{and}\quad\lambda'=\dots,7,8,5,6,3,4,1,2,\]
one of them on $T$ and the other one on $B$, then we have a model of the co-path. We call it \emph{$x$-oriented} if the order on $T$ is $\lambda$, and \emph{$y$-oriented} if the order on $B$ is $\lambda$. On one side, which we call $S_1$, $w_1$ is the first one; if $k$ is even, then $w_k$ is the last one on $S_1$; if $k$ is odd, then $w_k$ is the first one on the other side $S_2$. Together with the sides $T$ and $B$ this is a model of the co-path and two non-adjacent vertices which are adjacent to all $w_i$.

\emph{$\mathrm D_1$, $\mathrm D_2$.} $\mathrm D_1(k)-z$ is a co-path. Let $z$ be a vertex of $\mathrm D_2(k)$. If $z$ belongs to the co-cycle, then we have a co-path and two non-adjacent vertices which are adjacent to all of its vertices. Otherwise $\mathrm D_2(k)-z$ is the complement of an odd cycle $C_{2s+1}$ together with a universal vertex; the complement of $C_{2s+1}$ is represented by the arcs $\{j,j+1,\dots,j+s-1\}$ of the cyclically ordered set $\mathbb Z_{2s+1}$.

\emph{Standard positions.} In the other graphs the position of the vertices $x,y,u,v,c$ is described as follows. All statements about their neighbours in the co-path are immediately clear.
\begin{itemize}
\item[$x$:] a cap on $S_1$, which lies between the end of $w_1$ and the next one (type $0$), or which contains the end of $w_1$ and no other $w_i$-end (type $1$).
\item[$y$:] for $k$ odd a cap on $S_2$, between the end of $w_k$ and the next one, or containing the end of $w_k$ and no other $w_i$-end. For $k$ even a cap on $S_1$, between the end of $w_k$ and the preceding one, or containing only the end of $w_k$.
\item[$u$:] contains $r$; its end on $S_1$ is immediately after the one of $w_1$, and inside of $x$ if $x$ exists; its end on $S_2$ is after the ends of all $w_i$. So $u\disj w_1$, and $u$ crosses all other $w_i$.
\item[$v$:] for $k$ odd $v$ contains $r$; its end on $S_2$ is immediately after the one of $w_k$, and inside of $y$ if $y$ exists; its end on $S_1$ is after the ends of all $w_i$. For $k$ even $v$ contains $l$; its end on $S_1$ is immediately before the one of $w_k$, and inside of $y$ if $y$ exists; its end on $S_2$ is before the ends of all $w_i$.
\end{itemize}
In all cases $u$ and $v$ meet; $u$ is adjacent to $y$ iff $k$ is even, and $v$ is adjacent to $x$ iff $k$ is even, as it should be.

\emph{$z=w_i$.} Now the two parts $W'=\{w_1,\dots,w_{i-1}\}$ and $W''=\{w_{i+1},\dots,w_k\}$ can be moved independently. The elements $w_j$ of $W'$ contain $l$ for $j$ odd and $r$ for $j$ even; for the elements of $W''$ it is the other way round. On $T$ all ends of $W''$ precede those of $W'$, on $B$ all ends of $W'$ precede those of $W''$; so all elements of $W'$ cross all elements of $W''$. $w_1$ is the first element of $W'$ on $T$. If $k$ is odd, then $r\in w_k$, and $w_k$ is the last element of $W''$ on $T$; if $k$ is even, then
$l\in w_k$, and $w_k$ is the first element of $W''$ on $B$. The hub $h$ is the side $T$ and $a$ is the side $B$. $x$ is a cap on $T$, between the end of $w_1$ and the next one, or containing the end of $w_1$ only. $y$ is a cap on $T$ between the end of $w_k$ and the preceding one, or containing the end of $w_k$ only, if $k$ is odd; for $k$ even it is a cap on $B$ between the end of $w_k$ and the next one, or containing the end of $w_k$ only. $u$ contains $r$, its end on $T$ is immediately after the one of $w_1$ (inside of $x$),
its end on $B$ is between $W'$ and $W''$. If $k$ is odd, then $v$ contains $l$, its end on $T$ is immediately before the one of $w_k$ (inside of $y$), and its end on $B$ is between $W'$ and $W''$, after the one of $u$. If $k$ is even, then $v$ contains $r$, its end on $B$ is immediately after the one of $w_k$ (inside of $y$), and its end on $T$ is between $W''$ and $W'$. As the ends of $w_k$ and $w_1$ on $T$ are neighbours for $k$ odd, we can let $x$ and $y$ overlap for $\mathrm D_6$. For $\mathrm D_7$ and $\mathrm D_8$
let $c$ be a cap on $T$ which contains the ends of $w_k$ and $w_1$, and of $v$ and $u$, but of no other $w_i$, and let $x$ in $\mathrm D_8$ begin inside of $c$, after the ends of $w_1$ and $v$, and end outside of $c$, before the next end of $W'$. If $i=1$ or $i=k$, then $W'$ or $W''$ is empty, and the conditions on the end of $w_1$ or $w_k$ are void.

\emph{$z=a$ and $z=h$.} Let $k$ be odd. We take the $x$-oriented model, $x$ and $c$, $u$, $v$, $y$ in standard position; so $x$ is on $T$ and $y$ is on $B$. For $\mathrm D_6$ we extend $x$ and $y$ such that both contain $l$. For $\mathrm D_7$, $\mathrm D_8$ let $c$ be an arc which contains $l$, the end of $w_1$ (and $u$) on $T$, the end of $w_k$ and $v$ on $B$, and no other ends of the co-path; in $\mathrm D_8$ $x$ begins inside of $c$ and ends outside of $c$. If $z=a$, then $h$ is universal in $G-z$, and we have a model. If $z=h$, let
$a$ be the arc which contains $r$, begins on $T$ immediately after $x$ (after $c$ for $\mathrm D_7$), and ends on $B$ immediately after $y$, resp.\ $c$. It meets $w_1$ on $B$, $w_k$ on $T$ and all the other $w_i$. Let $k$ be even. If $z=a$, we take the $y$-oriented model; $S_1=B$, $x,y,u,v$ are in standard position, and $h=\co{y^+}$. The case $z=h$ is symmetric, where the symmetry reverses the co-path and exchanges $a$ and $h$, $x$ and $y$, $u$ and $v$.

\emph{$z=x$ and $z=y$.} If $z=x$, we take the $y$-oriented model with $h=T$, $a=B$, and $u,v,y$ in standard position; for $k$ odd $y$ is on $S_2=T$, for $k$ even it is on $S_1=B$. If $z=y$, we take the $x$-oriented model with $h=T$, $a=B$, and $u,v,x$ in standard position. In $\mathrm D_8-x$ let $c$ be a cap on $T$ which contains the ends of $w_k$ and $v$ and is to the left of all other ends in the $y$-oriented model.

\emph{$z=u$ and $z=v$.} For $z=u$ we take the model for $z=x$, and put $x$ on $T$ before all ends of the co-path and of $v$; for $\mathrm D_6$ we let $x$ and $y$ overlap. For $z=v$ we take the model for $z=y$ and put $y$ on the first place on $T$ if $k$ is odd, and on the last place on $B$ if $k$ is even; for $\mathrm D_6$ $x$ and $y$ overlap. In $\mathrm D_7-u$ $c$ has the same position as in $\mathrm D_8-x$, and $\mathrm D_7-v$ is symmetric. In $\mathrm D_8-v$ we take the $x$-oriented model, $c$ contains the end of $w_1$ on $T$
and is to the left of all others, and $x$ is in standard position and overlaps $c$.

\emph{$z=c$} ($\mathrm D_7,\mathrm D_8$). We take the $x$-oriented model with $h=T$, $a=B$, and $u$, $v$, $x$ in standard position.
\end{proof}

\begin{proof}[Proof for the path type]
Let the \emph{level} $i$ be the set of those of the vertices $p_i,q_i$ which belong to $G$. We use arcs $p_i\ni l$ and $q_i\ni r$ and describe the ends of $p_i$ and of $q_i^\circ=\co{q_i}$ on $T$ and $B$. If the ends of the levels are consecutive on both sides, with $p_i\subset q_i^\circ$, and if the orders of the levels are $\mu=1,3,2,5,4,\dots$ on one side and $\mu'=2,1,4,3,\dots$ on the other side, then this is a model of the ladder. It is called \emph{$x$-oriented} if the order on $T$ is $\mu$, and \emph{$y$-oriented} if the order on
$B$ is $\mu$. In the $x$-oriented model level $1$ is the first one on $T$, and level $k$ is the last one on $B$ for $k$ odd, on $T$ for $k$ even. In the $y$-oriented model level $1$ is the first one on $B$, and level $k$ is the last one on $T$ for $k$ odd, on $B$ for $k$ even. We say that $x$ is in \emph{standard position} if it is a cap on a side on which level $1$ is the first one, and lies between the end of level $1$ and the next one (type $0$) or contains the ends of level $1$ and no others (type $1$). Similarly $y$ is in
standard position if it is a cap on a side on which level $k$ is the last one, and lies between the end of level $k$ and the preceding one, or contains the ends of level $k$ only. $L$ and $R$ are always caps before, resp.\ after all other ends of the ladder on their side.

(1) \emph{Let $z$ be a vertex of level $i$.} Then the levels $<i$ and the levels $>i$ can be oriented independently: we take the levels $<i$ $x$-oriented and the levels $>i$ $y$-oriented, and on both sides the former precede the latter ones. Let $1<i<k$, and let $z'$ be the other vertex of level $i$. If $z'=q_i$, then the ends of $q_i^\circ$ are after all levels $<i$ and before all levels $>i$, except that on $T$ for $i$ odd, on $B$ for $i$ even, it is immediately before level $i-1$, which is the last one of the levels $<i$ on this side. So
$q_i^\circ$ includes the levels $\le i-2$, crosses level $i-1$ and is included in the levels $>i$, as it is required by the adjacencies of $q_i$. The case $z'=p_i$ is symmetric.

\emph{$\mathrm P_1$--$\mathrm P_9$.} Let $1<i<k$. We put $x$ on $T$, and $y$ on $T$ if $k$ is odd, on $B$ if $k$ is even, both in standard position. In $\mathrm P_1$ and for $k$ even let $a$ be the side $B$, in $\mathrm P_2$--$\mathrm P_4$ let $a$ be the side $T$. The vertex $b$ is the side $T$. $L$ and $R$ are on $B$ if $k$ is odd, and $R$ is on $T$ if $k$ is even. This is a model of $G-z$. If $z=p_1$, then we do the same; the ends of $q_1^\circ$, if $q_1$ exists, are put before all others, and $x$ is put on $T$ after $q_1^\circ$ and before all other
ends. If $z=q_1$, then we take the $y$-oriented model of the ladder, and put $x$ on $T$ before all other ends. In the case $i=k$ the positions of $a,b,L,R,x$ are the same as for $1<i<k$. If $z=q_k$, then the ends of $p_k$, if $p_k$ exists, are put after all others, and $y$ is put on its side before the end of $p_k$ and after all other ends of the ladder. If $z=p_k$, then we take the $x$-oriented model of the ladder, and put $y$ on its side after all other ends of the ladder.

(2) \emph{$\mathrm P_1$--$\mathrm P_9$, $z=x$ or $z=y$.} We take the $y$-oriented model if $z=x$, and the $x$-oriented model if $z=y$; the other vertices are put on the same places as in (1).

(3) \emph{$\mathrm P_1$--$\mathrm P_9$, $z\in\{a,b,L,R\}$.} If $k$ is odd, we take the $y$-oriented model, and $x$ on $B$, $y$ on $T$ in standard position. If $k$ is even, we take the $x$-oriented model, and $x$ and $y$ on $T$ in standard position. $L$ and $R$ are caps on $B$. If $a$ or $b$ exists in $G-z$, then only one of them, and it is adjacent to all other vertices except one, namely $a$ to all but $x$ ($k$ even), $R$ ($z=L$) or $L$ ($z=R$, $k$ odd), and $b$ to all but $y$. So we represent it by the complement of $x^+$, $R^+$, $L^+$ or $y^+$; the
caps $x,y,L,R$ do not contain another arc.

(4) \emph{$\mathrm R_1$--$\mathrm R_4$.} If level $k$ is the last one on $T$, let $h$ be the cap on $T$ which begins at $l$ and ends immediately before the end of $q_k^\circ$. If level $1$ is the first one on $T$, let $g$ be the cap on $T$ which begins immediately after the end of $p_1$ and ends at $r$. Let $L$, $R$ be on $B$, and let $b$ in $\mathrm R_1$ be the side $B$. A vertex which is adjacent to all vertices except $h$ ($b$ in $\mathrm R_4$) is represented by an arc which begins on $T$ after the end of $h$, before $r$, contains $r$ and $B$, and ends
at $l$. Similarly, the vertex $b$ in $\mathrm R_3$ and $c$ in $\mathrm R_4$, which is not adjacent to $g$ and adjacent to all other vertices, is represented by an arc which begins at $r$, contains $B$ and $l$ and ends on $T$, after the beginning of $h$ and before $g$. With these arcs we get a model of $G-z$ if $z$ is a vertex of the ladder, by the construction of (1), since then level $1$ is the first one and level $k$ is the last one on $T$; if $z=p_1$, then $g$ begins before all ends of the ladder, but after the
beginning of $h$; the case $z=q_k$ is symmetric. For $z=h$ and $z=g$ we use the same arcs with the $x$-oriented and the $y$-oriented ladder, respectively.

Now let $z\in\{b,c,L,R\}$. If $z$ is $b$ in $\mathrm R_1$, $\mathrm R_4$ or $L$ in $\mathrm R_2,\mathrm R_3$, then $h$ is adjacent to all vertices of $G-z$ except $q_k$ and possibly $R$, and $R\subset q_k$ in our models. So we can put $h=\co{q_k^+}$. If $z$ is $b$ in $\mathrm R_1,\mathrm R_3$, $R$ in $\mathrm R_2$, or $c$ in $\mathrm R_4$, then similarly we can put $g=\co{p_1^+}$. In the first case we take the $x$-oriented model, and $g$ as above (or, for $\mathrm R_1$, $g=\co{p_1^+}$); in the second case we take the $y$-oriented model, and $h$ as above. The other
vertices are represented as before.
\end{proof}
These models are explicit, and we have checked them by computer for all $k\le14$ (Section \ref{sec:comp}).

\subsection{Proof of the main theorem}
By Theorem \ref{thm:cycle}, Proposition \ref{prop:min} and the computation (C3) in Section \ref{sec:comp} all graphs in Theorem \ref{thm:main} are minimal non-CA graphs. As induced subgraphs of CA graphs are CA graphs, no CA graph contains one of them.

Conversely, let $G'$ be a graph which is not a CA graph. It contains a minimal non-CA graph $G$ as an induced subgraph. $G$ has neither twins nor universal vertices, so $\PP(G)$ is defined and not realizable by Theorem \ref{thm:hsu}. If $\PP(G)$ contains an $\FF_\I(m)$ for some $m\ge5$, then $G$ is of cycle type by Theorem \ref{thm:cycle}. Otherwise let $n$ be the smallest number of elements
of a non-realizable subset of $\PP(G)$. If $n\le9$, then $G$ was found in the computation (C2), so it is one of the graphs in the theorem. If $n\ge10$, let $X$ be a non-realizable subset with $n$ elements, chosen as in Section \ref{sec:setting}. By Theorem \ref{thm:A} it belongs to one of the families of Definition \ref{def:fam}, but not to $\FF_\I$. If $X$ is of type $\FF_\III$ or $\FF_\II$, then
$G$ is a $\mathrm D_1(k)$ or a $\mathrm D_2(k)$ by Propositions \ref{prop:F3} and \ref{prop:F2}. If $X$ is of type $\mathrm Q$ or $\mathrm T$, then $G$ is one of the graphs $\mathrm D_3(k),\dots,\mathrm D_{11}(k)$ by Propositions \ref{prop:Q} and \ref{prop:T}. If $X$ is of type $\mathrm P$ or $\mathrm R$, then by the choice of $X$ the assumptions of Section \ref{sec:path} or \ref{sec:R}
are satisfied, and $G$ is one of the graphs $\mathrm P_1(k),\dots,\mathrm P_9(k)$, $\mathrm R_1(k),\dots,\mathrm R_4(k)$ by Propositions \ref{prop:P} and \ref{prop:R}.\qed
%
\section{Computations}\label{sec:comp}
The proof of the main theorem depends on a computer in exactly three places:
\begin{itemize}
\item[(C1)] the determination of all obstructions with at most $10$ elements (Theorem \ref{thm:A} for $n\le10$);
\item[(C2)] the determination of all minimal non-CA graphs $G$ such that $\PP(G)$ has a non-realizable subset with at most $9$ elements (Section \ref{sec:setting});
\item[(C3)] the fact that the $34$ sporadic graphs are minimal non-CA graphs.
\end{itemize}
In (C1) and (C2) the search spaces are finite and were exhausted. All other computations which are mentioned below are only checks. The programs and their output belong to the ancillary files of this paper. They are collected in the file \texttt{anc/programs\_and\_data.json}, from which the script \texttt{anc/restore.py} writes the original files; \texttt{anc/README.md} explains how to run them.

\paragraph{The test of realizability.} All programs use the same simple test for pocsets with $n$ elements: the $n$ arcs are inserted one after the other into a cyclic sequence of end points, at all places where the relations to the previous arcs are the prescribed ones. A graph is tested by deleting universal vertices and all but one vertex of each class of twins, and testing the pocset
$\PP(G)$ (Theorem \ref{thm:hsu}). For all $1245$ graphs with $4$ to $7$ vertices we compared this with a test which does not use normalized models, but inserts the arcs in all possible ways such that the adjacencies are correct. There was no difference.

\subsection*{(C1) Obstructions with at most ten elements}
(\texttt{pocset\_mt2.cpp}.) An obstruction with $n$ elements is an extension of a realizable pocset with $n-1$ elements by one element. For $n=2,\dots,10$ the program extends all realizable pocsets with $n-1$ elements by one element in all possible ways, such that the axioms are satisfied and all subsets with four elements are realizable or the new pocset itself has four elements, and tests whether
the result is realizable and, if it is not, whether all subsets with $n-1$ elements are realizable. Isomorphic pocsets (up to flips) are identified by a canonical form, which is computed with \texttt{nauty}. Two of the relations of the new element can be excluded for the first pair which does not cross, by flipping the new element. The result is:
\begin{center}\small
\begin{tabular}{lrrrrrrrrr}\toprule
$n$ & 2&3&4&5&6&7&8&9&10\\\midrule
realizable pocsets & 2&5&17&78&527&4916&60308&895554&--\\
obstructions &0&0&1&1&15&29&11&9&11\\\bottomrule
\end{tabular}
\end{center}
For $n=8,9,10$ the obstructions are the ones in Definition \ref{def:fam}: $\FF_\I$, $\mathrm P_{00}$, $\mathrm P_{01}$, $\mathrm P_{11}$, $\mathrm Q_{00}$, $\mathrm Q_{01}$, $\mathrm Q_{11}$, $\mathrm T$, $\mathrm R$ and, for $n$ even, $\FF_\II$ and $\FF_\III$.

\subsection*{(C2) Graphs with small non-realizable sets}
(\texttt{lift3.cpp}.) We order all obstructions with at most $9$ elements, together with the choice of the flipped elements, first by the number of elements, then by decreasing number of disjoint pairs, and then in an arbitrary way. Let $G$ be a minimal non-CA graph such that $\PP(G)$ has a non-realizable subset with at most $9$ elements, and let $X$ be a non-realizable subset
which comes first in this order. If $X$ is an $\FF_\I(n)$, then $G$ is of cycle type by Theorem \ref{thm:cycle}. Let $W$ be a minimal set of vertices outside of $X$ such that $X\cup W$ satisfies the following \emph{requirements}: it contains the witnesses for all crossing pairs in $X$ and, for each element of $X$ which does not cross any other one, a vertex which is not adjacent to it. By Corollary \ref{cor:witness} we have $V(G)=X\cup W$. So no vertex of $W$ can be omitted, and each of them is not adjacent to some element of $X$.

For each $X$ (given with the choice of flipped elements, up to automorphisms) the program constructs all possible sets $W$ in a depth-first search. A state consists of the graph which is induced on $X\cup W'$, $W'\subseteq W$, and of the relations in $\PP(G)$ between the elements of $X$ and those of $W'$. As long as there are requirements in $X$ which are not satisfied, the program chooses a crossing pair $u,v$ with $u\in X$, $v\in X\cup W'$,
and one of the witnesses $\mathrm A(u,v)$, $\mathrm A(v,u)$, $\mathrm C(u,v)$ which is missing, or a missing vertex which is not adjacent to a given element of $X$, and tries all possibilities for this vertex (or for the first missing one of the two vertices of $\mathrm C(u,v)$), where a possibility consists of the relations to the elements of $X$ and the adjacencies to $W'$. After a possibility in which this vertex completes the witness has been treated, it is excluded in the following branches. A state is discarded if
\begin{itemize}
\item[(i)] the relations violate the axioms of a pocset; or there is a non-realizable set of elements, all of whose relations are known, which precedes $X$ (the program looks only for some of these sets);
\item[(ii)] some $w\in W'$ is not needed for any requirement in $X$, given the other vertices;
\item[(iii)] a missing witness of such a pair $u,v$ can no longer be added;
\item[(iv)] the graph on $X\cup W'$ is not a CA graph. (In this case $G$ is equal to this graph; so it is recorded if it is a minimal non-CA graph.)
\end{itemize}
The program was applied to all $46$ obstructions with $4$ to $7$ elements, and to the $10$ and $8$ obstructions with $8$ and $9$ elements which are different from $\FF_\I(n)$. In total these are $6635$ cases (obstructions with a choice of flipped elements), and the search terminated in all of them; there was no restriction on the number of vertices which became effective. It found $169$ graphs. The following
table shows the number of these graphs according to the number of elements of the smallest non-realizable subset of $\PP(G)$.
\begin{center}\small
\begin{tabular}{crr>{\raggedright\arraybackslash}p{.56\textwidth}}\toprule
elements & cycle type & sporadic & infinite families\\\midrule
$4$ & $0$ & $12$ & $\mathrm D_2(3)$\\
$5$ & $14$ & $0$ & --\\
$6$ & $24$ & $11$ & $\mathrm D_1(6)$, $\mathrm D_2(5)$, $\mathrm D_3(3),\dots,\mathrm D_6(3)$, $\mathrm P_1(3),\dots,\mathrm P_4(3)$\\
$7$ & $47$ & $11$ & $\mathrm D_7(5)$, $\mathrm D_8(5)$, $\mathrm D_9(4),\dots,\mathrm D_{11}(4)$, $\mathrm P_5(4),\dots,\mathrm P_9(4)$, $\mathrm R_1(5),\dots,\mathrm R_4(5)$\\
$8$ & & $0$ & $\mathrm D_1(8)$, $\mathrm D_2(7)$, $\mathrm D_3(5),\dots,\mathrm D_6(5)$, $\mathrm P_1(5),\dots,\mathrm P_4(5)$\\
$9$ & & $0$ & $\mathrm D_7(7)$, $\mathrm D_8(7)$, $\mathrm D_9(6),\dots,\mathrm D_{11}(6)$, $\mathrm P_5(6),\dots,\mathrm P_9(6)$, $\mathrm R_1(7),\dots,\mathrm R_4(7)$\\\bottomrule
\end{tabular}
\end{center}
(One more graph, $\mathrm D_4(7)$, whose smallest non-realizable set has $10$ elements, was found as a by-product of (iv).) This proves the completeness part of the main theorem for these graphs, and defines the list of the sporadic graphs: they are the graphs which are neither of cycle type nor belong to one of the $24$ families.

\emph{Checks.} The numbers $14$, $24$, $47$ of graphs of cycle type are the numbers of graphs in Definition \ref{def:cycle} for $m=4,5,6$, and the graphs agree; the largest one has $19$ vertices. So the search reproduces Theorem \ref{thm:cycle} in these cases. The graphs with at most $12$ vertices were also found in an independent way, see below.

\subsection*{(C3) The sporadic graphs}
For each of the $34$ graphs in Section \ref{sec:intro} the test shows that it is not a CA graph and that all its vertex-deleted subgraphs are CA graphs. The second test mentioned above, which does not use normalized models, gives the same result (\texttt{validate.cpp}).

\subsection*{Checks}
\begin{itemize}
\item \emph{All graphs with at most $12$ vertices} (\texttt{caprune.cpp}). With the generator \texttt{geng} of \texttt{nauty}, which was modified so that it extends only CA graphs, we determined all minimal non-CA graphs with at most $12$ vertices. This does not use Theorem \ref{thm:A}. The result agrees with the main theorem:
\begin{center}\small
\begin{tabular}{lrrrrrrrr}\toprule
vertices&5&6&7&8&9&10&11&12\\\midrule
minimal non-CA graphs&2&5&12&15&22&22&23&27\\
\quad cycle type&1&1&2&3&7&8&14&16\\
\quad infinite families $\mathrm D_i,\mathrm P_i,\mathrm R_i$&1&1&2&3&7&8&9&11\\
\quad sporadic&0&3&8&9&8&6&0&0\\\bottomrule
\end{tabular}
\end{center}
\item \emph{Known theorems.} The main theorem contains some published characterizations, and we compared the lists.
\begin{itemize}
\item Trotter and Moore \cite{TM} (we use the list as it is printed in \cite{Signed}): the complement of a bipartite graph is a CA graph iff it does not contain one of the graphs $\mathrm C_n$, $\mathrm T_n$, $\mathrm W_n$, $\mathrm D_n$, $\mathrm M_n$, $\mathrm N_n$, $\mathrm G_1$, $\mathrm G_2$, $\mathrm G_3$ defined there. For all orders up to $18$ these are exactly the graphs in our
list which are complements of bipartite graphs. In our notation they are, in this order, the members of the families $\mathrm D_1$, $\mathrm D_7$, $\mathrm D_6$, $\mathrm D_{11}$, $\mathrm P_8$, $\mathrm R_4$, and the sporadic graphs $S_{34}$, $S_{33}$, $S_{32}$.
\item Cao and Krawczyk \cite{CK3} determined all minimal non-CA graphs which are chordal. For all orders up to $17$ these are exactly the chordal graphs in our list. (All graphs of dense or path type contain an induced $C_4$, so the chordal graphs in our list are of cycle type or sporadic.)
\item For the classes of $P_4$-free, paw-free, diamond-free, and claw-free chordal graphs, the numbers of the minimal non-CA graphs in \cite{BDGS} agree with the numbers in our list for all orders up to $14$.
\end{itemize}
\item \emph{Exchange of vertices} (\texttt{exchange.cpp}). For all $255$ listed graphs $G$ with $11$ to $16$ vertices, all vertices $v$ and all possible neighbourhoods of a new vertex $v'$ in $G-v$ we tested whether $G-v+v'$ is a minimal non-CA graph. All minimal non-CA graphs which were found are in the list.
\item \emph{The definitions} (\texttt{check\_paper\_tables.py}). The graphs which are defined by Tables \ref{tab:dense} and \ref{tab:path} and the codes in Figure \ref{fig:sporadic} are the ones which are used by the programs.
\item \emph{The families} (\texttt{check\_converse.py}, \texttt{check\_models.py}, \texttt{direct\_small.py}). The witnesses in the proof of Proposition \ref{prop:nonCA} were checked for all $k\le13$, the models in the proof of Proposition \ref{prop:min} for all $k\le14$ (ladders) and $k\le15$ (dense type). Independently of these proofs, the realizability test shows that the graphs are minimal non-CA graphs for $k\le11$.
\item \emph{The proofs in Sections \ref{sec:path} and \ref{sec:R}} (\texttt{check\_maps.py}, \texttt{check\_Rhand.py}). The identifications of the resulting graphs with the graphs in the list were checked for $7\le k\le16$. For $10\le n\le13$ it was tested by exhaustive search that the vertices whose existence is excluded in Section \ref{sec:R}
do not exist.
\end{itemize}

\subsection*{A formalization in Lean}
The directory \texttt{anc/lean} contains a formalization in Lean 4 with the library Mathlib (both in version 4.37.1). Its statement \texttt{Characterization} (file \texttt{Defs.lean}) is the main theorem: a finite simple graph is the intersection graph of closed arcs of the circle $\mathbb R/\mathbb Z$ iff no graph of the list is isomorphic to one of its induced subgraphs.
The following parts are proved without further hypotheses:
\begin{itemize}
\item the graphs in the list are not CA graphs (\texttt{IsCircularArc.not\_hasForbidden}), and they become CA graphs if any vertex is deleted (\texttt{listIsMinimal}); this includes (C3);
\item Theorem \ref{thm:A} for $n\ge10$ (\texttt{largeObstructions}); the proof differs from the one in this paper, and it also covers the case $n=10$, which is a part of (C1) here;
\item a minimal non-CA graph $G$ for which the smallest non-realizable subset of $\PP(G)$ has at least $10$ elements contains a graph of the list (\texttt{liftCases}).
\end{itemize}
The implication that every graph which is not a CA graph contains a graph of the list is proved under one hypothesis, \texttt{SmallWitnessSearch}, which is the result of (C2): if $G$ is a minimal non-CA graph and $\PP(G)$ has a non-realizable subset with at most $9$ elements, then $G$ contains a graph of the list. This hypothesis is not checked by Lean; it relies on the programs \texttt{lift3.cpp} and
\texttt{pocset\_mt2.cpp}. So the formalization does not verify the main theorem unconditionally. The final theorem is \texttt{characterization\_of\_witnessSearch} in the file \texttt{Main.lean}; it uses only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
%
\phantomsection
\section*{Provenance}\label{sec:prov}
Tom Bradschetl was assigned the exploration of this problem about a decade ago by Ekkehard K\"ohler, for a thesis in completion of his degree as Master of Applied Mathematics at the Brandenburg University of Technology (BTU) in Cottbus. He has since left academia, and has not been affiliated with the BTU or any other academic institution.

Bradschetl got curious over the Christmas holidays and asked Claude to solve this problem, which it did with minimal input. This interaction is documented in the ancillary file \texttt{anc/\allowbreak provenance/\allowbreak interaction.md}.

\paragraph{Input.} The mathematical input was a conjectured list with the four groups of Section \ref{sec:intro}: a description of the graphs of cycle type, the numbers of the families of dense type ($11$) and of path type ($13$) with short descriptions (exact ones for $\mathrm D_1$ and $\mathrm D_2$), and the number ($34$) and the orders of the sporadic graphs, with one example. This list was not found by Bradschetl himself: it came from another interaction with an AI, to which he had given the same task, and which was still unfinished at the time of writing. The list came without a proof. The exact definitions of the remaining families, the sporadic graphs, the
proof, the programs, the formalization, and the text of this paper were worked out by Claude in the documented session.

\paragraph{Model and settings.} The proof and the paper were produced on 31 December 2026 in one session with the model and the settings stated on the title page. The formalization was finished, and the references were checked and corrected, on 1 January 2027 in the same session. Claude was used for all parts of the work: to find the proof, to write and run the programs, to search the literature on the web, to write the formalization, and to write the text. Besides Claude, the programs \texttt{nauty} \cite{MP} and Lean with Mathlib were used. A smaller model, Claude Haiku 5.5, was used once to read a list on a web page. Three further instances of Claude Opus 5.6 read the proofs; they found one gap and some omissions, which were repaired.

\paragraph{Verification.} No mathematician has checked the proof so far. The formalization in Lean, which Claude Opus 5.6 wrote mostly at effort level \texttt{xhigh}, proves the main theorem under one hypothesis, the result of the computation (C2); see the end of Section \ref{sec:comp}.
%

\end{document}